\newif\iftenpoint
\tenpointfalse
\iftenpoint
  \documentclass[10pt,a4paper]{article}
\else
  \documentclass[9pt,a4paper]{extarticle}
\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=20mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\iftenpoint\fi
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathptmx}
\usepackage{enumitem,microtype,fancyhdr,indentfirst}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=3]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={On the Turán problem for cycles of length 0 modulo k},
 pdfauthor={Minghui Yu},pdfsubject={Extremal graph theory},pdfkeywords={cycle lengths, extremal graphs, Turán numbers}}
\newcommand{\ex}{\operatorname{ex}}

\newtheoremstyle{flushstatement}{5pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}
  {\itshape}{0pt}{\bfseries}{.}{.5em}{}
\theoremstyle{flushstatement}
\makeatletter
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont\topsep 5pt plus 1pt minus 1pt\relax
  \trivlist\item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother
\renewenvironment{abstract}{%
  \par\small{\centering\bfseries Abstract\par}\smallskip%
  \leftskip=2.5em\rightskip=2.5em\parindent=2em\ignorespaces
}{\par}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}%
  \setlength{\jot}{3pt}}
\allowdisplaybreaks[1]
\newcommand{\authorinfo}{%
  {\large Minghui Yu$^{a,b}$\footnote{Corresponding author. E-mail address\quad
    \href{mailto:mhyu@mail.nwpu.edu.cn}{\texttt{mhyu@mail.nwpu.edu.cn}} (M. Yu).}\par}
  \medskip
  {\small
  $^{a}$School of Mathematics and Statistics,\\
  Northwestern Polytechnical University, Xi'an, Shaanxi 710129, China\\[2pt]
  $^{b}$Xi'an-Budapest Joint Research Center for Combinatorics,\\
  Northwestern Polytechnical University, Xi'an, Shaanxi 710129, China\par}}
\begin{document}
\thispagestyle{plain}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\begin{center}
{\LARGE\bfseries On the Tur\'an problem for cycles of length $0$ modulo $k$\par}
\medskip
\authorinfo
\end{center}
\endgroup
\setcounter{footnote}{0}

\begin{abstract}
\href{https://doi.org/10.1016/j.jctb.2026.06.003}{Bai, Grzesik, Li and Prorok} conjectured that for even $k\ge6$,
every $n$-vertex graph with no cycle of length $0$ modulo $k$ has at most
$(k-1)(n-1)/2$ edges. \href{https://arxiv.org/abs/2608.27404v2}{Chen, Liu, Wang, Wei and Yang} proved the conjecture
for all sufficiently large even $k$. We determine the Tur\'an number and
all extremal graphs for every even $k\ge6$ and every $n\ge1$.
Write $n-1=q(k-2)+r$ with $0\le r<k-2$.
The maximum number of edges is $q\binom{k-1}{2}+\binom{r+1}{2}$.
Equality holds precisely for connected graphs whose nontrivial blocks are $q$ copies
of $K_{k-1}$ and, if $r>0$, one copy of $K_{r+1}$.
\end{abstract}


\begingroup
\makeatletter
\renewcommand{\@pnumwidth}{2.5em}
\renewcommand{\@tocrmarg}{3em}
\renewcommand{\l@section}{\addvspace{2pt}\@dottedtocline{1}{0em}{2.1em}}
\pdfbookmark[1]{Contents}{contents}
\section*{Contents}
\@starttoc{toc}
\makeatother
\endgroup

\section{Introduction}\label{sec:main}

For a family $\mathcal F$ of graphs, the Tur\'an number $\ex(n,\mathcal F)$
is the maximum number of edges in an $n$-vertex graph containing no member
of $\mathcal F$ as a subgraph. For an integer $k\ge3$ let $\mathcal C_0(k)$
be the family of cycles of length divisible by $k$, and put $T_k(n)=\ex(n,\mathcal C_0(k))$.
We call the members of $\mathcal C_0(k)$ \emph{forbidden cycles}.
All graphs are finite and simple. The length of a path or cycle is its
number of edges.

Erd\H{o}s and Gallai~\cite{EG} proved that an $n$-vertex graph with no cycle
of length at least $k$ has at most $(k-1)(n-1)/2$ edges.
Gy\H{o}ri, Li, Salia, Tompkins, Varga and Zhu~\cite{GLSTVZ} proved that
$T_4(n)=\lfloor19(n-1)/12\rfloor$. Bai, Grzesik, Li and Prorok~\cite{BGLP}
determined $T_k(n)$ for every odd $k\ge3$.
For even $k\ge6$ they conjectured that the Erd\H{o}s--Gallai bound
holds for $T_k(n)$ when $n\ge k-1$, with equality for $k-2\mid n-1$
precisely when the graph is connected and every block is a $K_{k-1}$.
Chen, Liu, Wang, Wei and Yang~\cite[Corollary 1.2]{CLWWY} proved the
conjecture for all sufficiently large even $k$.

\subsection{The extremal graphs}
For $k\ge6$ even, write $n-1=q(k-2)+r$, $0\le r<k-2$, and put
\[
 f_k(n)=q\binom{k-1}{2}+\binom{r+1}{2}
       =\tfrac12\big((k-1)(n-1)-r(k-2-r)\big).
\]
A block is nontrivial if it contains an edge. In particular, a bridge is a nontrivial block.
Let $\mathcal G_k(n)$ consist of the connected graphs whose nontrivial blocks
are $q$ copies of $K_{k-1}$ and, if $r>0$, one copy of $K_{r+1}$.
Thus $\mathcal G_k(1)=\{K_1\}$.
Starting with one vertex, attach the cliques one at a time, identifying
one vertex of each new clique with a vertex already present.
Every cycle lies in one block, so $T_k(n)\ge f_k(n)$.

\begin{theorem}\label{th:main}
For every even $k\ge6$ and every $n\ge1$, we have
$T_k(n)=q\binom{k-1}{2}+\binom{r+1}{2}$.
The extremal graphs are precisely the members of $\mathcal G_k(n)$.
\end{theorem}

For $k\le n\le2k-3$, Lin~\cite[Theorem 4]{L} proved that every
$n$-vertex graph with at least $\binom{k-1}{2}+\binom{n-k+2}{2}=f_k(n)$
edges contains $C_k$, unless it consists of a $K_{k-1}$ and a $K_{n-k+2}$
meeting in one vertex. This proves Theorem~\ref{th:main} in this range.
For $n<k$ the result is immediate.

\subsection{A bound for 2-connected graphs}

Throughout the paper, let $k=2t$, $m=t-1$ and $d=t-1/2$, unless specified otherwise.
For a graph $J$ of order $|J|$ and size $e(J)$, put
\[
 \lambda(J)=(2t-1)|J|-2e(J),\qquad h(J)=\lambda(J)-(2t-1),\qquad
 i_J(S)=e(J)-e(J-S).
\]
Thus $i_J(S)$ counts the edges with at least one end in $S$. For disjoint sets $A,B$
we write $e(A,B)$ for the number of edges joining them and $e(A)$ for the number of
edges induced by $A$. We often identify a set of vertices with the subgraph it induces.
A subgraph $J$ satisfying $e(J)>a(|J|-1)$ for some $a>0$ is always understood to be nonempty.

\begin{theorem}\label{r21:dense}
Let $t\ge3$ and let $B$ be a 2-connected graph containing no cycle of length divisible by $2t$.
If $|B|\ge2t$ and $\delta(B)\ge t$, then
\begin{equation}\label{r21:line}
       2e(B)<(2t-1)|B|-t^2,\qquad\text{or equivalently,}\qquad h(B)>m^2.
\end{equation}
\end{theorem}

Since $r(2m-r)\le m^2$, this inequality gives strictness for every residue $r$.
The main part of the proof concerns graphs of minimum degree at least $t$.
\begin{lemma}\label{core}
Let $t\ge4$. If Theorem~\ref{r21:dense} has a counterexample of order $n$, then there is
a graph $D$ with no forbidden cycle such that
\[
  3t\le N=|D|\le n,\quad t^2-1\le\lambda(D)\le t^2,\quad
  \delta(D)\ge t,\qquad \kappa(D)\ge\left\lceil\frac{t^2+2}{2t-1}\right\rceil.
\]
Every subgraph $J$ of $D$ with $t+1\le |J|<N$ satisfies $\lambda(J)>t^2$. In particular,
\[
  i_D(S)>d|S|\quad(0<|S|\le N-t-1),\qquad
  i_D(S)\ge d|S|\quad(0<|S|\le N-t).
\]
Every nonempty subgraph $J$ of $D$ satisfies $e(J)\le d(|J|-1)$.
Moreover, $D$ has a cut of size greater than $e(D)/2+N/4$.
\end{lemma}

\subsection{Outline of the proof}
In Section~\ref{sec:reduction} we reduce Theorem~\ref{th:main} to
Theorem~\ref{r21:dense}. Deleting $2t-2$ vertices of current degree at most
$t-1$ costs fewer edges than the decrease in $f_k$. If the process stops
earlier, we use paths in two end-blocks. We then prove Lemma~\ref{core}.
The key step bounds the number of edges incident with any set whose
deletion leaves at least $t+1$ vertices.

In Section~\ref{sec:outside} we use this bound to find paths of prescribed
lengths modulo $2t$ between two given vertices. Joining two dense subgraphs
by disjoint paths then bounds the sum of their densities. We apply this to
the graph outside an even cycle $C$. Each path with distinct ends on $C$
and interior outside $C$ can be completed by either arc of $C$.

Section~\ref{sec:largeproof} treats $6\le k\le14$ by counting edges in
cuts. For $k=6$ we use three cuts arising from a proper 4-coloring.
For $k=8,10,12,14$ we retain prescribed edges of complete bipartite
subgraphs in a cut. Our bipartite bounds rule out a counterexample for
$k\le12$ and force a 10- or 12-cycle for $k=14$.

In Section~\ref{sec:conclusion} we finish the proof for $k\ge14$.
We consider a longest even cycle shorter than $k$ or a shortest even cycle
longer than $k$. The choice of the cycle restricts the neighbors on it
of vertices outside it. We use these restrictions to find a dense subgraph
outside the cycle and then complete an arc to a forbidden cycle.

\section{Preliminaries and reduction to a 2-connected graph}\label{sec:reduction}
\subsection{Preliminaries}\label{sec:block}
Write $d_X(v)=|N(v)\cap X|$. We count a 2-connected component as
an end-block. Disjoint paths are vertex-disjoint unless stated otherwise.
\subsubsection{Paths with prescribed ends}\label{sec:prescribed}
If $J+xy$ is 2-connected, every edge of $J$ lies on an $xy$-path,
since any two edges of $J+xy$ lie on a common cycle by subdivision
and Whitney's theorem~\cite[Theorem 7]{Whit}. If $J$ is 2-connected,
Fan~\cite{Fan} gives an $xy$-path of length at least the average
degree in $J$ of the vertices other than $x,y$. We also use the following
results.
\begin{theorem}\label{m6:th:twopath}
Suppose $J+xy$ is 2-connected and $d_J(v)\ge b+1$ for $v\notin\{x,y\}$,
where $b$ is a positive integer. The following hold in $J-xy$.
\begin{enumerate}
\item There are $b$ $xy$-paths whose lengths form an arithmetic progression
of difference one or two~\cite{GHLM}. For $|J|\ge4$ one vertex other than
$x,y$ may have smaller degree~\cite{COY}.
\item If every edge disjoint from $\{x,y\}$ has degree sum at least
$2b+3$, there are $b+1$ consecutive $xy$-path lengths or $b$ lengths
in progression with difference two~\cite{GLMX,BGLP}. In particular, for
$b=2$ there are two lengths differing by two.
\end{enumerate}
\end{theorem}
See Theorems 2.2 and 3.9 of~\cite{BGLP}. The lengths are at least
two and in a bipartite graph have the same parity.
\begin{lemma}\label{r19:three}
Let $|J|=a\ge4$ and $\delta(J)>a/2$. Each pair admits all lengths
in $[2,a-1]$ except possibly three. For each $x$ there is at most one
$y\ne x$ with no $xy$-path of length three. In this case
$a=2\delta(J)-1$, $xy\in E(J)$ and
$N(x)-y=N(y)-x$ is independent of size $(a-1)/2$.
\end{lemma}
\begin{proof}
Every pair has a common neighbor. For lengths at least four apply
Faudree and Schelp~\cite{FS}, since nonadjacent vertices have
degree sum at least $a+1$. If length three is missing for $x,y$,
a common neighbor misses all of $A=N(x)-y$ and $B=N(y)-x$. Thus
$\delta(J)-1\le|A|,|B|\le|A\cup B|\le a-\delta(J)$, forcing equality
throughout. Hence $xy$ is an edge and $A=B$ is independent.
For $y'\in A$ take $xvyy'$ with $v\in A-y'$, so there is no
second exception.
\end{proof}
\begin{lemma}\label{r20:collapse}
In a 2-connected graph $G$ partition the external neighborhood of a
connected induced subgraph $Q$ into nonempty sets $U_1,U_2$, each
vertex in $Q$ seeing at most one vertex in each set. Keep $Q$ and
its incident edges, identifying $U_1,U_2$ to roots $x,y$, respectively.
The resulting graph $H$ is simple, $H+xy$ is 2-connected and
$i_H(S)=i_G(S)$ for $S\subseteq V(Q)$. Each $xy$-path lifts to a
$U_1U_2$-path of the same length with interior in $Q$.
\end{lemma}
\begin{proof}
The incident edges correspond bijectively, determining the original
path ends. Deleting a root leaves a connected graph. After deleting
a vertex of $Q$, every remaining component of $Q$ meets the neighborhood
of a root by 2-connectivity of $G$, so $xy$ gives connectivity.
\end{proof}
\subsubsection{Minimum degree and closure}\label{r19:pre}
\begin{lemma}\label{r19:mind}
Let $t\ge3$ and suppose $J$ contains no forbidden cycle.
Every nonempty bipartite subgraph of $J$ has a vertex of degree at most $t-1$.
If $J$ is 2-connected and $u=|J|\ge2t$, then
\[
          \delta(J)\le\max\{t-1,\lfloor (u+1)/3\rfloor\}.
\]
\end{lemma}
\begin{proof}
For bipartite graphs apply Chu, Kashima, Maezawa and Park~\cite{CKMP}
for residue zero when $t\ge4$. For $t=3$ a cycle of length divisible
by three, given by Chen and Saito~\cite{CS}, has even length.

Otherwise a violation of the second bound gives $\delta(J)\ge t$,
$3\delta(J)\ge u+2$ and $J$ nonbipartite by the first bound.
By Dirac~\cite{D} the circumference is at least
$\min\{u,2\delta(J)\}\ge2t$. By Brandt, Faudree and
Goddard~\cite[Theorem 1.7]{BFG} the girth is three or four and all
lengths from the girth to the circumference occur, including $2t$.
\end{proof}

By Bondy and Chv\'atal~\cite{BC}, adding an edge of degree sum at
least $z$ in a graph of order $z$ preserves Hamiltonicity in both
directions. The threshold $z+1$ suffices for a Hamilton path with
prescribed ends, by first adjoining a vertex adjacent just to those ends.
\subsubsection{Dense subgraphs of minimum order}
\begin{lemma}\label{r19:min}
For $a>0$, $b\in\mathbb R$ and a positive integer $m$, choose $X$ of minimum
order with $|X|\ge m$ and $e(X)>a|X|-b$ in a given graph. Then
$i_X(S)>a|S|$ for $0<|S|\le |X|-m$. If two proper induced subgraphs
of order at least $m$ cover $X$ and intersect in $X[R]$, then
$a|R|>b+e(X[R])$. Both assertions also hold with $\ge$ in the choice of $X$.
\end{lemma}
\begin{proof}
Compare $e(X)$ with $e(X-S)$ for the first assertion. For the second,
the sum of the two sizes is $e(X)+e(X[R])\le a(|X|+|R|)-2b$.
In each comparison at least one bound is strict.
\end{proof}
Thus $\delta(X)>a$ if $|X|>m$. For $m=1$ and $a=b\ge1$ the strict
choice gives a 2-connected graph, since $|X|\ge3$ and $|R|\le1$ is
impossible. If $|R|<\delta(X)$, each side of a separation, including $R$,
has order at least $\delta(X)+1$. In a bipartite graph this improves to
$2\delta(X)$ by taking the disjoint neighborhoods of two adjacent vertices
off $R$ on that side.
\begin{lemma}\label{sm:bipmin}
Let $b\ge a>1$ and let the integer $m$ satisfy $2\le m\le2(\lfloor a\rfloor+1)$ and $\lfloor m^2/4\rfloor\le
am-b$. Put $l=\lfloor\min\{a,b/a\}\rfloor$. In a given bipartite graph, among the induced subgraphs satisfying
$|H|\ge m$ and $e(H)>a|H|-b$, choose one, $H$, of minimum order. Then $H$ is $(l+1)$-connected,
$\delta(H)\ge\lfloor a\rfloor+1$ and $i_H(S)>a|S|$ for $0<|S|\le|H|-m$.
\end{lemma}

\begin{proof}
The bound $\lfloor m^2/4\rfloor\le am-b$ gives $|H|>m$, so Lemma~\ref{r19:min} gives
the two degree and edge inequalities. For a cut of size at most $l$, each side including
the cut has at least $2\delta(H)\ge m$ vertices, contradicting $al\le b$.
\end{proof}

In particular, if $a\ge5$, a bipartite graph $H$ of order at least six with more than
$a(|H|-4)$ edges contains a 5-connected subgraph of minimum degree greater than $a$.
Apply Lemma~\ref{sm:bipmin} with $m=6$ and $b=4a$, since $9\le2a$.

\begin{lemma}\label{dense:common}
Let $a\ge5$, $\min\{a,6\}\le\eta\le a$ and let $X$ be of minimum order among
the subgraphs of a given graph satisfying
\[
                 |X|\ge6,\qquad e(X)>a(|X|-4)+\eta .
\]
Then $X$ is 4-connected, $\delta(X)>a$, and $i_X(S)>a|S|$ whenever $0<|S|\le |X|-4$,
except that for $X-S=K_4$ and $\eta<6$ the bound is $i_X(S)>a|S|+\eta-6$.
If deleting at most one edge makes $X$ bipartite, then $X$ contains a 5-connected
bipartite subgraph of minimum degree greater than $a$.
\end{lemma}
\begin{proof}
Since $2a+\eta\ge15$, we have $|X|\ge7$. Apply Lemma~\ref{r19:min} with
$m=6$ and $b=4a-\eta\ge3a$. Each side of a cut of size at most three has order
at least $\delta(X)+1\ge7$ including the cut, which is impossible.
If five vertices remain, use $10\le a+\eta$, and if four remain, use $e(X-S)\le6$,
with equality only for $K_4$. Finally, after the possible edge deletion we still
have more than $a(|X|-4)$ edges, so the preceding observation applies.
\end{proof}

\subsection{The block decomposition and the choice of a counterexample}\label{ch:red}

Let $J$ have $c$ components and blocks $B_i$, not counting isolated vertices.
Since $\sum_i(|B_i|-1)=|J|-c$, for $|J|>1$ we have
\begin{equation}\label{r21:blocks}
 h(J)=(2t-1)(c-1)+\sum_i h(B_i),\qquad
 h(J-v)=h(J)+2d_J(v)-(2t-1).
\end{equation}
For $|J|=t+p\ge1$ we have
\begin{equation}\label{r21:p}
 h(J)=m^2-p^2+2\left(\binom{t+p}2-e(J)\right).
\end{equation}
Thus $h(J)\ge0$ for $1\le|J|\le2t-1$. If Theorem~\ref{r21:dense}
holds up to order $n$, the same bound holds up to order $n$ for graphs
without forbidden cycles. Otherwise a smallest exception is 2-connected
with minimum degree at least $t$ by~\eqref{r21:blocks}, contradicting~\eqref{r21:line}.
Also Lemma~\ref{r19:mind} gives
\begin{equation}\label{evu:small}
 |B|\notin[2t,3t-2]\quad\text{for 2-connected $C_{2t}$-free $B$ with $\delta(B)\ge t$,}
\end{equation}
since $3t-2<4t$.
\begin{lemma}\label{r21:ends}
Let $H$ be a subgraph of a 2-connected graph $G$ with no forbidden cycle.
Suppose $H$ is not 2-connected, $\delta(H)\ge t$, $h(H)\le m^2$
(strictly for $t=3$) and every nonempty subgraph of $H$ of smaller
order has nonnegative $h$. Then $H$ has a 2-connected subgraph $E$
with $|E|\ge3t-1$, $\delta(E)\ge t$ and $h(E)\le h(H)$.
\end{lemma}
\begin{proof}
Choose distinct end-blocks $B_1,B_2$, in different components if possible.
Each has order at least $t+1$, and $h(B_1)+h(B_2)\le h(H)$ by~\eqref{r21:blocks}.
In each $B_i$ choose $E_i$ of minimum order with $|E_i|\ge t+1$
and $h(E_i)\le h(B_i)$. At order $t+1$, \eqref{r21:p} forces a clique.
Otherwise vertex deletion gives $\delta(E_i)\ge t$. Now $E_i$ is
2-connected, since any proper end-block would satisfy the same conditions.
If $|E_i|\ge2t$, use~\eqref{evu:small} and take $E=E_i$.

Write $|E_i|=t+p_i$ with $1\le p_i\le m$ and suppose $h(E_1)\le h(E_2)$.
By~\eqref{r21:p}, $p_1^2\ge m^2-h(E_1)\ge m^2/2$, so $p_1\ge3$
for $t\ge4$. For $t=3$ we have $h(E_1)\le1$, forcing $E_1=K_5$.

Take two disjoint paths in $G$ joining $E_1$ to $E_2$ with interiors
outside them, by Menger's theorem~\cite{M}. If the graphs meet, use
their common vertex as one path and find the other after deleting it.
Let $L_i$ be the path lengths in $E_i$ between the two ends there.
As $\delta(E_i)>|E_i|/2$, Lemma~\ref{r19:three} gives
$|L_i|\ge t+p_i-2$, counting length one when three is missing.
A clique gives one more length, so
$|L_1|\ge t+1$ and $|L_2|\ge t$. All lengths are in $[1,2t-2]$.
Thus $L_1$ meets every translate of $-L_2$ modulo $2t$.
Completing the two paths inside the $E_i$ gives a forbidden cycle.
\end{proof}
\subsubsection{Deleting vertices of small degree}\label{r21:period}
\begin{lemma}\label{r21:peel}
If Theorem~\ref{r21:dense} holds up to order $n$, then every
2-connected $n$-vertex graph $G$ without a forbidden cycle, $n\ge2t$,
satisfies
\begin{equation}\label{r21:either}
 h(G)\ge\min\{m^2+1,n-2t+3\}.
\end{equation}
If $h(G)\le m^2$, we can successively delete $n-2t+1$ vertices
of current degree at most $m$.
\end{lemma}
\begin{proof}
Suppose $h(G)\le m^2$. Delete vertices of degree at most $m$ while
possible, leaving $H$. The hypothesis forces at least one deletion,
each decreases $h$ by at least one and we cannot reach order $t$
by~\eqref{r21:p}. Thus $|H|\ge t+1$, $\delta(H)\ge t$ and $h(H)<m^2$.
If $H$ is not 2-connected, Lemma~\ref{r21:ends} contradicts the hypothesis.
Hence $|H|\le2t-1$. Unless $H=K_{2t-1}$, we have $h(H)\ge2$
by~\eqref{r21:p}. In the exceptional case the last deleted vertex had
at most one neighbor in the clique, since two give a $C_{2t}$.
This deletion decreased $h$ by at least $2t-3\ge3$.
In either case $h(G)\ge n-|H|+2$.
\end{proof}
\begin{proposition}\label{r21:periodprop}
Fix $t\ge3$. If Theorem~\ref{r21:dense} holds for this value of $t$, then Theorem~\ref{th:main} holds for
every $n$. Moreover, if $G$ is a 2-connected graph of order $n\ge4t-3$ containing no forbidden cycle and
$n-1\equiv r\pmod{2m}$ with $0\le r<2m$, then
\begin{equation}\label{r21:gap}
 e(G)\le f_k(n)-\min\left\{m,\,1+\left\lfloor (m-r)^2/2\right\rfloor\right\}.
\end{equation}
\end{proposition}
\begin{proof}
We use induction on $n$. Section~\ref{sec:main} covers $n\le4t-3$ for
Theorem~\ref{th:main}. Let $n\ge4t-3$ and first suppose $G$ is 2-connected.
If $h(G)>m^2$, then $2(f_k(n)-e(G))=h(G)-r(2m-r)>(m-r)^2$.
Otherwise Lemma~\ref{r21:peel} allows $2m$ deletions, each costing at most
$m$ edges. By induction, $e(G)\le f_k(n-2m)+2m^2=f_k(n)-m$.
This proves~\eqref{r21:gap}, including the endpoint $n=4t-3$.

An extremal graph is connected, since an edge between components
creates no cycle. For several blocks $B_i$ use induction on each.
We have $\sum_i f_k(|B_i|)\le f_k(n)$, with equality precisely when
at most one of the residues of $|B_i|-1$ modulo $2m$ is nonzero.
Indeed, replacing two positive residues $u,v$ by their sum modulo $2m$,
carrying a full period if needed, increases the sum of the bounds by
$uv$ for $u+v\le2m$ and by $(2m-u)(2m-v)$ otherwise.
Thus equality forces complete blocks of the stated orders, and
Section~\ref{sec:main} gives the converse.
\end{proof}
\subsubsection{Choice of a smallest counterexample}\label{red:pan}
Let $D$ be a counterexample to Theorem~\ref{r21:dense} of minimum
order $N$. Subject to this take $e(D)$ maximum for $t=3$ and minimum
for $t\ge4$.

\begin{lemma}\label{r21:choice}
We have $N\ge3t$. Every nonempty graph $J$ of smaller order without
forbidden cycles satisfies $h(J)\ge0$, and~\eqref{r21:either} holds
when $J$ is 2-connected of order at least $2t$. In the latter case
$h(J)\ge5$ for $t=3$.
\end{lemma}
\begin{proof}
By~\eqref{evu:small}, $N\ge3t-1$. At equality Lin's theorem~\cite[Theorem 4]{L}
gives $e(D)\le f_k(N)-1$ by 2-connectivity, so
$h(D)\ge t(2m-t)+2=m^2+1$. The preceding arguments and
Lemma~\ref{r21:peel} give the bounds on $h(J)$. For $t=3$,
\eqref{r21:either} gives five from order eight on. At orders six and
seven Lin's theorem gives $e(J)\le10,12$, respectively, so $h(J)\ge5$.
\end{proof}
\begin{lemma}\label{m6:lem:sep-degrees}
If $t=3$, then $D$ has minimum degree at least three and its vertices of degree three form an independent set.
\end{lemma}
\begin{proof}
Suppose $u,v$ are adjacent vertices of degree three, and put
$H=D-\{u,v\}$. Then $|H|\ge7$ and $h(H)=h(D)\le4$.
By Lemma~\ref{r21:choice} and~\eqref{r21:blocks}, any nonempty
graph of order less than $N$ without forbidden cycles and with
$h\le4$ is connected and its blocks have order at most five.
Comparing with cliques gives the list
\begin{equation}\label{r21:smblocks}
\begin{array}{c|cccc}
 h & 0 & 2 & 3 & 4\\ \hline
 \text{block} &K_5&K_5^-&K_2,\ K_4&K_3,\ \text{a graph of order 5 and size 8}
\end{array}
\end{equation}
For $a\ge5$, $K_a-e$ gives all path lengths two through $a-1$
between any pair. Omit one end of $e$ if possible, otherwise keep
its ends apart in the order, using a third internal vertex if both
are internal.

Without a $K_5$ the list and $|H|\ge7$ force $H$ to consist of two copies
of $K_5^-=K_5-e$ meeting at a vertex. Any pair then admits length
four, using two edges in each block if needed. Applied to the
neighbors of $u$ in $H$ this gives a 6-cycle.

Let $Q=K_5$ be a block. Between distinct components of $H-E(Q)$
we have lengths three and four modulo six. Indeed the chain of blocks
uses $Q$. If it uses another $K_5$ or $K_5^-$, take lengths one
through four in $Q$ and two through four there, fixing the remaining
segments to obtain six consecutive lengths. Otherwise at most one
other block occurs, as each contributes at least three to $h(H)$. It has diameter
at most two by the list, since on five vertices at most two edges
are missing.
Adjust the length in $Q$ accordingly.

Thus all neighbors of $\{u,v\}$ in $H$ belong to one such component.
Otherwise close by two edges through a common neighbor in $\{u,v\}$
or by three using $uv$. The vertex of $Q$ in this component is
therefore a cut vertex of $D$, a contradiction.
\end{proof}
\begin{lemma}\label{m6:lem:sep-five}
For every $t\ge3$, the graph $D$ contains no $K_{2t-1}$. If $D$ contains a copy of $K_{2t-1}$ minus one
edge, only the ends of the missing edge have neighbors outside the copy, and these ends separate $D$.
\end{lemma}
\begin{proof}
Let $Q$ be either graph. By the observation after~\eqref{r21:smblocks},
a vertex outside $Q$ has at most one neighbor in $Q$, since two give
a $C_{2t}$. Suppose a vertex $z$ universal in $Q$ has a neighbor in a
component $A$ of $D-Q$. There is another attachment by 2-connectivity.
Apply Lemma~\ref{r20:collapse} to $A$, taking $\{z\}$ as one class.
For $t\ge4$, Theorem~\ref{m6:th:twopath}(1) gives $t-1\ge3$ lengths
in progression of difference one or two. For $t=3$, Lemma~\ref{m6:lem:sep-degrees}
gives degree sum at least seven, so part~2 gives two lengths differing
by two. Each path can be completed in $Q$ by all lengths in $[1,2t-2]$,
since $z$ is universal. This gives $2t$ consecutive cycle lengths,
a contradiction. Now $N>|Q|$ and 2-connectivity give both assertions.
\end{proof}
\begin{proposition}\label{r21:min}
For $t\ge4$, we have $m^2-1\le h(D)\le m^2$ and every proper subgraph of order at least $3t-2$, say
$J\subsetneq D$, satisfies $h(J)>m^2$. Consequently for every $t\ge3$ the vertices of $D$ of degree $t$ form
an independent set.
\end{proposition}
\begin{proof}

Suppose first that $t\ge4$. Let $u\in\{3t-2,3t-1\}$. A subgraph of order $u$, say $J$, contains no
$K_{2t-1}$, so by Lin's theorem~\cite[Theorem 4]{L} we have $e(J)\le f_k(u)-1$. The corresponding remainders
are $m,t$, giving $h(J)\ge m^2+2,m^2+1$ respectively.

Suppose $D$ has a proper subgraph $J$ of order at least $3t-2$ with $h(J)\le m^2$, and choose such a $J$ of
minimum order. By the preceding paragraph $|J|\ge3t$, so minimality under vertex deletion gives
$\delta(J)\ge t$. If $J$ is not 2-connected, apply Lemma~\ref{r21:ends} with $G=D$ and $H=J$. The resulting
subgraph contradicts the minimality of $J$. If $J$ is 2-connected, it is a smaller counterexample or one of
the same order with fewer edges, contrary to the choice of $D$.

Deleting any edge of $D$ now gives $h(D)+2>m^2$, so $h(D)\ge m^2-1$. If $u,v$ are adjacent vertices of
degree $t$, then $h(D-\{u,v\})=h(D)$ and $N-2\ge3t-2$, a contradiction. For $t=3$ the last assertion is
Lemma~\ref{m6:lem:sep-degrees}.
\end{proof}

\subsection{Prescribed ends and the strict deletion inequality}\label{sec:core}
For $t\ge4$, take $D$ as in Section~\ref{red:pan}. Thus $N\ge3t$
and $m^2-1\le h(D)\le m^2$. The path lemmas below apply also to $t=3$.
\begin{theorem}\label{th:strict}
Suppose $t\ge4$. In $D$ every subgraph of order $u$ with $t+1\le u<N$, say $J$, satisfies
\begin{equation}\label{core:strict}
                  2e(J)<(2t-1)u-t^2 .
\end{equation}
Consequently $2i_D(S)>(2t-1)|S|$ for $0<|S|\le N-t-1$,
and every vertex cut $S$ satisfies
\begin{equation}\label{eq:cutstrict}
 (2t-1)|S|\ge t^2+2+2e(D[S]).
\end{equation}
\end{theorem}

\subsubsection{Path lengths modulo the given integer}\label{p:paths}

Let $k\ge2$ and let $H$ be connected of order at least two with
terminal vertex $y$. Give each $v\ne y$ a set $A_v\subseteq\mathbb Z_k$.
Call $v$ labeled if $A_v\ne\varnothing$. Require a labeled vertex
and the \emph{component condition} that for $u\ne y$ every component
of $H-u$ missing $y$ contains a labeled vertex. An unlabeled vertex
may have reserve labels $B_v$, otherwise $B_v=\varnothing$.
For $w\in N_H(y)$ put
\[
 L_w=\bigcup_{P}\big((A_v\cup B_v)+|E(P)|\big),\qquad L=\bigcup_w L_w,
\]
where $P$ ranges over all $vy$-paths with last edge $wy$, for all $v\ne y$.

Prescribe sets $D_w\subseteq\mathbb Z_k$. On a family containing
$\varnothing$ and all $A_v$, closed under union and translation, take
a nondecreasing translation-invariant weight $F$ with $F(\varnothing)=0$.
Call a nonempty member \emph{admissible} if a translate is contained
in some $D_w$. Assume $2\le F(A)\le q-2$ on admissible sets and
\begin{equation}\label{sm:gainset}
 F(A\cup(B+1))+F(B\cup(A+1))\ge F(A)+F(B)+2
\end{equation}
for admissible $A,B$. Put $c_v=F(A_v)$ at a labeled vertex and
$c_v=b_v\ge0$ at an unlabeled one, where $A\cup B_v$ belongs to the
family and $F(A\cup B_v)\ge b_v+2$ for every admissible $A$.
We take $b_v=0$ if $B_v=\varnothing$.

\begin{lemma}[Deletion lemma]\label{r31:deletion}
If
\begin{equation}\label{transfer:del}
 2i_H(S)+\sum_{v\in S}c_v>q|S|
 \qquad(\varnothing\ne S\subseteq V(H)-\{y\}),
\end{equation}
then $L_w\not\subseteq D_w$ for some $w$.
\end{lemma}
\begin{proof}
In a smallest counterexample every nonempty $A_v$ is admissible,
by taking any $vy$-path. Thus $|H|>2$ by~\eqref{transfer:del}.
If $H-y$ is disconnected, keep one component containing a labeled
vertex and restore $y$. If $y$ has a unique neighbor $w$, delete $y$,
make $w$ terminal and use $D_w-1$ at every new last edge. The component
condition ensures that a label remains. Both reductions preserve the
hypotheses, since every newly admissible set was admissible before.
Hence $H-y$ is connected and $d_H(y)\ge2$.

Distribute two units from each edge to its ends, giving each
$v\ne y$ at least $b'_v=\max\{0,q+\varepsilon-c_v\}$ for some
small $\varepsilon>0$. Indeed by~\eqref{transfer:del} every
vertex set demands at most twice its number of incident edges,
by considering just positive demands. Use a network with arcs
of capacity two from the source to edges and from edges to their
nonterminal ends, and capacity $b'_v$ from $v$ to the sink.
The demand bound on the vertices on the sink side gives every
cut capacity at least the total demand. Apply max-flow min-cut~\cite{FF}
and assign the surplus arbitrarily.
Between labeled vertices draw an arc $uv$ if $uv$ gives $v$ more than
$g(u,v)=F(A_v\cup(A_u+1))-F(A_v)$. Since $g(u,v)+g(v,u)\ge2$, there
are no opposite arcs. On a directed cycle transfer the least excess
over $g$ from head to tail on every edge. This preserves vertex totals
and removes an arc without creating any. Repeat until acyclic.

Delete a labeled sink $u$. At each nonterminal neighbor $v$ take the
union of $A_v,B_v,A_u+1$ as the new label set, clearing any reserve.
Its weight gain covers the lost share of $uv$, by the choice of $u$
at a labeled neighbor and by the reserve condition otherwise. Thus
\eqref{transfer:del} persists. A path using a transferred label
extends backwards through $u$ with its last edge unchanged.

Keep the component of $y$. Since $d_H(y)\ge2$ and $H-y$ was connected,
it contains a neighbor of $u$ other than $y$, now labeled. Any unlabeled
component missing $y$ after one further deletion has no neighbor at $u$,
contrary to the original component condition. This is a smaller
counterexample.
\end{proof}

We return to $k=2t\ge6$.
\begin{lemma}\label{u:trans}
In the setting of the deletion lemma, suppose each nonempty $A_v$ meets both
parity classes. Let $W\subseteq\{v\ne y:A_v=\varnothing\}$. Assign to each
$v\in W$ two distinct reserve labels of the same parity. Only vertices in $W$
receive the extra unit below. If no $L_w$ contains a whole parity class and
\begin{equation}\label{adm:degree}
 2i_H(S)+\sum_{v\in S}|A_v|+|S\cap W|>c|S|
 \qquad(\varnothing\ne S\subseteq V(H)-\{y\}),
\end{equation}
then some $w$ satisfies $|L_w|>c-2$.
\end{lemma}
\begin{proof}
Otherwise apply Lemma~\ref{r31:deletion} with $D_w=L_w$, $F(A)=|A|$,
$q=c$ and the family of sets meeting both classes together with
$\varnothing$. Each admissible $A$ has size in $[2,c-2]$ and
contains neither class in full. Since the shift by two acts cyclically on each parity class,
\[
 |(A+1)\setminus B|+|(B+1)\setminus A|\ge |(A+2)\setminus A|\ge2.
\]
This gives~\eqref{sm:gainset}. On $W$ take $b_v=1$, since the
reserve pair together with any admissible set gives at least three
labels. The lemma contradicts $D_w=L_w$.
\end{proof}
\subsubsection{Weights on sets of residues}\label{sm:weightsec}
Let $L_J(x,y)$ denote the set of lengths of $xy$-paths in $J$, reduced modulo $k$. We shall count the
residues of each parity separately. For integers $a,b\ge0$ put
\[
 R(a,0)=R(0,a)=a,\qquad
 2R(a,b)=1+R(a-1,b)+R(a,b-1)\quad(ab>0).
\]
Extend $R$ by bilinear interpolation on the unit squares. It is increasing and convex
in each coordinate, and the slope in either coordinate is nonincreasing
in the other. Indeed, for integers $a\ge1,b\ge0$,
\[
 R(a,b)-R(a-1,b)=2^{1-a-b}\sum_{j=0}^{a-1}\binom{a+b-1}j .
\]
Both sides equal one for $b=0$, equal $2^{-b}$ for $a=1$, and otherwise
are the mean of the values at $(a-1,b),(a,b-1)$ by the recurrence
and Pascal's identity. The sum with its factor is the probability
that $b$ tails precede the $a$th head in fair coin tossing, so it has
the required monotonicity. The slopes between grid lines are linear
interpolations of these differences.

Write $e_i$ for the $i$th unit vector. If $X=(x_1,x_2)\ne0$ is
nonnegative with each positive coordinate at least one, the recurrence
and the boundary values give
\begin{equation}\label{na:rec}
 \sum_{i:x_i>0}\Delta_i(X)=1,\qquad \Delta_i(X)=R(X)-R(X-e_i).
\end{equation}
Indeed the interpolation uses only grid points with the same set of positive coordinates.

\begin{lemma}\label{sm:gain}
Let $X,Y,P,Q$ be nonnegative vectors in $\mathbb R^2$, with $X,Y$ not both zero and all their positive coordinates at least
one. Suppose $\max\{P_i,Q_i\}\le\min\{X_i,Y_i\}$ for every coordinate and, whenever $X_i+Y_i>0$, we have
$P_i+Q_i\le X_i+Y_i-1$. Then
\[
                  R(P)+R(Q)\le R(X)+R(Y)-1 .
\]
\end{lemma}
\begin{proof}
Order vectors coordinatewise. Set $M_i=\max\{X_i,Y_i\}$, omitting coordinates with $M_i=0$. Put
$H_i(s)=R(M+(s-M_i)e_i)$. For $U\le V\le M$ increase one coordinate at a time. Replacing all other
coordinates by their values in $M$ can only decrease the increments, so
\[
             R(V)-R(U)\ge\sum_i \big(H_i(V_i)-H_i(U_i)\big).
\]
Apply this to the increments from $P$ to $X$ and from $Q$ to $Y$. To compute the contribution of coordinate
$i$ on the right we may reorder within that coordinate so that $M_i=X_i\ge Y_i\ge Q_i\ge P_i$. By hypothesis
$Y_i-Q_i\ge P_i-(M_i-1)$, whence
\[
 H_i(Y_i)-H_i(Q_i)\ge H_i(P_i)-H_i(M_i-1).
\]
Indeed, for $P_i\le M_i-1$ the right side is nonpositive. Otherwise the interval on the left lies further to
the right, is at least as long and $H_i$ is convex. Thus coordinate $i$ contributes at least
$H_i(M_i)-H_i(M_i-1)=\Delta_i(M)$. Sum and use~\eqref{na:rec}.
\end{proof}

Put $f(a,b)=2R(a,b)$. If $A\subseteq\mathbb Z_k$ contains $a$ even and $b$ odd residues, write
$f(A)=f(a,b)$. By the definition of $R$, identity~\eqref{na:rec} and Lemma~\ref{sm:gain} (with
$X=(a,b),Y=P=Q=(a-1,b-1)$), we have $f(a,0)=2a$ and for positive integers $a,b$,
\begin{equation}\label{sm:rec}
 f(a-1,b)+f(a,b-1)=2f(a,b)-2,\qquad f(a,b)\ge f(a-1,b-1)+2.
\end{equation}
By the recurrence and the difference formula at $(r+1,r)$,
\[
 R(r+1,r+1)-R(r,r)=1+\tfrac12\,4^{-r}\binom{2r}r.
\]
Using $\binom{2r+2}{r+1}=\frac{4r+2}{r+1}\binom{2r}r$, induction gives
\begin{equation}\label{r23:diag}
 f(r,r)=2r+2r\,4^{-r}\binom{2r}r .
\end{equation}

\begin{lemma}\label{sm:potential}
Use the graph and label assumptions of Lemma~\ref{r31:deletion} without reserve labels. Assume~\eqref{transfer:del}
with $c_v=F(A_v)$. The following hold.
\begin{enumerate}
\item Take $F(A)=f(A)$. If no $L_w$ contains an entire parity class, then some $w$ satisfies $f(L_w)>q-2$.
\item Take $F(\varnothing)=0$ and $F(A)=q-f(\overline A)$ for $A\ne\varnothing$, where $\overline A=\mathbb
Z_k-A$. If each nonempty $A_v$ meets both parity classes and satisfies $F(A_v)\ge2$, then $L=\mathbb Z_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose otherwise. In Lemma~\ref{r31:deletion} use $D_w=L_w$ in
(1) and $D_w=L$ in (2). Generate the family from $\varnothing$
and the $A_v$ by translation and union. In (1) each admissible $A$
contains neither class in full, with $2\le f(A)\le\max_w f(L_w)\le q-2$.
In (2) it contains a translate of a nonempty $A_v$ and is proper,
so $F(A)\ge2$ and $f(\overline A)\ge2$.

To verify~\eqref{sm:gainset}, translate $B\cup(A+1)$ to $A\cup(B-1)$.
Index each parity class in steps of two, writing $S,T$ for the
indices of $A,B-1$ in this class. For $U=S\cup T$, $V=S\cup(T+1)$,
\begin{equation}\label{r23:runs}
 |U|+|V|-|S|-|T|=|S\setminus T|+|(T+1)\setminus S|.
\end{equation}
In any cyclic group this is at least $|(T+1)\setminus T|$ and
also $|(S+1)\setminus S|$ by shifting the first term. Thus it
vanishes only for two empty or two full sets. In Lemma~\ref{sm:gain}
take $X,Y,P,Q$ to be the counts in the two classes of $U,V,S,T$
in (1), and of the complements of $S,T,U,V$ in (2).
The first two counts dominate both others in each coordinate.
Equation~\eqref{r23:runs} gives the unit difference wherever
$X_i+Y_i>0$, as in (1) $S,T$ cannot both be full and in (2)
neither is empty. Since $f=2R$, the lemma gives~\eqref{sm:gainset}
in both cases. Lemma~\ref{r31:deletion} now gives a contradiction.
\end{proof}
\begin{corollary}\label{sm:whole}
Use labels in $\mathbb Z_m$, $m\ge2$. Let $H$ be connected, with terminal
vertex $y$ and label sets $A_v$ for $v\ne y$. Suppose that adding a
vertex $x$ adjacent precisely to $y$ and all labeled vertices makes $H$
2-connected. On the family generated by the empty set and the labels under
translation and union let $F$ be nondecreasing and translation-invariant,
with $F(\varnothing)=0$. On nonempty proper members require
$2\le F\le q-2$ and~\eqref{sm:gainset}.
If $\bigcup_{v\ne y}(A_v+L_H(v,y))$ misses a residue, every nonempty
$G\subseteq H$ satisfies $2e(G)\le q(|G|-1)$ and
\begin{equation}\label{sm:wholebound}
         2e(G)+\sum_{v\in V(G)-\{y\}}F(A_v)\le q|V(G)-\{y\}|.
\end{equation}
\end{corollary}
\begin{proof}
Let $r$ be a missing residue. Use $D_w=\mathbb Z_m-\{r\}$ at each
last edge in Lemma~\ref{r31:deletion}. Suppose first that $2e(G)>q(|G|-1)$ and choose such a $G$ of
minimum order. Summing over blocks shows that $G$ is 2-connected, and
$2i_G(S)>q|S|$ for every nonempty proper $S\subset V(G)$ by minimality.
Link $x,y$ by disjoint paths $P,Q$ to distinct vertices $u,v$ of $G$,
meeting $G$ only there. The successor $z$ of $x$ is labeled. In $G$ with
terminal vertex $v$, label only $u$, with
$A_z+|E(P)|+|E(Q)|-1$. The component condition follows from 2-connectivity.
The deletion lemma gives a $uv$-path which, extended along $P-x$ and $Q$,
realizes the missing residue with a label at $z$.

Next choose a smallest $G$ violating~\eqref{sm:wholebound}. It is connected
by additivity. Take a shortest path from $y$ to $G$, ending at $z$ and
of length $l$, possibly zero. Subtract the bound for $G-S$ to get
$2i_G(S)+\sum_{v\in S}F(A_v)>q|S|$ for nonempty $S\subseteq V(G)-\{z\}$.
Some vertex of $G-z$ is labeled, since $2e(G)\le q(|G|-1)$ and if
$z\ne y$ then $F(A_z)\le q-2$ (no label set is full).
An unlabeled component $S$ of $G-w$ missing $z$, for $w\ne z$, would give
$2e(G[S\cup\{w\}])>q|S|$, also impossible. Apply the deletion lemma with
terminal vertex $z$ and labels translated by $l$, then append the chosen
path, a contradiction.
\end{proof}

\subsubsection{Closure using consecutive path lengths}

For an integer $a\ge0$ write
\begin{equation*}\tag{$P_a$}\label{core:Pa}
 2i_D(S)>(2t-1-a)|S|\qquad
 (\varnothing\ne S\subset V(D),\ N-|S|\ge t+1).
\end{equation*}
For $J=D-S$ use
\begin{equation}\label{core:identity}
 2i_D(S)=(2t-1)|S|+h(J)-h(D).
\end{equation}
\begin{lemma}\label{lem:close}
Let $D$ be 2-connected with no forbidden cycle. Suppose $2\le |Y|<|D|$ and let $Q$ be a component of $D-Y$.
Let $y\in Y$ have a neighbor in $Q$. Put $r_v=d_{Y-\{y\}}(v)$ for $v\in Q$. Fix an integer $a\ge0$. For each
vertex with $r_v>0$ choose an integer $p_v\ge2$, and elsewhere put $p_v=0$. Suppose for every nonempty
$S\subseteq V(Q)$ that
\begin{equation}\label{local:target}
             2i_D(S)+\sum_{v\in S}(p_v-2r_v)>(2t-1-a)|S|.
\end{equation}
Then for some $v$ with $r_v>0$ the set
$L_v^*=\bigcup_{w\in N(v)\cap(Y-y)} L_{D[Y]}(y,w)$
contains no $p_v+2+a$ consecutive residues.
In particular, suppose $P_a$ holds, $|Y|\ge t+1$, and each pair
in $Y$ admits $\ell$ consecutive lengths in $D[Y]$. If each outside
vertex sees at most $b$ vertices of $Y$ then $\ell<2b+2+a$.
\end{lemma}
\begin{proof}
Suppose otherwise and put $H=D[V(Q)\cup\{y\}]$.
No $L_v^*$ is full, since we can return via $v$ and $Q$ to $y$.
For $r_v>0$ take the first $p_v$ of the indicated consecutive
residues and add one to form $A_v$, leaving other vertices unlabeled.
By 2-connectivity a label exists and the component condition holds.
Moreover
$2i_H(S)+\sum_{v\in S}|A_v|$ equals the left side of~\eqref{local:target}.

If $L$ misses $I=\{0,-1,\ldots,-(a+2)\}$, neither parity class is
full and Lemma~\ref{u:trans} with $W=\varnothing$, $c=2t-1-a$ gives
$|L|>2t-|I|$. Thus take a path realizing $-j\in L\cap I$. Increase
its initial label by $j$ within the original interval,
possibly changing the neighbor in $Y-y$. The resulting path in $Y$
and the edge to $v$ close a forbidden cycle. Take $p_v=2r_v$ for the
last assertion.
\end{proof}
\subsubsection{Two-neighbor closure and paths through a prescribed vertex}\label{common:shortear}
The \emph{two-neighbor closure} of a set is obtained by repeatedly adding a vertex with at least two
neighbors in the current set until no such vertex remains.
\begin{lemma}\label{s7:delete}
Let $D$ be 2-connected with no forbidden cycle and satisfying $P_a$.
Let $|W|\ge t+1$, $|U|\le q$ and $l=2q+2+a$, where $q\ge1$ is an integer.
Suppose every pair in $W$ admits $l$ consecutive path lengths in $D[W]$.
Then the two-neighbor closure of $W-U$ in $D-U$ is $D-U$.

If $U$ contains distinct $x,y\in W$, it suffices to have $l-1$
consecutive lengths for every pair in $W$, provided either $x$
admits $l$ to all but at most one other vertex of $W$, or $y$ has
a neighbor in $U-W$.
\end{lemma}
\begin{proof}
Let $R$ be the closure. Restore $W\cap U$, then add vertices of $U$
with at least two old neighbors until none remains. Call the result $R'$.
Starting from $W$ we could make the same additions, first in $R-W$,
then in $R'-(W\cup R)$. The common lower bound on consecutive lengths
persists since the last vertex added has a neighbor other than the
opposite end.

Suppose $Q$ is a component of $D-R'$. Choose a neighbor $z$ of $Q$
in $R'$, preferring $x$ when specified and then vertices of $R'-R$.
Each $v\in Q$ sees at most one vertex in $R$, so $r_v=d_{R'-z}(v)\le q$.
By Lemma~\ref{lem:close} with $p_v=2r_v$ some $v$ with $r_v>0$
fails to give $2r_v+2+a$ consecutive residues. Hence we are in the
second assertion and $r_v=q$. This requires $z=x$, $U\subseteq R'$,
and neighbors of $v$ at every vertex of $U-x$ and at one vertex of $R$.
Indeed, if $Q$ misses $x$, at most $q-1$ vertices of $R'-R$ are
available before excluding $z$.

If $y$ has a neighbor in $U-W$, extend the $xy$-paths to that neighbor
to obtain $l$ consecutive residues in the union. Otherwise either $y$
already supplies $l$, or every vertex in $W-U$ does, so every vertex
of $R$ does by the same induction as above. Each case is impossible.
Thus $R'=V(D)$ and $R=V(D)-U$.
\end{proof}

A path with distinct ends $x,y\in F$ and nonempty interior outside
$F$ is \emph{external} to $F$. Suppose no such path has length $s+1$ or $s+2$,
where $s\ge0$. In forming the two-neighbor closure of $F$, each
new vertex at its addition lies on an external path of length at
most $s$. We may start with any larger set in which this holds
for the vertices outside $F$.

Indeed, from any two old vertices $a,b$ there are disjoint old paths
to distinct vertices of $F$ of total length at most $s$. Use a
trivial path for an end in $F$, continuing from the other to a
different end. On a common external path of length at most $s$ go
towards opposite ends. Otherwise choose such a path through
each start. Neither contains the other start. Direct each from
its start towards both ends and split it at the start and at all
common vertices. Regard the resulting segments as distinct arcs,
allowing parallel arcs.

Color the arcs red and blue so that arcs with the same head or
the same tail have different colors. Indeed on splitting each
vertex into its incoming and outgoing copies we have a bipartite
multigraph of maximum degree two. Each common interior vertex has
one incoming and one outgoing arc of each color. Thus each color
gives two disjoint paths from $a,b$ to distinct vertices of $F$.
Expanding the arcs, the four paths together have length at most
$2s$, so one pair has total length at most $s$. Joining it through a new
common neighbor gives length at most $s+2$, hence at most $s$,
proving the induction.

In particular if
the closure of $W-U$ in $D-U$ is $D-U$ and lengths $s+1,s+2$
are absent on paths external to $W$, each vertex outside $W\cup U$
lies on one of length at most $s$ avoiding $U$.
\subsubsection{Gaps in the lengths of external paths}
\begin{lemma}\label{s7:gap}
For integers $s\ge2$, $q\ge0$, let $P=p_0\cdots p_\ell$ be a shortest
external path of length greater than $s$ with ends in $W$.
Suppose either $q=0$ and $\ell\ge2s+1$, or $1\le q\le s-4$ and $\ell\ge2s-1$.
Let $U$ consist of the first $a=\lfloor q/2\rfloor$ and last
$b=\lceil q/2\rceil$ vertices of $P$. If the two-neighbor closure
of $W-U$ in $D-U$ is $D-U$, then
\begin{equation}\label{s7:gapineq}
                       \ell\le3s-2q-4.
\end{equation}
For $q=0$ it suffices that every vertex outside $W$ lie on an external
path of length at most $s$. For $q\ge2$ equality requires another
external path of length $\ell$ joining one end of $P$ to a vertex
of $W'=W-\{p_0,p_\ell\}$.
\end{lemma}
\begin{proof}
Put $h(j)=\min\{j,\ell-j\}$ and
\[
 i=\lceil\ell/2\rceil+a-b,\qquad A=i-s+2b+2,\qquad B=\ell-i-s+2a+2 .
\]
We have $0\le A-B\le1$. Since $\ell>s+2$, Section~\ref{common:shortear}
or the alternative for $q=0$ gives an external path of length at most
$s$ through $p_i$ avoiding $U$. Follow its two parts from $p_i$ to $W$.
After the last intersection $p_j$ with $P$ at least $h(j)$ edges remain.
Indeed, for $0<j<\ell$ append the longer segment of $P$ to obtain
an external path longer than $s$.

On each part consider the first segment between successive intersections
$p_j,p_k$ whose length $r$ is less than $|k-j|$. If there is none, the
part has length at least $h(i)$ by the preceding bound. For $q=0$ this
is at least $s$, impossible, and otherwise $h(i)\ge A+1$.

For such a segment with $j<k$ we have $j+r+\ell-k\le s$ by minimality.
Hence $j\le s-b-1<i$ and $k\ge\ell-s+a+1>\ell/2$. Reaching $p_k$ takes
at least $i-j+1\ge A-b$ steps. At least $b$ steps remain if the last
intersection is in the right half of $P$, and at least $1+a\ge b$ otherwise.
Thus this part has length at least $A$. In the reverse direction the
bound is $B$. If the two segments go in the same direction their
starting indices are distinct, giving at least $2B+1\ge A+B$ steps
in all. In every case $s\ge A+B=\ell-2s+2q+4$.

For $q\ge2$ both ends of the short path lie in $W'$. Unless the
stated path of length $\ell$ exists, after each last intersection
$p_j$ we need at least $h(j)+1$ steps, by the same extension along
$P$. This increases both bounds by one, proving the last assertion.
\end{proof}

\begin{corollary}\label{r29:gaps}
Let $D$ be 2-connected, $2\le |Y|<|D|$, and let $d_0,M$ be positive integers
with $M\ge d_0+2$. Suppose $\delta(D-Y)\ge d_0-1$ and no external path with
ends in $Y$ has length in $[d_0+1,M-1]$. If the two-neighbor closure of $Y$
is $D$, or each vertex outside $Y$ lies on an external path of length at
most $d_0$ with ends in $Y$, then
\[
 M\le\max\{2d_0,3d_0-4\}.
\]
\end{corollary}
\begin{proof}

Suppose $M>\max\{2d_0,3d_0-4\}$. For $d_0=1$ no external path
has length at most $d_0$, and the first addition gives the excluded
length two. For $d_0\ge2$ it suffices by Lemma~\ref{s7:gap} with
$s=d_0,q=0$ to find an external path longer than $d_0$,
since the shortest such path would have length at least $M$.

Take a component $Q$ of $D-Y$. Choose disjoint edges $au,bv$ from
$Y$ to $Q$. If $Q$ has a cut vertex, take $u$ in the interior of
an end-block $B$ with cut vertex $w$ and $v$ outside this interior.
Indeed both parts see $Y$ and together see at least two vertices there
by 2-connectivity. Otherwise put $B=Q,w=v$. Fan's theorem~\cite{Fan}
gives a $uw$-path in $B$ of length at least $d_0-1$, as non-ends retain
their degrees. For a bridge use its edge, since $d_0=2$. Continue to
$v$ avoiding $B-w$ and append $au,bv$.
\end{proof}

\subsubsection{Proof of the strict deletion inequality}\label{r21:add}
We use the following observation here and in Section~\ref{s7:tiny}.
\begin{lemma}\label{r30:extend}
Start with a graph $W$ of order $w\ge4$ and minimum degree $d\ge(w+2)/2$.
Add $u_i$ for $1\le i\le s$, each with at least $i+2$ earlier neighbors,
where $n=w+s\le2d$. We allow $u_s$ to have just $s+1$ earlier neighbors
if it misses some vertex of $W$ adjacent to an earlier $u_i$.
If $n=2d$ the resulting graph is Hamiltonian. For $n<2d$, each pair
with $j$ added ends admits all lengths from $2+j$ to $n-1$, starting
at $1+j$ if $W$ is complete.
\end{lemma}
\begin{proof}
Use the closure in Section~\ref{r19:pre} with threshold $\min\{n+1,2d\}$.
First complete $W$. In the exceptional case join $u_s$ to the specified
vertex since $(s+1)+w=n+1$. Next join $u_i$ to all original vertices
for $i=s,\ldots,1$, using $(i+2)+(w-1+s-i)=n+1$. The remaining
nonadjacent pairs have degree sum at least $2w$. Thus we have a
Hamilton cycle for $n=2d$ and Hamilton paths between all pairs otherwise.

For $n<2d$ use induction from Lemma~\ref{r19:three} or completeness.
For old ends only the Hamilton path is new. From $u_s$ go first to an
original neighbor distinct from the opposite end and use induction,
since $u_s$ has at least two original neighbors.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:strict}]
It suffices to prove $h(J)>m^2$ for induced $J$ of order in
$[t+1,N-1]$. First we show that no set $Y$ of order $2t-1$ satisfies
\[
 \delta(D[Y])\ge t\quad(t\ge5),\qquad
 e(Y)\ge17\quad(t=4).
\]
For $t\ge5$ every pair in $Y$ admits lengths two and four through
$2t-2$ by Lemma~\ref{r19:three}. For $t=4$ every pair admits lengths
two through six, with one possible exception. Indeed for minimum
degree at least four an exception at length three would require at
least seven missing edges by the same lemma. Otherwise deleting a
minimum degree vertex $v$ leaves at least 14 edges. For $d_Y(v)=3$
use Lemma~\ref{r30:extend} and note that $v$ shares a neighbor with
each other vertex. For $d_Y(v)=2$ the other six vertices form a clique.
From $v$ start at either neighbor, and for ends in the clique insert
$v$ in a Hamilton path unless the ends are its two neighbors $x,y$.

In this last case put $R=Y-v$ and take the component of $D-R$ containing
$v$. Partition $R$ into $\{x\}$ and the rest. The vertex $v$ sees just
$x,y$ in $R$. The same holds for every vertex outside $Y$ with two
neighbors in $R$, since every other pair admits length six in $Y$. In all other cases put $R=Y$, take any
component of $D-R$ and partition its contacts arbitrarily into two
nonempty sets. No outside vertex then sees two vertices of $R$.

Collapse the two sets of contacts as in Lemma~\ref{r20:collapse}.
The non-roots have degree at least $t$ and adjacent non-roots have
degree sum at least $2t+1$ by Proposition~\ref{r21:min}. By
Theorem~\ref{m6:th:twopath}(2) the roots admit $t$ consecutive lengths
or $t-1$ lengths in steps of two. The lengths common to all pairs
in $R$ include more than $t$ residues, at least two of each parity,
using one through five if $R=Y-v$. In either case they intersect
the negatives of the path residues, giving a forbidden cycle.

Suppose $t\ge5$ and $\eta=m^2-h(J)\ge0$. By Proposition~\ref{r21:min},
$|J|\le3t-3$. Delete vertices of current degree less than $t$ until none
remain. Each deletion decreases $h$ by at least one, so we cannot reach
order $t$ by~\eqref{r21:p}. The remaining graph is 2-connected by
Lemma~\ref{r21:ends}, since otherwise it contains at least $3t-1$ vertices.
By~\eqref{evu:small} and the preceding argument it has order at most
$2t-2$. Thus we obtain a set $W$ with
\begin{equation}\label{eq:W9}
 w=|W|=t+p,\qquad 1\le p\le t-2,\qquad
 \delta(D[W])\ge t\ge(w+2)/2.
\end{equation}
Choose $W$ in $D$ with $p$ as large as possible. By~\eqref{r21:p}
we have $\eta\le p^2$ for every such $J$.

Put $a=\max\{1,p-1\}$ and $z=N-|J|\ge3$. For $z\ge p+3$ we have
$p^2<az$. Otherwise $z\le p+2\le t$, so $2t\le |J|\le3t-3$.
Since $K_{2t-1}$ is absent, Lin's theorem~\cite[Theorem 4]{L}
gives $e(J)\le f_k(|J|)-1$ and
\[
 \eta\le(3t-2-|J|)^2-2\le(z-2)^2-2<az .
\]
Hence $P_a$ holds by~\eqref{core:identity}.

Starting with $W$, successively add $u_i$ with at least $i+2$ earlier
neighbors until this is impossible. By Lemma~\ref{r30:extend} we stop
at a set $Y$ of order $w+s<2t$, since $2\delta(W)\ge2t$ and a $2t$-cycle
is forbidden. Each outside vertex has at most $s+2$ neighbors in $Y$.
Put $g_0=1$ for $p=1$ and $g_0=2$ otherwise. Every pair in $Y$ with
$j$ added ends admits lengths $g_0+j$ through $w+s-1$.

Set $g=g_0+\min\{2,s\}$, $\ell=w+s-g$, $d_0=2t-w-s$ and $M=2t-g+1$.
Since $\ell\ge t+p-g_0\ge4+a$, Lemma~\ref{s7:delete} with $q=1$ gives the whole
graph as the two-neighbor closure of $Y$. Lemma~\ref{lem:close} with $b=s+2$ gives
$\ell\le2s+5+a$, or $d_0\le g+5+a-2p$. Also
$\delta(D-Y)\ge t-s-2=d_0+p-2\ge d_0-1$.
No external path between vertices of $Y$ has length in $[d_0+1,M-1]$, since it would
complete a $2t$-cycle. As $M-d_0=\ell+1$, Corollary~\ref{r29:gaps}
gives $M\le\max\{2d_0,3d_0-4\}$. But
\[
 \begin{aligned}
 M-2d_0&=2p+2s-g+1>0,\\
 M-3d_0+4&\ge4p+2s-2g-a\ge4p-2g_0-a>0 .
 \end{aligned}
\]
This proves~\eqref{core:strict} for $t\ge5$.

Now let $t=4$. We have proved that seven vertices span at most
16 edges. Eight spanning 20 would have minimum degree at least
four and hence a Hamilton cycle by~\cite{D}. Nine span at most
23 edges by Lin's theorem, since $K_7$ is absent. Larger orders
are covered by Proposition~\ref{r21:min}.
Choose a largest set $W$ with $5\le w=|W|<N$ and $h(W)\le9$, if one exists.
Then $w=5,6$. For $w=5$ we have a clique, and for $w=6$ at most two
edges are missing. Thus every pair admits all lengths from $w-4$ to $w-1$.
For $w=6$ use~\cite{FS} for four and five since nonadjacent vertices have
degree sum at least seven. There is a common neighbor, and one of the
remaining three vertices can be inserted in this two-edge path since only
two edges can be missing. At least three vertices of $W$ have neighbors
outside. Otherwise by 2-connectivity there are exactly two, forming a set
$S$, and $J=D-(W-S)$ has order greater than $w$. But
\[
 h(D)=h(J)+h(W)-7+2e(S)\ge h(J)>9 ,
\]
since $h(W)\ge7$ if $W$ is incomplete and $h(W)\ge5$ otherwise.

Take a shortest external path $P$ with ends $a,b\in W$ and length $L$.
Every pair in $W\cup V(P)$ admits four consecutive lengths by following
$P$ to distinct ends and completing in $W$. This persists in its
two-neighbor closure $Y$, which must be $D$. Otherwise maximality of
$w$ gives $h(D-S)>9$ for all nonempty $S\subseteq D-Y$, contradicting
Lemma~\ref{lem:close} with $a=0$, $p_v=2r_v$ by~\eqref{core:identity}.
External lengths modulo eight belong to $[5-w,8-w]$. Let $s\ge L$ be least
with $s\equiv8-w\pmod8$. Then $s\le L+3$, and lengths $s+1,s+2$ are excluded.
By Section~\ref{common:shortear}, each vertex outside $W$ lies at its
addition on an external path of length at most $s$.

If $L\ge7$, no internal vertex of $P$ sees $W-\{a,b\}$, by minimality.
Take the first added vertex $v$ seeing some $c\in W-\{a,b\}$. Another old
neighbor $u$ lies outside $W$, on an old external path with ends $a,b$.
Starting with $cvu$ and continuing to the nearer end gives
$L\le2+\lfloor(L+3)/2\rfloor$. Hence $L=7$, $w=6$, and $u$ is the midpoint
of a path of length ten. Both choices of end give length seven. Together
with $P$ this makes $a,b,c$ independent, impossible.

Thus $s=8-w$. By maximality of $w$, each vertex outside $W$ has at most
$w-3$ neighbors in $W$. Indeed, adding one with at least $w-2$ neighbors
would give $h\le8+7-6=9$ for $w=5$ and $h\le9+7-8=8$ for $w=6$.
Hence $\delta(D-W)\ge7-w=s-1$. External lengths $s+1,\ldots,s+4$
are excluded. Corollary~\ref{r29:gaps} with $Y=W$, $d_0=s$ and $M=s+5$
gives $s+5\le\max\{2s,3s-4\}$, impossible for $s=2,3$.

This proves~\eqref{core:strict} for every $t\ge4$.
The strict deletion inequality follows from~\eqref{core:identity}. Write $J_1,J_2$ for the two sides of a
separation, each including the cut. Both have order at least $t+1$. Substituting $h(J_i)\ge m^2+1$ in
\[
 h(J_1)+h(J_2)=h(D)+(2t-1)(|S|-1)-2e(D[S])
\]
and using $h(D)\le m^2$ gives~\eqref{eq:cutstrict}.
\end{proof}

\subsection{Maximum cuts in a smallest counterexample}\label{sec:maxcuts}

\subsubsection{Maximum cuts and equality in Edwards' bound}\label{cuts:edwards}
Write $\operatorname{mc}(G)$ for the maximum size of a cut. We need the equality case of Edwards' theorem. A
noncomplete 2-connected graph $B$ has an induced path $P=xyz$ such that $B-V(P)$ is connected. Indeed, if
$\{r,w\}$ is a vertex cut, then $B-r$ is connected with at least two end-blocks.
In each of two end-blocks choose a non-cut vertex adjacent to $r$.
Such vertices exist by 2-connectivity. Together with $r$ they form the required path.
If $B$ is 3-connected, among induced three-vertex paths choose $P$ maximizing the order
of a largest remaining component $C$. If there is another component $C'$, both have neighbors at all three
vertices of $P$. Take a shortest $xz$-path with interior in $C'$. Its first three vertices induce a path
whose deletion leaves $C$ connected to $y$, a contradiction.

Let $G$ be connected. Edwards' theorem~\cite{Ed} gives $\operatorname{mc}(G)\ge e(G)/2+(|G|-1)/4$. Equality
holds precisely when every nontrivial block is a complete graph of odd order. Indeed, cuts can be combined
by switching sides at cut vertices, so both the maximum and the bound are additive over blocks. For cliques
use $\operatorname{mc}(K_b)=\lfloor b^2/4\rfloor$. In a noncomplete block $B$ take the above path $P$ and a
maximum cut of $B-V(P)$. Give $x,z$ the same color, opposite to that of $y$. Averaging the two choices cuts
half the edges leaving the path and both path edges. Hence $\operatorname{mc}(B)\ge
e(B)/2+1+(|B|-4)/4=e(B)/2+|B|/4$, strictly exceeding the bound.

\subsubsection{Cuts in 3-connected graphs}\label{cuts:improved}
Represent colors by $\pm1$. Suppose every nontrivial block of a connected
graph $H$ is an odd clique. For any independent set $I$ there is a
maximum cut that remains maximum on changing the colors of any subset
of $I$. Indeed, balance each block, dividing the other vertices equally
if the block meets $I$, then align the colors at cut vertices.
In particular, if $\sum_{v\in H}\lambda_v\sigma(v)=0$ for every maximum
cut $\sigma$, then all $\lambda_v$ vanish, by taking $I$ to be a singleton.

\begin{lemma}\label{r20:cutmain}
Every noncomplete 3-connected graph $D$ of order $N$ satisfies
$\operatorname{mc}(D)>e(D)/2+N/4$.
\end{lemma}
\begin{proof}
Take $P=xyz$ induced with $H=D-V(P)$ connected as in
Section~\ref{cuts:edwards}. Equality in that argument requires odd clique
blocks in $H$, with either proper coloring of $P$ extending
every maximum cut $\sigma$ of $H$ to a maximum cut of $D$.
Comparing the two extensions gives
\[
 \sum_{v\in H}(\mathbf1_{xv\in E(D)}+\mathbf1_{zv\in E(D)}
                     -\mathbf1_{yv\in E(D)})\sigma(v)=0 .
\]
Thus all coefficients vanish. In particular $N_H(x),N_H(z)$
are disjoint. Each has size at least two and imbalance at most
one in every maximum cut, since otherwise changing the color
of the corresponding end in one extension improves the cut.
Thus each is a clique, as two nonadjacent neighbors could change
colors independently, giving sums differing by four.

A cut vertex $c$ of $H$ would now disconnect $D-\{y,c\}$ since
$x,z$ are nonadjacent and each sees just one component of $H-c$.
Thus $H$ is an odd clique. Put as many vertices of $N_H(x)$ as
possible on the larger side of a balanced cut of $H$. Its imbalance
is at least two since both it and its complement have size at least two.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{core}]
For the counterexample of minimum order chosen in Section~\ref{red:pan}, we have
$N\ge3t$ by Lemma~\ref{r21:choice} and $t^2-1\le\lambda(D)\le t^2$
by Proposition~\ref{r21:min}. Theorem~\ref{th:strict} gives the strict deletion
inequality and $\kappa(D)\ge\lceil(t^2+2)/(2t-1)\rceil\ge3$.
Since $D$ contains no $K_{2t-1}$, Lemma~\ref{r20:cutmain} gives the cut bound.

If $|D-S|=t$ then $h(D-S)\ge m^2\ge h(D)$, so~\eqref{core:identity} also gives $i_D(S)\ge d|S|$. By
Lemma~\ref{r21:choice} every nonempty subgraph of order less than $N$ has $h\ge0$, and spanning subgraphs
satisfy the same bound since $h(D)\ge m^2-1$.
\end{proof}

\subsection{Closure after deletions and small dense subgraphs}\label{s7:sec}
Throughout this subsection $t\ge7$ and $D$ is 2-connected of
order at least $3t$, with no forbidden cycle and satisfying $P_0$, i.e.,
\begin{equation}\label{s7:strict}
 2i_D(S)>(2t-1)|S|\qquad
 (\varnothing\ne S\subseteq V(D),\ |D-S|\ge t+1).
\end{equation}
\begin{lemma}\label{s7:small}
For $t+1\le w_0\le2t-1$ every subgraph of $D$ of order $w_0$ has a vertex of degree at most $\lfloor
w_0/2\rfloor$. Moreover, no set of $t+1$ vertices admits
within it lengths three through $t$ between every pair, with
length two also required for all but at most one pair if $t=7$.
\end{lemma}
\begin{proof}
Suppose $W_0$ violates either assertion. By Lemma~\ref{r19:three} or the
hypothesis in the second assertion, every pair in $W_0$ admits lengths four
through $w_0-1$, and for each vertex at most one other vertex fails to give
length three. Such an exception requires odd $w_0$.

While the current order $u$ is at most $2t-2$, add a vertex having more
than $\lceil u/2\rceil$ old neighbors if possible. Each added vertex has
at least $w_0+1-\lfloor u/2\rfloor\ge3$ neighbors in $W_0$. A pair with
$j=1,2$ added ends admits lengths $3+j$ through the current order minus
one. Indeed, for old ends insert the new vertex between two consecutive
neighbors on a Hamilton path to obtain the one additional length.
From a new end go first to a neighbor in $W_0$ distinct from the other
end, avoiding also its possible exception at length three when it is
in $W_0$. This proves the assertion by induction.

Write $W$ for the final set, $w=|W|$ and $s=2t-w$. Put $c=4$ if $w\le t+2$
and $c=5$ otherwise. Every pair in $W$ admits lengths $c$ through $w-1$.
There is a Hamilton cycle, by using adjacent ends. For $w=2t-1$ an outside
vertex with $t$ neighbors on the cycle could be inserted in it, so always
$d_W(v)\le\lceil w/2\rceil$ for $v\notin W$.

Take a component $Q$ of $D-W$. Partition $W$ into two classes both
meeting $N(Q)$, so that each $v\in Q$ sees $b_v$ classes with
$2d_W(v)-b_v\le w-1$. Only vertices with $d_W(v)=(w+1)/2$ impose
a restriction. If any exist, use as one class a set of this size
absent among their neighborhoods. Such a set exists. Otherwise each
edge of a Hamilton cycle in $W$ has its ends in at least
$\binom{w-2}{(w-3)/2}\ge s$ such neighborhoods, so we could insert
distinct vertices into any $s$ edges to obtain a $2t$-cycle.

Collapse the classes to $x,y$, retaining only $Q$, its edges to $x,y$
without multiplicities and the edge $xy$. The proof of Lemma~\ref{r20:collapse}
gives 2-connectivity, which is unaffected by suppressing parallel edges. By~\eqref{s7:strict},
$2e(Q)+\sum b_v\ge2i_D(Q)-(w-1)|Q|>s|Q|$. Thus Fan's theorem~\cite{Fan}
gives an $xy$-path of length greater than $s$, lifting to an external path.

Let $P=p_0\cdots p_\ell$ be a shortest external path of length greater than $s$. Since $W$ admits lengths
from $c$ to $w-1$, we have $\ell\ge2t-c+1\ge2s-1$ and $w-c\ge4$. By Lemma~\ref{s7:delete} with $q=1$ the
two-neighbor closure is the whole graph. If $s=1$, the first addition gives a forbidden external path of
length two. If $2\le s\le4$, then $\ell\ge2t-4\ge10>2s$, and Lemma~\ref{s7:gap} with $q=0$ gives
$\ell\le3s-4\le8$, a contradiction.

Let $s\ge5$. Take $q=\min\{s-4,\lfloor(t-4)/2\rfloor\}$. If $w\ge t+2$,
then $w-c\ge t-2\ge2q+2$. Lemmas~\ref{s7:delete} and~\ref{s7:gap} imply
\[
 2t-c+1\le\ell\le3s-2q-4\le
 \max\{s+4,3s-t+1\}\le\max\{t+2,2t-5\},
\]
which is impossible for $t\ge7$.

Thus $W=W_0$, $w=t+1$ and $s=t-1$. Take
$q=\lfloor(t-3)/2\rfloor\ge2$ and $U$ as in Lemma~\ref{s7:gap}.
Lemma~\ref{s7:delete} applies with $x=p_0$ and $y=p_\ell$.
Indeed for even $t$ every pair admits $t-3=2q+1$ consecutive
lengths and $x$ admits one more to all but at most one vertex.
For odd $t$ all pairs admit $t-2=2q+1$ consecutive lengths.
If $q\ge3$, then $p_{\ell-1}\in U-W$. Otherwise $t=7$ and
all but at most one pair also admit length two, by minimum degree
or the second hypothesis.
Hence $\ell\le3s-2q-4\le2t-3$. Equality is necessary, so
$p_0,p_\ell$ miss length three. The last assertion of Lemma~\ref{s7:gap}
gives a path of the same length from one of them to a third vertex
of $W$. A three-edge path in $W$ completes a $2t$-cycle.

\end{proof}

\subsubsection{Starting with fewer than half the modulus vertices}\label{s7:tiny}
Suppose also $\lambda(D)\le t^2$. For $6\le p=|Y|\le t$ put $z=t-p$.
Every $y\in Y$ has an outside neighbor. By Lemma~\ref{lem:close} with
$p_v=2r_v$, some outside vertex with $r_v=d_{Y-y}(v)>0$ has no neighbor
in $Y-y$ joined to $y$ within $Y$ by paths of $2r_v+2+a$ consecutive
lengths, provided for all nonempty $S\subseteq D-Y$ we have
\begin{equation}\label{s7:loss}
 2i_D(S)>(2t-1-a)|S|.
\end{equation}
Only $u=|D-S|\le t$ needs checking. Here $|S|\ge2t$ and, counting
missing edges by $\bar e$,
\[
 2i_D(S)-(2t-1)|S|=\lambda(D-S)-\lambda(D)\ge 2\bar e(Y)-(t-u)^2 .
\]
Thus we may take $a=0$ if $2\bar e(Y)>z^2$ or any $a$ with $2ta>z^2$.

\begin{lemma}\label{s7:start}
If $1\le x\le\lfloor(t-4)/2\rfloor$, $m=t+1-x$ and $D_0=\lceil(t+2)/2\rceil$, then every subgraph of $D$ of
order $m$ has a vertex of degree less than $D_0$.
\end{lemma}
\begin{proof}
Suppose $H$ violates the bound. Starting with $H$ add $u_1,\ldots,u_x$.
Just before step $j$ write $Y$ for the current set and put
\[
 p=m+j-1,\qquad z=t-p,\qquad
 b=\begin{cases}p-D_0& (j<x),\\ \max\{x,2\}& (j=x).\end{cases}
\]
We seek $d_Y(u_j)>b$. At $j=x\ge2$ require $d_{Y-y}(u_x)>b$
for a fixed original neighbor $y$ of $u_1$, where original means in $H$.
At earlier steps $b\ge j+1$, and each $u_j$ has at least $m+1-D_0$
original neighbors, so it shares a neighbor with every original vertex.
At the last step $u_x$ has at least $x+2$ neighbors or exactly $x+1$
and misses $y$, as allowed in Lemma~\ref{r30:extend}. Since
$t+1<2D_0$, that lemma gives lengths three through $t$ except possibly
length three between added ends. For these go
from the later one to an original neighbor and use the common neighbor
property at the earlier one. For $t=7$ only $u_1$ is added,
and $3+D_0>m$ gives length two as well. This contradicts
Lemma~\ref{s7:small}.

Suppose a step fails. Choose $y$ original unless already prescribed.
All $r_v\le b$ and $y$ admits lengths two through $p-1$ to every other
vertex by the same argument. For $z\ge3$ we have $2b+2\le p-z$.
Use $a=z-2$ in~\eqref{s7:loss}, since $z<t/2$ gives $2ta>z^2$.

For $z\le2$ we have $2b+2\le p-1$. Suppose first that $2b+2\le p-2$.
If $2\bar e(Y)>z^2$ take $a=0$. Otherwise at most two edges are missing, so
choose $y$ universal in $Y$ and use $a=1$ and the extra length one.
Indeed there are more than four original vertices, and if $y$ was
prescribed then $z=0$ and $Y$ is complete.

Equality $2b+2=p-1$ requires $z=1$ or $t=7,x=1$.
Here $y$ is free and has at most $b-1$ nonneighbors, so for $r_v=b$
one neighbor supplies length one. This suffices with $a=0$ unless
$Y$ is complete. Even then~\eqref{s7:loss} holds for $a=0$ except
possibly at $S=D-Y$, since any larger set of order $t$ containing
$Y$ is incomplete by $d_Y(v)\le b$. For $S=D-Y$ the deficit from
strict inequality is at most two. Choose $y$ so some $v$ has
$1\le r_v<b$, taking a neighbor of a vertex seeing at least two
vertices of $Y$ if possible, and otherwise using 2-connectivity.
Use $p_v=2r_v+2$ there in Lemma~\ref{lem:close}, permitted by
$p-1=2b+2$. This covers the deficit, completing the proof.
\end{proof}

\begin{lemma}\label{s7:six}
For $t=7$ the graph $D$ contains no $K_6$. For $t=8$ every ten-vertex subgraph of $D$ has at most 31 edges.
\end{lemma}
\begin{proof}
Let $F$ be a six-vertex clique. For $t=7$ choose $u$ maximizing
$|A|$ for $A=N_F(u)$ among outside vertices. Then $2\le|A|\le4$
by the selection argument at~\eqref{s7:loss} with $Y=F,a=1$ and by Lemma~\ref{s7:start}.
Put $Y=F\cup\{u\}$, $y\in A$. From $y$ to all other vertices we
have lengths one through six, except possibly six between the two
vertices of $A$ if $|A|=2$. Indeed for ends in $F$ insert $u$ between
two consecutive neighbors on a suitable Hamilton path. By~\eqref{s7:loss}
with $a=0$ some $v$ has at least three neighbors in $Y-y$, since
for $r_v=2$ one neighbor avoids the exception.

Since $u,v$ each see at least two vertices of $F$, every pair
except possibly $u,v$ admits length two.
If $|A|\ge3$, Lemma~\ref{r30:extend} gives lengths three through seven
between all pairs of $Y\cup\{v\}$, contrary to Lemma~\ref{s7:small}.
Otherwise $v$ sees $u$ and two vertices of $F-y$ by maximality.
For ends in $F$ we can now insert $v$ instead of $u$ at the exceptional
pair. For added ends choose distinct original neighbors avoiding the
opposite end, giving lengths three through six via $F$. To obtain seven
use closure with threshold nine. Add $vy$ first since the degree sum is
$3+6$, then join $v$ and next $u$ to all of $F$, again a contradiction.

For $t=8$ suppose ten vertices span at least 32 edges. By
Lemmas~\ref{s7:small} and~\ref{s7:start} delete vertices of degree at
most $5,4,4,4$, successively. Thus equality holds throughout, leaving
a clique $F$ of order six. Restore the vertices in reverse order.

Any three additions $u,v,w$ with at least four earlier neighbors each
must be independent with identical neighborhoods in $F$. Indeed, by
Lemmas~\ref{r30:extend} and~\ref{s7:small}, $w$ has just four earlier
neighbors and sees every original neighbor of $u,v$. Since $u$ sees
at least four vertices of $F$, these are precisely the earlier neighbors
of $w$. Applying the same argument in the order $u,w,v$ proves the claim.

This applies to the first three restored vertices. The fourth sees five
earlier vertices, at most four in $F$ by Lemma~\ref{s7:start}. Retain
two of the first three including one of its neighbors. It still has at
least four earlier neighbors, contradicting the preceding paragraph.
\end{proof}

\subsubsection{Edge bounds for small subgraphs}\label{sec:finite26}
Write $d=t-1/2$. Let $D$ be as in Lemma~\ref{core}, with $7\le t\le11$. Denote by $F_{t,j}$ the following
upper bound on the size of a subgraph of order $j$. Start with the complete graph bound. For
$\lceil(t+2)/2\rceil+2\le j\le t$ increase the bound by $\lceil t/2\rceil$ at each step, and for $t<j<2t$ by
$\lfloor j/2\rfloor$. Indeed, by Lemmas~\ref{s7:start} and~\ref{s7:small} we may successively delete
vertices of at most these degrees. For $(t,j)=(7,6),(8,10)$ reduce the resulting bound by one, by
Lemma~\ref{s7:six}. We obtain
\begin{equation}\label{se:small}
\begin{array}{c|rrrrrrrrrrr|c}
 t\ \backslash\ j&6&7&8&9&10&11&12&13&14&15&16&17\le j\le22\\ \hline
 7&14&18&22&26&31&36&42&48&54&60&66&\max\{6j-30,7j-49\}\\
 8&15&19&23&27&31&36&42&48&55&62&69&7j-43\\
 9&15&21&26&31&36&41&47&53&60&67&75&8j-53
\end{array}
\end{equation}
For $2t\le j\le22$ in the table the increment is $\max\{t-1,\lfloor(j+1)/3\rfloor\}$. Otherwise some
subgraph has minimum degree above this bound. Take a component $J$. We have $|J|\ge2t$ by
Lemma~\ref{s7:small}. By Lemma~\ref{r19:mind} the graph $J$ is not 2-connected. Choose an end-block with
smallest interior $X$. Then $t\le|X|\le10$ and $\delta(J[X])\ge t-1>|X|/2$. If $|X|=t$ the end-block is a
$K_{t+1}$. Otherwise consider $J[X]$ itself. Both contradict Lemma~\ref{s7:small}.

Similarly $F_{10,10}=36,\ F_{11,11}=46$, with increments $\lfloor j/2\rfloor$ thereafter up to $j=2t-1$.

\section{Paths with prescribed ends and the graph outside a cycle}\label{sec:outside}
For a cycle $C$ in $D$ each path joining two vertices of $C$
through $D-C$ can be completed along either arc. We use these
two lengths to bound the number of edges outside $C$.

\subsection{Adding path lengths}\label{sec:seq}
Consider two families of paths with the same distinct ends.
Paths from different families meet only at their ends and their
lengths sum to at least three. Write $E$ for the residues modulo
$2t$ of the first family. For $i=1,2$ let $\Delta_i(E)$ be the
largest cyclic gap measured in steps of $i$ over all orbits of
addition by $i$. Take the orbit size for a singleton and infinity
for an empty intersection. Adding $b$ terms in progression with
difference $i$ covers the group precisely for $\Delta_i(E)\le b$,
as each term of $E$ must cover the positions up to the next.
For $i=2$ and a prescribed parity it suffices to check that orbit
to obtain zero.

Thus for the second family in Theorem~\ref{m6:th:twopath}(1) we
need $\Delta_1(E),\Delta_2(E)\le b$, and (2) permits
$\Delta_1(E)\le b+1$. Fixed extensions only translate the lengths.
On losing at most $j<b$ neighbors at each non-root, replace $b$ by
$b-j$ since degree sums drop by at most $2j$, checking also
2-connectivity with the root edge added and degrees of former roots.
\subsection{Paths of prescribed parity and two dense subgraphs}\label{sec:pair}

\subsubsection{Labels of both parities}
\begin{lemma}\label{r23:label}
Let $x,y$ be distinct vertices of a 4-connected graph $X$ with
$\delta(X)\ge5$ and $X-\{x,y\}$ nonbipartite.
There exist a connected induced subgraph $H$ of order at least two,
a vertex $r\in H$ and sets of integers $T_v$ for $v\in H-r$ as follows.
\begin{enumerate}
\item The length of any $vr$-path in $H$ plus any element of $T_v$
is the length of an $xy$-path in $X$. Its last edge is either that
of the $vr$-path or a fixed edge throughout.
\item Call $v$ labeled if $T_v$ meets both parity classes.
There is a labeled vertex and the component condition holds with terminal vertex $r$.
\item For $v\in H-r$ put $d_v=d_X(v)-d_H(v)$. Then $d_v\le3$. If $d_v=2$ and $\delta(X)\ge6$, either
$v$ is labeled or $T_v$ contains two integers differing by two.
If $d_v=3$, both hold.
\item At least four vertices lie outside $H-r$. If precisely four remain,
then $r=y$ and $H=X-Q$ for a triangle $Q$ through
$x$ avoiding $y$. Any such triangle can be used. Every $v\in H-r$
seeing $Q-x$ is labeled by the lengths obtained via the two arcs.
\end{enumerate}
Moreover all vertices with $d_v=3$ have two common labels of
opposite parity unless some $T_v$ contains two integers differing
by two in each parity.
\end{lemma}
\begin{proof}
Start with $G=X$, $a=x$, $b=y$. Consider the odd cycles of $G-b$,
requiring them to avoid $a$ as well when
$G-b$ is triangle-free. Among the shortest of these cycles choose
one, $C$, minimizing its distance from $a$.
Put $g=|C|$ and let $P$ be a shortest path from $a$ to $C$ in $G-b$,
ending at $z$. Unspecified label sets are empty.
Write $Q=P\cup C$ and let $K$ be the component of $G-Q$ containing $b$.

If $K=\{b\}$ and $a\notin C$, take the first neighbor $s$ of $y$
internal on $P$, or a neighbor on $C$ if none is internal.
This is possible since $N_X(y)\subseteq Q$. Replace $(G,a,b)$ by
$(X-y,s,x)$, retaining $C$ and the suffix of $P$ from $s$ (just $s$
if $s\in C$), and redefine $z,Q,K$. The cycle is still shortest and
nearest in $G-b$, since a closer one could be reached along the deleted
prefix. An $ab$-path now gives an $xy$-path by reversal and appending
$sy$, so in this case add one to the labels calculated below.
We have $N_X(y)\subseteq Q\cup\{b\}$.
If the retained suffix is nontrivial, then $|K|\ge2$, since by
shortestness $x$ has at most one neighbor in the new $Q$.

First suppose $|K|\ge2$. Take $H=K,r=b$ and give $v\in K-b$ all
lengths from $a$ to $v$ internally outside $K$. Its lost neighbors
are on $Q$. On $P$ any two are at distance two by shortestness,
since consecutive ones give a shorter or equally short and closer
triangle. A neighbor on $C-z$ gives both parities. For $g\ge5$
two cycle neighbors are at distance two, since their odd arc has
length at least $g-2$, and there cannot be three.

If $v$ sees $C$, all its neighbors on $P-z$ are within two steps of
$z$, hence there is at most one. If $v$ has two cycle neighbors and
a neighbor on $P-z$, the latter must be the predecessor of $z$.
Otherwise replacing the middle vertex of the two-edge arc by $v$
gives an equally short odd cycle closer to $a$. In particular
$d_v\le3$. Write $l=|E(P)|$. Three cycle neighbors give $l+1,l+2,l+3$.
With the predecessor and two neighbors on $C$, neither is $z$.
If both are adjacent to $z$ we get $l,l+2,l+g$. Otherwise in
one direction from $z$ their distances differ by two. Using each
direction gives two labels differing by two in each parity.
Thus unless this last case occurs all vertices with $d_v=3$ admit
$l+2,l+3$ for $g=3$ and $l,l+g$ otherwise.
Let $B$ be the block of $G-K$ containing $C$ and $p_0$ the first
vertex of $P$ in $B$. Then $p_0Pz\subseteq B$, and $p_0$ separates
$B-p_0$ from the earlier vertices of $P$ in $G-K$ by maximality of $B$.
Since $G-\{b,p_0\}$ is connected, there is an edge $uw$ from $B-p_0$
to $K-b$. Indeed a path from $C-p_0$ to $K-b$ first enters $K$ from
$Q$. All vertices of $K-b$ seeing $B-p_0$ are labeled, since in $B$
any two vertices admit paths of both parities by linking them to $C$.

If the component condition fails, some component $M$ of $K-t$
missing $b$, with $t\ne b$, is unlabeled. Thus $w\notin M$ and the
neighbors of $M$ on $Q$ lie on $aPp_0$. There are at least three
since these together with $t$ separate $M$ in $X$. Let $p$ be the
first. Use instead $H=G[M\cup\{p\}]$ with terminal vertex $p$.
For $v\in M$ seeing a later vertex $p'$ on $P$, go from $a$ to $p$
along $P$, through $H$ to $v$, then via $p'$ along $P$ to $p_0$,
through $B$ to $u$, along $uw$ and by a fixed path in $K-M$ to $b$.
These pieces meet only at their joins. The lengths outside $H$ give
labels of both parities, and two choices of $p'$ give two differing
by two in each parity. The lost neighbors are just such later vertices
and possibly $t$. An unlabeled component missing $p$ after a deletion
could reach the rest only via $t$ and the deleted vertex, as required.

Finally let $K=\{b\}$. Then $a\in C$ and $N_G(b)\subseteq C$,
so $g\ge5$. The reversal has occurred
since initially a cycle through $x$ could only be a triangle.
Number $C$ starting at $a=0$. Among at least three neighbors of $b$
on $C-a$ take two indices $s_1<s_2$ of the same parity and an index
$d$ strictly between them. For $\delta(X)\ge6$ choose $d$ at
distance other than two from $a$. Indeed $G=X-y$ is triangle-free,
so if $ab$ is an edge neither cycle neighbor of $a$ sees $b$.
Otherwise $b=x$ has at least five neighbors on $C-a$, and we take
the extreme two of three of the same parity.

Since $C$ is chordless, $d$ has a neighbor $r$ outside $C\cup\{b\}$.
Let $H$ be its component there. Each vertex loses at most two
neighbors, both on $C$ and, if two, at distance two. Thus $|H|\ge2$.
For $v\in H-r$ seeing $j\in C-\{a,d\}$ use the edges $dr,vj$
and any $rv$-path in $H$ to go between $d,j$. Put $i=\min\{d,j\}$,
$k=\max\{d,j\}$. From $a$ go forwards to $i$, cross to $k$ by this
path, follow $C-a$ to $s_2$ and finish at $b$. Or go backwards to
$k$, cross to $i$ and use $s_1$. Both are paths since $i<s_2$ and
$k>s_1$. The two lengths added differ modulo two by $g+s_1+s_2$,
giving both parities. For $\delta(X)\ge6$ this labels every vertex losing two neighbors. If no label exists or the component
condition fails, deleting $a,d$ and $r$ or the offending vertex
separates $X$.

Only the initial choice $H=K$ with $Q$ a triangle through $x$ can
leave just four vertices outside $H-r$, since switching to $M$ also
leaves $t$ outside. For any such triangle $X-Q$ is connected and
every vertex seeing $Q-x$ is labeled. After a deletion an unlabeled
component missing $y$ could attach only via $x$ and the deleted
vertex. This proves part~4.
\end{proof}

In Lemma~\ref{r23:label} retain a component of $H-r$
containing a labeled vertex together with $r$. Take an end-block $A$
with interior avoiding $r$ and cut vertex $w$, or the whole graph with
$w=r$ for a single block. Each vertex of $U=A-w$ retains its degree
in $H$, at least two, so $A$ is 2-connected. Some vertex of $U$ is
labeled by the component condition. Fix a $wr$-path of length $l$
avoiding $U$.

To $A$ add a root $z$ adjacent precisely to the vertices of $U$ with
$d_v=3$, or to one labeled vertex of $U$ if there are none. Denote
the graph by $J$. Then $J+wz$ is 2-connected. Each vertex of $U$
loses at most two in degree, and all edges within $U$ are retained. Thus
\begin{equation}\label{r30:oddblock}
 d_J(v)\ge d_X(v)-2\quad(v\in U),\qquad e(J)\ge i_X(U)-2|U|.
\end{equation}
Every $wz$-path of length $m$ in $J$ ending in $vz$ gives $xy$-paths
of all lengths in $m-1+l+T_v$. Indeed omit $vz$ and append the fixed
path at $w$. Each such $T_v$ meets both parity classes.

\begin{lemma}\label{low:glm}
Let $Y$ be 4-connected with $\delta=\delta(Y)\ge5$, and suppose for distinct vertices $u,v$ that $Y-uv$ is
nonbipartite. If $Y-\{u,v\}$ is bipartite, each parity admits $\delta-3$ lengths in progression with
difference two for $uv$-paths. If the vertices of degree five in $Y$ are independent, each parity admits two
$uv$-path lengths differing by two.
\end{lemma}
\begin{proof}
If $Y-\{u,v\}$ is bipartite, it is 2-connected and at least one of $u,v$ sees both classes, since otherwise
the coloring extends to $Y-uv$. The other has two neighbors in one class, so we can choose distinct
neighbors of the ends in the same or opposite classes as desired. Apply Theorem~\ref{m6:th:twopath}(1) within this bipartite
graph of minimum degree at least $\delta-2$. The paths have the same parity. Append the two end edges.

Otherwise assume the vertices of degree five are independent.
Use Lemma~\ref{r23:label} with $X=Y,x=u,y=v$.
If some $T_i$ gives two labels differing by two in each parity,
take any $ir$-path. Otherwise the neighbors of $z$ in~\eqref{r30:oddblock}
have common labels of both parities. Non-roots have degree at least
three, so $|J|\ge4$, and adjacent non-roots have degree sum at
least seven. By Theorem~\ref{m6:th:twopath}(2) with $b=2$ there are two lengths
differing by two between $w,z$ in $J$. The common labels give the
assertion.
\end{proof}

\subsubsection{Paths between two given vertices}
For $a\ge6$ choose a subgraph of minimum order, say $X$, satisfying
\begin{equation}\label{pr:min}
              |X|\ge6,\qquad e(X)>a(|X|-4)+6 .
\end{equation}
By Lemma~\ref{dense:common}, we have $\delta(X)>a$, the graph $X$ is 4-connected
and for $0<|S|\le|X|-4$ we have $i_X(S)>a|S|$.

For distinct $x,y\in V(X)$ write $L_w$ for the length residues
of $xy$-paths ending in $wy$, and let $r$ be the largest number
of residues of one parity in any $L_w$.

\begin{lemma}\label{r12:nearbi}\label{u:mix}
Let $2a\ge11$ be an integer. Suppose $X$ is 4-connected of order
$n\ge6$, $e(X)>a(n-4)+\min\{a,6\}$ and $i_X(S)>a|S|$ for
$0<|S|\le n-4$, allowing equality if $a=5.5$ and $X-S=K_4$.
\begin{enumerate}
\item If $a\ge6$ and $r<t$, then $r>a-5/2$.
\item If $X-xy$ is nonbipartite, $L_X(x,y)$ contains a parity
class or has at least $2a-4$ elements.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume $r<t$. The size bound gives $n\ge8$, so $\delta(X)>a$.
Suppose first that $X-\{x,y\}$ is bipartite. In $H=X-x$ with terminal
vertex $y$, label by $\{1\}$ the neighbors of $x$ in the class containing
more of them, breaking ties arbitrarily. Write $U$ for this set.
The component condition follows from 4-connectivity.

Put $b=a$ for $a\ge6$ and $b=5.25$ for $a=5.5$. Then $e(X)>b(n-4)+6$
by integrality. For nonempty $S\subseteq H-y$ we claim
$i_H(S)+|S\cap U|>(b-1)|S|$. This follows by deletion if $j=n-|S|\ge4$.
Otherwise $b(n-4)+6<(n-2)^2/4+2n-3$ gives $n>4b-8$. At most
$(n-2)/2$ neighbors of $x$ in $S$ are unlabeled. Thus the difference
exceeds $b(n-4)+6-\binom j2-(n-2)/2-(b-1)|S|$, which is
$n/2+4-2b$ or $n/2+1-b$ for $j=2,3$, respectively.

For each last edge the paths from $U$ have one parity. Adding the
label gives a subset of $L_w$. By Lemma~\ref{sm:potential}(1)
with $q=2b-2$ we have $2r>2b-4$, giving (1). In (2)
Lemma~\ref{low:glm} gives at least $\lfloor a\rfloor-2$ residues
of each parity unless one class is full. Together we have at least
$2\lfloor a\rfloor-3\ge2a-4$.

Now let $X-\{x,y\}$ be nonbipartite. Use Lemma~\ref{r23:label}
with terminal $r_0$. At each labeled vertex take $A_v=T_v$ modulo
$2t$. At the unlabeled vertices $W$ with $d_v=2$ keep two reserve
labels differing by two. Then
$2d_v-|A_v|-\mathbf1_{v\in W}\le3$ by part~3.
For $\varnothing\ne S\subseteq H-r_0$ at least four vertices of
$X$ remain. Thus summation gives~\eqref{adm:degree} with $c=2a-3$
when the deletion bound is strict. Each last edge gives a common
last edge in $X$, so Lemma~\ref{u:trans} gives
$\max_w|L_w|>2a-5$, proving both assertions.

Equality in the deletion bound requires $a=5.5$, $H=X-Q$,
$r_0=y$ and $S=V(H)-y$, where $Q$ is a triangle through $x$
and $Q\cup\{y\}$ is a clique by Lemma~\ref{r23:label}(4).
A vertex of $S$ missing any vertex of $Q$ contributes at most two
instead of three, restoring strictness. Otherwise $Q$ consists of
universal vertices. Since $\delta(H)\ge3$, start a three-edge path
at $y$. Take any initial segment, append zero, one or two vertices
of $Q-x$ and then $x$, giving lengths one through six. In the
longest path thus obtained insert an unused vertex of $H$ between
the two vertices of $Q-x$, possible since $|H|\ge5$. The seven
lengths give (2).
\end{proof}

\subsubsection{Adding a set of residues to the path lengths}

Here $m\ge3$ is arbitrary and $L_Y(x,y)$ is taken modulo $m$.
For $E\subseteq\mathbb Z_m$ write $D_0=\mathbb Z_m-E$. Let $\mathcal I$ consist
of the intersections of one or more translates of $D_0$, together with the empty set.

\begin{lemma}\label{r29:transfer}
Let $E$ be nonempty and $a\ge2$. Suppose $H$ is nondecreasing and translation-invariant
on $\mathcal I$, with $H(\varnothing)=0$ and $1\le H(A)\le a-1$ for nonempty $A$.
Suppose, for $A,B\in\mathcal I$ not both empty, that
\begin{equation}\label{r29:H}
 H(A\cap B)+H(A\cap(B+2))\le H(A)+H(B)-1 .
\end{equation}
Suppose $Y$ is 2-connected and contains a subgraph $J$ of order at least two
with $e(J)>a(|J|-2)+1$. For any distinct $x,y\in V(Y)$,
$L_Y(x,y)+E=\mathbb Z_m$.
\end{lemma}
\begin{proof}
Put $q=2a$, $F(\varnothing)=0$ and $F(L)=q-2H(\overline L)$ for nonempty
unions of translates of $E$. On nonempty proper sets in this family
$2\le F\le q-2$. Taking $A=\overline L$, $B=\overline{L'}-1$
in~\eqref{r29:H} and translating one intersection gives~\eqref{sm:gainset}
on taking complements.

We may take $J$ 2-connected. Indeed, a block of order $n$ satisfying
the reverse bound contributes at most $a(n-1)-(a-1)$ edges, so summing
over blocks gives the reverse bound for their union. Link $x,y$ by
disjoint paths to distinct vertices $u,v$ of $J$, meeting $J$ only there.
Their total length translates the sumset. In $J-u$ label every neighbor
of $u$ other than $v$ by $1+E$, with terminal vertex $v$.
If $L_J(u,v)+E$ misses a residue, Corollary~\ref{sm:whole} gives
\[
 2e(J)-2\le2e(J-u)+\sum_{w\ne u,v}F(A_w)\le2a(|J|-2),
\]
since each labeled vertex has weight at least two. This is impossible.
\end{proof}

\begin{lemma}\label{r30:pairs}
Let $3\le d\le t$, $E=\{0,1,d,d+1\}\subseteq\mathbb Z_{2t}$ and
$a=t-(d-1)/2$. If a 2-connected graph $Y$ contains a subgraph $J$
of order at least two with $e(J)>a(|J|-2)+1$, then
$L_Y(x,y)+E=\mathbb Z_{2t}$ for any two distinct vertices $x,y$.
\end{lemma}
\begin{proof}
Put $k=2t-2d$. For $A\in\mathcal I$ use $H(A)=h(|A|)$, where
\[
           4h(n)=\min\{4n,2n+2,n+k+2\}.
\]
The weight of $\overline E$ is $a-1$. Each gap between successive
runs in ordinary cyclic order has at least two missing positions.
Moreover $i,i+k\in A$ implies $i+k+d\in A$, since every missing
position has a missing position at distance $d$.
Put $r(A)=|A\setminus(A+2)|$. A run of length $l$ contributes
$\min\{l,2\}$ to $r(A)$.

Write $n=|B|\ge m=|A|$, $p=|A\cap B|$, $q=|A\cap(B+2)|$ and $n>0$,
interchanging the inputs and translating if necessary. By counting
elements in $B\cup(B+2)$ and $B\cap(B+2)$ we have
\[
 n+m-p-q\ge\max\{r(A),r(B)\}.
\]
If $k=0$, all sets are invariant under translation by $t$ and
nonempty ones have size at least two. For $n=2$ at most one
intersection is nonempty. For $n>2$ we have $r(B)\ge4$, since the
runs occur in opposite pairs. Thus~\eqref{r29:H} holds.
For $k>0$ it also holds if $n\le k$, since up to $n$ the slope of
$4h$ is at least two, and $r(B)\ge2$ unless $n=1$, when the slope is
four. A loss of four in the sum of the sizes always suffices.

Let $n>k$ and $r(B)\le3$. Every run has length at most $k+d-2$,
the longest run of $\overline E$. A run containing $[0,k]$ and
starting at zero forces the additional position $s=k+d$, and
$[0,k+1]$ forces both $s,s+1$. Hence $r(B)=3$, $n\le k+2$, and
if $n=k+2$ then, up to translation, $B=[0,k]\cup\{s\}$.
Indeed there is at most one nonsingleton run, and three singletons
give $n\le k+1$.

Suppose~\eqref{r29:H} fails. The sum of the sizes drops by exactly
three. Pair the smaller of $p,q$ with $n$ and the other with $m$.
A unit lost at or below $k$ costs at least two in $4h$, so $p,q\ge k$. Hence $n=k+2$ and $m\ge k+1$.
Equality in the count gives
\[
  [2,k]=B\cap(B+2)\subseteq A\subseteq B\cup(B+2)=[0,k+2]\cup\{s,s+2\}.
\]
The set $A$ cannot contain both $s,s+2$, since no gap has size one,
or both $1,k+1$, since they force $s+1$. By reflection we may assume
$k+1\notin A$. Then $k+2\notin A$, and $1\in A$ since otherwise
$0\notin A$ and $m\le k$. If $s+2\in A$, a translate of $E$ in the
complement covering $s+1$ must contain $s,s+1$ and their translate
by $d$ or $-d$, meeting $1$ or $k$. Thus $A\subseteq B$, giving
$q=k-1$, a contradiction. Apply Lemma~\ref{r29:transfer}.
\end{proof}
\subsubsection{Labels in the two parity classes}
In a parity class modulo $2l$ index the positions in steps of two by $\mathbb Z_l$. Runs are cyclic, so the last and first positions are
adjacent. For $A\subsetneq\mathbb Z_l$ put
\[
                u(\varnothing)=0,\qquad u(A)=(|A|+1)/2\quad(A\ne\varnothing).
\]
Suppose $A,B$ are proper subsets, not both empty, and neither consists of a single run of length at least two. Then
\begin{equation}\label{na:one}
 u(A\cap B)+u(A\cap(B+1))\le u(A)+u(B)-1 .
\end{equation}
Indeed the difference in~\eqref{r23:runs} is at least the number of runs in each of $A,B$. Thus with $u$
replaced by cardinality, any two proper subsets not both empty satisfy~\eqref{na:one}. For the present $u$,
monotonicity suffices if one intersection is empty. If both are nonempty then $A,B$ cannot both be
singletons, so one has at least two runs. Hence the difference is at least two and we divide by two.

The following two families, including translates and intersections, satisfy~\eqref{na:one}. In the first
take $l=2h+1$ and require a proper subset $D$ to satisfy
\begin{equation}\label{na:5}
             i,i+1\in D\quad\Longrightarrow\quad i+h+1\in D.
\end{equation}
Call such a proper subset \emph{closed}. A single run of length between two and $h+1$ violates the condition
at its first two positions. For a longer run let $j$ be the first position after the run. Both $j-h-1,j-h$
lie in it, again a contradiction. For the second family start with a triple that is not a single run. It has
at most one consecutive pair, so any two distinct translates intersect in a set with no consecutive pair.

For real coordinates use the interpolation preceding Lemma~\ref{sm:gain} to define $R$. Let $\mathcal D$ be
a family of proper subsets of $\mathbb Z_l$ containing the empty set and closed under translations and
intersections. On this family let $\rho$ be nondecreasing under inclusion, translation-invariant, zero on
the empty set and at least one elsewhere. Require that replacing $u$ by $\rho$ preserves~\eqref{na:one}. For
a subset $A$ of $\mathbb Z_{2l}$ with parity parts $A_0,A_1$ both in $\mathcal D$, put
$h(A)=R(\rho(A_0),\rho(A_1))$.
\begin{lemma}\label{na:two}
If $A,B$ satisfy these conditions and are not both empty, then \(h(A\cap B)+h(A\cap(B+2))\le h(A)+h(B)-1 .\) \end{lemma}
\begin{proof}
For $A,B$ form the vectors of $\rho$ values on the two parity parts, say $X,Y$ respectively. From $A\cap
B,A\cap(B+2)$ form $P,Q$ similarly. Monotonicity and translation invariance give $P,Q\le X,Y$,
and~\eqref{na:one} gives the sum condition in every nonzero coordinate. Apply Lemma~\ref{sm:gain}.
\end{proof}

\subsubsection{Distances within a parity class}
Let $E\subseteq\mathbb Z_{2l}$ be nonempty and contained in one
parity class, $l\ge4$. Number that class in steps of two and let
$D_0\subseteq\mathbb Z_l$ be the positions not in $E$. Put
\begin{equation}\label{med:bound}
 \theta_j=R(j,j)+5/2=j+j4^{-j}\binom{2j}j+5/2
 \quad(j\ge2).
\end{equation}
In particular $\theta_2=21/4$, $\theta_3=103/16$ and $\theta_4=243/32$.
By~\eqref{sm:rec} and~\eqref{r23:diag}, $R(j,j-1)=R(j,j)-1/2$
and $\theta_{j+1}-\theta_j=1+\binom{2j}j/(2\cdot4^j)$. Thus $\theta_j>j+3$.

\begin{lemma}\label{smad:AP4}
Let $x,y$ be distinct vertices of a 4-connected graph $Y$, where
$Y-xy$ is nonbipartite. For some integer $j\ge2$ and $a\ge \theta_j$
suppose
\[
 i_Y(S)>a|S|\qquad(1\le|S|\le |Y|-4).
\]
For $a=5.25,5.5$ and $Y-S=K_4$ it suffices that $i_Y(S)>a|S|+a-6$.
For $|Y|\ge6$ and $x$ in no triangle of $Y-y$, we need the
bound only for $|S|\le |Y|-5$.
If $D_0$ belongs to a family as in Lemma~\ref{na:two} with
$\rho(D_0)\le j$, then $L_Y(x,y)+E=\mathbb Z_{2l}$.
\end{lemma}
\begin{proof}
Order five is impossible, as even the weaker bound gives
$d_Y(v)>2a-6>4$. Thus $\delta(Y)>a$. Intersecting a nonempty
set with its unit translate decreases $\rho$ by at least one
by~\eqref{na:one}. In particular $D_1=D_0\cap(D_0+1)$ has weight
at most $j-1$ and no run of $D_0$ has length greater than $j$.
If $Y-\{x,y\}$ is bipartite, use Lemma~\ref{low:glm}. Each parity
admits $\delta(Y)-3\ge j+1$ lengths in steps of two, which suffices.

Otherwise take $H,r,T_v,d_v$ from Lemma~\ref{r23:label}. Suppose
$L_Y(x,y)+E$ is proper. In Lemma~\ref{r31:deletion} take this
set for every $D_w$ and put $q=2a-2$. For $T_v$ meeting both
parities take $A_v=E+T_v$. At all other vertices put $A_v=\varnothing$,
keeping $B_v=E+\{i,i+2\}$ in reserve if $i,i+2\in T_v$.
Take $b_v=2$ at these latter vertices with a reserve.

Use the family consisting of $\varnothing$ and all $A=E+T$
with $T$ meeting both parities. The two parity parts of the
complement of $A$ are intersections of translates of $D_0$.
For $A\ne\varnothing$ put $F(A)=q-2h(\overline A)$ as in
Lemma~\ref{na:two}, and $F(\varnothing)=0$. Taking complements
there gives~\eqref{sm:gainset}. Every nonempty $A$ has weight at
least $q-2R(j,j)\ge3$, and at most $q-2$ if proper.
When $T$ contains $i,i+2$, one part of the complement lies in a
translate of $D_1$, giving weight at least $q-2R(j,j-1)\ge4$.
This verifies the reserve condition and gives $2d_v-c_v\le2$
by Lemma~\ref{r23:label}(3). Thus for $\varnothing\ne S\subseteq H-r$,
\begin{equation}\label{smad:15}
 2i_H(S)+\sum_{v\in S}c_v\ge 2i_Y(S)-2|S|>q|S|.
\end{equation}
The deletion lemma now contradicts Lemma~\ref{r23:label}(1).

When $x$ lies in no triangle of $Y-y$, at least five vertices
remain by Lemma~\ref{r23:label}(4), justifying the shorter range.
Only the weaker bound for $Y-S=K_4$ needs attention. Here $j=2$,
$H=Y-Q$ for a triangle $Q=xpzx$, and $S=V(H)-\{y\}$.
Since $2i_Y(S)-2a|S|\ge-1$ by integrality, it suffices to gain
two in the first inequality of~\eqref{smad:15}. Each vertex of
$S$ seeing $p$ or $z$ but not all of $Q$ gives at least one,
as it has labels of both parities and loses at most two neighbors.
If there are fewer than two such vertices, choose distinct $u,v,w$
in $S$ with $u,v$ complete to $Q$ and $w$ seeing $p,z$. Indeed,
$p,z$ each have at least three neighbors in $S$, so if only two
vertices see all of $Q$ the one exception sees both $p,z$.
If $v$ misses $y$, use the triangle $xpvx$ in Lemma~\ref{r23:label}(4)
to return to the strict case. Otherwise $xupwzvy$ and the paths
obtained by omitting any subset of $\{u,w,v\}$ give lengths three through six.
Together with one and two these suffice, since no run in $D_0$
has length three.
\end{proof}

\begin{corollary}\label{r19:arcs}\label{r19:cover}
Under the graph and degree assumptions of Lemma~\ref{smad:AP4},
each of the following suffices for $L_Y(x,y)+E=\mathbb Z_{2l}$.
\begin{enumerate}
\item $|D_0|\le j$, or $|D_0|=3$ and the three positions do not form a single run.
\item For $l\ge7$, $E$ contains $s=1$ or $2$ disjoint pairs of
difference $2\lfloor l/2\rfloor$ and $j=\lceil l/2\rceil-s$.
\item $l=8,\ j=2,\ E=\{1,5,7,11\}$ or
$l=9,\ j=3,\ E=\{\pm1,\pm5\}$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1) take cardinality, or $u$ on the intersections of translates
of a nonconsecutive triple, as shown after~\eqref{na:one}.

In (2) use just the given pairs and write $b=\lfloor l/2\rfloor$.
For $l=2b+1$ the set $\mathbb Z_l-\{0,b\}$ satisfies~\eqref{na:5},
since $i+b+1\in\{0,b\}$ implies $i=b$ or $i+1=0$. Hence so does
$D_0$ and we take $\rho=u$. For $l=2b$, take $\rho(A)=|A|/2$ on
proper sets with $A+b=A$. These are lifts of proper subsets of
$\mathbb Z_b$, so~\eqref{na:one} follows from~\eqref{r23:runs}.
Both choices give $\rho(D_0)=j$.

In (3) number $2i+1$ by $i$. The table gives $D_0$ and its intersections
with $D_0+r$ for $1\le r\le4$. Use all intersections of translates.
\[
\begin{array}{c|c|cccc}
 l&D_0&1&2&3&4\\\hline
 8&\{1,4,6,7\}&\{7\}&\{1,6\}&\{1,4,7\}&\varnothing\\
 9&\{1,3,4,5,7\}&\{4,5\}&\{3,5,7\}&\{1,4,7\}&\{5,7\}
\end{array}
\]
For $l=8$ give nonempty sets weight $(|A|+2)/3$. A set of size
at least three has three runs, giving~\eqref{na:one} by~\eqref{r23:runs}
if both intersections are nonempty. This cannot happen for two sets
of size at most two. Indeed every pair has distance three, since
a pair at distance two occurs in just two translates of $D_0$, whose
intersection is a triple. Differences between two translates of a
pair at distance three cannot include both zero and one.

For $l=9$ give sets of sizes $1,2,3,5$ weights $1,2,2,3$, respectively.
In~\eqref{na:one} monotonicity suffices if one intersection is empty,
or if either set is a translate of $D_0$, since two distinct translates
meet in at most three positions. Otherwise if both sets have at least
two elements, one intersection has size at most one. Indeed each set
has at most one consecutive pair, and a triple has none. For two
singletons at most one intersection is nonempty, and with just one
singleton their weights sum to at most two. Thus~\eqref{na:one}
holds throughout.
\end{proof}
\subsubsection{Paths of prescribed parity}
\begin{lemma}\label{r23:fixed}
Under the hypotheses of Lemma~\ref{r12:nearbi} suppose further that $a\le t-1$. If $X-xy$ is nonbipartite
then for either prescribed parity the number of distinct residues of lengths of $xy$-paths of that parity is
at least
\[
 \begin{cases}
 \lfloor a\rfloor-2,&a\in\{5.5,6.5\},\\
 \lfloor a\rfloor-3,&a<12,\ a\notin\{5.5,6.5\},\\
 \lfloor a+1/2\rfloor-4,&a\ge12.
 \end{cases}
\]
\end{lemma}
\begin{proof}
For $X-\{x,y\}$ bipartite take the first $\lfloor a\rfloor-2$ terms of
each progression in Lemma~\ref{low:glm}. Otherwise first let $a<12$.
Suppose one class contains at most $j$ terms, one less than the required
bound. Let $E$ be the complement of their negatives in this class, so
$0\notin L_X(x,y)+E$. We apply Corollary~\ref{r19:arcs}(1)
with $l=t$ and $|D_0|\le j$. Indeed $a>\theta_j$ for $j=2,3$ when
$a=5.5,6.5$ respectively. Otherwise $2\le j=\lfloor a\rfloor-4\le7$
and~\eqref{r23:diag} gives $R(j,j)-j\le7\binom{14}7/4^7<3/2$,
so again $a>\theta_j$. This gives a contradiction.

For $a\ge12$ use $J$ from~\eqref{r30:oddblock}. It has order at least
six by the degree bound, and since $|X-U|\ge4$,
\[
 e(J)>(a-2)|U|>(a-2)(|J|-4)+6.
\]
Choose in $J$ a minimal subgraph $K$ as in~\eqref{pr:min} with parameter
$a-2$. In $J+wz$ link $w,z$ to distinct vertices of $K$ by disjoint
paths meeting $K$ only there, necessarily avoiding $wz$.
Apply Lemma~\ref{u:mix}(1) in $K$ to these ends, taking as terminal the
one towards $z$. Appending the links gives $wz$-paths of one parity
with a common last edge $vz$, fixed by the lemma if $z\in K$ and by
the link otherwise. They give $t$ or more than $a-9/2$ residues,
hence at least $\lfloor a+1/2\rfloor-4$. A common shift using $T_v$
gives as many in the prescribed parity.
\end{proof}

\subsubsection{Paths between two dense subgraphs}
For a graph $G$ of order at least six let $B(G)$ be the smallest multiple of $1/2$ that is at least $5.5$ and satisfies
\[
                    e(G)\le B(G)(|G|-4)+\min\{B(G),6\}.
\]
If $t\ge7$ and $D$ is as in Lemma~\ref{core}, each subgraph $G$ of order at least six satisfies $B(G)\le
d=t-.5$. Indeed, for $j=|G|\le t$ use $(\binom j2-6)/(j-4)=(j+3)/2\le d$, and otherwise use $\lambda(G)\ge
t^2-1\ge8d-12$.

\begin{lemma}\label{r23:connect}
Let $p,q$ be positive integers and let $D$ be 3-connected with no forbidden cycle.
Suppose $X,Y\subseteq D$ have at most two vertices in common, with $X$ bipartite,
$\delta(X)\ge p\ge4$ and $|Y|\ge3$.
\begin{enumerate}
\item If the lengths of paths between any two distinct vertices of $Y$ represent at least $q$ residues of
each parity, then $p+q\le t+1$.
\item If $Y$ is also bipartite, $\delta(Y)\ge q\ge4$ and both subgraphs are 3-connected, then $p+q\le t+4$.
When $D$ is 4-connected and the subgraphs meet in at most one vertex, the conclusion holds without the
connectivity assumptions on the subgraphs.
\end{enumerate}
\end{lemma}
\begin{proof}
By Menger's theorem~\cite{M} we can take three disjoint paths
joining the subgraphs, meeting them only at their ends. Use each common
vertex as a trivial path and work in the graph with these vertices
deleted for the others.

In (1) first replace $X$ by an end-block. Keep two of the paths,
including all trivial ones. Between the ends in $X$ we have $p-1$
lengths in steps of two by Theorem~\ref{m6:th:twopath}(1), since
only the cut vertex may have smaller degree. In $Y$ use the parity
making the cycles even. After halving, the translates of an interval
of $p-1$ terms by $q$ residues cannot cover $\mathbb Z_t$, so
$p-1+q\le t$. Traversing a common edge twice would give length two.

In (2) color each path by its length plus the colors of its ends
modulo two, using fixed bipartitions. Keep two paths of the same
color, deleting any unused common vertex from both graphs. In the
last case first delete the possible common vertex from $D$, then
take end-blocks and choose the paths there. The graphs used are
2-connected, and degrees drop by at most one except at a possible
cut vertex. Thus we have $p-2,q-2$ lengths in steps of two and
all resulting cycles are even, giving $(p-2)+(q-2)\le t$.
\end{proof}

\begin{theorem}\label{u:pair}
Let $t\ge7$ and let $D$ be 3-connected with no forbidden cycle. Let $G_1,G_2\subseteq D$ each have order at
least six and have at most two vertices in common, with $B(G_i)\le t-.5$. Then
\begin{equation}\label{pr:sum}
                  B(G_1)+B(G_2)\le t+5.5 .
\end{equation}
In case of equality the nonintegral summand is at least $12.5$. In particular for $7\le t\le12$ the right side may be replaced by $t+5$.
\end{theorem}
\begin{proof}
Put $\alpha=B(G_1),\ \beta=B(G_2)$ and assume $\alpha+\beta\ge t+5.5$,
so both are at least six. Set $a=\alpha-.5,b=\beta-.5$. By definition
we may apply Lemma~\ref{dense:common} in $G_1$ with $\eta=\min\{a,6\}$.
The resulting $X$ satisfies the degree and deletion bounds
of Lemma~\ref{r12:nearbi}, using integrality if $a=5.5$ and a $K_4$ remains.
If deleting at most one edge makes $X$ bipartite, replace it by the
5-connected bipartite subgraph of minimum degree at least $\lceil\alpha\rceil$
given by Lemma~\ref{dense:common}. Choose $Y$ in $G_2$ similarly.

Both cannot be bipartite by Lemma~\ref{r23:connect}(2).
If neither is bipartite, take two disjoint connecting paths using
all common vertices as trivial paths. Between the ends in each graph
both parities occur by Lemma~\ref{r23:fixed}. Thus a full parity class
on either side gives a forbidden cycle. Otherwise Lemma~\ref{r12:nearbi}(2)
gives at least $2a+2b-8>2t$ residues in total. Negating one set and
subtracting the total connecting length gives a set meeting the other,
again impossible. A doubled common edge would have length two.

Thus assume only $X$ is bipartite. In $Y$ Lemma~\ref{r23:fixed} gives
at least $\beta-4.5$ residues of each parity, with strict inequality
unless $\beta$ is nonintegral and at least $12.5$.
Lemma~\ref{r23:connect}(1) gives
$t+1\ge\lceil\alpha\rceil+\beta-4.5\ge\alpha+\beta-4.5$,
proving both assertions.
\end{proof}

We next compare the sizes of two subgraphs across a separation. Under the hypotheses of Lemma~\ref{core} put $d=t-.5$ and take $Q\subset D$, $V=D-Q$ and $q=|Q|,\ v=|V|$.
Let $G\subseteq D$ meet $V$ in at most two vertices, with $|G|,v\ge6$. Write $|G|=j+s$. Suppose
\[
            i_D(Q)\le dq+e(G)-\alpha j+K,\qquad B(G)+B(V)\le P.
\]
Put $\beta=P-B(G)$. Then
\begin{equation}\label{r23:balance}
 (d-\beta)(v-j)+(d+\alpha-P)j
 \le t^2/2+12+K-(4-s)P-s\beta.
\end{equation}
Indeed, in $d(v+q)-t^2/2\le e(V)+i_D(Q)$ use $e(V)\le\beta(v-4)+6$ and $e(G)\le(P-\beta)(j+s-4)+6$. Whenever
$v\ge j+s$ we may replace $\beta$ by any upper bound for it.

We use the following form for both long and short even cycles. Suppose $t\ge8$, $v\ge j+s$, $s,j\ge0$,
$B(G),B(V)\le d$, $B(G)\ge\alpha+.5$ and
\[
 d-\alpha\le\min\{3,(t-4)/2\}.
\]
By Theorem~\ref{u:pair} for $t\le12$ take $P=t+5$ and otherwise $P=t+5.5$. Replace $\beta$ by $P-\alpha-.5$.
Now $d+\alpha-P\ge(t-8)/2$, since for $t\le12$ we use $d-\alpha\le(t-4)/2$ and for $t\ge13$ we use
$t-9.5\ge(t-8)/2$. Thus $d-\beta\ge(t-7)/2$ and using $P\ge t+5$ gives
\begin{equation}\label{r23:bothcuts}
 \frac{t-7}2(v-j)+\frac{t-8}2j
 \le t^2/2-4t-8+K+s(\alpha+.5).
\end{equation}

\subsection{Linking vertices of a cycle to a subgraph}\label{smad:22}
Let $D$ be as in Lemma~\ref{core}, $C=p_0\cdots p_{c-1}p_0$
and $Z=D-C$. Take indices modulo $c$. A set is \emph{linkable}
to a fixed $Y\subseteq Z$ if disjoint paths join its vertices to $Y$,
stopping at the first vertex in $Y$ and allowing trivial paths.
Use both directions in $Z$, only edges into $Z$ at $C$, and
no edges within $C$.
The rank $r(A)$ is the largest size of a linkable subset of $A$.

\begin{lemma}\label{r20:augmentation}
If $A,B$ are linkable and $|A|<|B|$, some $v\in B-A$ makes
$A\cup\{v\}$ linkable. Moreover
\begin{equation}\label{r20:rank}
 r(P\cup Q)+r(P\cap Q)\le r(P)+r(Q).
\end{equation}
\end{lemma}
\begin{proof}
By Menger's theorem $r(P)=\min_{S\cap Y=\varnothing}
(|P\cup S\cup N^+(S)|-|S|)$, where $N^+(S)$ is the set of out-neighbors of $S$.
Indeed $(P\cup N^+(S))-S$ separates $P$ from $Y$, and conversely
take for $S$ the vertices reachable from $P$ after deleting a
minimum separator, which may contain ends. For minimizing sets of
$P,Q$ use their union and intersection on the left of~\eqref{r20:rank}.
The sets counted by the first term then give exactly the union
and at most the intersection of the two original sets. This proves
\eqref{r20:rank}. In particular a vertex
not increasing the rank of $A$ cannot increase that of any superset.
If augmentation failed we would have $r(A\cup B)=|A|<|B|$.
\end{proof}

By Menger's theorem $r(V(C))\ge\min\{\kappa(D),c,|Y|\}$, taking
each path from its last vertex on $C$. Suppose $|Y|\ge2$ and
deleting at most one vertex of degree at most one from $Z$ leaves
a 2-connected $W$ containing $Y$. Two positions are linkable
precisely when they can first reach distinct vertices of $W$.
Indeed the two initial paths cannot both use the deleted vertex,
and 2-connectivity gives the continuation to $Y$.
\begin{lemma}\label{r20:color}
Let $k=2t$ and let $D$ have no forbidden cycle. Let $C$ have length $2h$ and let $J\subseteq Z$ be a
2-connected bipartite graph with $\delta(J)\ge b+1$, where $b$ is an integer with $2\le b<t$. Take a
linkage from positions of $C$ to $Y=V(J)$ as above.
Color each initial position by the sum modulo two of its index, the length of its path and the color of its
terminal vertex in a proper $0,1$-coloring of $J$.
If two positions are at distance $d$ on the cycle and
\begin{equation}\label{r20:cold}
(h-d)\bmod t\in[t-b,b],
\end{equation}
then their colors differ. Hence three positions satisfying this condition in pairs have rank at most two.
\end{lemma}
\begin{proof}
In $J$, by~\cite{COY}, the two terminal vertices are joined by paths of $b$ lengths in an arithmetic progression of difference two.
If the initial vertices have the same color, adding the linking paths and either arc gives even cycles.
Halving their lengths gives two intervals modulo $t$, each of size $b$, with initial terms differing by $h-d$.
By \eqref{r20:cold} their union contains every residue, a contradiction.
\end{proof}

\begin{corollary}\label{r20:row}
In a cyclic order of positions suppose every consecutive triple
has rank at most two. If at most one consecutive pair fails to be
linkable, the whole set has rank at most two. Under the assumptions
on $W$ above this also holds if at most one position has no first
vertex and at most two have fewer than two choices.
\end{corollary}
\begin{proof}
Assume there are at least three positions. A position with no
choice has rank zero. In the last case, if there is one, omit
it and start just after it. All remaining consecutive pairs in
this linear order are linkable. Otherwise at most one consecutive
pair fails, so break the order there or at any pair if none fails.
Each position after the second adds nothing to the rank
by~\eqref{r20:rank}.
\end{proof}

\subsection{The two arcs of an even cycle}\label{sm:main}
Let $t\ge7$, let $D$ be as in Lemma~\ref{core} and write $C=p_0\cdots p_{2h-1}p_0$,
$Z=D-C$ and $b=\lfloor t/2\rfloor$. Vertices at distance $h-b$ on $C$ determine
two arcs whose lengths differ by $2b$. We first give a condition under which we
can complete one of these arcs to a forbidden cycle.

Put $l=\lceil t/2\rceil$, $E=\{0,2b\}$ and
\[
 a_t=\begin{cases}
 103/16 & (t=7,8),\\
 243/32 & (t=9,10),\\
 35/4 & (t=11,12),\\
 10 & (t=13),\\
 t-3.5 & (t\ge14).
 \end{cases}
\]
Then $a_t\ge R(l-1,l-1)+5/2\ge l+2$ by~\eqref{med:bound}.
Indeed for $j=3,4,5,6$ the values of $R(j,j)$ are
$3+15/16,4+35/32,5+315/256,6+693/512$. Each further
increment is at most $3/2$, whereas increasing $t$ by two from
$t=14,15$ onwards increases $a_t$ by two.

\begin{lemma}\label{r19:two}
Let $h>b$. Suppose $X\subseteq Z$ is 4-connected, remains nonbipartite
after deletion of any edge and satisfies $i_X(S)>a_t|S|$ whenever
$1\le|S|\le|X|-4$. Two positions at distance $h-b$ cannot be linked
to $X$ by disjoint paths internally in $Z-X$.
\end{lemma}
\begin{proof}
As $|X|\ge5$, we have $\delta(X)>a_t$. The two links and the arcs
would give paths between the same vertices of $X$ with lengths
differing by $2b$. By Corollary~\ref{r19:arcs}(2) with $s=1$, one of them
closes to a forbidden cycle in $D$.
\end{proof}

\subsubsection{Adding one or two vertices to the graph outside the cycle}\label{pent:start}
Take $\alpha=a_t$. Since $b\le l$ and $b+l=t$, adding the pair
$E$ to $l$ lengths in progression with difference two covers
their parity class modulo $2t$.

\begin{lemma}\label{pent:ten}
Let $W$ be 2-connected and nonbipartite, with no 5-connected
bipartite subgraph of minimum degree at least $l+3$. Add two
nonadjacent vertices $x,y$, or add $x$ and take $y\in W$, giving
each new vertex at least two neighbors in $W$. If the enlarged
graph contains $G$ of order at least six with
$e(G)>\alpha(|G|-4)+6$, the $xy$-path lengths together with $E$
sum to $\mathbb Z_{2t}$.
\end{lemma}
\begin{proof}
Choose $X$ in $G$ by~\eqref{pr:min}. If it remains nonbipartite
after any edge deletion, link $x,y$ disjointly to distinct
vertices of $X$ by 2-connectivity and apply
Corollary~\ref{r19:arcs}(2) with $s=1$.

Otherwise choose a bipartite $J\subseteq X$ of minimum order with
$|J|\ge6$ and $e(J)>\alpha(|J|-4)$. By Lemma~\ref{sm:bipmin},
$J$ is 5-connected with $\delta(J)>\alpha\ge l+2$ and
$i_J(S)>\alpha|S|$ for $0<|S|\le|J|-5$, since five vertices
span at most six edges. Thus $J$ contains a new vertex, say $x$.
Include $y$ in $W$ if new, preserving 2-connectivity and
nonbipartiteness.

In $W$ take a path $L$ meeting $J-x$ only at its ends $r,s$,
of parity opposite to that prescribed by the bipartition of $J$.
Indeed any two vertices of $J-x$ admit both parities in $W$ by
linking to an odd cycle, so some segment has the required parity.
Take a shortest path $Q$ in $W$ from $y$ to $(J-x)\cup L$.
A first visit to $J-x$ at $v$ gives one parity class by continuing
to $x$ in $J$, using Theorem~\ref{m6:th:twopath}(1) and adding
$E$. If $Q$ ends inside $L$, continuing to either end gives both
classes. Otherwise let $v$ be the end of $Q$ in $J-x$.

We need the other parity of $xv$-paths. If $v=r$, use $L$ and
paths in $J-r$ from $s$ to $x$. If $x$ sees $r$ and the four ends
are distinct, start with $xr$ and $L$ and continue in $J-\{x,r\}$
to $v$. In either case the remaining graph is 3-connected with
minimum degree at least $l+1$, so the same theorem applies. Allow
interchanges of $r,s$ and of $x,v$.

Otherwise add the edge $rs$ to $J$ for odd $L$, and identify $r,s$
for even $L$, discarding a loop. Call the result $Y$. In the latter
case $r,s$ have disjoint neighborhoods. Thus $Y$ is 4-connected,
$x$ lies in no triangle of $Y$, and $Y-\{x,v\}$ is nonbipartite.
Indeed $J-\{x,v\}$ is 3-connected, so an $rs$-path there
avoiding the edge $rs$ gives an odd cycle in $Y-\{x,v\}$. For nonempty $S$ leaving at
least five vertices the strict deletion bound persists. In the
identification case a set containing the new vertex corresponds
to one larger by one and loses at most one incident edge.

Apply Corollary~\ref{r19:arcs}(2) in $Y$ with $s=1$. Every $xv$-path
of the required parity uses the added edge or passes through the
identified vertex entering at one end of $L$ and leaving at the
other, since otherwise it lifts to $J$. Inserting $L$ thus shifts
all these lengths by the same even number. Adding $E$ still gives
the entire required class. Append $Q$ to finish the proof.
\end{proof}
\begin{corollary}\label{pent:average}
Suppose $D$ contains no forbidden cycle and let $C=p_0\cdots p_{c-1}p_0$ be a cycle with $c=2h$ and $h>b$.
Assume $Z=D-C$ satisfies the hypotheses of Lemma~\ref{pent:ten} on $W$. Put $r=h-b$.
In $[1,c-1]$ choose a nonempty set $A$ such that each $d\in A$ satisfies $d\equiv h\pm b\pmod{2t}$.
Put $T_i=N_Z(p_i)$, $S_i=\bigcup_{d\in A} T_{i+d}$, $I_x=\{i:x\in T_i\}$ and $s_x=|I_x|$, with indices modulo $c$.
Assume that each $T_i$ is nonempty and some $S_i$ has at least two vertices.
Then for $\epsilon=0,1$ and every subgraph of $Z$ of order at least six, say $G$, we have
\begin{equation}\label{pent:av}
e(G)+\frac1c\sum_{x\in G}\big(\epsilon s_x+|I_x-A|\big)
\le\alpha(|G|-3+\epsilon)+6 .
\end{equation}
\end{corollary}
\begin{proof}
For each $i$ add a vertex with neighborhood $S_i$ and, for
$\epsilon=1$, one with neighborhood $T_i$. Replace each new vertex
of degree one by its sole neighbor as path end, omitting the new
vertex. For $\epsilon=0$ take any vertex of $T_i$ as the other end.
If $j>0$ new vertices remain, Lemma~\ref{pent:ten} excludes every
subgraph of order at least six exceeding its edge bound. Otherwise
a path between the two ends has length summing with an element of
$E$ to $-r-2+j$ modulo $2t$. Restore the $2-j$ missing end edges
and use the corresponding cycle positions $p_i,p_{i+d}$, $d\in A$.
One arc closes a forbidden cycle since $\{d,c-d\}\equiv r+E$.

For some $i$ we have $j>0$, so $e(G)\le\alpha(|G|-4)+6$. Thus
also when $j=0$, counting the new vertices and their edges to
$G$ gives
\[
 e(G)+|G\cap S_i|+\epsilon|G\cap T_i|
 \le\alpha(|G|-3+\epsilon)+6.
\]
Indeed each omitted vertex contributes at most one while saving
$\alpha$. Average over $i$, since each $x$ occurs $|I_x-A|$ times
in $S_i$ and $s_x$ times in $T_i$.
\end{proof}

Write $g=|G|$ and let $n_0(G)$ count the vertices of $G$ with no neighbor on $C$.
Each nonempty $I_x$ gives $|I_x-A|\ge |A|$. Hence the proof of the corollary gives
\begin{equation}\label{cy:common}
 e(G)\le \min\left\{\alpha(g-4),\
 \alpha(g-3+\epsilon)-\frac{|A|+\epsilon}{c}\big(g-n_0(G)\big)\right\}+6 .
\end{equation}

\subsection{Paths with prescribed ends modulo 14, 16 and 18}\label{nn:start}
Let $7\le t\le9$. In a given graph choose $X$ of minimum order satisfying
\begin{equation}\label{ec:dense}
 |X|\ge6,\qquad e(X)>a(|X|-4)+\eta,\qquad \min\{a,6\}\le\eta\le a.
\end{equation}
Take $a\ge5$. We also allow $a=4.5$ if $t=7$ and $X$ lies in the graph
$D$ of Lemma~\ref{core}. Unless specified otherwise take $\eta=\min\{a,6\}$.

\begin{lemma}\label{fr:pure}
The graph $X$ is 4-connected. If deleting at most one edge makes it
bipartite, it contains a 2-connected bipartite subgraph of minimum degree
greater than $a$, which may be taken 5-connected for $a\ge5$.
Otherwise let $G\supseteq X$, choose distinct $u,v$ with $G+uv$
2-connected and put $L=L_G(u,v)$. Then the following hold.
\begin{enumerate}
\item For $a=4.5,5$ each parity class contains two terms of $L$ differing by two.
\item For $a\ge5.25$ let $E$ lie in one parity class and miss at most
two terms of that class, or three that do not form a single run in steps of two.
Then $L+E=\mathbb Z_{2t}$. Thus $L$ has at least three terms of each parity.
For $t=8$ at least one of any two distinct residues of the same parity
modulo eight occurs. For $a\ge6.5$ the three missing terms may also be consecutive.
\item For $a\ge5.5$ or $a\ge6$, the set $L$ contains a parity class or has
size at least seven or eight, respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
For $a\ge5$ use Lemma~\ref{dense:common}. For $a=4.5$ either $X$
is $K_6$ minus at most one edge or $|X|\ge12$ by~\eqref{se:small}.
In the former case $X$ is 4-connected and each pair admits paths of lengths
two through five, by ordering the internal vertices to avoid the missing edge.
In the latter case $\delta(X)\ge5$ by minimality. Each side of a cut
of size at most three, including the cut, then has at least six vertices.
Adding their bounds contradicts~\eqref{ec:dense}. After a possible edge
deletion we still have more than $4|X|-12$ edges, so the bipartite
assertion follows from Lemma~\ref{sm:bipmin} with $(4,12,6)$.

Link $u,v$ by disjoint paths to distinct vertices of $X$, meeting $X$
only there. The paths cannot use an added edge $uv$, and their lengths
only translate the residues obtained in $X$. For $a=5$ the minimum degree
exceeds five. For $a=4.5$ and $|X|\ge12$, the degree-five vertices
are independent, since deleting two adjacent ones costs only nine edges.
Thus Lemma~\ref{low:glm} gives part~1 in both cases.

For part~2 apply Corollary~\ref{r19:cover}(1) with $5.25$, or with $6.5$
for the last assertion. The deletion bound of Lemma~\ref{dense:common}
includes the allowed relaxation when a $K_4$ remains. If a parity class
contains at most two terms of $L$, take $E$ to be the complement of
their negatives in that class to miss zero. Modulo eight take $l=4$
and let $E$ consist of the negatives of the two prescribed residues.
For part~3 apply Lemma~\ref{r12:nearbi}(2) with $5.5,6$. When four remaining
vertices form a clique, $i_X(S)>5.5|S|-1/2$ gives $i_X(S)\ge5.5|S|$ by integrality.
\end{proof}

\subsection{The graph outside an even cycle}\label{outside:both}
Let $t\ge7$ and let $D$ be as in Lemma~\ref{core}. For $C=p_0\cdots p_{c-1}p_0$,
$c=2h$, put $Z=D-C$, $z=|Z|$, $I_x=\{i:xp_i\in E(D)\}$, $s_x=|I_x|$ and
$p(U)=\sum_{x\in U}s_x$ for $U\subseteq Z$. Thus
\begin{equation}\label{outside:base}
 e(Z)+p(Z)=e(D)-e(C)\ge dz+dc-t^2/2-e(C).
\end{equation}

Call $s_x$ the weight of $x$. We seek a dense subgraph of $Z$,
using~\eqref{r23:bothcuts} when $Z$ has a small separator.

Suppose $D$ has no $(c+2)$-cycle. Along any path $v_0\ldots v_b$ in $Z$,
\begin{equation}\label{fa:path}
           \sum_{i=0}^b s_{v_i}\le c\qquad (b\le c).
\end{equation}
Indeed $I_{v_i}+i$ are disjoint modulo $c$. A coincidence replaces
an arc by a path two edges longer, or closes a path of length $c$
through a common neighbor. For a longest even cycle this works for
all $b$, since a coincidence at distance greater than $c$ gives
a longer even cycle.

Any vertex of weight greater than $h$ sees at least two consecutive
pairs on $C$, by counting gaps. At most one vertex can see two such
pairs, since we could insert two vertices into distinct edges.
Now assume $10\le c=2h<2t$ and $c>t$. For $7\le t\le9$,
\eqref{outside:base} and~\eqref{se:small} give
\begin{equation}\label{nn:c}
\begin{aligned}
e(Z)+p(Z)&\ge dz+\Delta,\qquad \Delta=dc-t^2/2-e(C),\\
\Delta&\ge
\begin{cases}
9.5,\ 11.5 & (t=7,\ c=10,12),\\
12,\ 16,\ 18 & (t=8,\ c=10,12,14),\\
8.5,\ 14.5,\ 18.5,\ 20.5 & (t=9,\ c=10,12,14,16).
\end{cases}
\end{aligned}
\end{equation}

\subsection{Rotations and edges outside the cycle}\label{r12:outside}
Retain the notation of Section~\ref{outside:both}, with $d=t-1/2$.
\subsubsection{Translates of neighborhoods on a cycle}
Suppose $c=2h<2t$ and $D$ contains no $(c+2)$-cycle.
\begin{lemma}\label{mid:translate}
Let $v,w$ be distinct vertices of $Z$. Then
\begin{equation}\label{ec:cross}
                |(I_v+1)\cap I_w|\le1.
\end{equation}
For each $vw$-path in $Z$ of length $l$ we have, modulo $c$,
\begin{equation}\label{smad:shift}
 (I_v+r)\cap I_w=\varnothing\qquad
 (1\le r\le c,\ r=l\text{ or }r\equiv l+c+2\pmod{2t}).
\end{equation}
From $m$ consecutive residues in steps of $\sigma=1,2$ we thus
obtain at least $m-(2t-c)/\sigma$ consecutive shifts in the same
steps. Adding $p\ge1$ such shifts to a nonempty set $A$ in a single
orbit of addition by $\sigma$ gives at least
$\min\{c/\sigma,|A|+p-1\}$ positions. For $\sigma=1,p\ge2$ and
$a$ consecutive pairs in $A$, the bound is $\min\{c,2|A|-a+p-2\}$.
\end{lemma}
\begin{proof}
For distinct $i,j\in I_v$ with $i+1,j+1\in I_w$ go through $v$ from
$p_i$ to $p_j$, backwards to $p_{i+1}$, through $w$ to $p_{j+1}$
and forwards to $p_i$. This gives length $c+2$, allowing trivial arcs.
Replacing the $r$-arc by the path through $v,w$ gives length $c+2$
or $0$ modulo $2t$, proving~\eqref{smad:shift}. For $r=c$ use the
common neighbor.

Shift the lengths by $c+2$ and delete $[c+1,2t]$ in each cyclic
order. We lose at most $(2t-c)/\sigma$ terms, preserving consecutiveness
modulo $c$. Each further shift adds a position until the orbit is full,
since a nonempty proper subset has a successor outside it. Finally
$|A\cup(A+1)|=2|A|-a$.
\end{proof}
\subsubsection{Rotations of paths outside a cycle}\label{r22:rotation}
Again exclude $C_{c+2}$, allowing some weights $s_v$ to be set to zero. Let $W$ be an induced subgraph of $Z$ and
let $M$ be the set of vertices of $W$ of weight at least two.
Give each vertex $u$ a cost $b_u\ge0$, constant on $M$ with value $\beta$.
For $v\in M$ fix a real number $a_v$. Let $L$ be a nonnegative function on subsets of $M$, superadditive on
disjoint sets, with $L(\varnothing)=0$.
If some $T\subseteq M$ satisfies \(\sum_{v\in T}a_v-L(T)>\sum_{u\in N_W(T)-T}b_u,\) choose an
inclusion-minimal such $T$. On $T$ and its neighbors keep just the edges incident with $T$, obtaining a
graph $F$.
For nonempty $A\subseteq T$ a vertex of $F-T$ having all its neighbors in $A$ is called private to $A$.
Here and in the rotation argument write $m=|A|$ in place of $t-1$. Let $K$ be the total cost of vertices private to $A$. If at least $r$ vertices of $A$
have no neighbor in $T-A$, then
\begin{equation}\label{sm:rotsum}
K+L(A)<\sum_{v\in A}a_v+\beta(m-r).
\end{equation}
Indeed, subtract the reverse inequality for $T-A$. At most $m-r$ new external neighbors occur, each of cost $\beta$.

Choose a path in $F$ with both ends in $T$ containing as many vertices of $T$ as possible and subject to
this as few other vertices as possible. Let the set of its vertices in $T$ be $A$, where $m=|A|$.
Each edge has end weights summing to at least two. Both ends of
a path of length $c$ therefore have weight zero, by pairing the other
$c$ vertices and applying~\eqref{fa:path}. A path of length $c+1$ would
then start with two vertices of weight zero. Thus every path in $F$,
including any extension of the chosen path at either end in $F$, has
weight at most $c$, and $m\le c/2$.
We say that a cycle exists here if $F$ contains a cycle through all of $A$ avoiding $T-A$.
In this case $r=m$ and all external neighbors of $A$ are private to $A$. Otherwise we can start in $T-A$,
reach the cycle directly or via one vertex outside it, and follow the cycle through all of $A$,
contradicting maximality. This works even if we first reach the cycle outside $A$.
Write $S=\sum_{v\in A}s_v$ and $Y=N_F(A)-A$. In the cycle case we also have
\begin{equation}\label{fr:closed}
\begin{aligned}
S=c&\ \Longrightarrow\ Y\text{ consists of vertices of weight zero},\\
S=c-1&\ \Longrightarrow\ d_A(u)+d_A(v)\le m
\quad (u,v\in Y\text{ distinct and of positive weight}).
\end{aligned}
\end{equation}
Indeed, a path along the cycle can cover $A$ and any designated cycle vertex. Alternatively, start such a
path at a prescribed vertex of $A$ and prepend a neighbor outside the cycle.
In the second assertion both $u,v$ lie off the chosen cycle. Otherwise we obtain a path through $A,u,v$
along the cycle, possibly after one initial edge.
If $d_A(u)+d_A(v)>m$, two consecutive vertices of $A$ in the cyclic order are adjacent to $u,v$, respectively.
Delete the arc between them containing no other vertex of $A$ and append $u,v$, again a contradiction.
Hence if the set $Y_+$ of positive-weight external neighbors has at least two vertices, summation yields $e(A,Y_+)\le m|Y_+|/2$.

If there is no such cycle and $m\ge2$, let $r$ count the possible ends of paths satisfying our choice on the same vertex set.
None has a neighbor in $T-A$. For two simultaneous ends the sets of neighbors off the path are disjoint and
all their vertices are private to $A$, since otherwise we can extend the path or form a cycle. Vertices on
the path belonging to $F-T$ need not be private to $A$. List the vertices of $A$ in order as
$v_1,\ldots,v_m$.
Consider the end $v_m$. Of the initial vertex and possible internal vertex of each segment $v_i\cdots
v_{i+1}$, at most one is adjacent to $v_m$. If there is an internal vertex and $v_i$ is adjacent to $v_m$,
follow the path to $v_i$, go to $v_m$ and continue backwards to $v_{i+1}$. This saves an internal vertex
(for $i=m-1$ simply replace the final segment by an edge).
If $v_m$ is adjacent to the internal vertex, or the segment is an edge and $v_m$ is adjacent to $v_i$, the
same reversal makes $v_{i+1}$ an end without changing the vertex set.
Thus each end has at most $r-1$ neighbors on the path. At equality all $r-1$ ends other than the fixed end
are attainable with it.
For $m=1$ put $r=1$. All neighbors are then private to $A$.

\subsubsection{An edge bound from path rotations}
Let $Q\subseteq W\subseteq Z$, $q=|Q|$ and $\epsilon=|W-Q|$. Set the weights in $W-Q$ equal to zero.
Put $d=t-1/2$, choose $\gamma>1$ and write $\alpha=d-\gamma,\ \beta=\gamma-1$.
We may reduce some weights in $M=\{v\in W:s_v\ge2\}$ to $s'_v\in[2,s_v]$, keeping $s'_v=s_v$ elsewhere. Let
$B$ be the number of vertices of $Q$ of weight zero.
\begin{lemma}\label{r22:rotate}
Let the costs $b_v$ of vertices of positive and zero weight be $\beta,b$, respectively, with $b\ge\beta$.
At least one of the following holds.
\begin{enumerate}
\item There is a graph $G\subseteq W$ containing $W-M$ such that, with $g=|G\cap Q|$,
\begin{equation}\label{r22:money}
e(G)\ge \alpha g+e(W)+\sum_{v\in Q}s'_v-dq+(\gamma-b)B-b\epsilon.
\end{equation}
\item There is a path as in Section~\ref{r22:rotation}, with $A,m,r,K,S$ as defined there.
Writing $S'=\sum_{v\in A}s'_v$ and denoting by $l$ the number of vertices private to $A$, we have
\begin{equation}\label{r22:expense}
\beta l+L(A)\le K+L(A)<S'-m-\beta r,\qquad
L(T)=\max_{U\subseteq T}\{\alpha|U|-i_W(U)\}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
If $\sum_{v\in M}(s'_v-\gamma)-L(M)\le\sum_{v\in W-M} b_v$, take a set attaining $L(M)$, say $U$, and let
$G=W-U$. Then $e(G)-\alpha g=e(W)-\alpha q+L(M)$, and substituting $\sum_{v\in W-M}
b_v=\beta(q-|M|-B)+b(B+\epsilon)$ gives \eqref{r22:money}. Otherwise, by subadditivity of $i_W$, the
function $L$ is superadditive on disjoint sets.
Thus \eqref{sm:rotsum} with $a_v=s'_v-\gamma$ gives \eqref{r22:expense}.
\end{proof}

When $m\ge2$ and the cycle exists, $r=m$ and $Y=N_W(A)-A$ consists of the $l$ private vertices.
Write $e'=e(A,Y)$. If $K\ge \eta e'/m-\xi$ with $0\le\eta\le m$, then
\begin{equation}\label{r22:cyclecost}
S'>\gamma m+K+L(A)\ge
\gamma m+\eta\left(\alpha-\frac{m-1}2\right)-\xi.
\end{equation}
Indeed, $L(A)\ge(\eta/m)L(A)\ge(\eta/m)(\alpha m-\binom m2-e')$.
In particular, for $\beta\le m$ we may take $\eta=\beta,\xi=0$.

\subsection{Attachments to a short cycle}\label{sec:attach}
Throughout this subsection $t\ge7$, $10\le c=2h<2t$, $c>t$ and $D$
has no $(c+2)$-cycle. We retain the notation of Section~\ref{r12:outside}.
A vertex is exceptional if it can be inserted into two edges of $C$.
There is at most one. Reduce its weight, if necessary, to $\tau$ and
write $s'_v$ for the resulting weights. In~\eqref{r22:money} we use
\begin{equation}\label{r31:choices}
\begin{array}{c|cccc}
t&7&8,9,10&8\le t\le13&t\ge7\\ \hline
(\gamma,b,\tau)&(2,1.2,d)&(2,1.9,6)&(2.5,2.5,d)&(3,3,d)
\end{array}
\end{equation}

\begin{lemma}\label{r22:common}
Two vertices $u,v$ with a common neighbor in $Z$ cannot both have weight
at least $t-2$. If both have weight at least two, then
$s'_u+s'_v\le1.5t-.25$. For $\gamma=2$ and $a=\mathbf1_{uv\in E(Z)}$, either
$s'_u+s'_v\le t+2-a$ or $s'_u+s'_v=t+3-a$ and $t\ge9$.
In the latter case, if there are at least two common neighbors in $Z$,
all have weight zero.
\end{lemma}
\begin{proof}
We may assume both weights are at least two, as otherwise
the reduced sum is at most $1+d$. Write $X=I_u$, $Y=I_v$, with $u$ nonexceptional, choosing the larger
set as $X$ if both are nonexceptional. Put $x=|X|$, $j=h-x$,
$a=\mathbf1_{uv\in E(Z)}$. By~\eqref{ec:cross} and~\eqref{smad:shift},
$Y$ avoids $X\pm2$ and meets each of $X\pm1$ at most $1-a$ times.
Since $|(X+1)\cup(X+2)|\ge2x-1$,
$s'_u+s'_v\le\min\{x+d,c+2-x\}\le1.5t-.25$.

Let $e\le1$ gaps of $X$ have length one and $g$ have length at least
three. Outside the four translates there are $b_0$ positions, where
\[
 \sum_{d'\ge3}(d'-2)=2j+e,\qquad
 b_0\le g-e+\sum_{d'\ge6}(d'-5)\le2j ,
\]
summing over gap lengths $d'$ with multiplicity. Indeed at most $g-e$
elements of $X$ are flanked by two large gaps. If $j\le1$ then
$|Y|\le b_0+2-2a\le4$, proving the first assertion.

Let $\gamma=2$. For $j\le1+a$ the sum is at most
$h+j+2-2a\le t+2-a$. For $j\ge3+a$ we have $x\le t-4-a$ and
$s'_v\le6$ except possibly for $t=7$. In that case $s'_v\le6.5$
suffices unless $x=3-a$, when $b_0\le\max\{x,2j-2\}$ gives $|Y|\le6$.
Indeed a gap of length at least six saves at least two in the bound on $b_0$.
Thus failure requires $j=2+a$, $h=t-1$, $b_0=2j$ and $|Y|=6$,
giving $s'_u+s'_v=t+3-a$.
Equality in the bound on $b_0$ requires $2j+e$ gaps of length three
and none longer. If $e=0$ each such gap is followed by another, so
$Y\subseteq X$. If $e=1$, then $x\ge2j+2$. Thus $x\ge6$ and $t=h+1=x+j+1\ge9$.
Also at most one gap has length two, since for $e=1$ there are
$x-2j-2\le1$. Thus $X\pm1,X\pm3$ cover all positions. Indeed a
missing position and both positions at distance two from it must all
lie in $X$, since three consecutive positions cannot be absent.
For two common neighbors $w,w'$ use $uw,uw'vw$ in~\eqref{smad:shift}.
\end{proof}
\begin{lemma}\label{r12:charge}
For all choices in~\eqref{r31:choices}, inequality~\eqref{r22:money} holds.
\end{lemma}
\begin{proof}
Otherwise take $A,m,r,K,l,S,S'$ as in~\eqref{r22:expense}
of Lemma~\ref{r22:rotate}.
For $m=1$ we have $l=d_W(v)$ for the only vertex $v$, hence
$K+L(A)\ge\alpha\ge S'-\gamma$, impossible.

Suppose first there is no cycle as in Section~\ref{r22:rotation}.
For simultaneous ends $u,v$,
$l\ge d_W(u)+d_W(v)-2(r-1)$ and
$L(A)\ge2\alpha-d_W(u)-d_W(v)+\mathbf1_{uv\in E(W)}$.
Thus
\[
 2t-2\ge S'>2t-3+m-r+(\gamma-2)(r+l-2)+\mathbf1_{uv\in E(W)} .
\]
Hence $r=m$, $uv$ is absent and the bound on $l$ is tight.
For $m=2$ the ends have a common neighbor, contrary to Lemma~\ref{r22:common}.
Otherwise every two members of $A$ can be ends by rotation, so $A$ is
independent. The off-path neighborhoods of the ends are disjoint and
account for all $l$ private vertices. This holds for every pair among
$m\ge3$ ends, so each neighborhood is empty. Now $m\le t-2$ by
\eqref{r22:expense}, and $L(A)\ge m(\alpha-m+1)$ gives
$S'>m(t+.5-m)\ge2t-2$, checking $m=3,t-2$.

In the cycle case $r=m$, and $Y=N_W(A)-A$ consists of the $l$ private
vertices. Taking $\eta=\beta,\xi=0$ in~\eqref{r22:cyclecost} gives
$S'>(\gamma-1)(t-\gamma)+(\gamma+1)m/2$, excluding $\gamma=3$.
For $m=2$ there is a common neighbor, so Lemma~\ref{r22:common}
excludes $\gamma=2.5$. For $\gamma=2$ the number $n$ of common
neighbors in $W$ satisfies
\[
  S'-4>K\ge l\ge n=i_W(A)-l-e(A)>2t-1-S'-e(A)
\]
by~\eqref{r22:expense}. Thus $S'>t+2-e(A)$ by integrality of $n$.
By Lemma~\ref{r22:common} we have $S'=t+3-e(A)$, $t\ge9$ and
$n\ge t-3$. Hence $K\ge1.9n>t-1\ge S'-4$, a contradiction.
Let $m\ge3$, $\delta=2t-2-S$, $z=|\{y\in Y:s_y=0\}|$, $p=l-z$,
$\rho=b-\beta$, and $f=\binom m2+ml-i_W(A)$. Using
$L(A)\ge\max\{0,\alpha m-i_W(A)\}$ in~\eqref{r22:expense} gives
\begin{equation}\label{r30:missing}
 \beta l+\rho z<2t-2-\gamma m-\delta,\quad
 0\le f<(m-\beta)l+m^2/2-(m-2)t-2-\delta-\rho z .
\end{equation}
First assume $t\ge8$. Then $K\ge1.9l-.9p$, so~\eqref{r22:cyclecost} gives
$.9p>\delta+(\gamma-.95)m+2-.1t-1.9\gamma>\delta$.
Thus $S<c$ by~\eqref{fr:closed}. If $S=c-1$, then $p\ge2$ and
$K\ge.9(l+z)\ge1.8e(A,Y)/m$, so
$S'>(\gamma-.9)m+1.8(t-\gamma)>2t-3$, impossible. Hence $\delta\ge2$.

For $\gamma=2.5$ the lower bound on $S'$ forces $m=3$, $t=12,13$
and $\delta=2$. By~\eqref{r30:missing}, $l\le8,9$, respectively,
and $f=z=0$, $p=l\ge8$. For $\gamma=2$ we have $\delta<t-1.5m$,
so $m\le5$. At $m=5$ we would have $t=10,l\le5$ and $f<0$.
Put $L=2t-3-2m-\delta$. Then $l\le L$ and $l+.1z\le L+.1$
by~\eqref{r30:missing}, separating $z\le1$ from $z\ge2$. Substitution
gives $p-f\ge7+2\delta-t$ for $m=3$, and $p-f\ge16+3\delta-2t$
for $m=4$. As $p-f\le L$, we have $\delta\le t-m-3$.

For either $\gamma$ we now have $f\le p-m+2$. The bound on $.9p$
gives $p\ge m$ (for $m=4$ it gives $.9p>3.4$). Select $m$ positive
vertices of $Y$, discarding vertices missing edges to $A$ first.
At most two edges to $A$ are missing among those selected, so
the two sets admit an alternating Hamilton path. Indeed, in a
Hamilton cycle of $K_{m,m}$ put the ends of one missing edge
nonconsecutively, possible since $m\ge3$, and break at the other. Hence $\delta\ge m$ by~\eqref{fa:path}.
If $\delta=3$, then $m=3$, $p\ge4$ and $p-f\ge3$. Start at any
fourth positive vertex, go to a neighbor in $A$ and interlace $A$
with three complete positive vertices. This again violates~\eqref{fa:path}.

Only $\delta=4$ remains, with $t=10,m=3,S=14$. Interlace $A$ in
any order with four fixed complete positive vertices. By~\eqref{fa:path}
we have $c=18$, and the translated index sets partition $\mathbb Z_{18}$.
Summing the indices modulo eighteen before and after interchanging the
first two vertices of $A$ gives $2(s_u-s_v)\equiv0\pmod {18}$ for
all $u,v\in A$. The weights lie in $[2,10]$ and sum to fourteen,
which is impossible.

Finally let $t=7$. Then $m\le4$ and substituting $l\le11-2m-\delta$
in~\eqref{r30:missing} gives $f<5.5-3\delta$ for $m=3$ and $f<1-4\delta$
for $m=4$. Thus $c=12$. For $\delta=0$, $z=l$ by~\eqref{fr:closed},
so $1.2l<12-2m$. For $\delta=1$ we have $m=3$, $l\le4$ and $f\le2$.
Then $p\le1$ since otherwise~\eqref{fr:closed} gives $f\ge3p/2$.
Using these bounds in~\eqref{r30:missing} gives $l\ge3$,
$f\le2-\delta$ for $m=3$ and $f=0$ for $m=4$.

Start a path through $A$ with an edge $uv$ of $A$, also allowing a detour
from $u$ to $v$ via $Y$. This is possible as at most two edges are missing.
For $m=3$ if the edge from $v$ to the third vertex is missing, use
another common neighbor in $Y$, available since then at most one edge to
$Y$ is missing. Fixing the shifts from $v$ onwards in~\eqref{fa:path}
gives $|I_u\cup(I_u+1)|\le s_u+\delta$, impossible for $\delta=0$.
For $\delta=1$ at most one edge is missing, so we may start at any vertex.
At a nonexceptional one $2s_u-1\le s_u+1$. The three weights must then
be $7,2,2$, contrary to Lemma~\ref{r22:common} applied to an edge
at the vertex of weight seven.
\end{proof}

\begin{corollary}\label{r22:outside}
For $\tau=d$ in~\eqref{r31:choices} every nontrivial component $K$
of $Z$ contains a nonempty $G$ with $e(G)>(d-\gamma)|G|$.
\end{corollary}
\begin{proof}
Take $W=Q=K$ in~\eqref{r22:money}. Then $e(K)+\sum s'_v>d|K|$
by strict deletion of $K$, or of $K-x$ if the weight of $x$ was reduced.
\end{proof}
\subsubsection{Components and end-blocks}\label{r30:sides}
Use the first applicable column of~\eqref{r31:choices}, with $\alpha=d-\gamma$.

\begin{lemma}\label{nn:weakblock}
Suppose $h=t-1$. Each nontrivial component $K$ of $Z$ has a
2-connected block $R$ such that all vertices of weight at least $t-1$
in $K$ have the same first vertex in $R$. No two of them are adjacent.
\end{lemma}
\begin{proof}
Use Corollary~\ref{r22:outside} with $\gamma=2,2.5,3$ for
$t=7$, $t=8$, $t\ge9$, respectively. Thus $K$ contains a nonempty $G$ with
$e(G)>a|G|$ for $a=4.5$ at $t=7$ and $a=5$ otherwise.
By Lemma~\ref{fr:pure}(1) for $t=7$, or Lemmas~\ref{dense:common}
and~\ref{low:glm} otherwise, $G$ contains a 2-connected
subgraph $J$ which is bipartite of minimum degree at least five or
in which each pair admits two lengths differing by two in each parity.

Let $R$ be the block containing $J$. Each $v\in K$ first reaches $R$
at a unique vertex, $v$ itself if $v\in R$.
Suppose $s_x,s_y\ge t-1$ with distinct first vertices. Link $x,y$
disjointly to $J$, using 2-connectivity in $R$.
In $J$ we have four lengths in progression of difference one or two
by~\cite{COY} unless $J$ is $K_6$ minus at most one edge, which
itself offers lengths two through five. Thus by Lemma~\ref{mid:translate}
we have two consecutive shifts or three in steps of two.
Each takes $I_x$ onto the complement of $I_y$ by cardinality.
Hence both index sets are full parity classes.
If $J$ is nonbipartite, two lengths of each parity after adding the links
give at least one shift of each parity in $[1,c]$, impossible.

If $J$ is bipartite, at least four vertices of positive weight in $Z$
can be linked to $J$ by Menger's theorem.
Augment $x,y$ to a linkable triple by Lemma~\ref{r20:augmentation}
and at each start choose a cycle neighbor. Two starts have the same sum
modulo two of the chosen index, link length and terminal color in $J$.
At least one is $x$ or $y$. The four lengths in $J$ give a shift
in $[1,c]$ of the parity of the difference of the chosen indices,
contrary to~\eqref{smad:shift}.

Finally, adjacency of $x,y$ would itself force the same full parity
class at both ends by the shifts $\pm1$. Some positive vertex $z$ has
a different first vertex, since otherwise the common first vertex
separates $J$ from $C$. Link $z$ and the nearer of $x,y$ to $J$ as above,
avoiding the other vertex. With the option of prepending $xy$, we get
two residues of each parity even for bipartite $J$, again impossible.
\end{proof}

\begin{lemma}\label{ec:root}
A connected set $Q\subseteq Z$ of order $q\ge2$ with at most one neighbor
in $Z-Q$ contains a vertex of weight at most one.
\end{lemma}
\begin{proof}
Otherwise a longest path of $Q$, of order $m$ and ends $x,y$, has
$m\le h$ by~\eqref{fa:path} applied to its first $h+1$ vertices if necessary.
On the path the end degrees sum to at least $2t-2-s_x-s_y\ge2m-4$.
For $m\ge4$ this is at least $m$, so some neighbor of $x$ has
its predecessor adjacent to $y$. The resulting cycle gives $q=m$
by maximality. But for $3\le q=m\le t-1$ strict deletion gives
$dq<i_D(Q)\le\binom{q+1}2+2t-2\le dq$, checking the two endpoints.
For $m=3<q$, $Q$ is a star and two leaves have weight at least $t-2$,
contrary to Lemma~\ref{r22:common}. For $m=2$ both weights are at
least $t-2$, so $x,y$ have no common neighbor in $Z$ by that lemma.
Thus $2t\le i_D(Q)\le s_x+s_y+2$, forcing $c=2t-2$ and both weights
$t-1$ by the shifts $\pm1$, contrary to Lemma~\ref{nn:weakblock}.
\end{proof}

\begin{theorem}\label{r22:mainblock}
The graph $Z$ has a 2-connected block $W$ containing a nonempty $G$
with $e(G)>\alpha|G|$. Outside $W$ there are at most one isolated vertex
and one leaf adjacent to $W$. If $h<t-1$, or if $C$ maximizes $e(Z)$
among cycles of its length, then $|Z-W|\le1$.
For $t=10$ we may take $G$ containing all vertices of $W$ of weight
at most one, with
\begin{equation}\label{r22:sevenfive}
 e(G)\ge7.5|G|+.1n_0(G)+11 ,
\end{equation}
where $n_0(G)$ counts its vertices of weight zero.
\end{theorem}
\begin{proof}
Suppose $Z$ has two nontrivial components $Q_1,Q_2$, or deleting a
cut vertex $a$ from a component leaves two such components.
On either side, omitting subscripts, use~\eqref{r22:money} with
$W=Q$ or $Q\cup\{a\}$, respectively, setting $s_a=0$ in the latter case.
Put $q=|Q|$, $V=D-Q$, $v=|V|$, $\lambda=\sum_{x\in Q}(s_x-s'_x)$,
$H=i_D(Q)-dq-\lambda$ and let $B$ count the vertices of weight zero in $Q$.
Then $H>\tau-d$ by strict deletion of $Q$, or of $Q-x$ if $s'_x<s_x$.
By Lemma~\ref{ec:root} the resulting graph $G$ has $g=|G\cap Q|\ge1$ and
\begin{equation}\label{r22:root}
 e(G)\ge\alpha g+H+(\gamma-b)B-b>\alpha g+\tau-d-b.
\end{equation}
Put $w=\max\{1,t-7\}$. Since $\sum_i(v_i-g_i)\ge2c$ and
$\lambda_1+\lambda_2\le c-\tau$, choose a side with
$w(v-g)-2\lambda\ge(w-1)c+\tau$.

For $t\ge8$ use this side, adding a vertex of $V$ as an isolated
vertex of $G$ if necessary so $|G|=g+1$. Then $e(G)>\alpha(g-1)+1$, so $g\ge5$
by the complete graph bound and $B(G)\ge\alpha+.5$.
Apply~\eqref{r23:bothcuts} with $j=g,s=1,K=\lambda+\gamma$,
since $v\ge g+1$ and $\gamma\le\min\{3,(t-4)/2\}$.
We get $(t-8)c+\tau\le(t-7)(v-g)-2\lambda\le t^2-6t-16$,
impossible as $c\ge t+1$ and $\tau>t-8$.

\emph{The case $t=7$.}
On either side we have $H\ge.5$ by integrality of $2H$. Thus
\eqref{r22:root} gives $e(G)\ge4.5g+H+.8B-1.2\ge4.5g-.7$.
Since $|G|\le g+1$, the complete graph bound and~\eqref{se:small}
give $g\ge16$. Put $A=\max_{J\subseteq V,\ |J|\ge6} e(J)/(|J|-3)$,
choosing a maximizer $J$ of minimum order $j$.

Suppose $A>5.25$. Apply Lemma~\ref{fr:pure} to $J$, taking
both parameters in~\eqref{ec:dense} equal and sufficiently close to $A$ from below.
If deleting at most one edge makes $J$ bipartite, delete in the
resulting graph vertices of degree at most six until twelve remain,
using Lemma~\ref{r19:mind}. Since $v\ge j\ge12$, we get
$e(J)\le6(j-12)+36+1=6j-35$ and $(6-A)(v-3)\ge17$.

Otherwise, if $W=Q$, choose as $a$ any vertex of $C$ with a neighbor in $Q$.
For $p\in C-\{a\}$ the graph $V+ap$ is 2-connected. Indeed after
deleting any vertex, a component of $V$ disjoint from the remaining
cycle can consist only of $a$, since also deleting $a$ would otherwise
disconnect $D$. This can happen only for $a$ outside $C$ with its
sole neighbor in $Z-Q$. Put $E_p=L_V(a,p)$. For $A>6$,
$5.5<A\le6$, $5.25<A\le5.5$ respectively, Lemma~\ref{fr:pure}(2),(3)
gives at most six, seven, eight terms in $\overline E_p$, with at most
four in each parity. For fixed sum the slopes of $R$ give the
largest value when the arguments differ most. Hence
$1+f(\overline E_p)/2\le b_0$, where $b_0$ is respectively
$1+R(4,2)=21/4$, $1+R(4,3)=179/32$, $1+R(4,4)=195/32$.

In $D[Q\cup\{a\}]$ with terminal $a$, label every vertex of $Q$
seeing some $p\in C-\{a\}$ by $1+E_p$ for one such $p$.
No label plus a path length to $a$ gives zero. Contract $V-a$
and join the resulting vertex to $a$. This gives a 2-connected
graph, since removing that vertex leaves a connected graph and
for any other deletion we use 2-connectivity of $D$.
The weight in Lemma~\ref{sm:potential}(2) with $q=2b_0$
satisfies~\eqref{sm:gainset} and gives nonempty labels weight at least
two by the bound on $f$. Thus $e(G)+g-B\le b_0g$ by
Corollary~\ref{sm:whole}. For $a\in C$ use $G\cup\{a\}$, so
edges to $a$ count positive vertices attached only to $a$.
Since $B\ge e(G)-(b_0-1)g$ and $B\le g$, \eqref{r22:root} gives
\begin{equation}\label{r22:marks}
 H\le .2e(G)+(.8b_0-5.3)g+1.2\le(b_0-5.3)g+1.2 .
\end{equation}
For $A>6$ the bipartite case is impossible and~\eqref{r22:marks} gives
$H\le1.2-.05g<.5$. Thus $A\le6$.

Return to the chosen side. Thus $v\ge g+7+2\lambda$ by integrality.
As $G_i\subseteq V_{3-i}$ for either choice of $i$, we have $e(G)\le6(g-2)$.
Lemma~\ref{core} and $e(V)\le A(v-3)$ give
\begin{equation}\label{r29:side}
 H\ge(6.5-A)(v-3)-5-\lambda\ge(6.5-A)(g+4)-5 .
\end{equation}
Also $H\le5.5c-18.5\le47.5$, since $W\cup C$ is proper and has at least $i_D(Q)+c$ edges.

If $A\le5.25$, then $H\ge1.25g$, so $g\le38$. Yet~\eqref{r22:root} gives
$H\le1.5g-10.8<1.25g$.
For $A>5.25$ in the bipartite case, $(6-A)(v-3)\ge17$ gives
$H\ge.5g+14$, so $g\le67$. Here $e(G)\le5.25(g-2)$.
Indeed $V$ contains a bipartite subgraph of minimum degree at least six.
If the bound fails, apply Lemma~\ref{fr:pure} in $G$ with $a=5.25$ and
then Lemma~\ref{r23:connect}. The two subgraphs meet in at most one vertex,
and either $6+6>t+4$ or $6+3>t+1$ gives a contradiction.
Thus~\eqref{r22:root} gives $H\le.75g-9.3<.5g+14$.

Finally in the other case~\eqref{r22:marks} gives $H\le(.8b_0-4.1)g-1.2$.
For $5.25<A\le5.5$ and $5.5<A\le6$ this is at most $.775g-1.2$ and
$.375g-1.2$, respectively. Since $g\ge16$, both contradict the corresponding
lower bounds $g-1$ and $.5g-3$ in~\eqref{r29:side}.

\emph{Choice of $W$.}
For $t\ge11$ a nontrivial component exists since $|Z|\ge t+2$
and every isolated vertex is exceptional. Corollary~\ref{r22:outside}
gives a nonempty $G\subseteq Z$ with $e(G)>\alpha|G|$.
For $t\le10$ apply Lemma~\ref{r12:charge} to all of $Z$. In~\eqref{outside:base}
we lose at most $c-6<\Delta$ by~\eqref{nn:c} for $t\le9$.
For $t=10$ we get~\eqref{r22:sevenfive} in $Z$, since
$9.5c-50-F_{10,c}-(c-6)\ge11$ by Section~\ref{sec:finite26}.

Take $W$ to be the block containing a smallest nonempty $F\subseteq G$
with $e(F)>\alpha(|F|-1)$. Such an $F$ is 2-connected by summing over blocks.
By the two exclusions above, all vertices
outside $W$ are isolated or leaves adjacent to $W$. Each has weight
at least $t-1$, so for $h<t-1$ there is at most one. For $h=t-1$
there is at most one isolated vertex, and two leaves would have the
same neighbor by Lemma~\ref{nn:weakblock}, contradicting
Lemma~\ref{r22:common}. Here $W$ is the only 2-connected block.

Suppose an isolated vertex $x$ and a leaf $y$ both occur.
Then $x$ can be inserted into two edges of $C$, so $y$ cannot be
inserted into any. Hence $I_y$ is a full parity class, say the even
indices, and by~\eqref{ec:cross} $I_x$ consists of all even indices
and one odd index $i$. An edge $p_jp_l$ between two odd positions
would give a $(2t-1)$-cycle by replacing $p_jp_{j+1},p_lp_{l+1}$
with that edge and $p_{j+1}yp_{l+1}$. Insert $x$ next to $p_i$
and an even neighbor on this cycle, a contradiction.
Thus each odd position other than $i$ has an external neighbor by
minimum degree. Replacing it by $x$ increases $e(Z)$.
Finally deleting from $G$ the vertices outside $W$ costs at most
one edge per vertex, preserving both assertions on $G$.
\end{proof}
\subsubsection{Separating pairs outside a cycle}
\begin{lemma}\label{et:three}
Let $7\le t\le9$ and let $D$ satisfy Lemma~\ref{core}. Suppose $H$ is a
nonempty induced subgraph obtained by deleting at least ten vertices.
If each vertex of $H$ has at most one neighbor in $D-H$ for $t=7$
or at most two for $t=8,9$, then $H$ is 3-connected.
\end{lemma}
\begin{proof}
Otherwise, since $\delta(H)\ge6$, some pair $S$ disconnects $H$.
Let $Q$ be a smallest component of $H-S$. Put
$G=H[Q\cup S]$, $V=D-Q$, $q=|Q|$ and $v=|V|$. Then $q\ge5$ and
$v\ge q+12$. For $t=7,8,9$ put $\alpha=5.5,5.5,6.5$, respectively.
Strict deletion gives
$dq<i_D(Q)\le e(G)+(d-\alpha)q$ with $d=t-.5$.
Hence $B(G)\ge\alpha+.5$. By Theorem~\ref{u:pair} we may take
$P=t+5$ in~\eqref{r23:balance}, with $j=q$, $s=2$, $K=0$ and
$\beta=P-\alpha-.5$. Since $d+\alpha\ge P$,
$12(d-\beta)\le t^2/2-2t+2-2\beta$.
The left side is $6,6,18$ and the right side is $.5,4,10.5$,
respectively, a contradiction.
\end{proof}

\subsection{Neighbors of the block outside the cycle}\label{smad:binary}
Let $C,W$ be as in Theorem~\ref{r22:mainblock}, with $S=Z-W$, $s=|S|\le1$.
We identify positions on $C$ with their indices.
Let $U$ consist of the $u$ positions with at least two neighbors in $W$,
and let $b$ count those with none. For $7\le t\le11$ put
$f_t=6,6,11,11,16$, respectively. Then $F_{t,c}=h^2+f_t$ by
Section~\ref{sec:finite26}. If $c-u+s>0$, strict deletion of
$(C-U)\cup S$ gives
\begin{equation}\label{na:count}
 (t-1.5)(c-u+s)+b+e(U)<e(C\cup S)\le h^2+f_t+hs ,
\end{equation}
since at most $c-u-b+s$ edges go to $W$. We may also let $b$
count positions with no first vertex in $W$, which only decreases $b$.
For the lower bounds on $u$ below, substitute $h=5,t-1$ for
$t\le9$ and $h=6,t-1$ otherwise, using concavity. For the
remaining bounds use $e(U)\ge\max\{0,2u-c\}$.
\[
\begin{array}{c|l}
7&u\ge5,\qquad u=5\ \Longrightarrow\ b+e(U)\le3,\\
8,9&u\ge6,\qquad u=6,\ \big(c=12\text{ or }(t,c)=(8,10)\big)\ \Longrightarrow\ b\le2,\\
10,11&u\ge7 .
\end{array}
\]

For any $R'\subseteq Z$ write $U_j=\{p_i:d_{R'}(p_i)\ge j\}$,
$K_j=C-U_j$, $k_j=|K_j|$. For $t\ge12$ suppose $|R'|\ge t+1$,
$B(P)\le8$ for every $P\subseteq D-R'$ of order at least six,
and each vertex of $Z-R'$ has fewer than $j$ neighbors in $R'$,
where $j=2,3$. If $k_j+|Z-R'|>0$, strict deletion gives
\begin{equation}\label{smad:L}
 L_j=(t-.5)k_j+e(U_j)-e(K_j,R')<16h-26 .
\end{equation}
Indeed $L_j+(t+.5-j)|Z-R'|<e(D-R')\le8(2h+|Z-R'|-4)+6$.

\begin{lemma}\label{smad:nobip}
Let $C$ be a longest even cycle of length less than $2t$, maximizing
$e(Z)$ among ties, with $c\ge12$ and $c>t$. For $7\le t\le13$ the graph
$Z$ contains no 2-connected bipartite subgraph of minimum degree at
least $\max\{6,t-2\}$. For $t\ge14$ it contains no 5-connected bipartite
subgraph of minimum degree at least $t-3$.
\end{lemma}
\begin{proof}
Suppose such a subgraph $J$ exists. Put $b=2,3,4$ for $t=7$,
$8\le t\le13$, $t\ge14$, respectively. By Lemma~\ref{r20:color}
with parameter $t-b$, in any linkage to $J$, positions of the same
color avoid distances in $[r,h-b]$, where $r=\max\{1,h-t+b\}$.
The total rank is at least four, five or eight, respectively.

Suppose $r=1$. For $b=4$, $h\ge8$, at most three positions have each
color since $4(h-3)>2h$. For $b=3$, $h\ge7$ at most two have each
color since $3(h-2)>2h$. Thus $h=6$, $7\le t\le11$. Take the positions
of $U$ in~\eqref{na:count} and any further position with a first vertex
if available. Their number is at least $b+4$ by the bounds there. These positions are pairwise
linkable. Add positions increasing the rank until it equals the total
rank, preserving pairwise linkability by~\eqref{r20:rank}.

Among the cyclic gaps $g_1,\ldots,g_m$ of this set, at least $b+2$
sums $g_{i-1}+g_i$ are at least $7-b$. Indeed, each other triple
has rank two, so any two determine the third. With at most one large
sum the rank is two. Otherwise split at the large sums into intervals
including their ends. Each has rank two, successive intervals share
an end and the last shares both ends with the previous union.
Thus~\eqref{r20:rank} bounds the rank by the number of intervals.

Hence $24\ge2m+(b+2)(5-b)$, with equality since $m\ge b+4$.
For $b=3$ every adjacent sum is two or four, so all seven gaps would
be odd. For $b=2$ the adjacent sums are two or five. Starting at a sum
of two gives four unit gaps and two of length four. If $u=5$ at least
four further positions can each complete $U$ to this set by~\eqref{na:count}.
Yet only the merged gap, of length two or five, can be split, in at
most two ways. Thus $u=6$, with no other first vertices and $e(U)\ge4$,
contrary to~\eqref{na:count}.

Suppose $b=3,r=2$, so $h=t-1$. Among three positions of one color
two are adjacent since $3(t-3)>c$. Number the long arc between them
from zero to $c-1$. No path between its ends on this arc can shorten it
by $2,4,\dots,2(t-5)$ edges, since the new path and the edge have
half-difference in $[3,t-3]$, giving a forbidden cycle as in
Lemma~\ref{r20:color}. Nor may we shorten it via an isolated $x\in Z$.
Within either parity class, numbered $0,\ldots,h-1$ in steps of two,
the neighbors of $x$ can differ only by $1,h-2,h-1$. Among four, the
first and third and the second and fourth would differ by at least
$h-2$, forcing the middle two to differ by $h-3$. Thus $s_x\le6<t$.

Odd chord spans in the original numbering can only be $c-5,c-3$,
each at most twice. Indeed two equal spans with left ends at distance
$j\in[2,4]$ save $2j-2$ edges by taking the first chord, going backwards
to the second left end and taking the second chord.
Within one parity class, two edges of span $d$ with left ends at distance
$j$ in steps of two save $4\min\{d,j\}-2$, using them directly if they
do not cross. Hence $d,j\ge q=\lfloor t/2\rfloor-1\ge3$.
As $3q>h-1$, each span occurs at most twice and a repeated one
lies in $[3,h-4]$. A repeated span three precludes span one,
since an edge of span one is internally disjoint in the linear order
from one of the two spans, saving six edges together. Thus each
parity class induces at most $(h-1)+(h-7)=2t-10$ edges.

In a class three positions with at most one first vertex each would
cost at most $6+4+(2t-10)+3+3<3(t-.5)$ edges, counting cycle edges,
chords of odd and even span, edges to $W$ and edges to $Z-W$.
Two positions without first vertices cost at most $4+4+(2t-10)<2(t-.5)$
since isolated vertices were excluded. Both violate strict deletion.
Each consecutive triple in this class has distances two, two and four,
hence rank at most two. Corollary~\ref{r20:row} now gives total
rank at most four, impossible.

Finally let $b=4,r=2,3$. We have $B(P)\le8$ for every $P\subseteq D-J$
of order at least six. Otherwise apply Lemma~\ref{dense:common} at eight,
obtaining a 5-connected bipartite subgraph of minimum degree at least
nine or, by Lemma~\ref{r23:fixed}, five residues of each parity
between every pair. Both contradict Lemma~\ref{r23:connect}.

Starting at $J$, add vertices of $Z$ having at least three earlier
neighbors until none remains, giving $R'$. Give each new vertex the
color opposite to two earlier neighbors. Any two vertices of $R'$ can
be linked to $J$ along edges of different colors by repeatedly moving
the later vertex to an earlier neighbor of opposite color, avoiding the
other current vertex. No used vertex is revisited.
At each position of $U_3$ choose two neighbors of one color and add
the index modulo two to this color. The distance restriction holds for
these colors since the pairs admit distinct representatives and the links
alternate. It also holds between such a position and one in $U_1-U_3$
using any neighbor in $R'$.

Apply~\eqref{smad:L} with $j=3$. Thus
$z=|U_3|>2h-(16h-26)/(t-2.5)$, also true for $u+k_3=0$.
Separate each color at gaps of at least $h-3$. Each group spans at
most $r-1$, since the first span reaching $r$ would be at most
$2(r-1)\le h-4$. There are at most two groups per color as $h\ge12$.
Thus $z\le4r$. With $h=t-4+r$ the lower bound increases in $t$ and
gives $z\ge10$ for $r=2$, $z\ge13$ for $r=3,t\ge15$.
For $r=3,t=14$ we have $z\ge11$ and both colors have two groups.
Any position of $U_1$ must be within two of all members of some
group of its color, as it cannot start a third group. For a group of
size $j$ this gives at most $6-j$ positions. Thus $|U_1|\le24-z$
and $182>L_3\ge13.5(26-z)-2(24-2z)\ge189$, a contradiction.
\end{proof}
\subsubsection{Lengths between two positions}
Number an arc from $0$ to $n$. For two sets $A,B$ of integers,
$|B-A|\ge |A|+|B|-1$ if both are nonempty. With both sizes at least
two, equality forces arithmetic progressions of the same difference.
Indeed, order $B$ and $-A$ increasingly. Each path across their sum
table moving right or down between opposite corners gives that many
increasing sums. At equality the two intermediate entries in each unit
square must agree.

\begin{lemma}\label{sm:degree}
Let $v$ be distinct from the ends of an arc of length $n$
and see $s\ge2$ vertices on it.
In the arc together with $v$ its ends admit $s-1$ or more lengths
in $[2,n+1]$. For $v$ outside the arc and $n=c-2$, adding the other
arc gives at least $\min\{s,c-2\}$ lengths if $s\ge t$.
For $n=c-1$ and $v$ isolated in $Z$, we obtain at least $t$ lengths
if $C$ maximizes $e(Z)$ among cycles of length $c$.
\end{lemma}
\begin{proof}
Split the neighbor indices before and after $v$, or anywhere in
their order if $v$ is outside, into nonempty sets $A,B$.
The detours through $v$ give $n+2-(B-A)$.

For $v$ outside, every positive difference can be used. Exactly
$s-1$ such differences force a progression, since translating the
minimum to zero gives closure under nonnegative differences.
In both remaining assertions $s\ge t$, so the step is one as
$n<2(t-1)$. For $n=c-2$ we gain length two unless both ends are
neighbors, in which case $s=c-1$. For $n=c-1$, fewer than $t$
lengths force $s=t$. Substitute $v$ for an internal vertex of the
progression. This vertex is isolated outside the new cycle by maximality.
The same bound on lengths holds between the unchanged ends on the
same vertex set, so it too has degree $t$, impossible for adjacent vertices.
\end{proof}

Let $W$ be a 2-connected subgraph of $D$. For distinct $v,w\in W$ let
$E$ be any set of lengths of $vw$-paths with nonempty interiors outside
$W$, allowing a common translation. Recall the gaps $\Delta_i$ of
Section~\ref{sec:seq}.

\begin{lemma}\label{r20:out14}
Suppose $W$ contains a nonempty $J$ with $e(J)>a(|J|-1)$, $a\ge2$.
Then $\Delta_1(E)>\lfloor a+1/2\rfloor$ or $\Delta_2(E)>\lfloor a\rfloor$.
Moreover, if two consecutive pairs in $E$ start at cyclic distance
$d\ge3$, then $a<t-(d-1)/2$.

In particular, for $a=t-2.5$ there is no translate of $\{1,2,8,9\}$
in $E$ when $t\ge7$. For $7\le t\le8$ and $a=t-2.5$, suppose $12\le c\le2t-2$,
$1\in E\subseteq[1,c]$ and $E\cap\{11,13\}\ne\varnothing$.
If at most four odd and at most five even terms occur, then
$|E|\le7+\mathbf1_{14\in E}$.
\end{lemma}
\begin{proof}
Take $J$ of minimum order and put $b=\lfloor a\rfloor$.
By Lemma~\ref{r19:min}, $J$ is 2-connected, $\delta(J)\ge b+1$
and $d_J(u)+d_J(u')=i_J(\{u,u'\})+1>2a+1$ for every edge $uu'$.
Join $v,w$ disjointly to $J$. Apply Theorem~\ref{m6:th:twopath}(1)
in $J$, or (2) if $a\ge b+1/2$. Since $L_W(v,w)+E\ne\mathbb Z_{2t}$,
Section~\ref{sec:seq} gives the gap bound. Lemma~\ref{r30:pairs}
gives the second assertion since $e(J)>a(|J|-2)+1$.
For $a=t-2.5$ and $t\ge7$ take $d=7$ to exclude $\{1,2,8,9\}$ and its translates.

If the last bound fails, at least eight terms occur, nine if fourteen occurs.
At most $t-3$ terms between the extremes are missing. The gap across zero
is at most $2t+1-11\le t-2$, so $\Delta_1(E)\le t-2$.
At least four even and three odd terms occur. Four terms in a parity
class give gaps of at most $t-3$ steps. With just three odd terms,
one is $1$ and another is $11$ or $13$. The third lies between
them or is $13$ for $t=8$, so again $\Delta_2(E)\le t-3$.
This contradicts the first assertion.
\end{proof}
\begin{lemma}\label{r31:twoarcs}
For $t\ge8$ use $\alpha$ from~\eqref{r31:choices}, equal to
$t-2.5$ for $t\le10$, $t-3$ for $11\le t\le13$ and $t-3.5$ otherwise.
Let $W\subseteq D$ be 2-connected, containing a nonempty $G$
with $e(G)>\alpha|G|$ but no bipartite subgraph of the kind excluded
in Lemma~\ref{smad:nobip}. For path lengths $E$ as in
Lemma~\ref{r20:out14} the following hold.
\begin{enumerate}
\item For $8\le t\le11$ no parity class contains two disjoint pairs
of difference $2\lfloor t/2\rfloor$. For $t=8,9$ each class has at most
five terms, and $E$ contains no translate of $\{1,5,7,11\}$.
For $t=8$ five terms of a class must be consecutive in steps of two.
\item For $t\ge9$ we have $|E|<t$, improving to $|E|<t-1$ for $t\ge12$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $a=\alpha$. In $G$ choose $X$ as in Lemma~\ref{dense:common}
with $\eta=\min\{a,6\}$. Then $X$ remains nonbipartite after any
edge deletion. Link the two ends disjointly to $X$ in $W$.
Adding the path lengths between their ends in $X$ to $E$ misses
a residue. For part~1 use Corollary~\ref{r19:arcs}(2) with $s=2$.
The thresholds $5.25,103/16,103/16,243/32$ are less than
$5.5,6.5,7.5,8$, respectively. Parts~1 and~3 of that corollary
give the remaining assertions for $t=8,9$.

For part~2 let $t=9$, $|E|\ge9$. Each parity has at least four terms,
so its gaps are at most twelve. By Lemma~\ref{r20:out14} there is
an overall gap of at least eight. Thus up to translation nine terms
lie in $[0,10]$. They start at least six consecutive pairs since the
two missing positions destroy at most four. All starts differ by at
most five by Lemma~\ref{r30:pairs}, so they form an interval of six.
Thus seven terms are consecutive and the other two isolated, forcing
both omissions odd. Six even terms are impossible.

For $t\ge10$ put $p=t$ for $t=10,11$ and $p=t-1$ for $t\ge12$.
If $E$ meets both parities use Lemma~\ref{r12:nearbi}(2)
since $p+2a-4>2t$. In one parity, $t$ terms suffice by
2-connectivity and nonbipartiteness of $X$. For $t\ge12$ any
$t-1$ terms include two differing by $2\lfloor t/2\rfloor$, so
use Corollary~\ref{r19:arcs}(2).
\end{proof}
\subsubsection{External neighbors of the cycle}
\begin{lemma}\label{smad:all}
Let $t\ge8$ and choose $C$ as in Lemma~\ref{smad:nobip}. Then
$t\le11$, $Z=W$, every position has an external neighbor and some
position has at least two.
\end{lemma}
\begin{proof}
By Theorem~\ref{r22:mainblock} and Lemma~\ref{smad:nobip} we may
apply Lemma~\ref{r31:twoarcs} with its notation $G,E,a,X$.
Use the notation of~\eqref{smad:L} with $R'=W$ and put $m=|U_2|$, $S=Z-W$.

\emph{Counting positions.}
For $t\le11$ the bounds following~\eqref{na:count} give $3m>2h$.
For $t\ge12$ we have $|X|>2a-3\ge t$ by the complete graph bound,
and $B(X)\ge a+.5$. Thus $B(P)\le8$ for all $P\subseteq D-X$ of
order at least six by Theorem~\ref{u:pair}. Indeed $B(P)=8.5$
could occur only for $t\ge14$ with equality, violating the condition
on the nonintegral summand. Since $a\ge a_t$, translating
$U_2$ by $h-\lfloor t/2\rfloor$ gives a subset of $K_1$ by
Lemma~\ref{r19:two}. Otherwise the corresponding positions have
distinct neighbors in $W$, linkable to $X$. Thus $k_2\ge k_1\ge m$,
so $e(K_2,W)=k_2-k_1$ and~\eqref{smad:L} give
$(t-.5)h\le(t-1.5)(2h-m)+k_1\le L_2<16h-26$.
For $t\ge15$ this is impossible since $(16.5-t)h\le21$.
For $12\le t\le14$ we again get $3m>2h$, since
$4h(t-1.5)>3(16h-26)$ for $h\le t-1$.

\emph{Path lengths.}
We can take for $E$ the lengths in $C\cup S$ between distinct positions
of $U_1,U_2$, since they have distinct representatives in $W$.
Put $p=t$ for $t\le11$ and $p=t-1$ otherwise.
By Lemma~\ref{r31:twoarcs} we have $|E|<p$ for $t\ge9$.
For $t=8$ this holds when $\{1,c-1\}\subseteq E\subseteq[1,c]$
or when $c=14$ and $\{2,12\}\subseteq E\subseteq[2,14]$,
except that $|E|\le8$ when $c=14$ and $1,13,14\in E$.
Indeed, subtract one in the second case. The odd terms cannot form
one run since it would contain $1,3,\ldots,11$. Hence at most
four odd terms occur by Lemma~\ref{r31:twoarcs}, so apply
Lemma~\ref{r20:out14}.

\emph{Excluding a leaf.}
Suppose $x\in S$ sees $w\in W$. Then $s_x\ge t-1$.
For $p_j\in U_2$ choose a neighbor in $W-w$. Going from $w$ via $x$
and $C$ to this vertex and subtracting three gives
$E_j=(I_x-j)\cup(j-I_x)$ modulo $c$, with representatives in $[0,c-1]$.

For $t=8$ suppose by symmetry that $I_x$ contains at least four even
indices. Distances one and five from $j$ would give $1,5,7,11$
or $1,5,9,13$, both excluded by Lemma~\ref{r31:twoarcs}. Nor can
two and four coexist for $c=14$, or for $c=12$ if $j\in I_x$,
by the exclusion of two disjoint pairs of difference eight.
Thus except for a missing even $j$ when $c=12$, a pair
$j\pm i$ of even indices is missing for some $i\in\{1,2,4,5\}$.
There are at most $h-4$ missing even indices. For $c=12$ at most
one pair occurs and has at most two midpoints, so $m\le4$.
For $c=14$ only a pair at distance four gives two allowed midpoints,
as both arc half-lengths must be allowed. Three indices cannot be
pairwise at distance four, giving $m\le5$, also impossible.

For $t\ge9$ we have $t-1\le s_x\le|E_j|<p$. Thus $t\le11$,
$s_x=t-1$ and $I_x=2j-I_x$ for all $p_j\in U_2$. Fix one such
$j_0$. The periods $2(j-j_0)$ generate a subgroup of even residues
of order $r\ge m/2$ dividing both $h$ and $t-1$. Hence $h=t-1$ and $r=h$
or $h/2$. Thus $I_x$ is one parity class. Indeed for $r=h/2$ it is
a union of two classes modulo four. If of opposite parity, both
are fixed by reflection and hence both have the parity of $j_0$.
Now $E_j$ misses only one term of a parity class modulo $2t$, so
contains two disjoint pairs of difference $2\lfloor t/2\rfloor$,
a contradiction.

\emph{Isolated vertices and missing neighbors.}
Suppose either $S$ contains an isolated vertex $x$ or $P=C-U_1$
is nonempty. If there are adjacent positions in $U_1,U_2$, use
Lemma~\ref{sm:degree} on the longer arc at $x$ if present and
otherwise at $v\in P$. Adding the short arc gives at least $t+1$
lengths in $[1,c]$ in the first case and $t$ in $[1,c-1]$ in the
second, both impossible by the bounds on $|E|$.

Hence both neighbors of each position of $U_2$ belong to $P$.
Thus $k_1\ge m$ and $h\ge m$, so $h\ge7$
since $h=6$ would give $m=6$ and $k_1\le2$ by~\eqref{na:count}.
As $3m>2h$, two positions of $U_2$ have a common cycle neighbor
$w\in P$. Some vertex outside their longer arc sees at least $t$
positions on it. Indeed take $w$, unless $d_C(w)<t$. Then $w$
has degree $t$ and sees $x$, which has degree at least $t+1$,
so take $x$. By Lemma~\ref{sm:degree} the two positions admit
at least $\min\{t,c-2\}\ge p$ lengths in $[2,c]$, again impossible.
Thus $S=P=\varnothing$, excluding $t\ge12$ since then $k_1\ge m>0$.
\end{proof}
\begin{lemma}\label{r31:forces}
Under the hypotheses of Lemma~\ref{smad:all}, assume also
$c\ge14$ if $t\ge10$. Put $r=h-\lfloor t/2\rfloor$.
For all $v\in Z$ we have $s_v\le2$ and
$|(I_v+r)\cup(I_v-r)|=2s_v$.
If $t=8,9$ and $s_v=2$, then $c=2t-2$ and the two indices are at
distance three.
\end{lemma}
\begin{proof}
Put $b=\lfloor t/2\rfloor$. Call $1\le i<j\le h$ incompatible if
no two distinct external vertices admit paths through $C$ of lengths
$i,j,c-i,c-j$ up to translation. We claim this holds if
\begin{enumerate}
\item $j=i+1$ and $c-2i-1$ has cyclic distance at least seven from
zero modulo $2t$, or
\item $i+j=2r$.
\end{enumerate}
In part~1 the lengths form two consecutive pairs whose initial terms
differ by $c-2i-1$. Use Theorem~\ref{r22:mainblock} and
Lemma~\ref{r30:pairs} since $\alpha\ge t-3$. In part~2 they form
two disjoint pairs of difference $2b$ in one parity class, excluded
by Lemma~\ref{r31:twoarcs}.

If a position has incompatible distances from two indices of $I_v$,
its only external neighbor is $v$, since a different one gives all
four lengths plus two. Thus $0,j-i\in I_v$ force $-i,j\in I_v$,
and $0,i+j\in I_v$ force $i,j\in I_v$.
For $0,1$ take $i=h-5,h-4$ in part~1, giving differences nine and seven.
Together these force both translates of the pair by $\pm(h-4)$.
For $h=6,7$ these shifts cover the cycle by iteration.
For $h\ge8$ we have $t\ge9$, so also take $i=h-6$ giving eleven.
The shifts $h-4,h-5$ again generate the whole cycle.
This contradicts the existence of a position with two external neighbors.

Now $4\le2r\le h$. By part~2, distance $2r$ forces consecutive
indices by taking $i=1$, and any smaller positive even distance
forces $2r$ by taking $j-i$ equal to it.
Larger even distances are possible only for $h=b+2,b+3$.
For $t=8,9$ only distance six with $h=6$ remains, also forcing
consecutive indices by the exclusion of $1,5,7,11$ there.

For $h\le8$ and any odd distance $d\ge3$ use $i=(d-1)/2$ in part~1.
Then $c-d$ has cyclic distance at least seven from zero except when
$t=8,9$, $c=2t-2$, $d=3$. Otherwise we again obtain consecutive
indices. Hence if two indices have the same parity then $t\ge10$,
$h=7,8$ and all indices have that parity. Since $3(2r+2)>c$
in these cases, there are at most two. Exclusion of distance $2r$
gives the union size.
\end{proof}

\section{Cuts and complete bipartite subgraphs}\label{sec:largeproof}
In this section $3\le t\le7$. When $t=3$, a cut obtained from a proper coloring
need not be a maximum cut. Instead, the sum of the sizes of the three cuts
is fixed. For $4\le t\le7$ we use the lower bound in Lemma~\ref{core} and
choose a cut respecting prescribed bipartitions.

\subsection{Induced cycles, ears and marked vertices}\label{sm:rootcut}
\begin{lemma}\label{ten:labelcycle}
Let $J$ be 3-connected and let $x,y$ be distinct. In $J-y$ label the edges incident with $x$ using at least
two labels. There is an induced cycle through $x$ avoiding $y$, say $C$, such that the two edges at $x$ on $C$
have distinct labels and $J-V(C)$ is connected. It suffices to assume that $J-\{x,y\}$ is connected and that
deleting at most two vertices other than $y$ leaves $J$ connected.
\end{lemma}
\begin{proof}
In $J-\{x,y\}$ choose a path $P$ whose ends are adjacent to $x$ by edges with distinct labels. In
$J-(V(P)\cup\{x\})$ maximize the order of the component containing $y$, denoted by $Q$, and subject to this
minimize the length of $P$. Thus $P$ together with $x$ induces a cycle, since a chord would shorten $P$. By
hypothesis $Q$ has at least two neighbors on $P$, say $p_1,\ldots,p_s$ in order.

Any other component $R$ also has at least three neighbors on the cycle. No two of its neighbors on $P$ have
a vertex $p_i$ strictly between them, since rerouting through $R$ would enlarge $Q$. If $R$ also meets the
neighborhood of $x$, choose an edge from $x$ to $R$. Its label differs from that of the edge from $x$ to one
end of $P$. Keeping that end and going through $R$ to any of its neighbors on $P$ shows that these neighbors
of $R$ all lie at or before $p_1$ (including $p_1$), or all at or after $p_s$ (including $p_s$).

If $p_1$ were not the first vertex, deleting $x,p_1$ would separate the preceding segment from $Q$. Thus
$p_1,p_s$ are the ends, so no other component has a neighbor at $x$. Any remaining component has all its
neighbors on a segment $p_iPp_{i+1}$. Deleting $p_i,p_{i+1}$ then separates this component and the interior
of the segment from $Q$, a contradiction.
\end{proof}

We next describe how to add ears while keeping the remaining graph connected.
Let $J$ be 3-connected, let $x,y$ be distinct, and let $F$ be a 2-connected induced subgraph containing $x$
but avoiding $y$, with $R=J-V(F)$ connected. Such an $F$ exists by Lemma~\ref{ten:labelcycle} on assigning
distinct labels to the edges at $x$. We can enlarge $F$ to $J-y$ preserving these properties, at each step
adding either a vertex with at least two old neighbors and all its edges to the old graph, or an ear with at
least two internal vertices and no other new edges. Every new vertex has a neighbor in the remaining graph.

Suppose $R\ne\{y\}$. If $R$ has several blocks, choose an end-block whose interior avoids $y$, say $B$, with
cut vertex $s$ towards $y$. If $R$ is a block take $B=R,s=y$. If $B$ is a bridge take its end other than $s$.
Otherwise take a vertex of $B-s$ with at least two old neighbors if one exists. In the remaining case add a
vertex $z$ adjacent to $s$ and all vertices of $B-s$ with an old neighbor. The resulting graph is
3-connected. Indeed $B$ is 2-connected and after deleting two vertices of $B$ each component is adjacent to
$z$, since otherwise these vertices separate $J$. Label each edge from $z$ to $B-s$ by the corresponding
unique old neighbor. There are at least two labels, as otherwise $s$ and this unique neighbor separate $J$.
For $z,s$ apply Lemma~\ref{ten:labelcycle}, breaking the resulting cycle at $z$ and reattaching the two edges
to the indicated old neighbors. This gives the desired ear. Since the cycle is induced in a 3-connected
graph, every new vertex has a neighbor in the remaining graph.

The following lemma on paths to a fixed vertex will be used for moduli 6, 8 and 10.
\begin{lemma}\label{r22:goodall}
Let $H$ be a connected graph containing a cycle, $y\in V(H)$, and let $D$ be a set of positive integers. Mark
vertices in $H-y$ so that after any vertex deletion each component avoiding $y$ contains a marked vertex.
Suppose that for each marked vertex no two paths from it to $y$ have lengths differing by an element of $D$.
Then there is a cycle $v_0v_1\cdots v_{g-1}v_0$ such that whenever $|g-2i|\in D$ and $1\le i<g$, the vertex
$v_i$ is unmarked, differs from $y$, has degree two and admits two paths to $y$ whose lengths differ by
$|g-2i|$. These paths may be taken along the two arcs to $v_0$
followed by the same fixed path to $y$ meeting the cycle only at
$v_0$, for all such $i$.
\end{lemma}
\begin{proof}
Choose a marked vertex $u$ that is not a cut vertex. If there is a cut vertex, apply the hypothesis to the
cut vertex of an end-block whose interior avoids $y$. Otherwise delete $y$ to see that a marked vertex exists.
If $H-u$ contains a cycle, delete $u$ and mark its neighbors other than $y$. Paths from these vertices to $y$
can be extended backwards to $u$, preserving the length condition. After deleting a vertex $w$ in the new
graph, any component avoiding $y$ with no neighbor at $u$ was already a component after deleting $w$ in the
original graph. Thus every such component still contains a marked vertex.

Continue until deleting the chosen $u$ leaves a tree, rooted at $y$. Choose a deepest vertex $c$ such that the
subtree rooted at $c$ contains at least two neighbors of $u$. Choose two whose tree path passes through $c$,
possibly ending at $c$. This path together with $u$ gives a cycle $v_0v_1\cdots v_{g-1}v_0$ with $v_0=c$. If
$1\le i<g$ and $|g-2i|\in D$, follow either arc from $v_i$ to $c$ and then the $cy$-path in the tree. The
lengths differ by $|g-2i|$, so $v_i$ is unmarked, distinct from $u$ and has lost no neighbor.

By the choice of $c$, the subtree containing $v_i$ rooted at a child of $c$ contains just one neighbor of
$u$, on the chosen path. Hence any additional neighbor of $v_i$ lies in a branch off this path containing no
neighbor of $u$. Deleting $v_i$ leaves this branch as a component, so it contains a marked vertex. Following
the tree path from this vertex to $v_i$ and then either of the two paths gives a contradiction.
\end{proof}

When $H$ is the union of all $xy$-paths, we may mark only $x$, since after any vertex deletion each component
avoiding $y$ contains $x$.

\begin{lemma}\label{m6:exit}
In a connected graph $R$ mark the vertices in $X\cup Y$, where
$X,Y$ are nonempty sets that may intersect. Suppose that after
deleting at most two vertices every component contains a marked
vertex. If for each distinct $x\in X,y\in Y$ no two $xy$-paths have
lengths differing by two or four, then every 2-connected block of
$R$ is an odd cycle.
\end{lemma}
\begin{proof}
On a cycle $Q$ call a vertex an end if it can reach a marked vertex
by a path otherwise avoiding $Q$, possibly trivial. There are at least
three ends, since deleting all ends leaves no remaining vertex of
$Q$ able to reach a mark. Two ends are paired if they
have disjoint such paths to $X,Y$, respectively.

The ends split into at least two classes with pairs exactly across
classes. Indeed adjoin two vertices with neighborhoods $X,Y$.
A pair exists by Menger's theorem, since no vertex of $R$ separates
$Q$ from both and $R$ is connected. Given a pair, follow a path
from any third end to its first meeting with one of the two paths,
possibly at a new vertex. Thus the third end is paired with at least
one of the two, proving transitivity of nonpairing.

We claim that each even cycle $Q$ of length $2l$ has at least four
vertices that are not ends. Indeed ends at distance $l-1$ or $l-2$ belong
to the same class by using both arcs. This excludes a 4-cycle, since at least three
ends are present. For $l\ge3$ order the positions cyclically with the
odd one of these two steps. It is coprime to $2l$, as any common
divisor divides two or four. The other step now gives a distance
$d$ with $2\le d\le l-1$, being neither the same step up to sign
nor a half turn.

Suppose at most three positions are not ends. There are at most
three runs of consecutive ends, each in one class. A longest run and
any other run have just one missing position between them in some
direction. Their total size $s$ is at least $l-1$, as a possible
third run has size at most $(2l-4)/2$. Across this gap we obtain all
distances from two to $s$ in that direction, in particular $d$.
Thus all ends lie in one class, a contradiction.

For a 2-connected block $B$ of $R$, add a vertex adjacent to all ends
defined with $B$ in place of $Q$. The resulting graph is 3-connected.
Indeed after deleting two vertices of $B$ each remaining component
of $B$ has an end since each component of $R-B$ attaches only once.
Apply the construction of Section~\ref{sm:rootcut} avoiding the added
vertex. Each vertex of the current graph with a neighbor in the
connected remainder can reach a mark otherwise outside the current
graph. Thus the initial induced cycle is odd.

A first ear with at least two internal vertices gives an even cycle
on which only the two ear ends might fail to be ends of the cycle.
If a single vertex is added, take a shortest even arc of the old
cycle between two of its neighbors. The arc contains at most one
other neighbor, since among three positions two have even distance
along the arc. Thus on the resulting even cycle only these at most
three neighbors can fail to be ends. Both cases contradict the claim.
\end{proof}

\subsection{Three cuts and the case \texorpdfstring{$k=6$}{k = 6}}\label{sec:threecuts}\label{sec:sixproof}

\begin{theorem}\label{m6:th:block}
Every 2-connected graph $G$ of order $n\ge6$ without a cycle of length
divisible by six satisfies
\begin{equation}\label{eq:modsix}
 2e(G)\le5n-10.
\end{equation}
\end{theorem}

By Lemma~\ref{r21:peel} and the argument for orders six and seven in
Lemma~\ref{r21:choice}, it suffices to exclude the counterexample $G=D$ chosen
for $t=3$ in Section~\ref{red:pan}. Thus $n\ge9$, $2e(G)\ge5n-9$ and adding
any missing edge creates a forbidden cycle. By Lemmas~\ref{m6:lem:sep-degrees}
and~\ref{m6:lem:sep-five}, $\delta(G)\ge3$, the degree-three vertices are
independent and only the nonadjacent pair of a $K_5^-$ can have outside
neighbors.

We prove 4-colorability and sum an edge bound over the three cuts obtained by
pairing the colors. Call degree-two vertices with identical neighborhoods
\emph{twins}. Attachments of a subgraph are its outside neighbors. A path
through a set has its ends outside and nonempty interior in the set. Residues
are modulo six unless specified.

\subsubsection{Vertices of degree two in a cut}
No bipartite subgraph of $G$ contains a cycle of length divisible by three. By
a theorem of Gauthier~\cite{Gau} (see also~\cite[Theorem 3.1]{CCKP}), every
2-connected graph without such a cycle has twins or adjacent degree-two vertices.

\begin{lemma}\label{m6:roots}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $J$ be the union of its $st$-paths, whose lengths agree modulo three.
If there are neither twins nor adjacent degree-two vertices outside $\{s,t\}$,
then $J$ is a path of length at most two.
\item Let $H$ be 2-connected and bipartite, with no cycle of length divisible by three.
If there are neither twins nor adjacent degree-two vertices outside $c$, then
there exist distinct vertices $u,a,b,x,y$ other than $c$ with
\[
 N(c)=N(u)=\{a,b\},\quad N(a)=\{c,u,x\},\quad N(b)=\{c,u,y\},\quad d(x)=d(y)=2.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), if $J$ contains a cycle apply Lemma~\ref{r22:goodall} with $s$
marked, $y=t$ and $D=\{1,2,4\}$. The resulting cycle gives adjacent degree-two
non-roots at $l,l+1$ for length $2l+1$, or $l-2,l-1$ for length $2l\ge6$. For
length four, positions one and three give twins. Hence $J$ is a path of length
at most two.

For (ii) we claim that any path $auvb$ with $d(u)=d(v)=2$, $d(a)\ge3$ misses a
pair of twins or adjacent degree-two vertices. Otherwise $H-\{u,v\}$ is the
union of its $ab$-paths by taking cycles through $uv$ and any other edge. If
$ab$ is present, closing by $ab$ and $auvb$ forces all other lengths to be one
modulo three. Part (i) leaves only $ab$, impossible. Contract $auvb$ to $w$.
Since $a,b$ lie in opposite parts, the graph is simple with $d(w)\ge3$. New
twins would give a four-edge $ab$-path. Cycles lift unchanged modulo three, so
Gauthier's theorem gives a cut vertex, necessarily $w$ by 2-connectivity of
$H$. Each resulting component sees both $a,b$ in $H$. Lengths through distinct
components are nonzero modulo three and cannot be opposite. Thus all agree,
contradicting (i) since $a,b$ are nonadjacent in opposite parts.

Hence $c$ has a twin $u$ by Gauthier's theorem, as an adjacent degree-two pair
including $c$ gives such a path. Their common neighbors $a,b$ have degree at
least three. Deleting $c$ preserves 2-connectivity. Indeed $H-\{c,u\}$ is
connected since each remaining component of $H-\{a,b\}$ sees both $a,b$, and
after any other deletion $c$ is a leaf or $acb$ can be replaced by $aub$. Now
both $a,b$ have degree two. If neither does, apply Gauthier's theorem. If only
$a$ does, apply the claim to $buax$ with $x$ its third neighbor in $H$. Thus
in $H-c$ the other neighbors $x,y$ of $a,b$ differ, else $H=K_{2,3}$ with
twins $u,x$. Replace $xauby$ in $H-c$ by $xy$, preserving 2-connectivity and
cycle lengths modulo three. New twins would give a three-edge path between
same-part vertices. Thus Gauthier's theorem gives $d(x)=d(y)=2$.
\end{proof}

\begin{lemma}\label{m6:lem:6}
A graph with neither a forbidden cycle nor a 4-clique is 3-degenerate.
\end{lemma}
\begin{proof}
Suppose a connected subgraph $J$ has minimum degree at least four. In a cut
call vertices of cut degree two low and the rest high. Choose a maximum cut
$B$ minimizing first the number of low vertices, then of twin pairs. By
maximality $B$ is connected and $2d_B(x)\ge d_J(x)$, so low vertices have
degree four in $J$ and may change sides. No edge of a maximum cut joins low
vertices, as moving one leaves the other of cut degree one.

We claim that twins $x,y$ with neighbors $p,q$ have no low neighbors in $J$.
If $xy$ is absent, moving $x$ leaves $p,q$ high since both still see $y$ in
the cut. Hence no low vertex becomes high, proving the claim by symmetry.
Otherwise moving $x$ makes $y$ high, so say $p$ becomes low. If $q$ does too,
moving $p$ next leaves $y,q$ low and adjacent in the cut unless $pq\in E(J)$,
giving a 4-clique. Thus only $p$ becomes low. Minimality forces a new twin
pair involving $x$ or $p$, as other low vertices keep their cut neighborhoods.
Both see $y$ whose only further cut neighbor $q$ is high. Hence $x,p$ are
twins, so $x$ sees the original third cut neighbor $r$ of $p$. Moving $y$
instead similarly gives $yr$, yielding the 4-clique $p,r,x,y$.

Keep one representative of each low neighborhood in $B$, obtaining a connected
graph $B'$. Suppose a high vertex $p$ has $d_{B'}(p)\le2$. It had $h\le1$ high
cut neighbors and $l\ge2$ low ones forming a set $S$ in at most $2-h$ classes.
At most one class is a singleton, so $S$ is independent in $J$ by the claim.
Moving $S\cup\{p\}$ gains at least $2l$ edges and loses at most $l+h$.

Thus the degree-two vertices of $B'$ are independent and without twins.
Gauthier's theorem gives a cut vertex. Apply Lemma~\ref{m6:roots}(ii) in an
end-block at its cut vertex $c$, high in $B'$. In $B$ the low neighbors of $a$
are represented by $u,x$ and its only high neighbor is $c$. If either class
has size at least two, the same move increases the cut. Thus $d_B(a)=d_B(b)=3$
by symmetry. Moving $u$ makes $a,b$ low, forcing $x,y$ high. Hence $ux,uy\in
E(J)$, giving $xacbyux$.
\end{proof}

\subsubsection{An edge bound for cuts}
In an arbitrary 2-coloring of $H$ with $d$ monochromatic edges mark an
independent set $U$ of degree-two vertices incident only to bichromatic edges
and on no alternating 4-cycle. Let $p_i$ count vertices of degree $i$ and $p$
those of degree at least three. Put $P=p+|U|$ and
\[
 \gamma=4|H|-6+d-2e(H)-P,\qquad \Gamma=\gamma-p_1-2p_0.
\]

\begin{lemma}\label{m6:lem:marked}
If $H$ has no cycle of length divisible by three then $\gamma\ge0$ for
$|H|\ge2$ and $\Gamma\ge0$ for $|H|\ge4$. With a proper coloring and
$|H|\ge4$, equality $\gamma=0$ requires $H=K_{2,a}$, $a\ge3$. Every cut of $G$
satisfies $\Gamma>0$.
\end{lemma}
\begin{proof}
Induct on the order for $\gamma$, clear at orders two and three. Retain all
legal marks. A reduction to $H'$ removing a net $k$ vertices and $l$ edges
with $P-P'\le t$ gives
\[
 \gamma(H)-\gamma(H')\ge4k-2l-t+d-d'.
\]
Deleting an isolate or leaf has $t\le1$ and gains at least one. Sum over
components if disconnected. Splitting at a cut vertex and discarding its mark
gives $\gamma\ge1+\gamma_1+\gamma_2$ since $P_1+P_2\ge P-1$. Hence assume
2-connectivity. For $K_{2,a}$, $a\ge3$, we have $2e+p=4|H|-6$ and a mark requires exactly one two-edge path between centers with both
edges bichromatic, so $|U|\le d$. For $C_4$ use $|U|\le2$, zero for a proper coloring.

Delete any three consecutive degree-two vertices on a path with $l=4,t\le4$.
For a proper coloring instead replace the four-edge path by a monochromatic
edge. Cycles lift unchanged modulo three, no new alternating cycle arises and
at most three marks are lost. Thus $\gamma\ge12-6-3-1=2$, also without
2-connectivity.

Suppose twins $u,v$ have neighbors $x,y$, where $3\le d_H(x)\le d_H(y)$ by the
preceding case. Take $u$ unmarked. If $d_H(x)\ge4$, deleting $u$ preserves $P$
and cannot leave $K_{2,a}$, else $x,y$ are its centers and $H=K_{2,a+1}$. Let
$d_H(x)=3$ with third neighbor $z$. If $d_H(y)=3$, its third neighbor $z'$
differs from $z$, else $H=K_{2,3}$. Delete $x,y,u,v$ with
$l=6,t\le4+\mathbf1_{v\in U}$. A mark at $v$ requires two monochromatic edges
on $xuyvx$. For a proper coloring replace $zxuyz'$ by a monochromatic edge,
giving $\gamma\ge16-10-4-1=1$.

Let $d_H(y)\ge4$. Deleting $x,u,v$ gives $l=5,t\le4$, sufficient if $xuyvx$
does not alternate since then $d-d'\ge2$. If it alternates and $yz$ is absent,
delete $u$ and mark $v$, now on no 4-cycle. This offsets the loss at $x$ and
excludes equality for a proper coloring. Otherwise $yz$ is present and
$d_H(z)\ge3$ by 2-connectivity. Now $\delta(J)\ge2$ for $J=H-\{x,u,v\}$ and
$yz$ lies on no 4-cycle there, else we close its other three edges by $yuxz$.
This excludes $K_{2,a}$, so $\gamma(J)\ge1$ for a proper coloring. Here
$t\le1+\mathbf1_{d_H(y)=4}+\mathbf1_{d_H(z)=3}$, leaving only
$d_H(y)=4,d_H(z)=3$ with $xz,yz$ bichromatic. Let $a,b$ be the other neighbors
of $y,z$ in $J$. If $ya$ or $zb$ is monochromatic, delete $x,u,v,y,z$ with
$l=8,t\le5,d-d'\ge1$. Otherwise mark $y$ or $z$ in $J$ to reduce the loss to
two, unless both $a,b$ are marked. Then delete all seven vertices with
$l=10,t\le7$, as the remaining neighbors of $a,b$ have opposite colors and
only these two further degrees change.

Without twins, Gauthier's theorem gives $auvb$ with $d_H(u)=d_H(v)=2$ and
$d_H(a),d_H(b)\ge3$. For $J=H-\{u,v\}$ again $\delta(J)\ge2$ and there is no
three-edge $ab$-path. Thus $\gamma(J)\ge1$ for a proper coloring since
opposite parts of $K_{2,a}$ admit length three. Here $l=3,t\le3$ by
independence of marks. Only $d_H(a)=d_H(b)=3$ with one mark among $u,v$ and
all three edges bichromatic remains. Thus $ab$ is absent.

Contract $auvb$ to $w$, suppressing parallel edges. Cycles lift unchanged
modulo three. Let $c$ count common neighbors of $a,b$. For $c\le1$ keep the
color of $b$, interchanging ends so its edge to any common neighbor is
bichromatic. Let $f$ count monochromatic edges from $a$ to noncommon
neighbors. Then $k=3,l=3+c,d'-d=2-2c-2f$, so we need $t\le4+2f$. We lose two
units on the path and at most $c$ at common neighbors. For $f=0$ only marks at
the $2-c$ other neighbors of $a$ can also be lost, since no new alternating
cycle arises. Otherwise count marks at the $4-c$ neighbors of $w$. Each
further lost mark lies opposite $w$ on a new alternating 4-cycle and uses two
originally unmarked neighbors. Equal pairs give an original alternating
4-cycle, intersecting distinct pairs a 6-cycle after contraction. Hence
$t\le2+c+(4-c)=6$.

For $c=2$ let $x,y$ be the common neighbors. Two of their four edges to $a,b$
are monochromatic. If one has degree two, 2-connectivity gives
$|H|=6,e(H)=7,p=2,|U|\le1$. If $d_H(x)=3$, delete $u,v,a,b,x$ with
$l=8,t\le6,d-d'\ge2$, and similarly for $y$. Otherwise take $a$ incident to a
monochromatic edge and delete $u,v,a$ with $l=5,t\le3,d-d'\ge1$.

For a proper coloring equality in the path case requires $c=0,\gamma(J)=1$.
Both neighbors of $a$ off the path must be marked, else contraction gives
$t\le3$. In $J$ they and $a$ form the interior of a four-edge path with
distinct ends since marks miss 4-cycles. The earlier replacement gives
$\gamma(J)\ge2$.

For $\Gamma$ delete leaves and isolates down to minimum degree two or order
four. Each deletion decreases $2e+P+p_1+2p_0$ by at most four, as a neighbor
changes its contribution by at most one. A forest on four vertices gives at
most ten, by checking a star and otherwise using $8+|U|\le10$.

For a cut of $G$ each component of order $s$ contributes $\Gamma+6\ge
\min\{5s/3,6\}$, since trees of order $s\ge2$ have $\Gamma=s-4+p_2-|U|$.
Summing and subtracting six gives strictness for a disconnected cut or a tree.
For equality, deleting leaves must preserve $\Gamma$, requiring their
neighbors to have degree three at deletion. Thus we have $K_{2,a}$ with leaves
attached at distinct vertices of its part $T$ of size $a$, where $2+2a\ge
n\ge9$.

Hence $a\ge4$. No two vertices of $T$ have another common neighbor in $G$, as
a third vertex of $T$ completes a 6-cycle through the centers. Thus $G[T]$ is
a matching with at most one edge, since two give a 6-cycle. At least two
vertices isolated in $G[T]$ therefore have degree three, each with a leaf of
degree at least four in $G$. No vertex outside $T$ sees two leaves, as a
two-edge path between them closes through their distinct neighbors in $T$ and
a center off the path. Each of the two leaves sees just one member of $T$ and
at most one leaf, so must see both centers, a contradiction.
\end{proof}

Put $g(0)=2,g(2)=0$ and $g(j)=1$ otherwise. For a properly colored $H$ as
above of order at least four,
\[
 2e(H)+\sum_x g(d_H(x))+|U|=4|H|-6-\Gamma(H).
\]
Since $j+g(j)$ is two for $j\le2$ and at least four otherwise, at least three
vertices have degree at most two. If just three do, all others have degree
three.

\subsubsection{Three consecutive residues and separating pairs}

Let $J$ be 3-connected with edge $uv$, allowing independent choices of
positive lengths on some edges. Suppose $uv$-paths avoiding $uv$ have lengths
in $\lambda+R$, where $R=\{5,0,1\}$. Let $F\subseteq J-v$ be induced of order
at least three with $J-F$ connected. Call the vertices of $F$ with outside
neighbors ends. Two ends are paired if disjoint paths from $u,v$ first meet
$F$ there. For total length $s+\lambda$, all lengths between them in $F$ lie
in $R-s$. If $u\in F$ it pairs with every other end, of which there are at
least two. If $u\notin F$ some pair avoids any given end by Menger's theorem
after deleting it.

As in Lemma~\ref{m6:exit}, nonpairing partitions the ends into classes. Indeed
any third end pairs with at least one of a given pair by following a path
outside $F$ towards $v$ until meeting their paths. For $a,a'$ and $b,b'$ in
two distinct classes we can choose four paths realizing all cross pairs.
Starting with $a,b$, the path from $a'$ must first meet that from $a$, and
that from $b'$ must meet the path from $b$ before either of the others.

Let $h\in\{1,2,3\}$ and $r\equiv2h-3$. Consider ends $p_1,\ldots,p_{2h}$
such that for $i<j$ the pair $p_i,p_j$ admits residues $d,r-d$ in $F$,
where $d=j-i$. Then all
lie in one class. Indeed positions $h$ apart cannot pair, as their lengths
differ by three. Suppose $p_i,p_j$ with $1\le i<j\le h$ belong to different
classes. For $1\le d<h$ we have $\{d,r-d\}=\{h-2,h-1\}$, forcing
$s\in S=\{1-h,2-h\}$ for a pair. Distance $h+d$ gives both residues
shifted by three from those at distance $h-d$, forcing $s\in S+3$.
Pair $p_i,p_{i+h}$ with $p_j,p_{j+h}$ in either order using the four
paths above. The same total minus $2\lambda$ lies in the disjoint triples
$S+S$ and $S+S+3$.

By Lemma~\ref{r20:collapse} and Theorem~\ref{m6:th:twopath}(2) with $b=2$, two
groups of attachments as in that lemma are joined through the component by
paths differing in length by two. For a 2-cut $u,v$ of $G$ each component with
its edges to $u,v$ supplies two such paths. Call each such subgraph a side.
Three sides give two pairs of like parity, hence three consecutive even
lengths. Thus there are two sides $A,B$ and
\[
 h(A)+h(B)=h(G)+5+2\mathbf1_{uv\in E(G)}\le9+2\mathbf1_{uv\in E(G)}.
\]
Both have order at least five by the degree conditions. If $uv$ is present,
$A+uv$ is 2-connected and cannot be $K_5^-$ since both roots have outside
neighbors. Thus~\eqref{r21:smblocks} gives $h(A),h(B)\ge6$, impossible.

If neither side is $K_5^-$, each has $h\ge4$ by~\eqref{r21:smblocks}, since a
triangle or $K_4$ in the block chain gives degree two or adjacent degree-three
vertices. Say $h(A)=4$. Two $K_5^-$ blocks give lengths four through eight,
meeting the negatives of the two lengths in $B$. Otherwise $A$ has five
vertices and eight edges. Name its vertices $u,v,x,y,z$ with $xz$ or $uz$ the
other missing edge, exchanging roots if necessary. The paths $uyv,uxyv,uxyzv$
give all possible lengths, so we may add this edge, a contradiction. Thus
exactly one side is $K_5^-$, since two give a 6-cycle. The other has
$uv$-lengths in $R$.

Replace each such $K_5^-$ by its missing edge marked with lengths $2,3,4$. No
interior vertex belongs to a 2-cut. After deleting it and any other vertex the
side remains connected to a surviving root, and for a second deletion outside,
every outside component still meets a root by 2-connectivity. Thus
intersecting interiors coincide with the same roots. The resulting simple
graph $J$ remains connected after any one or two deletions since for each separating
pair we suppressed one whole component. Order three would require at least two
marked edges since $n\ge9$, giving length six on the triangle. Hence $J$ is
3-connected.

Fix a marked edge $uv$. Our observation applies with $\lambda=0$. If another
marked edge avoids $v$, Lemma~\ref{ten:labelcycle} gives an induced cycle
through it avoiding $v$ with connected complement (label just this edge
differently at one endpoint). All its vertices are ends. Two marks on an arc
between paired ends would give five consecutive lengths. Hence there are at
most two marks. With two, removing them leaves two paths, each in one class,
necessarily distinct classes. Across them both arcs offer three consecutive
residues, hence equal lengths modulo six when the marks count two. Moving an
end one step changes their difference by two, impossible since one path is
nontrivial.

Suppose the cycle has just one marked edge and $g\ge2$ ordinary edges.
Give the mark length two for odd $g$, three otherwise. The total is
$2\lfloor g/2\rfloor+3$. Take $h\in\{1,2,3\}$ congruent to $\lfloor g/2\rfloor$
modulo three. As $2h\le g$, applying the observation along the ordinary
edges puts all ends in one class, impossible. Every other mark must therefore meet $v$, and
similarly $u$. Hence there is at most one 2-cut.

A path $aubq$ with common neighbor $c$ gives lengths one through four for
consecutive pairs of $aubqca$ by the edges, triangles,
$acbu,uacb,bucq,qbuc,cbua$ and the long arcs. The remaining pairs form
$abcuqa$ and admit
\[
 cu,cb\quad(1,2,3),\qquad ab,aq,uq\quad(2,3,4),
\]
using the arcs and, for length four, $aucqb,aubcq,uacbq$.

\begin{lemma}\label{six:triple30}
Let $J=H+uv$ be 3-connected, where $uv\notin E(H)$ and $uv$-paths in $H$ have
lengths in $\lambda+R$. Suppose the degree-three vertices of $J$ other than
$u,v$ are independent, $H-v$ has neither a forbidden cycle nor a $K_5^-$, and
no two neighbors of $v$ in $H$ admit both residues two and four in $H-v$. Then
$H-v$ is bipartite or has diameter at most two.
\end{lemma}
\begin{proof}
Suppose $J-v$ is nonbipartite. Choose a largest connected set $S$ containing
$v$ such that $J-S$ has a nonbipartite block $B$. Each component of $J-(S\cup
B)$ has at most one neighbor in $B$ and hence sees $S$. Thus $J-S=B$. For
$x\in B$ adjacent to $S$, maximality and 2-connectivity make $B-x$ connected
and bipartite. Label the edges from $x$ to it by the bipartition classes, both
of which occur. Apply Lemma~\ref{ten:labelcycle} in $J/S$ avoiding the
contracted vertex, since deleting two vertices outside $S$ preserves
connectivity. The resulting induced odd cycle has connected complement also in
$J$. Every position is an end, so our observation applied cyclically forces a
triangle.

Enlarge it to $J-v$ as in Section~\ref{sm:rootcut}. We show inductively that
each graph $F$ is $K_4$ or an edge $xy$ with a nonempty independent set $T$ of
common neighbors. Apply the observation after each addition, when every new
vertex is an end.

Suppose we add an ear $p_0\ldots p_d$ with $d\ge3$. For $d\ge4$ the internal
vertices cannot all lie in one class. An old end in another class admits old
paths to $p_0,p_d$ of lengths $a,b$ with $a-b-d$ odd, allowing a trivial path,
since distinct old vertices admit both parities. For some $i\in\{1,2,3\}$ the
lengths $a+i,b+d-i$ differ by three modulo six. The endpoints admit old
lengths $h,h+1$ with $h=1$ if adjacent and $h=2$ otherwise. Thus
$d+h\equiv1,2,3$ or $4$. Of the two cycles take the odd one. Residue one
requires $d\ge5$, three requires $d\ge6$, and five precludes pairing
consecutive positions. Thus only $d=3$, or $d=6,h=2$ with neither endpoint an
end of $F$, remains.

For $d=3$ the endpoints are adjacent but admit no old length three, so they
are $x,y$ after possibly renaming the triangle. All ends on the ear lie in one
class. If $|T|\ge2$ each $z\in T$ admits lengths one through three to both
endpoints, giving different triples to $p_1$. If $|T|=1$ at least one endpoint
is an end by independence at degree three, and $z$ admits $1,2,4$ to it.
Either way all ends are in one class.

For $d=6$ the endpoints belong to $T$. Each old end $c$ admits lengths
$j,j+1,j+2$ to both, with $j=1$ for $x,y$ and $j=2$ otherwise. Such a $c$
exists by independence at degree three for $|T|=2$, and otherwise by taking a
third member. The two triples to $p_i$ preclude pairing unless $2i\equiv0$.
Thus all ends except $p_3$ are in one class, forcing $u=p_3$. From $u$ to
$c,p_1$ we have $j+3,j+4,j+5$ and $0,1,2$, respectively. Thus paths from
$c,p_1$ to $v$ otherwise outside $F$ have residues $\lambda+2-j,\lambda-1$. If
they meet before $v$, give them a common tail, producing a $cp_1$-path
avoiding $v$ of parity $1-j$. Yet $F$ gives all residues except $j+4$, forcing
residue $2-j$. Otherwise truncating at the distinct predecessors of $v$ and
joining through $F$ gives all even residues since the missing residue $j+4$
becomes odd, again impossible.

Now add a vertex $a$ with at least two old neighbors. A triangle gives the
stated forms, as does joining just $x,y$. If $a$ meets $z,w\in T$, no third
member of $T$ exists since it gives a four-edge $zw$-path. Only $ax,ay,zw$ can
be pairs since $xy$ admits $1,2,4$, $az,aw$ admit $1,3,4$ and the others admit
one through four. Neither $z$ nor $w$ can be an end since it would belong to
the class of $a$ but could not pair outside it. Thus $u=a$ with other ends
$x,y$.

Otherwise suppose $a$ meets $x$ and just one $z\in T$. For $w\in T-z$ the path
$azyw$ has common neighbor $x$. A third $t\in T$ gives $azytxw,zaxtyw$ of
length five from $a,z$ to $w$ in addition to two through four. The end $w$
admits one through four to $x,y$ and two through five to any such $t$ by
$wxt,wxyt,wxzyt,wyzaxt$. This precludes pairing with any end. Thus $|T|=2$
with $a,w$ ends. The same subgraph occurs for an old $K_4$. Indeed three
neighbors give $K_5^-$, and for two neighbors $x,z$ name the others $y,w$ with
$w$ an end by independence at degree three. Possible pairs lie on $ayxzwa$.
Thus $u\in F$, since a complete multipartite graph in which each vertex is
avoided by some edge contains a triangle or a 4-cycle. As $a,w$ are ends,
$u=a$ or $w$ and the other ends are its two cycle neighbors.

In both cases the other ends $s,t$ admit lengths two and four and each admits
two through four to $u$. Thus paths from $v$ to $\{s,t\}$ otherwise outside
$F$ have residue $\lambda-3$. No outside vertex sees both $s,t$, by length
four or the hypothesis at $v$. Identify $s,t$ to $r$, retaining only $J-F$ and
its edges to them. This gives a 2-connected graph since $J-F$ is connected of
order at least two and after one deletion each component still sees $s$ or $t$
by 2-connectivity of $J-u$. Degree-two non-roots were degree-three neighbors
of $u$, hence independent and missing $r$ by the four-edge paths.

Lemma~\ref{m6:roots}(i) gives twins $b,b'$ among them. Write $p,q$ for their
neighbors in order along a $vr$-path through $b$, which misses $b'$. The
prefix to $p$ has residue $\lambda-3$ since we may append $pbu$ or $pbqb'u$.
Hence the suffix from $q$ to $s$ or $t$ has residue four. Extend by four edges
in $F$ to $u$, adding $bq,ub'$ to get a $bb'$-path of residue four avoiding
$p,v$. Close by $bpb'$ if $p\ne v$. Otherwise the two neighbors of $v$ also
admit $bqb'$, a contradiction.
\end{proof}

For a 2-cut $u,v$ of $G$, the side $H$ opposite its $K_5^-$ satisfies the
lemma with $\lambda=0$. Indeed the cut is unique, $H+uv$ is 3-connected and no
two neighbors of $v$ admit residue four in $H-v$. Diameter at most two gives a
$uv$-path of length at most three, so $H-v$ and similarly $H-u$ are bipartite.
Their colorings agree up to reversal on the connected graph $H-\{u,v\}$. Thus
$H$ is bipartite with at most two vertices of degree below three,
contradicting Lemma~\ref{m6:lem:marked} and its consequence. Hence $G$ is
3-connected and contains no $K_5^-$.

\subsubsection{Small subgraphs and the deletion inequality}

\begin{lemma}\label{r22:sixfan}
The graph $G$ contains no $K_4$, no 4-cycle with a common neighbor of its
vertices, and no path $aubq$ with common neighbor $c$ for which $d_G(u)=3$ or
$d_G(c)=4$.
\end{lemma}
\begin{proof}
In the second configuration every pair admits length four and adjacent pairs
admit one through four. Thus each outside vertex sees at most one of the five.
Any outside component has at least three attachments. Since only a matching is
missing, split them into two nonempty sets with all cross pairs adjacent. The
two paths differing by two now yield six consecutive cycle lengths.

Given a 4-clique $K$, put $F=J=K$ if each outside vertex sees at most one
member. Otherwise let $q$ see $b,c\in K$ and denote the others by $a,u$.
Without a 4-clique suppose we have the stated path. In both path cases put
$F=G[\{a,u,b,q,c\}]$, $Z=(N(b)\cap N(c))-\{a,u\}$ and $J=G[\{a,u,b,c\}\cup
Z]$. No $z\in Z$ sees $a$ by the excluded 4-cycle with a common neighbor, or
$u$ since this gives $K_5^-$ if $ab$ is present and $K_4$ otherwise. An edge
$zz'$ gives $zbuacz'z$. By our list only $cu,cb$ can lack length four in $F$.
For $cu$ use $cqbau$ if $ab$ is present, and otherwise $c$ or $u$ has no
outside neighbor. Substituting any $z\in Z$ for $q$ and using $zbucz'$ shows
each outside vertex sees at most one member of $J$.

Take a component $D$ outside $J$ with attachment $r$, choosing $r=q$ in the
path case since $d_J(q)=2$. From $r$ to each other attachment we have lengths
one through three for $J=K$, two through four otherwise, using
$zbz',zbcz',zbucz'$ within $Z$. Thus the lengths through $D$ lie in three
consecutive residues.

In $G[D\cup\{r\}]$ take an end-block $B$ with interior avoiding $r$ and entry
$z$, taking $z=r$ for a single block. Each interior vertex loses at most one
neighbor, its label in $J-r$, so $B$ is 2-connected. At least two labels
occur, else $z$ and the sole label separate $G$. Add $v$ adjacent to $z$ and
the labeled vertices. This gives 3-connectivity since after two deletions in
$B$ every component sees $v$ by 3-connectivity of $G$. In each $zv$-path
avoiding $zv$ replace the last edge by the edge to the label and prepend a
fixed $rz$-path outside $B-z$. Hence the lengths of these $zv$-paths also lie
in three consecutive residues.

In $B$ equal labels exclude residue four and distinct labels exclude residue
two and adjacency. Indeed distinct labels admit length two in $J-r$ and three
in $J$ by our list and $zbcz'$. For length two use $c$ or an adjacent path
vertex if $c$ is an end. Thus the diameter exceeds two and
Lemma~\ref{six:triple30} makes $B$ bipartite. Vertices in $B-z$ of degree two
in $B$ are labeled and independent, having degree three in $G$. Without twins
among them, Lemma~\ref{m6:roots}(ii) at $z$ gives three such vertices $u,x,y$
in its notation. Their labels agree by the two-edge paths from $u$, yet $x,y$
admit length four via $z$.

Thus there are twins, necessarily with the same label $p$. With their
neighbors they form a $K_{2,3}$ meeting $J$ only at $p$, since neither also
sees $r$. Take $F=K$ if $p\in K$, and otherwise choose $q\in Z$ so $p\in F$.
In $G-p$ link $F-p$ to the $K_{2,3}$ minus $p$ by two disjoint paths meeting
them only at their ends. Let $s_i$ be their ends in $F$ and $l_i$ their
lengths. The opposite ends are the other neighbors of the twins, admitting
lengths two and four to $p$. Thus $s_i,p$ cannot admit one through four.
Writing their three lengths as $1+\epsilon_i$ through $3+\epsilon_i$, closing
via $p$ gives $l_i+2+\epsilon_i\equiv0$. For $F=K$ both $\epsilon_i=0$ and we
close by two edges on each side avoiding $p$. Otherwise $p\ne c$, since $p=c$
requires the absence of $K$ and ends $u,b$, yet $c$ or $u$ has no outside
neighbor. Our five pairs give length $\epsilon_1+\epsilon_2$ between $s_1,s_2$
in $F-p$, two via $c$ if $p$ is a path endpoint and one incident to $c$
otherwise. Close by four edges in the $K_{2,3}$, again a contradiction.
\end{proof}

Thus $G$ is 4-colorable by Lemma~\ref{m6:lem:6}, coloring in reverse deletion
order. For $\varnothing\ne S\subseteq V(G)$ with $|G-S|\ge4$,
\begin{equation}\label{m6:delete}
                     2i_G(S)>5|S|.
\end{equation}
Indeed $h(G-S)\le4$ leaves only $K_2,K_3$ in~\eqref{r21:smblocks}, since five
vertices spanning eight edges give a 4-clique or a 4-cycle with a common
neighbor. At most one such block is possible. Hence $h(G-S)>4\ge h(G)$. No
degree-four vertex sees three degree-three vertices, and no two degree-three
vertices have two common neighbors of degree four. In either case the four
vertices meet at most ten edges.

Split the attachments of a connected induced $C$ into nonempty $A,B$. Suppose
each pair $a\in A,b\in B$ admits through $C$ at most one residue of each
parity. Mark the neighbors of $A,B$ in $C$. Lemma~\ref{m6:exit} gives only
bridges and odd cycles as blocks. For $A=\{r\}$ we may also use
$G[C\cup\{r\}]$ with $r$ as first marked set. Indeed 3-connectivity gives the
component condition and we extend paths by fixed edges to attachments. Thus
for $A=\{r\}$ some vertex of $C$ sees two members of $B$. Otherwise a terminal
bridge away from $r$ gives degree at most two in $G$, and a terminal odd cycle
gives adjacent degree-three vertices.

\begin{lemma}\label{m6:prop:oneK}
There is at most one $K_{2,j}$ with parts $\{v,t\}$ and $T=N_G(v)$, counting
$j=3,4$ together.
\end{lemma}
\begin{proof}
Suppose $F_1,F_2$ are distinct copies with corresponding subscripts. Give
value one to centers $v,t$ and zero to members of $T$. Each pair except the
centers admits lengths differing by two, of parity given by the sum of its
values. A connection joins the copies, internally avoiding both. Its value is
its length plus its end values modulo two. Closing two disjoint connections of
equal value by such paths gives three consecutive even lengths. The copies
meet, else there are three disjoint connections, none ending at $v_i$.

If $v_1$ is a center of $F_2$ then $T_2\subseteq T_1$, giving three centers
with three common neighbors or identical copies. If $v_1\in T_2$, then
$v_2,t_2\in T_1$, hence $v_1,t_1\in T_2$. Since $v_1v_2$ is an edge, one
$j_i=4$, allowing distinct $x\in T_1-\{v_2,t_2\}$ and $y\in T_2-\{v_1,t_1\}$
with cycle $v_1xt_1v_2yt_2v_1$. Thus $v_i$ lies outside the other copy. For
$t_1=t_2=t$, $x\in T_1\cap T_2$ take distinct $a_i\in T_i-x$ to obtain
$ta_1v_1xv_2a_2t$. Two shared members of the $T_i$ give a 6-cycle via $v_1$
and four edges in $F_2$. Also $t_1\in T_2$ and $t_2\in T_1$ give internally
disjoint three-edge $t_1t_2$-paths.

To prove the intersection is a singleton it remains to exclude $s=t_1\in T_2$,
$t_2\notin T_1$, $T_1\cap T_2=\{x\}$. In $G-\{s,x\}$ take a connection of
length $l$ from $a\in A=T_1-x$ to $r$. From $a$ we have lengths $1,3$ to $s$
avoiding $x$, and $2,4$ to $x$. If $r=t_2$ we have $1,3$ to either $s,x$
avoiding the other. Close via $s$ for even $l$, via $x$ otherwise. Thus $r\in
T_2-\{s,x\}$. Closing via $s$ using $2,4$ from $r$ forces $l$ even. Closing
via $x$ using two edges in $F_2-s$ gives $l+4,l+6\not\equiv0$, so $l\equiv4$.
Hence $j_2=3$, else $F_2-s$ offers length four. The component containing the
path's interior outside both copies attaches only in $A\cup\{s,x,r\}$ since
$r=t_2$ was excluded. From $r$ to $s,x$ through it only residues five and zero
occur. Both pairs admit two through five in the union, using $v_2$ and the
other shared vertex for odd lengths. Taking $r$ as root in the preceding
observation gives a common neighbor of two other attachments. Within $A$ or
$\{s,x\}$ this contradicts length four, and across them gives equal lengths
from $r$ to the two sets, impossible.

Let $s$ be the unique shared vertex, of value $\sigma_i$ in $F_i$, and
$A_i=T_i-s$. In $G-s$ all connections have value opposite to the trivial one
at $s$, by closing via $s$. Take two disjoint ones. If $s\in T_i$ and either
$j_i=4$ or one ends at $t_i$, their ends still admit lengths differing by two
in $F_i-s$. Closing in the other copy, where we may use $s$, gives a
contradiction. This excludes any connection from $t_i$, since it could replace
a prefix up to its first meeting with the two paths. Thus connections join
$A_1,A_2$ with parity $1+\sigma_1+\sigma_2$.

Arrange $s=t_2$ if possible. The component $C$ of $G-F_1$ containing $F_2-s$
attaches only in $A_1\cup\{s\}$. An $A_1$-path through $C$ missing $F_2$ is
even by linking its interior to $F_2-s$. Otherwise its initial and final
portions to $F_2$ are connections of like parity. An odd path thus has an odd
segment $P$ between successive visits to $A_2$.

If $s=t_2$, extend one connection through the first odd segment, avoiding
$v_2$ and leaving one member of $T_2$ unused. Indeed if $v_2$ occurs, its
segment has length two, so start on a side containing an odd segment.
Otherwise reverse if only the last segment is odd. This changes parity but
leaves lengths one and three to $s$ via $v_2$ and the unused vertex, a
contradiction on closing via $s$.

If $s\in T_2$, both $A_i$ have size two. Again $P$ misses $v_2$. Its interior
misses every connection, else follow one to its first meeting there and
continue to $t_2$ if present, or to either end, violating the end or parity
condition. To any connection of length $l$ append $P$, go via $v_2$ to $s$ and
close by two or four edges. Thus $l+e(P)\equiv4$ and all connections have the
same residue. Closing two disjoint ones by two and four edges in $F_1$ and two
in $F_2-s$ gives $2l\equiv4$, so $l\equiv5$.

If all $A_1$-paths through $C$ are even they have residue zero by closing in
$F_1$. For $s\in T_1$ write $A_1=\{a,b\}$. Apply Lemma~\ref{r20:collapse} in
$G-s$ with roots $a,b$. Before adding $ab$ the graph is bipartite with $a,b$
together, since a nonbipartite block on the chain of $ab$-paths gives both
parities by linking its entry and exit to an odd cycle. If $y$ in the opposite
part sees $s$, an $ab$-path through $y$ splits into odd segments each of
residue five by appending $ys$ and closing in $F_1$. Their sum is not zero.
Thus restoring $s$ and its edges to $C$ preserves bipartiteness, forcing all
vertices of $C$ to have degree three by Lemma~\ref{m6:lem:marked}. Yet $C$
contains an edge.

It remains that $s=t_1=t_2$ or all connections have residue five. In the first
case split the attachments of $C$ excluding $s$ into two nonempty groups. In
the second replace $C$ by a component outside both copies containing a
connection's interior, grouping its attachments other than $s$ by $A_1,A_2$.
Paths between groups through the component have residue zero or five,
respectively. No vertex of $C$ sees two members of one group by length four in $F_i$.
Apply Lemma~\ref{r20:collapse} in $G-s$. Degree-two non-roots were independent
degree-three neighbors of $s$. Since root paths have length at least five,
Lemma~\ref{m6:roots}(i) gives twins among them. At most one common neighbor is
a root by length two through a twin. If it represents distinct neighbors, they
admit four edges via the twins and their other neighbor, contradicting length
two in $F_i$.

The twins thus give a third copy through $s$, distinct since $C$ contains
neither original pair of centers. In $G-s$ contract the three disjoint
connected graphs $F_i-s$ and take a minimal tree joining the contracted
vertices. Their distances have parities $1+\sigma_i+\sigma_j$, since at a
third contracted vertex we can lift by an even path between attachments in
$A_k$, possibly coincident. The sum is odd, but counts every edge twice.
\end{proof}

\subsubsection{Pairs of neighbors on 4-cycles}

\begin{lemma}\label{m6:th:bow}
No degree-four vertex $v$ lies on two 4-cycles $vx_1px_2v,vy_1qy_2v$ meeting
only at $v$ with $X=\{x_1,x_2\}$ and $Y=\{y_1,y_2\}$ independent.
\end{lemma}
\begin{proof}
Let $F$ be their union. Since $v$ misses $p,q$ and four-edge $pq$-paths in $F$
can avoid any other given vertex, $p,q$ have no common neighbor. Every
$X,Y$-path with interior outside $F$ is odd by lengths $2,4,6$ in $F$.

Consider a component $D$ outside $F$ attaching in $X\cup\{p,q\}$. If each
$x_i,t$ with $t\in\{p,q\}$ admits through $D$ at most one residue of each
parity, we claim $|D|=1$. Odd residues must be one for $p$ and five for $q$,
by lengths $1,3$ and $3,5$ respectively. Thus no edge in $D$ joins a neighbor
of $X$ to a neighbor of $p$ or $q$, nor is there a four-edge $x_1x_2$-path through $D$.

If $d=|D|\ge2$, Lemma~\ref{m6:exit} gives only bridges and odd cycles as
blocks. With $b$ cyclic blocks and $\epsilon=1$ if $D$ has a leaf, zero
otherwise, $e(D)=d-1+b$ and $2b+\epsilon\le d-1$. Put $f(z)=|N(z)\cap V(F)|$.
Vertices with $f(z)\ge2$ meet $X$ and have pairwise disjoint neighborhoods in
$D$. A common neighbor gives a four-edge $x_1x_2$-path unless both see just
the same $x_i$ in $X$, when $x_i$ admits lengths $2,4$ through $D$ to one of
$p,q$.

Assign the $f(z)-1$ extra incidences at each such $z$ to distinct neighbors
with $f=0$ as far as possible. If $z$ meets $p$ or $q$, all its neighbors in
$D$ have $f=0$, so only a leaf with $f=3$ can have one left. At most one such
leaf meets each of $p,q$, else $x_1,x_2$ admit length four avoiding $v$. Any
other vertex with one left sees both $x_i$ and all its neighbors in $D$ meet
$X$. Two such vertices cannot be adjacent, as any further neighbor gives a
four-edge $x_1x_2$-path and $D$ must meet $p$ or $q$. Thus each gives a
three-edge $x_1x_2$-path via a neighbor in $D$, with disjoint interiors. A
leaf with $f=3$ meeting $p$ gives another via $p$, also internally disjoint.
Two paths give a 6-cycle, so at most $1+\epsilon$ incidences remain, counting
a possible leaf meeting $q$. Hence $\sum f(z)\le d+1+\epsilon$ and
$2i_G(D)\le4d+2b+2\epsilon\le5d$, contrary to~\eqref{m6:delete}.

If such $X,Y$-paths exist, their union $B$, including unused ends as isolates,
is induced and bipartite with $X,Y$ in opposite parts. Indeed in $G-\{v,p,q\}$ identify $X,Y$
to $x,y$ and add $xy$. Its block is bipartite as every other $xy$-path lifts
to an odd path. Each block edge except $xy$ lies on such a path and parallel
edges are interchangeable.

An internal vertex $s$ of $B$ has no neighbor outside $B\cup\{p,q,v\}$.
Otherwise in the identified graph $s$ separates a component with attachments
$s,p,q$ in $G$. Split a lifted path at $s$ into lengths $A,B'$ to $X,Y$. Then
lengths through the component from $s$ to $p,q$ lie in
$\{1-A,5-B'\},\{5-A,1-B'\}$, respectively, by extending to $X,Y$ and using the
odd residues above. Since $A,B'$ have different parities, taking $s$ as root
in the observation before Lemma~\ref{m6:prop:oneK} gives a common neighbor of
$p,q$.

Each component $D$ outside $B\cup\{p,q,v\}$ attaches, say, in $X\cup\{p,q\}$
as it cannot meet both $X,Y$. Fix an $x_1y_1$-path as above of length $L$,
renaming ends if needed. Even lengths through $D$ from $x_1,x_2$ to $p$ have
residue $5-L$. Indeed append $y_1vx_2p$ or $y_1qy_2vx_2p$ to the path, or
start with $x_2vy_1$ or $x_2vy_2qy_1$ and append the reversed path and $x_1p$.
For $q$ the residues are respectively $1-L,5-L$, by appending $y_1q$ or
$y_1vy_2q$ and for $x_2$ also prefixing $x_2px_1$. Thus $D$ is a singleton
seeing both $x_i$ and $p$, forcing $L\equiv3$.

Thus $H=G-\{v,p,q\}$ is bipartite, placing each added vertex opposite its two
neighbors in $B$. Let $W$ consist of the vertices of $H$ missing both $p,q$.
Some $X,Y$-path as above has length at least three, else $n=7$. The vertices
two steps from its ends are distinct and in $W$, since a three-edge path
closes with three edges in $F$. Extend the bipartition to a cut $K$ by placing
$v,p,q$ independently and uniformly. Of $N=|H|$ vertices, those in $W$ retain
degree at least three and each other has cut degree two with probability at
most half by placing its unique neighbor in $\{p,q\}$ last. At most $N-|W|+5$
edges lie outside $H$, each crossing with probability half. By
Lemma~\ref{m6:lem:marked},
\[
 2e(G)\le2\mathbb E e(K)+N-|W|+5
 \le 4n-6-|W|-\tfrac12(N-|W|)+N-|W|+5
 =5n-4-\tfrac12(N+3|W|)\le5n-10,
\]
since $N\ge6$ and $|W|\ge2$, a contradiction.

Finally suppose no such $X,Y$-path exists. Let $R,S$ be the residues from $X$
to $q$ and $Y$ to $p$ with interior outside $F$. Both are nonempty by taking a
shortest $X,q$-path in $G-\{v,p\}$ and using symmetry. It avoids $Y$ and $q$
misses $X$. For $r\in R,s\in S$ of like parity the paths are disjoint and
$r+s\equiv0$ by closing with two edges to $p,q$, either replaceable by three
on its 4-cycle. Thus one set has only even residues as five is the only
possible odd one. For even $s\in S$ the lengths from $X$ to $p$ through the
exterior lie in $\{1,-s\}$ by appending its path for even lengths and closing
by two or four edges in $F-p$. If $R=\{5\}$ fix such $s$. Each exterior component meeting $X,q$ is a singleton by the claim, giving $2\in R$. Thus both sets
have even residues, unique and opposite. Applying the claim on both sides
gives $2\in R\cap S$, again impossible.
\end{proof}

Call two neighbors of $x$ a good pair if $x$ is their only common neighbor. If
$d_G(x)=3$ and fewer than two pairs are good, $x$ is a center in
Lemma~\ref{m6:prop:oneK}. Indeed let $N(x)=\{a,b,c\}$ with $a,b$ and $b,c$
having other common neighbors $p,q$. Outside $N(x)$ these coincide, else
$xapbqcx$ is a 6-cycle. Both inside give a 4-clique. If only $p=c$ is inside,
$axbq$ has common neighbor $c$, contrary to Lemma~\ref{r22:sixfan}.

Similarly let $N(v)$ split into two independent pairs $a,b$ and $c,d$, neither
good. Distinct outside common neighbors contradict Lemma~\ref{m6:th:bow}, and
a single one gives Lemma~\ref{m6:prop:oneK}. Otherwise say $c$ sees $a,b$.
Then $d$ misses both by Lemma~\ref{r22:sixfan}. Put $Q=(N(c)\cap
N(d))-v\ne\varnothing$ and $F=G[\{v,a,b,c,d\}\cup Q]$. Edges $qq'$ in $Q$ or
$qa$ give $qdvacq'q$ or $acbvdqa$, and likewise for $qb$. No outside vertex
sees $a,b$ by Lemma~\ref{m6:th:bow}, or $c,d$ by definition. All other pairs
avoiding $v$ admit length four by $avdqc,acbvd,avbcq,cavdq,dvacq,qcvdq'$ and
symmetry. Thus each outside vertex sees at most one in $F$.

Since $d_F(a)=2$, a component outside $F$ meets $a$, hence both $\{a,b\}$ and
$\{c,d\}\cup Q$ by 3-connectivity. From $a$ we have lengths one through four
to $c$ and two through five to $d,q$, using also $ac,avc,avbc$,
$avd,acvd,avbcqd$ and $acq,avcq,acbvdq$, respectively. Thus each cross pair
admits at most two consecutive residues through the component.
Lemma~\ref{m6:exit} gives only bridges and odd cycles as blocks. A leaf or
singleton gives degree at most two in $G$, and a terminal odd cycle gives
adjacent degree-three vertices, impossible.

\subsubsection{Averaging over proper colorings}

\begin{proof}[Completion of the proof of Theorem~\ref{m6:th:block}]
Choose uniformly a proper coloring with four labeled colors available. Their
three partitions into pairs give cuts $B_i$. Choose legal marks $U_i$ only at
vertices of degree three or four in $G$. Put $w(x)=\sum_i g(d_{B_i}(x))$. Each
edge crosses twice, so
\begin{equation}\label{m6:sixa:r6:avg}
 \sum_i(\Gamma(B_i)+|U_i|)+\sum_x(w(x)-2)=10n-18-4e(G)\le0.
\end{equation}
For $d_G(x)\ge5$, at most one cut degree is two since they sum to $2d_G(x)$,
so $w(x)\ge2$. Otherwise list the multiplicities of the other colors on $N(x)$
in decreasing order as its type. Subtracting each from $d_G(x)$ gives the cut
degrees, hence
\[
\begin{array}{c|ccc|cccc}
 \text{type}&111&210&300&220&310&400&211\\\hline
 w-2&-2&0&2&-1&1&2&0
\end{array}
\]

Mark degree-three vertices in each cut where their cut neighbors form a good
pair. This is legal by independence. For type $111$ the marks offset $-2$
unless the vertex is a center in Lemma~\ref{m6:prop:oneK}, when there are
none. Reserve a surplus mark if all three pairs are good, and any mark for
type $210$. Fix orders to settle ties.

A vertex is full if all incident edges cross. For degree four count $-1$ for
each full occurrence of type $220$ and $1$ for every other full occurrence,
giving $w-2$. Call a full degree-four vertex balanced if in each component induced by the
opposite side it has equally many neighbors of both colors. Otherwise
interchange the colors in the first component violating balance. For fixed
vertex and cut this involution preserves fullness and changes the counts, so
at most one coloring in each pair gives $220$. In expectation only balanced
occurrences need be counted, each of type $220$ and full once.

Let $D$ be twice the number of type $111$ centers plus the number of balanced
vertices with neither same-color pair good, minus the total $w-2$ at degrees
at least five. We claim $\sum_i\Gamma(B_i)>D$ for each coloring. By
Lemma~\ref{m6:lem:marked} assume $D\ge3$. All positive terms come from the
centers of one copy in Lemma~\ref{m6:prop:oneK}. Thus both centers $x,y$ have
degree three with neighbors $p,q,r$ of distinct colors, and $D\le4$. At least
two neighbors have degree at least five by independence and~\eqref{m6:delete},
so say $d_G(p)\ge5,w(p)=2$.

Let $B$ be the cut where $p$ has degree two. If opposite $x,y$, it lies on
$pxqyp$ after relabeling. Deleting $p,x,y$ removes four edges, no marks and
loses at most one unit at $q$, so $\Gamma(B)\ge12-8-1=3$. Otherwise move $p$
across, retaining legal marks in the new cut $B'$. The vertices $p,x,y$ are
unmarked by degree or the 4-cycle $xqyrx$. Put $a=d_G(p)-2\ge3$. Their cut
degrees rise from two to $a,3,3$, giving $a-2$ more edges and three units of
$g$. At the other $a$ neighbors we lose at most one each including marks. Any
further lost mark lies opposite $p$ on a new 4-cycle and uses two of the $a-2$
new cut neighbors besides $x,y$, since $q,r$ were unmarked. These pairs are
disjoint, as equal pairs give an old 4-cycle through a mark and intersecting
distinct pairs a 6-cycle. Hence
\[
 \Gamma(B)\ge\Gamma(B')+2(a-2)+3-a-\lfloor(a-2)/2\rfloor\ge3.
\]

To contradict~\eqref{m6:sixa:r6:avg} in expectation it remains to cover each
balanced occurrence having a good same-color pair by reserved or new marks
over all colorings. A mark specifies its coloring, vertex and cut.

Let such a $v$ have color $A$, neighbor colors $B,B,C,C$ and unused color
$D'$. Denote classes by their colors. Balance gives each neighbor a neighbor
in $G[B\cup C]$. Thus one of color $B$ cannot itself be balanced of cut degree
two in $AC\mid BD'$, requiring neighbor colors $A,A,D',D'$. Similarly for $C$.
Simultaneously mark these $v$ in each cut where they have degree two, lie on
no 4-cycle and have no marked cut neighbor.

If a marked neighbor $x$ of color $B$ prevents such a mark in $AC\mid BD'$,
its neighbors have colors $A,C,D'$. Recolor $v$ with $D'$, preserving balance
and the pairs. Now $x$ is full in $D'C\mid BA$. Thus each degree-three
neighbor prevents at most one of the four marks in the two colorings combined.
If both pairs are good, this involution gives at least two marks for the two
occurrences by~\eqref{m6:delete}. If just one is good, use a mark on $v$
whenever present.

In each remaining occurrence choose a blocking $x$ in the unique good pair of
color $B$. Let $N(x)=\{v,y,z\}$ in colors $A,C,D'$. The pair $v,y$ is good. If
$v,z$ are good, recoloring $v$ with $D'$ maps this occurrence to the reserved
mark at $x$ of type $210$. The original color is the only one missing at $x$
and its neighbors, giving at most two preimages by changing $v$ or $z$. Give a
unique preimage the whole mark.

For two preimages, the other shows that $z,y$ are good and $z$ has
neighbor colors $B,B,C,C$, also in the original coloring as $vz$ is absent.
Give the mark of type $210$ to the preimage changing the earlier of $v,z$.
The other uses the reserved mark of type $111$ at $x$ in its own coloring.
For fixed coloring and $x$, the vertices $v,z$ have each other's colors
as their only alternatives. Thus such pairs are disjoint among three
neighbors of distinct colors. At most one pair occurs, and only its
later vertex uses this mark.

Finally suppose $v,z$ are not good. Write $N(v)=\{x,b,c,d\}$ in colors
$B,B,C,C$. Then $z$ misses $b$ by goodness of $x,b$, so sees say $c$. Any
common neighbor $p\ne v$ of $c,d$ differs from $x$ and must be $z$ by
$vxzcpdv$. Thus $v$ lies on no 4-cycle in $AB\mid CD'$. Hence one of $c,d$,
say $c$, is marked, so $b,d$ have degree at least four.

Recolor $v,x$ with $D',A$ respectively, giving a proper coloring $\psi$.
Propose marking $v$ in $CD'\mid AB$, where its cut neighbors $x,b$ are good.
Now $v$ has type $211$, $x$ is full and $b$ sees both $D'$ and $C$, so cannot
be balanced of cut degree two. Thus no existing mark conflicts. We recover the
source since $x$ is the unique degree-three cut neighbor. Restore $v$ to the
color of $x$ and $x$ to that of $b$.

Only a proposal at $b$ could conflict. Its colors $(A,B,C,D')$ correspond to
$(C,D',A,B)$ since $v$ is its higher-degree cut neighbor. Write
$N(b)=\{x',v,p,q\}$ in colors $C,D',A,A$ in $\psi$, with $z'$ of color $B$
adjacent to $x',p,q$. The two copies of $K_{2,3}$
\[
  (\{v,z\},\{x,c,d\})\qquad\text{and}\qquad(\{b,z'\},\{x',p,q\})
\]
are disjoint. Indeed $x$ misses $b$, and $x'$ has neighbor colors $B,B,A$, so
is neither $c$ nor $d$.

In the original coloring balance gives a shortest path from $b$ to $\{c,d\}$
using $B,C$. It starts $bx'z'$ since $v$ has color $A$ and $x'$ misses $x$ by
independence at degree three. It avoids $x$, of degree one on this side.
Removing $b,x'$ leaves an odd path from $z'$ to $\{c,d\}$ internally outside
the copies. The other source coloring likewise gives an odd path from $z$ to
$\{p,q\}$ internally in $D',A$ outside the copies. These paths are disjoint as
both source colorings agree with $\psi$ off the copies. In each copy join the
ends by one or three edges, giving three consecutive even cycle lengths. This
completes the marking and the proof.
\end{proof}

\subsection{Bipartite subgraphs with a part of size \texorpdfstring{$t-1$}{t minus one}}\label{aux:cut}
Throughout this subsection $t\ge5$ and $D$ is 2-connected,
of order at least $t+2$, without a forbidden cycle and satisfying
$P_0$ in~\eqref{core:Pa}. Thus $\delta(D)\ge t$, and $D$ is
nonbipartite by Lemma~\ref{r19:mind}.

\subsubsection{External paths of the opposite parity}\label{r20:earsec}
Let $W\subseteq D$ be bipartite with parts $X,Y$, $V=X\cup Y$
and $|V|\ge t+1$. Assume each vertex outside $V$ sees at most
one vertex in each part.
Fix $A\subseteq V$. Consider paths meeting $V$ just at their ends, of odd
length for ends in one part and even length otherwise, with at least one
end in $A$. We allow length one. For $A=V$ such a path exists. Indeed if
an odd cycle meets $V$ at least twice take a segment between consecutive
visits. Otherwise join the cycle by two disjoint paths to $V$ and use a
suitable arc. When such paths exist, take a shortest one $P=p_0\cdots p_m$,
where $a=p_0\in A$ and $b=p_m$. Put $Z=V\cup V(P)$ and form $W^*$ by
adding a distinguished edge $ab$ to $W$, marking it separately if present.
\begin{lemma}\label{r20:ear}
Suppose $z\in A-\{a,b\}$ satisfies the following.
\begin{enumerate}
\item For each $w\in V-z$, in $W$ there are at least $t-2$ distinct residues of $zw$-path lengths. In $W^*$
there are also two $zw$-paths using the distinguished edge with lengths distinct modulo $2t$. For $t=5$ assume
also that in $W$ from $z$ to every other vertex of one part we have four residues, or each vertex outside $V$
has at most one neighbor in $V$.
\item If $m\ge2$ then in $W$ from $z$ to each of $a,b$ the residues include a progression of $t-2$ terms with
difference two, with $t-1$ terms for at least one end. For $t=5$ both have four terms.
\end{enumerate}
We take $A=V$ except in the following case. Let $t=5$, $A\subseteq Y$,
and suppose that in $W$ each of $a,z$ admits lengths $3,5,7$ to every
vertex of $X$ and $2,4,6,8$ to every other vertex of $Y$.

Then $z$ has no neighbor outside $Z$. If $z\in Y$ and $d_X(z)<t$,
then $m=1$ and $z$ has at least $t-d_X(z)$ neighbors in $Y$.
\end{lemma}
\begin{proof}
If $z$ has a neighbor in a component $Q$ of $D-Z$, put
$H=D[V(Q)\cup\{z\}]$. For $v\in Q$ let $I_v=N_D(v)\cap(Z-z)$ and
$A_v=\bigcup_{w\in I_v}(1+L_{D[Z]}(z,w))$. For $I_v\ne\varnothing$
we may assume $A_v$ is not the whole group, since otherwise
any $zv$-path in $H$ closes a forbidden cycle. It suffices to show
that $A_v$ meets both parity classes and
$f(\overline A_v)\le2t-1-2|I_v|$. Indeed 2-connectivity gives a labeled
vertex and the component condition, and with $q=2t-1$ the second
weight in Lemma~\ref{sm:potential} gives $F(A_v)\ge2|I_v|$.
Thus the left side of~\eqref{transfer:del} is at least $2i_D(S)>q|S|$
by $P_0$. A path realizing zero then closes with its label to a forbidden cycle.
If $I_v\subseteq V$, replace the distinguished edge by $P$. Every path using it gains $m-1$ steps, giving
parity opposite to paths avoiding it. For $|I_v|=1$ the difference formula for $R$ gives
\[
 f(\overline A_v)\le f(2,t-2)=2(t-2)+4(t+2)2^{-t}\le2t-3 .
\]
If $|I_v|=2$ the vertices lie in opposite parts and paths in $W$ suffice. For $t\ge6$ use $f(2,2)=11/2\le2t-5$
and for $t=5$ use $f(1,2)=9/2\le5$.

If $I_v$ contains an internal vertex of $P$, go to $a,b$ and append the corresponding segments. This gives two
sets of residues of opposite parity. For $|I_v|\le3$, when $t\ge6$ use $f(1,2)\le2t-7$ and when $t=5$ use
$f(1,1)=3$. Let $|I_v|\ge4$, so $m\ge3$.

Suppose first that $I_v$ contains at least three internal vertices.
Any two indices of the same parity differ by two, since otherwise
going through $v$ shortens $P$ by an even number. Using such a pair
shifts the two progressions from $a,b$ by two in opposite directions,
so each gains a term unless it already fills a parity class. For $t=5$
all residues occur. For $t\ge6$ use $f(0,1)=2\le2t-9$ for $|I_v|=4$.
If $|I_v|\ge5$ then $v$ sees at most one vertex of $V$ since $A=V$
and a path of length two between opposite parts would replace $P$.
Thus there are two indices of each parity and the longer progression
fills both classes.

Otherwise $I_v$ consists of $c\in Y$, $d\in X$ and two internal
vertices $p_i$. Since $cvd$ has length two we have $c\notin A$,
so $c\ne a$, $A\ne V$ and $t=5$. For either
index $i$, one of $aPp_ivc,aPp_ivd$ has the required parity, so
$i\ge m-2$. Hence the indices are $m-2,m-1$. Before adding one in
$A_v$, paths from $z$ to $c,d$ give lengths two through eight.
Going via $b$ and adding one or two steps gives nine. Going via
$a$ gives $i+2,i+4,i+6,i+8$ for both indices. Only the indices
themselves could be missing modulo ten. But neither is zero or one,
since we could close $aPp_ivc$ by eight edges or $aPp_ivd$ by seven,
respectively. This proves the first assertion.

Finally let $z\in Y$ and $d_X(z)<t$. If $m\ge2$, $z$ has no neighbor in $Y$.
If it sees an internal vertex of $P$, go through it from $z$ to either
end. Exactly one resulting path has the required parity and hence length
at least $m$. The other must have length two between vertices of $Y$,
contrary to the outside neighbor condition. Thus $d_D(z)<t$, impossible.
Now $m=1$ and $\delta(D)\ge t$ give the last assertion.
\end{proof}

\subsubsection{Paths through a prescribed edge}\label{r22:design}
We use the following observation here and for two intersecting copies
of $K_{3,3}$ in Section~\ref{sec:tenend}. Fix $z$ and require two
distinct lengths modulo $2t$ from $z$ to a given vertex, using
a marked edge added if necessary. On adding a vertex $v$, an old
mark works for target $v$ if it works for some earlier neighbor
other than $z$. For a new mark $av$ and target $v$ append $av$ to
two ordinary paths from $z$ to $a$. For an old target it suffices
that the mark $au$ works for an earlier neighbor $u\ne a,z$ of $v$.
Replace $au$ by $avu$, increasing both lengths by one.

Let $X$ consist of $h\ge4$ rows and $C$ of $s\ge\max\{h,5\}$ columns.
Each column misses at most one row, each row sees at least $h-1$
columns and $s=5$ for $h=4$. To the original columns $C$ we may
add new columns seeing at least two rows each. Write $Y$ for all
columns and $W$ for the bipartite graph. Mark an edge $ab$, adding
it if necessary.

\paragraph{Filling gaps.}
Order the rows on an alternating path and reserve the end columns.
Fill each gap by a distinct common original column. If every row
sees an available column, at most one pair is unfillable, since
every column available must then miss one of this pair and see
all other rows. Two consecutive gaps together admit every available
neighbor of the middle row and disjoint gaps admit all available
columns. Thus Hall's theorem~\cite{Hall} fills the gaps if none is
unfillable, there are enough columns and each intermediate row sees
at least two available columns.

For $h=4$ with one or two prescribed original end columns we can
use three or four rows, even after discarding an original column
provided three remain available. Indeed at most one row sees fewer
than two available columns. Such a row misses two, and so does
one row of any unfillable pair. Place this row at an end of the
order, next to a prescribed column if it is not itself the prescribed
row end. It sees every reserved column. Choose a compatible row
at the other end. Keep an unfillable pair apart, choosing the middle
row suitably when using three rows. With four available columns
either row of an unfillable pair misses two, so either can be put
at an end. The preceding criterion applies.
\begin{lemma}\label{r22:mark}
In each case below, from $z$ to every other vertex there are two paths using the distinguished edge of
distinct lengths modulo $2h+2$.
\begin{enumerate}
\item We can choose $z\in C-\{a,b\}$ such that when $a,b$ include a row then $z$ sees at least one such row,
and for $h=4$ we can make $z$ see all such rows. If $a,b$ are columns and at least one is original, we can
choose any $z\in C-\{a,b\}$.
\item $s\le h+1$, $a\in C,b\in Y$ and $z$ is any row. For $h=4$ assume also $b\in C$.
\end{enumerate}
For $h=4$ and $a,b\in C$ we can also take length eight from any row
to any original column through the distinguished edge.
\end{lemma}

\begin{proof}
First let $h=4$ and $Y=C$.
Let $a,b$ be original columns. For length eight from a row $x$ to
a column $w$, replace $a,b$ by a single column with the neighbors
of $a$, interchanging $a,b$ first if $w=a$. This leaves four columns.
Fill the gaps as above with all four rows, ending at $w$
(the replacement if $w=b$). In an internal gap expand the replacement in either order
that works, since $b$ sees one of its two rows. At the end simply
append $ab$ after reaching $a$.

Fix a target. We claim that one path with at most two edges
on each side of $ab$ suffices if $z,a,b$ are not all rows.
Otherwise all paths through $ab$ to this target have the same
length, since none exceeds eight. The original graph is 3-connected. After deleting
at most two vertices, any two remaining columns still share a row
if at most one row was deleted. No row is then isolated. If two
rows were deleted the other two share a column and no column
is isolated.

Each component off the path has at least three attachments. On
one side it therefore has two, necessarily at distance two since
a detour between consecutive vertices lengthens the path. Both
attach through a single vertex, again to prevent a longer detour.
The same holds on the other side if there are two attachments.
The component is a singleton or an edge, since deleting the forced
vertex and the corresponding vertex or sole attachment on the other
side separates any further vertices.

An edge component requires two attachments on each side in opposite
parts. Then the path is $p_0\ldots p_5$ with $p_2p_3$ marked.
For any such path with $p_2,p_3$ in opposite parts at least one
of the three remaining vertices is a singleton $v$, seeing
$p_0,p_2,p_4$ up to reversal. For a remaining edge $uw$ with $u$
seeing $p_0,p_2$ use $p_0vp_4p_3p_2uwp_5$. Otherwise the three
singletons meet both parts since the path uses three vertices
of each. A singleton $w$ in the other part sees $p_1,p_3,p_5$, giving
$p_0vp_4p_3p_2p_1wp_5$. Both have length seven.

Thus only singletons remain, and only one part can occur at
least three times on the path. All vertices of this part must
lie on it. This requires four rows, two on either side, contrary
to the condition on $z,a,b$.

First let $z$ be a column seeing all row ends of $ab$. A marked target
is reached via the other marked vertex, using a common row if needed.
If $a,b$ are columns and the target is a third column, use two distinct
common rows, one on each side. If both are rows, start with either,
orienting $ab$ so the second sees the target column or shares a column
other than $z$ with the target row. At most one pair is unfillable.

Suppose $a$ is a row and $b$ a column. Start with $zab$ and reach
a further column via a common row different from $a$. For a further
row $w$ seeing $b$ use $zabw$. Otherwise use the order $zbaw$, filling
$zb$ via a common row other than $a$ and $aw$ via a column outside
$\{z,b\}$. If the latter gap is unfillable, both other rows see all
three remaining columns. After $zab$ go via one or both of these
rows to $w$, filling the gaps distinctly.

It remains to treat marked columns with a row end $x$ of the path.
For a column target we already have length eight. If it is marked,
reach the other marked column in at most three steps avoiding the
target, then append the marked edge. Otherwise reach one marked column
by an edge if possible and use a common row different from $x$ after
the marked edge. If $x$ misses both, go first to an unmarked column
other than the target. On each side of $ab$ we have at least two
common rows to choose from, giving length six.

For two row ends $x,w$ take $xabw$ up to symmetry if possible.
Otherwise one, say $x$, misses both marked columns. The other rows
$r,s,w$ see both. Use $xcrabw$ and $xcrabsdw$ with distinct
$c,d\in C-\{a,b\}$. Interchange $r,s$ to make $sw$ fillable.
The gap $xr$ is fillable since $x$ sees all three columns, and
the two disjoint gaps together admit all three.

For part~1 with $h\ge5$ fix an original column $z$. Choose four
neighbors and four more original columns, each chosen row seeing
at least two of them. Indeed whenever a row has been missed twice
choose a neighbor of it. At most one row imposes this condition
before the last choice and it has at least three neighbors besides $z$.

On these nine vertices part~1 holds for every marked pair avoiding
$z$. There are also two ordinary lengths from $z$ to every other
vertex. For a row use its edge or go via another row and a shared
column. For a column use length two or go via a third column and
two distinct common rows. Both properties persist on adding any vertex
with two earlier neighbors other than $z$, by the observation at
the start of this subsection. Add the remaining original columns,
then rows and new columns. For a marked row end choose $z$ among
its original neighbors other than the other end.

For $h=4$ assign each new column on $ab$ a neighboring row, keeping
the assigned rows and any marked row distinct. Choose $z$ seeing
these rows. If one end is original and $z$ prescribed, assign the
new end a neighbor of $z$, possible since $z$ misses at most one row.
Apply the same observation, adding the marked columns first and
using their assigned rows. The ordinary lengths needed are one
and three to a neighboring row, two and four to an original column
via distinct common rows with an intermediate column, and two
and four to a new end via its assigned row.

In part~2 with both columns original, restrict to four rows and five
original columns containing $z,a,b$ and also the desired end whenever
it is a row or an original column.
Each selected row misses at most two columns since $s\le h+1$, so the
four-row proof applies. For a new end first reach a neighboring row
different from $z$ and then extend by one edge.

Finally let $h\ge5$, $z=x$ a row, $a$ original and $b$ new.
Even omitting $a$ and one row, two rows admit lengths two and
four, since any pair shares at least $h-3$ original columns
before deletion. Avoiding one row, $a$ admits one and three to
a neighboring row and three and five to a nonneighbor, using
its at least three remaining neighbors and filling the gaps.

Thus reach $b$ via $a$, or $a$ via a neighbor of $b$ other than
$x$ followed by $ba$. For another original target reverse part~1.
For two row ends, if one sees $b$ start there with $ba$ and
continue avoiding the first row. Otherwise start at an end seeing
$a$, use $ab$ and continue via a neighbor of $b$ avoiding $a$ and
the first row. For another new column extend by one edge from a
row other than $x$. The lengths differ by less than $2h+2$.
\end{proof}
\subsubsection{Excluding a bipartite subgraph of large minimum degree}\label{sec:xii-five}
\begin{lemma}\label{lem:xii-five}
Suppose further that $|D|\ge3t$ and $\kappa(D)\ge\min\{4,t-2\}$.
Then $D$ has no bipartite subgraph with minimum degree at least $t-2$ and
part sizes $t-1,s$, where $s=5$ for $t=5$ and $s\ge t-1$ for $t\ge6$.
\end{lemma}
\begin{proof}

Put $h=t-1$. Suppose such a subgraph has parts $X,Y_0$ with $|X|=h$ and $|Y_0|=s$.
We call the vertices in $X$ rows. Let $Y$ consist of all
vertices outside $X$ with at least two neighbors in $X$. Put $V=X\cup Y$ and let $W$ consist of all edges
between $X,Y$. If $|Y|=h$ and some vertex outside $V$ has two neighbors in $Y$, interchange parts and repeat
this enlargement. The new $Y$ has size at least $h+1$. Call vertices in $Y_0$ original columns and those in
$Y-Y_0$ new columns.

The following path lengths occur in $W$ between distinct ends.

\[
\begin{array}{c|c|l}
\text{Ends}&\text{length}&\text{Further conditions}\\\hline
X,X&2h-2&\\
X,Y&2h-1&\\
X,Y_0&3,5,\ldots,2h-1&\\
Y_0,Y&2,4,\ldots,2h-2&\\
Y,Y&2h&|Y|\ge h+1\\
X,X&2,4,\ldots,2h-2&s\le h+1\\
X,Y&3,5,\ldots,2h-1&s\le h+1
\end{array}
\]

Use the gap criterion preceding Lemma~\ref{r22:mark}.
For $h\ge5$ each row sees at least $h-3\ge2$ available columns.
For $s\le h+1$ each pair shares at least $2h-2-s\ge h-3$
original columns, enough when at most one is reserved.

When using all $h$ rows take distinct compatible first and last
rows and separate the possible unfillable pair. For fewer rows
with an original column end, choose the opposite row first, then
a different neighbor of the original column outside the unfillable
pair. With three rows take the middle one outside that pair,
and with more separate them as before. For length two use a common
row. Only length $2h$ with $s=h$ and both ends original needs
an extra column. Place two neighbors of a new column consecutively,
using it in this gap, and choose distinct compatible first and
last rows among the rest. No pair is unfillable as $s=h$.

For $h=4$ all pairs of rows share an original column. If none
is reserved any compatible order works. Otherwise use the observation
for four rows preceding Lemma~\ref{r22:mark} when using three
or four of them. With two choose the opposite row first, then
a neighbor of the original column avoiding that row and its
possible unfillable partner. Again for length two use a common row.
If $|Y|\ge h+1$ then a path of length $2h$ between two columns together with a two-edge path via an outside
vertex gives a $2t$-cycle. By the definition of $Y$ and our convention on interchanging parts,
\begin{equation}\label{bip:contacts}
              d_X(v)\le1,\quad d_Y(v)\le1\qquad (v\notin V).
\end{equation}

Choose $P,a,b,Z$ with $A=V$ as in Section~\ref{r20:earsec}. If $m\ge2$, $|Y|=h$ and
$a,b\in Y$, interchange the parts, which preserves~\eqref{bip:contacts}.
Take $C=Y_0$ in Lemma~\ref{r22:mark} and choose $z\in Y_0-\{a,b\}$ by part~1.
The table gives $t-2$ terms in steps of two from $z$ to every other vertex.
For $m\ge2$ we get an extra term from the edge to an adjacent row end, or
from length $2h$ to a column end when $|Y|>h$. This supplies the extra term
at one end, and at both ends when $h=4$, in which case we also have four
residues to every other column. Thus Lemma~\ref{r20:ear} gives $m=1$ and
a neighbor of $z$ in $Y$.

Distinguish any edge within $Y$ incident with an original column. By the
same two lemmas every original column other than its ends has no neighbor
outside $V$ and has a neighbor in $Y$. In particular there are two distinct
edges within $Y$ incident with distinct original columns.

Suppose $|Y|\ge h+2$. Choose two distinct edges in $Y$ incident
with distinct original columns, including an edge from an original to
a new column if possible. Otherwise each original column has an
original neighbor. For $h=4$ in this latter case take two independent
edges if possible. If none exist, the edges among the five original
columns form a star without isolated vertices. Pair the four leaves so
that neither pair misses a common row and take the edges at one pair.
This is possible as each row misses at most two columns, so the pairs
to avoid form a matching.

We claim that these edges give a $(2h+2)$-cycle unless $s=h$, both
edges join original columns and all new columns have the same two
neighbors. Call the one or two paths formed by the edges prescribed.
Each has an original end. Order the rows cyclically, filling each gap
by one column or a prescribed path in either direction. If $e$ new
columns occur on the paths, first use $(h+2-s-e)^+$ other new columns
singly, specifying two neighbors of each to be consecutive. When two
are needed, $s=h,e=0$, and outside the exception the pairs can be
chosen distinct, so both can be consecutive.

Count as available each unused original column and each path with two
original ends. The latter acts as one column missing only a row missed
by both ends, if any. Indeed if neither orientation works, one end
misses both rows or both ends miss the same row.
At most two original columns have been lost, so each row sees at
least $h-3$ available columns. At most one pair has no available column.
Keep it nonconsecutive unless already joined. For $s=h$ each pair
originally shares at least $h-2\ge3$ columns. For $h\ge5$ with one
required consecutive pair, treat it as a segment. At least three
other rows remain so any other specified pair can be separated.
For $h=4$ with a singly filled gap, our choice of edges gives three
available columns with no row missed twice. Thus every pair is fillable.

Match the remaining gaps to the available columns and the paths with
a new end. There are $s+e-2$ choices in all, at least the number of
gaps, with equality if any gap was filled singly. A path with a new
end fits at least two gaps of the original cyclic order. Of two neighbors
of its new end, if consecutive, their gap and at least one adjoining gap
work. Otherwise at most two of the four incident gaps fail.
Thus any $h-1$ or more gaps together admit all choices. Disjoint gaps
together admit all available columns, numbering at least $h-2$.
Any three gaps contain two disjoint ones. Two consecutive gaps together
admit all available columns seen by their common row, enough for $h\ge5$.

For $h=4$ suppose this row sees only one available column. It has lost
two original neighbors, requiring a path with a new end. Indeed for
$e=0$ we ruled this out, and if the only new column is internal, the
two original ends together lose at most one neighbor at any row.
Thus the original end of a path with a new end sees the common row.
The new end sees at least one of the three rows. If it sees only the
middle one among them then the original end sees one of the other
two. Hence the path fits at least one of the gaps.

Hall's theorem now fills all remaining gaps. If there are surplus
choices, first match the prescribed paths, which each fit at least two
gaps, then augment to cover all gaps without losing any prescribed path.
This gives the required cycle. Thus $|Y|\le h+1$, or $s=h$ and all
new columns see precisely the same two rows, with no edge to an
original column.

For $h=4$ we have $Y=Y_0$. An edge within $Y_0$ gives an eight-edge
path from any row to any column by Lemma~\ref{r22:mark}, so no outside
vertex sees both a row and a column.
In all cases $s\le h+1$. Distinguish an edge $ab$ in $Y$ incident with an
original column. For each row use part~2 of Lemma~\ref{r22:mark} and the last
two rows of the table to apply Lemma~\ref{r20:ear}. When $h=4$ the extra
condition follows from~\eqref{bip:contacts} and the preceding paragraph.
Hence no row has a neighbor outside $V$. If $|Y|\le h+1$, only $a,b$ and
possibly one new column have neighbors outside $V$. There is no new column
for $h=4$, so in either case this contradicts $\kappa(D)\ge\min\{4,h-1\}$,
since $|D|\ge3t>|V|$.

Finally, if $|Y|\ge h+2$, distinguish each of the two edges among original
columns in turn. Among the original columns only a common end of the two
edges can have neighbors outside $V$. Deleting that end if present and the
two rows adjacent to the new columns separates the remaining original
columns and rows from the new columns, contradicting 4-connectivity.
\end{proof}

\subsection{Edge bounds for bipartite graphs}\label{aux:roots}

We prove the following bounds for the graphs obtained by retaining
edges of a cut. Here $k=2t$ and a \emph{forbidden cycle} has length
divisible by $k$.

\begin{theorem}\label{r22:eightstruct}\label{ten:bip}\label{th:xii-bip}\label{rt:c8}
Let $4\le t\le7$, $a=\lfloor t/2\rfloor+1$. Let $G$ be bipartite of order
$n\ge m$, with $m,\alpha,\beta$ as in the table below,
without $K_{a,a}$ or a forbidden cycle. For $t=7$ suppose
also that $G$ contains neither a 10-cycle nor a 12-cycle. Then
\[
                 e(G)\le\alpha n-\beta\le (tn-\lfloor t^2/2\rfloor)/2
\]
unless $t=5,6$ and $G$ has a bipartite subgraph of minimum degree
at least $t-2$ with parts of sizes $t-1,s$, where $s=5$ for $t=5$
and $s\ge5$ for $t=6$.
\end{theorem}

For a smallest counterexample
use Lemma~\ref{sm:bipmin} with the parameters in the three middle
columns below. We obtain $\kappa(G)\ge\mu$ and
\begin{equation}\label{t10:i}
   i_G(S)>\alpha |S|\qquad(\varnothing\ne S\subset V(G),\ |G-S|\ge m).
\end{equation}
\[
\begin{array}{c|ccc|c}
t&\alpha&\beta&m&\mu\\\hline
4&2&4&4&3\\
5&5/2&6&4&3\\
6&3&9&6&4\\
7&7/2&49/4&7&4
\end{array}
\]
In particular $\delta(G)\ge\kappa(G)$. For $t=6$ both parts have
at least six vertices by the exclusions. We retain these assumptions
on $G$ throughout the proof, sometimes writing $B$ for $G$.

For $t=4,5,6$ we find a 4-cycle and consider its two-neighbor
closure. To restrict the attachments of each remaining component
we need paths between two prescribed vertices. We establish the
required path results first. For $t=7$ we shall instead take maximal
2-connected subgraphs of circumference at most eight.

\subsubsection{Closed sets}
A vertex of a set $Z$ adjacent to a component of $G-Z$ is called
a contact of that component. Suppose $Z$ is closed, so each outside
vertex has at most one neighbor in $Z$. Partition the contacts of a
component $Q$ into two nonempty sets and identify them to roots
$x,y$ as in Lemma~\ref{r20:collapse}. Write $H$ for the resulting
graph. We have $H+xy$ 2-connected and $e(H)=i_G(Q)$. In particular,
for $|Z|\ge m$ we have $e(H)>\alpha(|H|-2)$.

\begin{lemma}\label{r20:rootclaim}
For $t=5,6$, any $K_{a,a}$ in $H$ uses just one root. Its $a$
incident edges there come from at least two distinct contacts.
Any two distinct such contacts lie in one part and admit no path
in $G[Z]$ of length $4,6,\ldots,2t-4$.
\end{lemma}
\begin{proof}
Neither a $K_{a,a}$ using neither root nor one with all $a$ edges
at a single contact is possible in $G$. The roots are nonadjacent
and have no common neighbor. In the copy minus the root the other
ends admit lengths $2,4,\ldots,2a-2$ by alternation. Restoring the
two edges gives all the claimed lengths since $a=t-2$. Their
complements in $2t$ form the same list.
\end{proof}

\begin{lemma}\label{r30:starforest}
Let $F$ have at least three vertices in a 3-connected bipartite graph.
If $F$ has no external path of length five through eight, every
external path in its two-neighbor closure has length at most four.
If all external paths have length at most four, the graph outside
$F$ is a star forest, possibly with isolated vertices.

If the circumference is at most eight, every longest cycle contains
one whole part provided the graph is $K_{3,3}$-free or has
minimum degree at least four.
\end{lemma}
\begin{proof}
A shortest longer path in the closure would have length at least
nine, contrary to Lemma~\ref{s7:gap} with $s=4,q=0$. For the second assertion a cycle
outside sends three disjoint paths to $F$, two of whose ends on the
cycle admit an arc of length at least three. In the resulting forest
two leaves of one tree have distance at most two since we can extend
their path to distinct vertices of $F$.

For the last assertion take a longest cycle $C$. External paths
have length at most the shorter arc between their ends, so the
vertices outside $C$ induce a star forest. A single-edge component
would give two vertices in each part of $C$ with all cross distances
three, impossible. In a larger star each leaf sees at least two
vertices of $C$. Distinct contacts of different leaves are antipodal,
so all leaves see the same antipodal pair and have degree three.
No vertex has distance at least three from both, so the center
misses $C$ and at least three leaves give a $K_{3,3}$.

Two isolated vertices in opposite parts each miss at most one
possible cycle neighbor, none for $|C|=6$. Thus two cycle edges
oriented from rows to columns have all four ends seeing the
respective outside vertices. Joining row ends and column ends
through them gives a longer cycle.
\end{proof}

\subsection{Paths between two roots}
\subsubsection{Choosing the roots}\label{r31:pickroots}
We use the following reduction with $\lambda=2,5/2,3$. Consider a bipartite
graph $H$ with nonadjacent roots $x,y$, where $J=H+xy$ is 2-connected.
We also allow $H-y$ alone to be bipartite. Suppose
\begin{equation}\label{r31:rootdensity}
             e(H)>\lambda(|H|-2).
\end{equation}
We restrict the $xy$-path lengths to some translate of a given set
modulo $k$, either for all paths or separately for each last edge. We may also exclude
specified subgraphs in $H$ or in $H-\{x,y\}$. Among graphs satisfying
these conditions choose one of minimum order.

We claim that $J$ is 3-connected, and
\begin{equation}\label{r31:rootstrict}
          i_H(S)>\lambda|S|\qquad(\varnothing\ne S\subseteq V(H)-\{x,y\}).
\end{equation}
Moreover, if $x$ has a neighbor not adjacent to $y$, then $d_H(x)>\lambda$.

Indeed take a largest set $S$ of non-roots with $i_H(S)\le\lambda|S|$,
possibly empty. Then $T=H-S$ still satisfies~\eqref{r31:rootdensity}
and satisfies~\eqref{r31:rootstrict} by maximality. If $T+xy$ is
2-connected then $S=\varnothing$ by minimality. Otherwise choose an
end-block $L$ of $T+xy$ whose interior misses $x,y$, with cut vertex
$z$ towards the roots. In a component missing both roots take the
end-block away from the first vertex of that component reached from
a root in $H$, allowing the whole component and that first vertex as
$L,z$ when it has just one block. Thus $z$ can reach a root off
$L-z$, and $L$ is 2-connected by the degree bound on its interior.

Since $J$ is 2-connected, by Menger's theorem two disjoint paths
join $x,y$ to $L$, meeting it only at their ends $u,v$.
Neither can use $xy$. We can take $z$ as one end,
by following a path from $z$ to a root off $L-z$ until it meets
one of the two paths, then rerouting. Take $L-uv$ with roots $u,v$.
It satisfies~\eqref{r31:rootdensity} by~\eqref{r31:rootstrict} in $T$
on $V(L)-\{u,v\}$. The length restriction persists by appending the
two fixed paths, taking $y$ as last root if it belongs to $L$. Every
old root retained is a new root, so the other conditions persist as
well. This contradicts minimality and proves~\eqref{r31:rootstrict}.

If $u,v$ separate $J$, retain a component of $J-\{u,v\}$ missing both
roots with its edges to $u,v$. Such a component exists since $xy$ is
an edge. Adding $uv$ makes the new graph 2-connected, as after one
deletion the edge replaces all excursions outside it. A cycle through
$xy$ and an edge at the component gives the fixed continuations as
above. Again~\eqref{r31:rootstrict} gives~\eqref{r31:rootdensity},
a contradiction. Finally if $xp\in E(H)$ and $py\notin E(H)$, use
$H-x$ with roots $p,y$. This graph is 2-connected since $J$ is
3-connected, and prefixing $xp$ preserves the length restriction.
Thus minimality gives $d_H(x)>\lambda$.

\subsubsection{Lengths differing by two}\label{sm:layer}
Suppose $x,y$ are nonadjacent, $J=H+xy$ is 3-connected and $H-y$
is bipartite. Use the ear construction of Section~\ref{sm:rootcut}
in $J$, enlarging a 2-connected induced subgraph $F$ containing $x$
to $H-y$ while $J-V(F)$ stays connected. Call the vertices in the part
of $x$ columns, the others rows. Let $D(v)=D_F(v)=L_F(x,v)$ for $v\ne x$,
and $D(x)=\{0\}$, taking lengths modulo $k$.

For $b=1,2$ and $k\ge2b+6$ even, suppose for each last edge the
$xy$-path lengths belong to a translate of $\{0,2,\ldots,2b\}$.
For $b=2$ call such a translate a \emph{triple}. Call $v$ good
if $D(v)$ is contained in such a translate, and bad otherwise.
Every vertex with a neighbor outside $F$ is good by appending a
fixed path to $y$ off $F$. In particular all new vertices are good.

Every nonempty set in such a translate has a unique shortest
containing arc as $2b<k/2$. Write $p,h$ for its center and radius,
so the set contains $p\pm h$, with $0\le h\le b$. Put
$|u|_k=\min_{j\in\mathbb Z}|u-jk|$.
Consider a path in $F$ of length $d\ge2$ with good internal vertices.
Take sets of lengths from $x$ to its two ends avoiding the interior,
with centers $p_i$ and radii $h_i$. At position $j$, $1\le j<d$,
the two arcs shifted by $j,d-j$ must fit an arc of length $2b$.
Hence $|p_1-p_2+2j-d|_k\le 2b-h_1-h_2$. Unless $k=10,b=2,h_1=h_2=0$,
the interval for the representatives has length at most $k-4$.
Consecutive representatives thus increase by two, giving
\begin{equation}\label{ten:seg}
            d+h_1+h_2+|p_1-p_2|_k\le 2b+2
\end{equation}
by comparing the first and last terms.

For $b=2$ a good vertex admitting lengths $i,i+4$ lies in \emph{layer}
$i$ until it becomes bad. An ear joining vertices with layers adds
just one vertex, its ends in one layer and the new vertex in the
next, by~\eqref{ten:seg}. No ear joins $x$ to layers 1 through 5,
or to layer 6 if $k\ge12$. If the $xy$-path lengths lie in one triple,
all neighbors of $y$ with layers lie in the same layer.

For $k\ge12$ all ears have length at most six. So does any initial
nonseparating induced cycle. Indeed a cycle of length $2h\ge8$ through
$x$ makes both vertices $h-3$ steps from $x$ bad since the arcs differ
by six. This applies also to vertices reached from them off the cycle.
On an induced nonseparating cycle each vertex has a neighbor outside.

For $k=10,12$ suppose every edge at $x$ in each 2-connected induced
$F\subseteq H-y$ containing $x$ with connected complement in $J$
lies on a 4- or 6-cycle in $F$. We say that the edges at $x$ lie on
short cycles. This holds for $k=12$. Indeed contract $J-V(F)$ to
$t$. The graph is still 3-connected, using 2-connectivity of $F$
when $t$ is deleted. Label the prescribed edge differently from all
other edges at $x$ in $F$. By Lemma~\ref{ten:labelcycle} it belongs
to an induced cycle avoiding $t$ with connected complement. Restoring
the contracted vertices preserves these properties, so the cycle
has length at most six by Section~\ref{sm:layer}.

\begin{lemma}\label{r30:tailtree}
Suppose the edges at $x$ lie on short cycles. If all good vertices
of $F$ other than $x$ lie in layers 1 to 4 or all in layers 2 to 5,
then $x$ has no neighbor in $H-V(F)$. If also $H$ is bipartite
and all $xy$-path lengths lie in one triple, then $H-V(F)$ is a tree
and every vertex added later, except $y$, has just one later neighbor.
\end{lemma}
\begin{proof}
Suppose $x$ gains a neighbor and let $v$ be the first. On a 4- or
6-cycle through $xv$ in the enlarged graph go from $v$ away from
$x$ to the first vertex $w$ of $F$, in $j$ steps. Such a vertex
occurs before $x$, since the other edge at $x$ is old.
Say $w$ lies in layer $i$. The reverse segment from $x$ to $w$
has at least $i$ steps. Indeed in $F$ a vertex in any layer $a$
in use has distance at least $a$ from $x$ by its triple. If the
segment leaves $F$ at such a vertex it needs at least $a+2$ steps,
enough by parity as $i-a\le3$. Hence $i+j=3,5$. The lengths
$1,i+j,i+j+4$ make $v$ bad, impossible.

For the second assertion put $R=H-V(F)$. Unless $R=\{y\}$ apply
Lemma~\ref{m6:exit} in $R$ with $X=\{y\}$ and $Y$ the other vertices
seeing $F$. The marks meet every component after at most two deletions
by 3-connectivity of $J$. For $w\in Y$ a fixed edge to $F$ gives
two initial lengths differing by four. Thus all $wy$-paths in $R$
have one residue, since only one pair in a triple differs by four.
Being bipartite, $R$ is a tree. Two new vertices on an ear would be adjacent along
the ear to one another and each see the connected remainder, giving
a cycle in $R$. Thus each step adds one vertex with just one neighbor
in the remainder.
\end{proof}

\subsubsection{The case of two residues}
\begin{lemma}\label{ten23:two}
Let $B$ be 2-connected and bipartite. Suppose adding $z$ with neighborhood
$\{t\}\cup W$, $t\notin W$, gives a 3-connected graph. For $k=8,14$
and $1\le s\le k/2$, suppose the $tw$-path lengths modulo $k$ lie
in some $\{i_w,i_w+s\}$ for each $w\in W$. Then $s=2$ and $B$ is
one of the following graphs.
\begin{enumerate}
\item $K_{2,d}$ with $d\ge2$ and $t$ in the part of size two.
\item $K_{r,2}$ with $r\ge3$ and $t$ in the part of size $r$.
\item The parts are $\{t,a,b\},P\cup U$, where $|P|\ge2$,
$|P\cup U|\ge3$, and $P$ avoids $W$. The neighborhoods of vertices
in $P,U$ are $\{t,a,b\},\{a,b\}$ respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the ear construction with $t,z$ as roots. At each vertex other
than $t$ seeing the remainder, paths from $t$ differ by $0,\pm s$
modulo $k$ by continuing to $z$ through the remainder. This includes
all new vertices and all vertices of degree two. The initial cycle
forces $s=2$ by arcs differing by two, so its length is four since
longer cycles also give difference four. Apply~\eqref{ten:seg}
with $b=1$.

In (1) write the parts as $\{t,a\},P$. The center and radius for
$t,a$ and each $p\in P$ are $(0,0),(2,0),(2,1)$. The only possible
ear of length at least three joins $a,p$ in three steps. But another
$q\in P$ still has degree two and admits one and five steps via the
edge $tq$ and $tp$ followed by the ear and $aq$. A single new vertex
enlarges $P$ or sees all of $P$, giving (2) or (3). Indeed if $w$
sees $p,r\in P$ but misses $q\in P$, use $tq,tpwraq$.

In (2) the smaller part $p,q$ gives $(2,1)$, the larger except $t$
gives $(3,1)$. We can only enlarge the latter or add $w$ seeing two
of its vertices $a,b\ne t$. If a third $c\ne t$ exists it admits
two and six steps by $tpc,tpawbqc$, so must see $w$. All three
therefore admit these lengths. Also $p,q$ admit one and five by
$tp,tqawbp$ and symmetry. Only $t,w$ can see the remainder,
contrary to 3-connectivity. Thus $r=3$, giving (3).

In (3) each $p\in P$ admits one and five by $tp,tqarbp$, with
$q\in P-p$ and $r\in(P\cup U)-\{p,q\}$. Thus $P\cap W=\varnothing$.
The vertices $a,b$ admit two and four, those of $U$ three and five.
By~\eqref{ten:seg} we can only enlarge $U$ or add $v$ seeing two
members $w,w'$ of $U$. Now $a,b$ admit two and six by $tpaw'vwb$
and symmetry. Every vertex of $U$ admits three and seven, using
$tpaqbw'vw$, its counterpart for $w'$, and $tpaw'vwbu$ for
$u\notin\{w,w'\}$. Only $t,v$ can see the remainder, again impossible.
\end{proof}

\subsubsection{Small circumference}
\begin{lemma}\label{sm:equal}
In a 2-connected graph $F$ of circumference at most $d$, successive
attainable $xu$-path lengths differ by at most $d-2$. For $k>d-2$
and fixed $x$, at most one $u\ne x$ has all lengths congruent
modulo $k$. They then all equal some $l\le d/2$.
In bipartite $F$, $l=2$ gives $K_{2,m}$ with part $\{x,u\}$.
For $l=3$ deleting $x,u$ leaves nontrivial stars, with one part
seeing $x$, the other $u$.
\end{lemma}
\begin{proof}
Transform one path into another, replacing the segment from the
first divergence to the next meeting by that of the target path.
This increases the common prefix and changes length by at most
$d-2$, proving the gap and equality assertions.
On a cycle through $x,u$ they are opposite, so $l\le d/2$.
Another such vertex lies outside this cycle. Take an ear through
it. Its ends lie inside distinct $xu$-arcs or all three lie on a
cycle. But the two $xu$-paths using the ear have total length
greater than $2l$. Every edge lies on an $xu$-path, proving the
case $l=2$. For $l=3$ each other vertex sees just one root and a
non-root. A three-edge path avoiding the roots would extend to
length five between them, leaving only stars.
\end{proof}

\begin{lemma}\label{lem:xii-six}
A 2-connected bipartite graph $F$ of circumference at most six
has one of these forms.
\begin{enumerate}
\item[A.] One part has size at most three.
\item[B.] There are pairs $A,B$ in opposite parts, every other vertex
having neighborhood $A$ or $B$, each occurring at least twice.
\item[C.] Deleting two opposite vertices $u,v$ leaves at least three
nontrivial stars as in Lemma~\ref{sm:equal}. We allow $uv$.
\end{enumerate}
Every path $P$ has length at most nine. A component of $F-V(P)$
whose vertices have degree at least three in $F$ occurs only in A
and contains a vertex of degree three. If $P$ has length at least
six and such a component exists then $P$ has length six and
the component is a single vertex seeing positions $1,3,5$ of $P$
starting at zero.
\end{lemma}
\begin{proof}
For circumference four, ears on a 4-cycle have length two and
cannot join both opposite pairs, giving $K_{2,s}$. Otherwise take
a 6-cycle. External paths have length at most the shorter arc.
One of length three gives three arms $up_iq_iv$. Internal vertices
on distinct arms admit lengths six or seven, using
$q_1p_1up_3q_3vq_2,p_1q_1vq_3p_3up_2q_2$ and symmetry.
Thus the arms lie in separate components off $u,v$, and every
$uv$-path besides the edge has length three by pairing with an arm.
Deleting $uv$ preserves 2-connectivity since an arm can replace it
after any vertex deletion. Lemma~\ref{sm:equal} gives C.

Otherwise outside vertices are independent since each outside edge
lies on an external path. Label cycle edges $a_ib_j$ for
$1\le i\ne j\le3$. Given outside vertices $a',b'$ in opposite parts,
choose two neighbors of each. The omitted indices agree, since
$b_2,b_3$ and $a_1,a_3$ give $b_1a_2b_3a'b_2a_1b'a_3b_1$.
Hence all outside neighborhoods are $A=\{a_2,a_3\}$ or
$B=\{b_2,b_3\}$. Also $a_1b_1$ is absent by
$a_1b_1a_2b'a_3b_2a'b_3a_1$, giving B. Additions confined to one
part give A.

In A paths have length at most six. A component off $P$ with
degrees at least four would be a singleton in the smaller part,
yet $P$ would use at most two of that part and three of the other.
A six-edge path exhausts the smaller part, proving the assertions.

In B each internal vertex with neighborhood $A$ or $B$ uses both
members of its pair. Thus path length is at most seven and length
at least six uses both pairs, since three members allow at most one
such internal vertex. In C the two end segments up to $u,v$ and
the middle segment each have length at most three.
Suppose a component off $P$ has degrees at least three. In B if
it contains $a\in A$, at least two vertices with neighborhood $A$
lie on $P$. They have a common unique neighbor off $a$, forcing
$P$ to have length two. But $a$ has a neighbor in $B$ by
2-connectivity, leaving vertices of degree two in the component.
In C a star center there similarly forces a path of length two
between leaves. The other common end and leaves of other stars
remain in the component. A component confined to $u,v$ is
impossible since a path avoiding either misses an entire star.
\end{proof}

\begin{corollary}\label{r20:stars}
To such an $F_0$ add a vertex $v$ giving a $K_{3,3}$-free bipartite
graph $F$. Suppose $v$ sees both ends of a six-edge path $U$ in
$F_0$. Let $t\in F_0-V(U)$ lie in the part of $v$, with $t$ and
all its neighbors off $U$ of degree at least three in $F$. Then
$F_0$ has form C. The common end $A_0$ in the part of $v$ lies on
$U$, and $t$ is a center with two leaves, both seeing $v$, at least
one off $U$.
\end{corollary}
\begin{proof}
We have $d_{F_0}(t)\ge3$. In A, $U$ uses four vertices opposite
$v$ and exhausts the old part of $v$. In B it uses both pairs.
In C, $U$ meets a common end. If only one, it splits $U$ into
two segments of length three, so is $A_0$ by parity.
Thus $t$ is a center with at least two leaves seeing $t,A_0$.
On $U$ such leaves are ends, so see $v$, as do leaves off $U$
by degree. Three give $K_{3,3}$ and two on $U$ force length two
through $A_0$.
\end{proof}

\subsection{An 8-cycle and the two parts}\label{sec:small12}
Use Section~\ref{sm:layer} with $k=10,12$ and $b=2$.
Suppose $F$ contains a cycle $C$ of length at least eight but none
through $x$ this long. Take two paths from $x$ to $C$ disjoint
except at $x$. Using the longer arc gives $|C|=8$ and both paths
are edges to opposite vertices. There is no third neighbor on $C$.
Nor is there one outside, since $F-x$ is connected and a path
through it to $C$ could be paired with one of the edges.
Each column of $C$ admits lengths two, four, six and eight and is
bad. If this is the first such cycle, only a single row was added.

Now let $C=xparbscqx$ and $A=\{a,b,c\}$. Thus $a,c$ admit two
and six, and $b$ four. If $p,q$ each see at least two members of
$A$, every such row admits three and seven. For $p,q$ use a common
neighbor in $A$ and the cycle. For $r$ use $xpar$ and
$xqcsbpar,xpaqcsbr$ or $xqbscpar$ according as $pb$ or $qa$ is
present or neither is. Treat $s$ symmetrically. For any outside
row extend the paths to $a$ or $c$. If $qa$ or $pc$ is present,
$b$ also admits six via $xpaqcsb$ or $xqcparb$.

\begin{lemma}\label{r22:8rows}
Let $F$ contain $C=xparbscqx$ and have just four rows and at least
five columns. Suppose $p,q$ and all outside columns have degree at
least three in $F$. Then $a,c$ and all outside columns are bad.
Also $b$ admits four and eight and is bad if it sees $p$ or $q$.
\end{lemma}
\begin{proof}
Every outside column $w$ sees both a row in $\{p,q\}$ and one in
$\{r,s\}$, giving lengths two, four and eight along $C$ and one
further step. Also $w$ sees $r,q$ or $s,p$, giving eight to $b$
by $xparwqcsb$ or symmetry.

For length eight to $a,c$, if some $w$ sees $p,q$ use
$xpwqcsbra,xqwparbsc$. Otherwise all outside columns see $r,s$.
Say $w$ sees $p$. Replace $a$ by $w$ on $C$ and take the longer
arc to $p$, then $pa$. If no outside column sees $q$ to allow
the same for $c$, then $q$ sees $a$ or $b$, giving
$xqapwrbsc$ or $xparwsbqc$.
\end{proof}

\begin{lemma}\label{r21:fourcols}
Suppose instead $F$ has just four columns and no $K_{3,3}$.
Assume $p,q$ and every bad vertex have degree at least three.
Among rows seeing at least two of $A$, call those seeing $x$
type I and the rest type II. Type I rows are bad, good type II
rows lie in layer 3 and good vertices among $a,c$ in layer 2.
If $b$ is good without a layer, the possibilities are
\begin{enumerate}
\item $D(b)=\{2,4\}$. The neighbors in $A$ of $p,q$ are $ab,bc$
respectively. No row sees both $a,c$.
\item $D(b)=\{4,6\}$. Only $p,q$ have type I, both seeing $ac$ in $A$.
\end{enumerate}
All other rows occur only in (1), see $x,b$ and lie in layer 1.
\end{lemma}
\begin{proof}
Use the paths above, noting that type I admits one, three and seven.
Every $xb$-path has length at most six. Four occurs, and two or six
by the degree of $p$. Without six neither $qa$ nor $pc$ occurs
and a row $i$ seeing $a,c$ gives $xpaicqb$. Without two, each type I
row sees $x,a,c$, leaving just $p,q$ by exclusion of $K_{3,3}$.

Every remaining row $u$ sees just $x$ and a column $d\in A$,
so is good. For $d=a,c$ it admits one, three and seven.
For $d=b$ and six attainable to $b$ it admits one, five and seven,
as every path longer than two to $d$ avoids $u$. Both are impossible,
leaving only (1) with one, three and five.
\end{proof}

In (1) put $h_1=a,h_2=c$. Suppose every further graph stays
$K_{3,3}$-free with bad vertices of degree at least three. Use
the following description, initially for $m=2$.
\begin{equation}\label{r21:groups}
\begin{array}{c|c|c}
\text{Rows}&\text{Neighbors}&\text{Restrictions}\\\hline
 P_i&x,b,h_i&1\le |P_i|\le2\\
 R_i&b,h_i& |P_i|+|R_i|\ge2\\
 L&x,b&
\end{array}
\qquad(1\le i\le m).
\end{equation}
The bounds follow from exclusion of $K_{3,3}$ and $d_F(h_i)\ge2$.
Choose $p_i\in P_i$ and $u_i\in(P_i\cup R_i)-\{p_i\}$.
Here $D(b)=\{2,4\}$ since deleting $x,b$ leaves stars and isolated
vertices. For $j\ne i$, use $xp_jh_ju_jbu_ih_ip_i$ for six to $h_i$
and seven to $p_i$, besides two and one, three, respectively.
For rows of $R_i$ use $p_i$ on the way to $h_i$ instead, giving
seven besides three. Thus $P_i$ are bad, and good vertices among
$h_i,R_i,L$ lie in layers 2, 3, 1, respectively.

From $b$, of center three and radius one, \eqref{ten:seg} bounds
ears to $x$ and layers 1, 2, 3 by two, three, two, one.
Thus an ear longer than two has form $thub$, $t\in L$.
This or adding a column seeing two rows of $L$ adds a group.
Three neighbors in $L$ give $K_{3,3}$. Adding rows at $x,b$
or $b,h_i$ preserves the table. It remains to add a row $w$ seeing
$h_i,h_j$, $i\ne j$, or a column $g$ seeing $v\in R_i,v'\in R_j$,
possibly $i=j$. Then $xp_ih_iwh_jp_jb$ or $xp_ih_ivgv'b$ gives
six to $b$. Thus $L$ is empty since its degree-two vertices would
admit one, five and seven.

For $m\ge3$ choose $\ell\notin\{i,j\}$. The paths
\[
       xp_\ell h_\ell u_\ell bp_jh_jwh_i,\qquad
       xp_\ell h_\ell u_\ell bv'gvh_i
\]
make $h_i$ bad. Extending to an unused row of $R_i$ gives nine
besides three and seven. Hence $R_i$ is empty on adding $w$,
and on adding $g$ all its rows see $g$, so $|R_i|\le2$.
If $R_i=\{v,v''\}$ then $xp_\ell h_\ell u_\ell bp_ih_iv''gv$
and symmetry make both rows bad. These paths remain available for
repetitions with unused groups.

\subsection{Induced cycles through a root for modulus ten}\label{sec:modten}\label{sec:tenlong}
Here $k=10$ and $D_G(u,v)$ denotes the set of $uv$-path lengths modulo ten.

\begin{lemma}\label{ten:long}
Let $H$ be bipartite and $K_{3,3}$-free, $x,y$ nonadjacent,
$J=H+xy$ 3-connected and $H-\{x,y\}$ free of forbidden cycles.
Suppose $D_H(x,y)$ lies in a triple and
\begin{equation}\label{eq:rootinc}
            2i_H(S)>5|S|\qquad(\varnothing\ne S\subseteq V(H)-\{x,y\}).
\end{equation}
Then every induced cycle through $x$ avoiding $y$ with connected
complement in $J$ has length four or six.
\end{lemma}
\begin{proof}
Call a cycle through $x$ of length at least eight long.
Suppose an induced long cycle starts the ear construction.
We prove that each current $F$ is series-parallel, that is, has
no $K_4$ minor,
and its edges are covered by induced long cycles.
By~\eqref{eq:rootinc} non-roots have degree at least three,
with those of degree three independent.

\subsubsection{Series-parallel graphs}
In series-parallel $F$, each component outside a 2-connected
subgraph $B$ has just two neighbors there. Indeed any three vertices
of $B$ lie in disjoint pairwise adjacent connected sets. Split
a common cycle into three segments. If none exists take a fan of
two paths from the third vertex to a cycle through the others.
Their ends lie inside opposite arcs. Use the fan minus its ends
and split the cycle into two segments each containing an end and
a prescribed vertex.

For $B$ a cycle call these components with their incident edges,
and the chords, bridges. Their ends cannot alternate. An ear on
$B$ preserves the series-parallel property unless it alternates
with a bridge. Indeed replacing bridges and ear by edges gives an
outerplanar graph. Each bridge with its ends joined is a minor of
$F$. Gluing along an edge preserves exclusion of $K_4$ minors. Two
branch sets avoiding the joint must lie on one side and the common
edge replaces any use of the other side.

If $N+pq$ is 2-connected and series-parallel, $N$ is built from
edges by series and parallel compositions with terminals $p,q$
by~\cite[Lemma 3.1]{NRsp}, allowing $pq$ in parallel.
Suppose its internal vertices are non-roots in $H$ with all further
edges going to one outside vertex $z$. For each subnetwork with
$m$ edges and internal set $I$ put
$f=2m-5|I|+2|I\cap N_H(z)|>0$ by~\eqref{eq:rootinc}.
Then $f\le2$ and apart from a single edge only one or two paths
of length two with middle vertices seeing $z$ can occur.
Indeed in series $f=f_1+f_2-5+2\mathbf1_{wz\in E(H)}$ at the joint
$w$. By induction $w$ sees $z$, so both factors are edges by
bipartiteness. Parallel factors must be two-edge paths by simplicity
and parity, at most two by exclusion of $K_{3,3}$.
Taking $z=y$ and an edge at $x$ as $pq$ shows $H-y$ cannot be
series-parallel.

In series-parallel $F$ take a 2-connected $B$ containing $x$. Each component
$Q$ of $F-B$ sees $J-V(F)$ since its two neighbors in $B$ do not
separate $J$. Hence a degree-two vertex $w\ne x$ in $B$ incident
with no omitted edge of $F[V(B)]$ is good in $B$, continuing to $y$
directly or through such a $Q$. Suppose $w$ becomes bad on adding
to $B$ a new ear with ends other than $w$ or a single vertex.
Only a single new vertex $z$ can block every such continuation.
Each $Q$ seeing $w$ sees only $z$ outside $F$. With its edges to
$B$ it is a network as above since joining its ends gives a
2-connected minor of $F$. Thus $Q$ is one degree-three vertex.
Consequently
\begin{equation}\label{ten:rescue}
 D_B(w)+\epsilon\subseteq D_{F+z}(z),\qquad
 \epsilon=1\text{ for opposite parts},\quad 2\text{ for the same part}.
\end{equation}
Indeed in opposite parts $wz$ must be present. In the same part $w$
needs such a $Q$ by minimum degree, hence at least two since $w$ cannot
have degree three.

\subsubsection{A long cycle and an ear}\label{ten:oneear}
Take $x,p,q$ in order on a long cycle, with arc lengths $a,b,c$
where $a\ge0$, $b,c\ge1$. Join $p,q$ by a path of length $l\ge2$.
Assume this theta graph is induced in $F$, or the cycle is induced
and the path is the new ear, allowing additional edges at a single
new vertex. In either case we allow omitted edges $xw$ with
$D_F(w)=\{1\}$. We claim
\begin{align}
 a>0&\quad\Longrightarrow\quad b=l\in\{2,3\},\label{ten:onea}\\
 a=0&\quad\Longrightarrow\quad b\equiv c\equiv l\pmod{10}
   \text{ or two of }b,c,l\text{ are both 2 or both 3.}\label{ten:oneb}
\end{align}

First take an old theta or a new ear of length at least three.
Every degree-two vertex other than $x$ is good by the preceding
argument, except possibly in the latter case at an omitted $xw$.
When $a=0$ or $w$ is off the $b$-arm, it remains good since
the two old lengths coincide and only one more occurs.

For $a>0$ put $d=|a-c|_{10}$ and $j=|l|_{10}$. On the $b$-arm
use initial sets $\{a,c+l\},\{c,a+l\}$. If $d+j\le4$ the centers
coincide and the radii sum to $\max(d,j)$, by taking half the sum
and half the absolute difference of $d,j$. For $d+j\ge6$ the longer
difference wraps around, moving one center by five and replacing its
radius by five minus that radius. Hence for $b\ge2$, unless
$d=j\in\{0,5\}$, by~\eqref{ten:seg}
\[
                 d+j\le4,\qquad b+\max(d,j)\le6 .
\]
The same applies with $l,b$ exchanged.

To justify this on the $b$-arm with an omitted $xw$ ending inside it,
if $b\ge11$ each internal position modulo five occurs twice five
apart. All four lengths differ by five between occurrences so the
two old lengths cannot both be one in each. Hence the four fit at
every position. If $b\le10$ both arcs from $x$ to $w$ have length
at least eleven, so $a$ or $c$ is at least six. On this segment
\eqref{ten:seg} forces $b\equiv l$, since otherwise the far end
has two lengths via the $b,l$ arms. As $b+l$ is not forbidden,
$b\not\equiv0,5$. Applying the bound to $l$ gives $l+|b|_{10}\le6$,
so $l=b\in\{2,3\}$.

For $b,l\ge2$ the exception requires $l\ge10$ or $d=j=5$.
Interchanging arms forces another exception, giving forbidden
$b+l\equiv0$. Thus $b,l\le6$, neither equals six and $b+l\le6$.
For $b=1$ the bound on $l$ gives $l=3,5$. For unequal arms the
possibilities up to order are $(2,4),(1,3),(1,5)$. Take $a\ge c$,
so $a\ge2$. Write $h=|b-l|/2$, $p_0=(b+l)/2$. On the $a$-arc
\eqref{ten:seg} gives $a+h+|c+p_0|_{10}\le6$, so $a\le5$.
For $c+p_0\le5$ the left side is $a+c+\max(b,l)\ge8$ and
otherwise at least $10-\min(b,l)\ge8$.

For $a=0$ take a longest arm $d$ and the others $i,j$. If $i,j$
are incongruent, \eqref{ten:seg} gives $d\le5$ and hence
$d+\max(i,j)\le6$, impossible. If only $d$ differs modulo ten,
apply it to the longer of $i,j$, of length at least two by simplicity.
Thus both are at most five, so equal and $2i\le6$ as claimed.

Now suppose a single vertex $z$ is added. Since $z$ is good, choose
representatives $A,B,C$ of $a,b,c$ such that
\[
  A, C, A+B, C+B\quad(a>0),\qquad 0,B,C\quad(a=0,\ A=0)
\]
lie in an interval of length four. Indeed adding one gives lengths
to $z$ and directed differences in $[-4,4]$ are unique.
Putting $m=(A+B+C)/2$, symmetry or the pair $B,C$ gives lengths
$m+1\pm s$ to $z$ for some $0\le s\le2$.

Cycle vertices other than $x$ at positions $m\pm3$ modulo ten
have these two distinct arc residues, excluding omitted edges.
They stay good since otherwise~\eqref{ten:rescue} gives, after
subtracting $m+1$, the residues $\pm s$ and either $\pm3$ for
$s=1$ or $1\pm3$ for $s=0,2$, in no triple. Thus they cannot
admit $m\pm1$.

For $a>0$ reverse so $d=A-C\ge0$, thus $d+|B|\le4$. If $b\ge6$
take the vertex $3+(B-d)/2\in[1,5]$ steps after $p$, at position
$m+3$. Going via $z$ both ways gives $m+5-d,m+d-1$, one of
them $m\pm1$ for $d=0,2,4$. For $b=4$ we have $B=4,d=0$.
Take $a\ge2$. At position $a-1\equiv m-3$ replacing the four
steps on the other arc by two gives $m+1$, again impossible.

For $a=0$ assume $b,c\ge4$ and $B,C$ not both two. On the $b$-arm
position $i$ admits also $b+2-i\equiv2m-i+2-C$. If $C=-4$ take
$i=m+7\in[3,5]$ since $B\le0$, $b\ge6$. For $C=4$ use $i=9,10,1$
for $B=0,2,4$, valid since $b\ge10,12,4$ respectively.
Thus exclude $\pm4$ also for $B$ by symmetry. Otherwise choose
$C\in\{-2,0\}$ and $i=m+3\in[1,4]$ since $b\ge8$. Each time
$i\equiv m\pm3$ and the extra length is $m\pm1$, proving both rules.

\subsubsection{Adding the next ear}
Assume $F$ satisfies the induction hypothesis. Every edge $e=uv$
serving as a chord of any cycle of $F$ satisfies
\begin{equation}\label{ten:chord}
                         e=xw,\qquad D_F(w)=\{1\}.
\end{equation}
Take an induced long cycle containing $e$. A bridge joins $u,v$.
Otherwise on the other arc take the last vertex from $u$ among its
successor and the other ends of bridges starting at $u$.
Nonalternation makes it separate $u,v$ in $F-e$, impossible.
A shortest path in the bridge gives an induced theta, so the rules
force $e=xw$ with the two other arms congruent to one and of length
at least eleven. Their interiors lie in distinct components of
$F-\{x,w\}$. For any $xw$-path forming an induced cycle with $e$,
use the arm in another component and~\eqref{ten:oneb}. Otherwise
a chord $xw'$ allows induction on path length for all chord edges
at once. The prefix to $w'$ and the shorter path using $xw'$ both
have length congruent to one.

A single new vertex $z$ cannot see three vertices on a long cycle, even
with chords. By~\eqref{ten:onea} two neighbors besides $x$ are
two steps apart on the arc avoiding $x$. If $z$ sees $x$ too,
\eqref{ten:oneb} puts both at distance two from $x$ or, for cycle
length congruent to four, at positions congruent to two. Neither
is possible.

Use induced long cycles for the following reduction. Let $u,v$
be the ear ends, choosing two neighbors of a single new vertex.
We reduce to $u,v$ internal to distinct arms of an old theta $T$
containing a long cycle. Indeed suppose a long cycle through $u$
misses $v$ and its bridge through $v$ misses $u$. Join the bridge
ends through $v$ inside it, possible by 2-connectivity on joining
the ends. Otherwise $u,v$ lie on a common long cycle. This is clear
if one is $x$. Else take a $uv$-path avoiding $x$ and a long cycle
containing its first edge. If $v$ lies outside, its bridge sees $u$
and the last vertex where the path leaves this cycle. Thus every
long cycle through $v$ uses both contacts to reach $x$ and return.

For three neighbors of $z$ apply this to every pair. Unless we
have $T$, a long cycle through two neighbors other than $x$ misses
the third. Its bridge must attach at both, so every long cycle
through the third contains all three, impossible.
For just two ends on a long cycle an alternating bridge gives $T$.
Otherwise the step preserves the series-parallel property. To cover
the ear when $u,v\ne x$ replace the equal arc by~\eqref{ten:onea}.
When $u=x$ use the longer old arm unless one is an edge, in which
case use the edge and the new ear of length at least eleven
by~\eqref{ten:oneb}. Without an edge, if the ear is shorter than both
old arms all lengths are congruent and the old arms have length at
least twelve. Otherwise the new cycle is at least as long as the old.
The new cycles are induced.

\subsubsection{An ear across two arms}
Each omitted edge on $T$ is a chord of a cycle in $T$, so both
rules apply by~\eqref{ten:chord}. Thus either $x$ is a branch
vertex with all arms congruent or two arms have equal length
two or three and $x$ lies on the remaining arm. Let $l$ be the
ear length.

On a long cycle $C$ of length $2h$ in $T$ we seek an internal
vertex $w\ne u,v$ of an arm, $h-2$ steps from $x$, such that
the opposite arc length can be increased by two or four modulo
ten. Then $w$ becomes bad since $h\pm2$ force the triple centered
at $h$ and exclude omitted edges. Thus $l=2$ and either $w$ sees
$z$ or at least two vertices $r$ outside $T$ see just $w,z$ and
some $w'$ in $T$ by the proof of~\eqref{ten:rescue}.

Here $w'$ lies on the same arm as $w$, else $F$ has a $K_4$
subdivision. For $w'\ne x$ apply~\eqref{ten:onea} to $C$ with
$wrw'$. Replace the two steps from $w$ to $w'$ avoiding $x$
by $wrw'$. For $w'=x$ replace the initial $h-2$ steps by $xrw$.
The new cycle has length $2h$ or $h+4$, both at least eight.

Suppose the arms containing $u,v$ form such a $C$. We need only
obtain the increase with the initial $h-2$ steps internally avoiding
$u,v$. Indeed $w$ cannot see $z$ and every replacement through $r$
must remove $u$ or $v$, since three neighbors on a long cycle are
impossible. Thus $w'$ is two steps after $w$, with midpoint $u$
or $v$. This midpoint and two vertices $r$ see $w,w',z$, a $K_{3,3}$.

Write the cyclic order $x,u,p,v,q$ with successive distances
$s,a,b,c,t$, where $p,q$ are branch vertices, allowing $s=0$ or
$t=0$. Write $R$ for the third arm length. We arrange that
\[
   R\equiv b+c,\qquad l\equiv a+b,\qquad b\le2,\qquad
   \max(s,t)>h-2 .
\]
Then take $w$ on the longer of the segments of lengths $s,t$.
Replace the $a+b+c$ steps from $u$ to $q$ on the opposite arc by
the ear to $v$, the $b$ steps back to $p$ and the third arm,
or reverse this route. The gain is $2b$ modulo ten.

If $x$ is a branch vertex take $q=x$ and $s+a\ge b+c$, so
$R\equiv b+c$. By~\eqref{ten:onea}, $l=a+b\in\{2,3\}$.
In a tie take $a=1$, so always $s>h-2$.
Otherwise $R=b+c\in\{2,3\}$. For $x=u$, after reversing if needed,
\eqref{ten:oneb} gives $l\equiv a+b$. When all three lengths are
congruent take $t\ge a$, so $t>h-2$. Otherwise $l=a+b\le3$ and
$t\ge2h-5>h-2$. For $x\ne u,v$ we have $l=a+b\in\{2,3\}$.
The first ear vertex after $u$ admits $s+1,s+2l-1,s+2l-1+2c$
by going directly or via $p$ to $v$ using the $b$ steps or the
third arm and $c$ steps. Goodness forces $l=2,c=1$, so $s+t=2h-3$
and $\max(s,t)>h-2$.

It remains that $u,v$ lie on two equal short arms, as follows
also when $x$ is a branch vertex since their lengths sum to less
than eight and are congruent. Take the remaining arm and that of
$u$ for $C$. The remaining arm has length at least $2h-3$.
Choose $w$ on its longer side from $x$. Go along this arm to a
branch vertex, starting there if possible. From there reach either
ear end directly or via the other short arm. The two lengths differ
by twice the distance of that end from the other branch vertex,
thus by two or four. Hence~\eqref{ten:seg} gives $l\le4$. The detour
between branch vertices via $u$, the ear and $v$ gains two or four steps,
since the gain is even and differs from $l$ by at most one.
Hence $l=2$. If $w$ sees $z$ use $w,u$ as ear ends, returning to
the preceding case. Otherwise replace a segment by the path through
$r$ as above. The segment is on the remaining arm, since a detour
via a short arm to reach $w$ takes at least three steps.
Both short arms remain, with $r,u$ on distinct arms forming a long
cycle. Taking these as ear ends again gives the preceding case.
This proves the induction, contradicting the property of $H-y$.
\end{proof}

\subsection{A path bound for moduli ten and twelve}\label{aux:bounds}\label{sec:tenshort}\label{aux:last}
Write $W$ for $K_{4,4}$ minus a perfect matching and one further edge.
For bipartite graphs we use the condition
\begin{quote}
$(*)$ \quad If three vertices in one part have two common neighbors,
then at most three vertices see at least two of the three.
\end{quote}

\begin{lemma}\label{ten:short}\label{lem:xii-low}\label{lem:xii-high}
Let $x,y$ be nonadjacent in $H$ with $J=H+xy$ 2-connected.
Suppose $H-y$ is bipartite and $e(H)>\lambda(|H|-2)$.
\begin{enumerate}
\item For $(k,\lambda)=(12,3)$ suppose $H$ is $K_{4,4}$-free.
For some edge at $y$, the lengths of the $xy$-paths ending with
that edge lie in no triple.
\item For $(k,\lambda)=(10,5/2),(12,2)$ suppose $H$ is bipartite
and $K_{3,3}$-free. For $k=10$ exclude forbidden cycles in
$H-\{x,y\}$. For $k=12$ suppose $H$ satisfies $(*)$ and contains
neither $W$ nor a forbidden cycle. Then the lengths of the
$xy$-paths in $H$ lie in no triple.
\end{enumerate}
\end{lemma}

Condition $(*)$ is inherited by subgraphs. Take a smallest
counterexample for a fixed pair $(k,\lambda)$. By
Section~\ref{r31:pickroots}, $J$ is 3-connected and for every
nonempty set $S$ of non-roots
\begin{equation}\label{eq:xii-low}
 i_H(S)>\lambda|S|.
\end{equation}
In particular non-roots have degree at least three, at least four
if $\lambda=3$. For $k=10$ those of degree three are independent. The
roots have degree at least two, with $d_H(x)>\lambda$ whenever a neighbor
of $x$ misses $y$. By Lemma~\ref{ten:long} for $k=10$ and the
contraction argument before Lemma~\ref{r30:tailtree}, the edges
at $x$ lie on short cycles. We use Section~\ref{sm:layer} with $b=2$.
Bad vertices have degree greater than $\lambda$ in the current graph.

\subsubsection{Four columns}
For $\lambda=2$ we need the following consequence of the exclusions.

\begin{lemma}\label{r21:fourneigh}
Let $D$ consist of four vertices in one part. At most three opposite vertices see at least three vertices of
$D$. Suppose three opposite vertices each see at least three vertices of $D$, all see $z\in D$ and a fourth
sees at least two vertices of $D-\{z\}$. Then two of the first three have the same neighborhood in $D$, a
triple $D'$. The remaining one sees precisely two vertices of $D'$ and every vertex outside the first three
sees at most one vertex of $D'$.
\end{lemma}
\begin{proof}
Indeed given four such vertices choose a triple of $D$ in each neighborhood. If distinct, these give
$K_{4,4}$ minus a perfect matching, containing $W$. If two coincide the others each see at least two vertices
of this triple, contrary to $(*)$.

For the second assertion choose a triple containing $z$ in each of the first three neighborhoods. If distinct
they omit precisely $D-\{z\}$. Let the fourth miss $z$ and at most one other vertex to obtain $W$. If one of
the first three sees all of $D$, the other two cannot choose identical triples by the absence of $K_{3,3}$.
Thus the first can choose the remaining triple, again a contradiction. Hence $D'$ exists as stated. The third
vertex sees precisely two vertices of $D'$ by the absence of $K_{3,3}$. By $(*)$ each further vertex sees at
most one vertex of $D'$.
\end{proof}

\begin{lemma}\label{lem:xii-standard}
No graph $F$ in the ear construction can have just four columns
$x,a,b,c$ and an 8-cycle $xparbscqx$ with $p,q$ bad.
\end{lemma}
\begin{proof}
In case (1), $p,q$ see all four columns. Thus each column besides
$x$ admits lengths two and six. Every row sees two of $\{a,b,c\}$
or is a row outside the cycle seeing $x$ and one of these columns.
Thus every row admits lengths three and seven by
Section~\ref{sec:small12}. Those seeing $x$ are bad and see all
four columns. By Lemma~\ref{r30:tailtree}, $x$ gains no neighbor.
Since $p$ misses $y$, we have at least four such rows, a contradiction.

We may therefore assume (2).

Continue the ear construction, adding $y$ last. It too has at least
two old neighbors and is good by assumption. All non-roots have
degree at least three, and for $k=10$ those of degree three are
independent by the strict inequality for pairs. Each 10-cycle used
when $k=10$ will avoid both roots.

First let $D(b)=\{2,4\}$ in Lemma~\ref{r21:fourcols}. Use
\eqref{r21:groups} until the first departure from the table.
If the table persists to the end, choose $i$ with $y$ outside
$R_i\cup\{h_i\}$, possible since $m\ge2$. Then $R_i$ is empty
since its vertices would have degree two. This leaves $d_H(h_i)\le2$. Thus a departure
occurs and $L$ is then empty.

Suppose $m\ge3$. For $k=12$, $(*)$ on $x,b,h_i$ gives $|P_i|=1$.
Adding a row seeing $h_i,h_j$ makes $h_i$ bad and $R_i$ empty as
shown after~\eqref{r21:groups}. Then $d_H(h_i)\le |P_i|+1$,
impossible for $k=12$ and also for $k=10$ since $h_i$ sees $p_i$
of degree three. Adding a column $g$ using $R_i$ makes $h_i$ bad
and uses all of $R_i$, with $|R_i|\le2$. Since $d_H(h_i)\ge3$
and even $d_H(h_i)\ge4$ for $k=10$, we have $|R_i|=2$ and both
rows are bad. For $k=10$ put $S=P_i\cup R_i\cup\{h_i\}$. Then
$i_H(S)=3(|S|-1)\le5|S|/2$, a contradiction.

For $k=12$ the column $g$ uses no other group by $(*)$ on $b,h_i,g$.
Now $b$ is bad or in layer 2. By~\eqref{ten:seg} until layer 5
appears we can only add rows at $b,h_j$ in unused groups or repeat
the preceding argument with another group. Two columns $g,g'$ using
$v\in R_i,v'\in R_j$ in different groups cannot have a common new
neighbor, since for $\ell\notin\{i,j\}$ the path
$gvh_ip_ixp_\ell h_\ell u_\ell bv'g'$ has length ten.
Thus $g$ has degree two and must be $y$, leaving an unused group
with a row of degree two, again impossible.

We return to four columns. For $m=2$, if the first departure added
a row, include it. If it added a column, consider the graph just
before this addition. Put $A=\{a,b,c\}$ and let $P,R$ be the rows
of types I and II in Lemma~\ref{r21:fourcols}. Thus all rows belong
to $P\cup R$, all of $P$ are bad and good vertices among $a,c$ and
$R$ lie in layers 2 and 3, respectively.

Suppose all members of $P$ see just $a,c$ in $A$.
Then $P=\{p,q\}$ and $D(b)=\{4,6\}$. Until the next column
is added \eqref{ten:seg} allows only new rows in $R$, since the
bounds from $b$ to $x$ and layers 2 and 3 are zero, two and three.
Such a column must occur since $p$ misses $y$ and $d_H(x)\ge3$.
The next column $g$ sees $i,j\in R$ or lies on an ear $igub$ with
$i\in R$. In the first case use $xqcpaigjb$ if $j$ sees $b$,
interchanging $a,c$ if necessary, and $xpaigjcsb$ if neither sees
$b$. In the second case take $xqcpaigub$. Thus $b$ is bad or in layer
4. Extending the lengths three and seven to $i$ puts $g$ in layer 4
and $u$, if present, in layer 5. By Lemma~\ref{r30:tailtree},
or directly if we have reached $y$, we have $N_H(x)=P$, impossible
since $p$ misses $y$.

We may therefore choose different pairs $ab,bc$ seen by two members
$p,q$ of $P$, relabeling if necessary. All three columns in $A$
admit lengths two and six, possibly only after the first extra column
in the departure above. A good vertex there lies in layer 2.
Each row seeing at least two vertices of $A$ but not $x$ belongs
to $R$, including all later such additions. If good it lies in layer 3.
By~\eqref{ten:seg}, up to the first appearance of layer 6 we can
otherwise only add columns $g$ in layer 4 with sets $I_g\subseteq R$
of at least two old neighbors, and rows in layer 5 seeing two or more
such columns.

These sets $I_g$ decrease by inclusion. Indeed any $u\in R-I_g$ is
bad once both $u,g$ occur, so cannot be added later or used by a
later column. Take distinct $i,j\in I_g$, and put $A_v=N(v)\cap A$.
If $A_i\cup A_j=A$, the path $igj$ in a suitable order links any
prescribed pair in $A$. Assuming $u$ sees $c$, up to interchanging
$a,c$, use $xpaigjbqcu$ to give length nine besides three and seven.
For $A_i=A_j=ac$ use $xpaigjcqbu$ if $u$ sees $b$, and
$xpbqcigjau$ otherwise. For $A_i=A_j=ab$ the first path works
when $u$ sees $c$. Otherwise take another neighbor $w\ne q$ of $c$.
According as $w$ sees $a$ or $b$ use $xqcwaigjbu$ or $xqcwbigjau$.
The case $bc$ is symmetric.

Thus all new columns share two rows $i,j$ and a row in layer 5 has
just two old neighbors, since three would give $K_{3,3}$. For $k=12$
there is at most one such row. Indeed $i,j$ share also $d\in A$.
For at least three new columns apply $(*)$ to $i,j$ and the first
row of layer 5. For just two columns $g,h$ apply it to $g,h,d$.

For $k=10$ two new columns $g,h$ other than $y$ cannot share three
rows of $R$. Among three choose two seeing $a,c$ respectively, since
three cannot all see $ab$ or all see $bc$. Use $iapbqcj$ for these
two and four steps via $g$, the third row and $h$. Thus if a row
of layer 5 sees $g,h$ with $h$ later, then $|I_h|=2$.
Apply Lemma~\ref{r30:tailtree} just after the first new column,
when all good vertices besides $x$ lie in layers 2 to 4. Unless
the new row is $y$, it and $h$ have degree three, a contradiction.
Hence layer 6 is impossible for either modulus.

For $k=12$ count two edges at each row and extra column when added,
including $y$, treating the initial rows likewise. Above $2(|H|-4)$
the excess is at most $|P|$ plus the numbers of rows seeing all of
$A$ and of $g$ with $|I_g|=3$. Indeed $|P|,|I_g|\le3$ by
Lemma~\ref{r21:fourneigh} applied to $A$ and $x$ or $g$. By $(*)$ on
$A$ at most one row sees all of $A$, since four rows see at least
two. If $|I_g|=3$, Lemma~\ref{r21:fourneigh} gives two of its rows
using the same pair in $A$, with no other row seeing this pair.
In particular no row sees all of $A$. A second such column uses the
same triple $I_g$ by nesting. Then the two rows see four common columns
and the third sees the two new ones, contrary to $(*)$ on these
three rows. Thus the excess is at most four.

For $k=10$ assign $2d-5$ to each row or new column, with $d$ the
number of edges counted at its addition, including $y$. For any rows
$I$ seeing at least two of $A$ and sharing a column outside $A$,
\[
 \sum_{i\in I}(2|A_i|-3)=\sum_{i\in I}\binom{|A_i|}{2}\le6
\]
by the absence of $K_{3,3}$. Thus $P$ contributes at most six and
$R$ at most two, as at most two rows see all of $A$. The first new
column $g$ with $|I_g|\ge3$ and its rows together contribute at
most one by the same sum. Thus together with all of $R$ they give
at most three. By nesting a second such column can only be $y$.
It sees at most three of those rows since among four, three see a
common member of $A$. This adds at most one and every remaining
term is negative. Thus $2e(H)-5(|H|-4)\le10$, contradicting
\eqref{r31:rootdensity} as in the case $k=12$.
\end{proof}

\subsubsection{The first cycle of length at least eight}
\begin{lemma}\label{r22:firstcycle}
Let $F_0,F$ be the graphs just before and after the first cycle of
length at least eight appears. The new ear has length $d\le4$,
putting $d=2$ for a single new vertex. If $F$ contains such a cycle
through $x$, it contains an 8-cycle through $x$.
\end{lemma}
\begin{proof}
Each such cycle consists of the ear and an old path $U$.
If the two ends have singleton length sets from $x$ in $F_0$, they
are $x,u$ with all $xu$-paths of length two or three by
Lemma~\ref{sm:equal}. For $d=2$ the cycle is too short. For
$d\ge3$ the first ear edge lies on a short cycle using the whole
ear, so again $e(U)+d\le6$, impossible.

Otherwise~\eqref{ten:seg} gives $d\le5$. Equality requires a
singleton end $u$ and another end $v$ of radius one with the same
center. If $u=x$, the old lengths to $v$ include residues $1,-1$.
By Lemma~\ref{lem:xii-six} this requires $k=10$ and gives an old
10-cycle. Otherwise all $xu$-paths have length $l=2,3$. Take two
disjoint except at their ends, the first ending in $vu$. Indeed
$v$ is opposite $u$, so use $K_{2,m}$ or an edge at $v$ and one in
another star in Lemma~\ref{sm:equal}, as a unique star has a center
separating $F_0$. Some internal vertex of the second path has degree
two in $F$. At distance $i$ from $x$ on it we obtain
$i,2l-i,2l+4-i$ by going directly, via $u$, or replacing $vu$ by the
ear. These give $1,3,7$, $1,5,9$ or $2,4,8$, contradicting goodness.

Suppose $F$ contains a cycle through $x$ of length at least eight
but none of length eight through $x$. The only lengths are ten and
twelve as $\ell=e(U)\le9$. For $\ell\ge8$ only form C of
Lemma~\ref{lem:xii-six} is possible. At least one end segment up
to a common end has length three, going from a leaf via the center
and another leaf to the common end adjacent to the first.
For a 12-cycle we have $\ell=8,9$. Shorten one such segment to an
edge to get a 10-cycle through $x$. This only fails if $\ell=8,d=4$
and $x$ is internal to the segment. Its distances to the ends,
$1,7$ or $2,6$, differ by at least four modulo $k$.
But~\eqref{ten:seg} allows at most two, since the center distance
plus both radii bounds every such difference.

Take a 10-cycle through $x$, so $\ell=10-d$. We record three facts.
\begin{enumerate}
\item For $d\ge3$ the distances along $U$ from $x$ to its ends
are at least two. Otherwise their difference modulo $k$ is at most
$6-d$ by~\eqref{ten:seg}, forcing $k=10,d=3$ and $x$ an end.
The other admits one or three besides seven by the short cycle
through the first ear edge. One gives an old 8-cycle and three
violates~\eqref{ten:seg}.
\item In either direction from $x$ the first vertex admits one and
nine, the next two and eight. If the first edge or first two edges
lie on an old 6-cycle the respective vertex admits five or four,
so is bad.
\item A three-edge subpath of $U$ with adjacent ends contains $x$
internally, or shortening gives an 8-cycle through $x$.
An end $w$ two steps from $x$ cannot see both neighbors of $x$
on $U$. Otherwise the new vertex next to $w$ admits three and seven,
and replacing the first edge of the longer path by three through the
other neighbor and $w$ gives nine.
\end{enumerate}

In A, $\ell=6,d=4$. Write $U=l_0al_1bl_2cl_3$ with part
$\{a,b,c\}$. By (1),(3) we have $x=l_1,b,l_2$ and neither
$l_0,l_3$ sees $b$, so both see $a,c$. For $x=l_1$,
$xbl_2cl_3ax$ makes $l_2$ bad by (2), so it sees $a$.
Now $xal_0,xbl_2al_0cl_3$ violate~\eqref{ten:seg}, and similarly
for $x=l_2$.

For $x=b$, $xl_1al_0cl_2x$ makes $l_1,l_2,a,c$ bad.
Thus $l_1,l_2$ both see all three columns, impossible for
$\lambda=3$ by degree and for $\lambda=2$ by $(*)$.
For $k=10$ any further old vertex $w$ sees say $a$ up to symmetry.
Use $xl_1aw,xl_1cl_2aw$ and nine via $xl_1cl_3$, the ear and $l_0aw$.
Thus $w$ sees all three columns too, giving $K_{3,3}$.
Hence $i_H(\{l_1,l_2,a,c\})=10$, again impossible.

In B, $\ell=6,7$ and $U$ uses both pairs. If two degree-two vertices
with a common neighborhood lie on $U$ and one is internal, the first
or last four vertices lie on a 4-cycle, impossible by (1),(3).
Thus with at least three degree-two vertices necessarily
$U=XPARBQY$, where $X,Y$ see $P,Q$ and $R$ sees $A,B$.
For $x=A,B$, $APXQBRA$ makes $R$ bad although of degree two.
For $x=R$ extend one, five and nine to $A$ by one edge to another
degree-two neighbor of $A,B$.

In C denote the common ends by $A,B$. Every edge except $AB$
lies on an old 6-cycle. For $\ell=8$ take the end segment $wtuA$
above. By (3), $x=t$. The new vertex admits two and eight around
the cycle and six via $B$, another star and $A,w$, impossible.

Hence $\ell=6,7$. If $x=A$ follow $U$ three steps toward a farther
end. If the first step reaches $B$, the third vertex sees $A$,
contrary to (3). Otherwise the first is bad by (2) so is a star
center. The second is an internal leaf, also bad since both steps
lie on an old 6-cycle. Similarly if $x$ is a center with two or
more leaves it sees an internal leaf on $U$, impossible.
Thus $x$ is a leaf seeing $A$ and a center $t$, allowing a single-edge
star. As $t$ is bad and internal, take another leaf $w$.
Off $U$ it is bad of degree two by extending one, five and nine
to $t$ by $tw$, using another star for five. On $U$ it must be
an end two steps from $x$ since it sees just $A,t$, violating (3).
\end{proof}

\begin{lemma}\label{r23:outereight}
In case (2) of Lemma~\ref{ten:short} suppose $d=3,4$ as above
and $C=xparbscqx$ is an 8-cycle with $p,q$ bad.
The components of $J-V(C)$ avoiding $y$ are singletons in one part.
\end{lemma}
\begin{proof}
The old path $U$ of $C$ contains $pxq$, since new vertices are good.
These are components of $F_0-V(U)$ with degrees at least three in
$F_0$. If any exist then only A is possible, with part $S$ of size three.
If both parts occur, vertices outside $S$ see all of $S$, so we
have an adjacent row $t$ and column $w$ in the components.
Then $U$ uses just two vertices of $S$ and has length four.
Up to reversal there are two cases.

If $S=\{x,a,w\}$ and $U=qxpar$, the bad $p$ sees $w$.
The new $c$ admits two and six and $xtwparbsc$ gives eight.
If $S=\{p,q,t\}$ and $U=apxqc$, every outside neighbor of $t$
sees all of $S$, as does $x$ if adjacent to $t$. Thus $t$ sees
one of $a,c$, say $a$, by degree and exclusion of $K_{3,3}$.
The new $r$ admits three and five and $xpatwqcsbr$ gives nine.
Both contradict goodness.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ten:short}]
First suppose $F=H-y$ has circumference at most six.
In case (1) every vertex except possibly $x$ has degree at least
three in $F$. Hence only A is possible and one part has size
three. In the other part, of size $s$, all non-roots see the
three vertices and $y$, so $s\le4$ by exclusion of $K_{4,4}$.
Then $e(H)\le3s+s+2\le3(|H|-2)$, impossible.

In case (2) each part of $H$ has size at least five.
Indeed let one part have size $2\le m\le4$ and sum over degrees $d$
in the other. For $k=10$ we have
\[
  5(m-2)<\sum (2d-5)\le\sum\binom d3\le 2\binom m3 ,
\]
a contradiction. For $k=12$ we have $\sum(d-2)\le2(m-2)$.
Indeed for $m=3$ at most two vertices have degree three. For $m=4$
at most three have degree at least three by Lemma~\ref{r21:fourneigh},
and if there are three at most one has degree four by exclusion of
$K_{3,3}$. Again this contradicts the edge bound.

Thus A is impossible. In B degree-two non-roots in opposite parts
must both see $y$. In C take a star avoiding $x$. A single edge
is impossible for the same reason. Its leaves see $y$ and the
same common end, so by exclusion of $K_{3,3}$ there are just two.
Its center misses $y$, giving adjacent degree-three non-roots and
excluding $k=10$. For $k=12$ take a leaf other than $x$ from each
of two more stars. These too see $y$ and hence the same common end,
violating $(*)$ on $y$, that end and the first center.

Thus $H-y$ has a cycle of length at least eight.
For case (2) the part-size argument above remains valid.
Let $F_0,F$ now denote the graphs just before and after the first
such cycle appears. The initial cycle is short by the property of
edges at $x$. If $F$ has such a cycle through $x$ choose an 8-cycle
$C=xparbscqx$ by Lemma~\ref{r22:firstcycle}. Otherwise take any
long cycle $C$ in $F$. By Section~\ref{sec:small12},
$C=parbqcsdp$, $x$ sees only $p,q$, the columns on $C$ are bad
and the only new vertex is a row.

Let $F'$ be induced by $C$, $x$ and the components of
$J-(V(C)\cup\{x\})$ avoiding $y$. It lies in $F$ with connected
remainder and is 2-connected by 3-connectivity of $J$. It can
thus be used in the ear construction. If $x\in V(C)$ the cycle
neighbors $p,q$ of $x$ are bad in $F'$, admitting lengths one
and seven, and also three or five for $k=10$ by the property of
edges at $x$.

We show that the included components are singletons in one part.
They retain their degrees, all greater than $\lambda$.
In case (1), each such component has a vertex of degree at most three
in $F_0$ by Lemma~\ref{lem:xii-six} applied to the old path on $C$.
Here $x$ outside $C$ has no neighbor in these components.
Hence a single vertex $v$ was added, the old path has length six,
and all old degrees in the component are at least three.
By the same lemma the component is a single vertex opposite $v$.

In case (2) for an ear of length three or four apply Lemma~\ref{r23:outereight}.
For one new vertex $v$ let $U=C-v$. Suppose some added component
contains a vertex $t$ in the part of $v$. Every neighbor of $t$ outside
$U$ is in that component. By Corollary~\ref{r20:stars}, $F_0$ has form C
and $t$ has two leaves adjacent to $v$, at least one outside $U$.
For $k=10$ this gives adjacent degree-three non-roots, contrary to the
strict inequality for the edges incident with this pair.

Let $k=12$. The leaves are common neighbors of $t,v,A_0$, where
$A_0$ is the common end in the part of $v$. Denote the other common end by $B_0$. Each end of $U$ sees besides $v$ at least one
of $A_0$ or $t$, since ends other than $B_0$ see $A_0$ and $B_0$ sees $t$. By $(*)$ at least one end is a leaf
of $t$.

Write $U$ starting at this leaf as $u_0u_1\ldots u_6$. Then $u_1=A_0$ and $u_4=B_0$, since from $A_0$ avoiding
$B_0$ or from $B_0$ avoiding $A_0$ one can take at most three steps and the common ends admit only lengths one
and three. The other leaf of $t$, say $w$, lies outside $U$. Since $u_6$ sees $A_0,v$, by $(*)$ apart from
$u_0,w,u_6$ the vertices $A_0,v$ have no common neighbors.

In $F[V(C)\cup\{x\}]$ there cannot be two paths from $x$ to either of $u_2,u_3$ differing in length by six.
Otherwise that vertex is bad and misses $v$, so has degree at least three in $F_0$ and must be a star center.
It has a further leaf outside the cycle distinct from $x$ since neither $u_2,u_4$ nor $u_1,u_3$ are opposite
on the cycle. This leaf still has degree two in $F$ since it is in the part of $v$ or sees $A_0$, either of
which excludes adjacency to $v$. But extending both paths by one makes it bad, a contradiction.

If $x$ lies outside, $u_2$ lies in the part of $x$ and admits lengths two and eight. If $x$ is on the cycle,
neither $u_2,u_3$ nor the new vertex $v$ can be next to $x$ on it, forcing $x=u_5$. On the 10-cycle obtained
from $C$ by replacing $vu_0$ with $vwtu_0$ the new vertex $v$ admits lengths two and eight, again a
contradiction.

Thus the components are as claimed.
Suppose first $x\in V(C)$.
By Lemma~\ref{lem:xii-standard} we have more than four columns,
so $F'$ has just four rows and an outside column $w$. By
Lemma~\ref{r22:8rows}, all columns except $x,b$ are bad and $b$
admits lengths four and eight. Hence $b$ is bad or in layer 4.

The rows $r,s$ admit lengths three and seven. For $r$ use $xpar$.
Among $a,c,w$ each sees at least three rows. If one sees both
$p,q$, take such a column $h$ and another $i$ seeing $s$, possible
since every column missing $s$ sees both $p,q$. Use $xphqisbr$
up to interchanging $p,q$. Otherwise all three see $r,s$ and one
of $p,q$, with both used by $pa,qc$. If two see $q$, use
the row order $p,s,q,r$ with one column seeing $p$ then two seeing
$q$, and similarly if two see $p$.

Thus good vertices besides $x$ lie in layers 3 and 4. By
Lemma~\ref{r30:tailtree} no further neighbor of $x$ is possible.
Since $p$ is bad it misses $y$, so $d_{F'}(x)\ge3$. Say $x$ sees $r$.
Then $r,b$ admit additionally lengths one and two and are bad.
Only $x,s$ can see the remainder, contradicting 3-connectivity of $J$.

Finally let $x\notin V(C)$. Again $F'$ has just four rows.
The four bad columns on $C$ see at least three rows each,
excluding case (1) by $K_{4,4}$ and $\lambda=2$ by
Lemma~\ref{r21:fourneigh}. Thus $k=10$. All other columns except
$x$ see a vertex in each of $\{p,q\},\{r,s\}$ and thus admit
two, four, six and eight, so are bad. Good rows lie in
layers 1 and 3 respectively by going either way around $C$.
By Lemma~\ref{r30:tailtree}, $N_H(x)=\{p,q\}$ and
$T=H-V(F')$ is a tree. Hence $y$ sees $p,q$ and is a column.
Since $H$ has at least five rows, root $T$ at $y$ and take a
deepest leaf. It sees at least two old rows, all in one layer
since the path from it to $y$ is fixed. Its distance to $y$
is even and its siblings, also leaves, use the same pair of
rows by the common triple. The parent sees no old column and has
at most two children by the absence of $K_{3,3}$. Hence parent
and leaf have degree three, impossible.
\end{proof}

\subsection{Small bipartite subgraphs for modulus twelve}
Return to the smallest counterexample $B$ in Theorem~\ref{th:xii-bip}
for $t=6$. Write $Z$ for the two-neighbor closure of $F$, $|F|\ge6$.
In the absence of external paths of length $b+1,b+2$, each added
vertex lies at its addition on an external path of length at most $b$
by Section~\ref{common:shortear}. There any two vertices of $Z$ are
joined disjointly to distinct vertices of $F$ in at most $b$ steps
in total, using a trivial path at an end in $F$.

Call a pair good if its path lengths contain a triple.
Suppose $B$ is $K_{3,3}$-free or each pair of vertices of $Z$
in the same part admits four, six or eight in $B[Z]$. For a component of $B-Z$ let $U$ be its set of contacts.
We cannot take a nonempty proper subset $U_1$ of $U$ in one part
such that for each $v\in U-U_1$ paths to all of $U_1$ admit a
common triple depending on $v$. Indeed identify $U_1,U-U_1$ to
$x,y$ as in Lemma~\ref{r20:rootclaim}. This gives $H-y$
bipartite and $e(H)>3(|H|-2)$. A $K_{4,4}$ in $H$ would leave
a $K_{3,4}$ in $B$ on deleting its unique root, and would
also give two contacts violating the path condition by that lemma.
Thus $H$ is $K_{4,4}$-free. Fixing the last edge fixes $v$, leaving the complementary triple
for $xy$-paths, contrary to Lemma~\ref{ten:short}(1).
We refer to this as grouping the contacts in $U_1$.

\begin{lemma}\label{lem:xii-core}
$B$ contains neither $W$ nor $K_{3,3}$.
\end{lemma}
\begin{proof}
Suppose $F=W$ with rows $a,b,c,d$ seeing $CD,B'CD,AB'D,AB'C$
respectively. We may interchange $c,d$ and $C,D$ simultaneously
or exchange parts. On the cycles
\[
                  aDbB'cAdCa,\qquad aDcAdB'bCa
\]
and their symmetric images every pair of rows can be consecutive
in row order, giving two and six. Pairs across $\{a,b\},\{c,d\}$ can
also be opposite, giving four. For $ab,cd$ use $aCdB'b,cDbCd$
and transpose for columns.
Nonadjacent opposite vertices admit three and five on the cycle
and seven via $aCbDcB'dA,aCbDcAdB',cAdB'bDaC$ and symmetry.
Every edge occurs on the first cycle up to symmetry, giving seven.
For $aC,bB',bC,cD$ use the following for three and five.
\[
 \begin{array}{cccc}
 aDbC&bDcB'&bDaC&cB'bD\\
 aDcB'dC&bDcAdB'&bDcAdC&cAdB'bD
 \end{array}
\]
Thus all pairs are good and remain so, extending from an old
neighbor distinct from the target. External lengths five through
ten are impossible. With $b=4$ join any pair in one part of $Z$
via $F$ in four, six or eight steps. Grouping a single contact gives
$Z=V(B)$. Lemma~\ref{r30:starforest} leaves a star forest off $F$,
its leaves seeing at least three vertices in $F$ and isolated
vertices all four opposite ones.

Fix an 8-cycle above. A single-edge component can replace an edge
by three steps in at least four ways since each end misses at most
one opposite vertex. A larger star can replace two steps by four
with at least two choices of midpoint since two ordered leaves
exclude at most two. Two nontrivial components thus give a 12-cycle.
Indeed choose edge-disjoint segments, possible even for two larger
stars since two vertices have at most one common cycle neighbor.
If a larger star is the only nontrivial component, there is an
isolated $z$ in the part of its center since both parts have size
at least six. After replacing $uvw$, replace the other cycle edge
$ut$ at $u$ by $uvzt$.

Otherwise both parts have isolated vertices. Take two edges oriented
from rows to columns around the cycle. Join their row ends and their
column ends through isolated vertices in opposite parts, giving a
10-cycle. A single-edge component can replace at least two of the
remaining six original edges. In its absence another isolated vertex
in each part allows the same operation again. Either gives a 12-cycle.

Now take $F=K_{3,3}$ with parts $X,Y$. Without additions every
remaining component has four or more contacts meeting both parts.
Group by parts using four within parts and one, three and five
across. Thus we may add a column $w$. Every vertex of $Y$ now forms
a good pair with every other vertex, and continues to do so.
Indeed for six to any other column, put two neighbors of $w$
consecutively in row order, one last if $w$ is the end.
External lengths seven through eleven are excluded. With $b=6$
extend the two disjoint paths to $F$ to give four, six or eight
within parts of $Z$. For totals zero or one add four or three,
otherwise one or two according to parity. Grouping a single contact
shows that $Y$ misses $B-Z$, so each member sees a new row.

Take the first new row $z$ seeing $Y$, say at $1$ in $Y=\{1,2,3\}$.
Seeing two would give $W$ on $F,z,w$, since all but one missing edge
form a matching. Hence $z$ sees another old column $v\notin Y$.
The column $v$ sees at most one of $X$, or $F,z,v$ gives $W$ similarly.
When added $v$ thus saw a new row $h$, which in turn saw two
earlier columns $r,s\notin Y$.

At its addition $r$ lay on an external path of length at most six
between members of $X$ since no added row yet saw $Y$.
Distance three or five to either end, preceded by $1zvhr$, gives
seven or nine. Thus $r,s$ each see at least two of $X$.

Let $L$ consist of $F$ and $z,v,h,r,s$. A new row $z'$ seeing
column 2 lies off $L$ and misses $1,3,r,s$ by exclusion of $W$.
Follow $2z'$ then a short external path through $z'$ to an end
other than 2, using at most six steps. First return to $L$ after
$j$ steps. For $j\le4$ the possible ends are $v$ for two,
$z,h$ or an original row for three, and $1,3,r,s,v$ for four.
For lengths $10,9,8$ to the new vertices and $1,3$ use prefixes of
\[
  2a3brhsc1zv,\qquad 2a3brc1zvh,\qquad
  2a3brcshv,\qquad 2a3b1zvhr ,
\]
where $X=\{a,b,c\}$, $c$ sees $r,s$ and $b$ sees $r$.
Interchange $r,s$ as needed or $1,3$ in the first eight steps of
the first path.

For $j\ge5$ and a route of length six it ends in $Y$ and misses $r$,
so close in six steps using $r$ between two rows. To give nine
or seven to a prescribed row $c$ use $2a1zvhrb3c$ with $b$ seeing
$r$, and $2a1zvhrc$ if $c$ sees $r$ or symmetrically $s$.
Otherwise $a,b$ see both and we use $2arhsb1c$.
Each case gives a 12-cycle.
\end{proof}

\subsubsection{External paths}
\begin{lemma}\label{lem:xii-bypass}
Let $F\subseteq B$, $|F|\ge6$. Suppose each outside vertex sees
at most two vertices of $F$ and lies on an external path of length
at most six. Exclude external lengths seven through nine and suppose
neither end at length ten occurs as an end at length five or six.
Join the ends of each external path of length six in an auxiliary
graph on $V(F)$ with components of order at most three.
Then each component of $B-V(F)$ is $K_{2,t}$, $t\ge3$, where the
$t$ vertices have all their neighbors in $F$ in one component of
order three of the auxiliary graph.
\end{lemma}
\begin{proof}
Take a shortest external path $P=v_0\ldots v_l$ longer than six.
Then $l\ge10$. Put $m=\lceil l/2\rceil$ and $b=4$ for $l=10$,
otherwise $b=5,6$ for odd, even $l$ respectively. Shorter external
paths of the same parity from either end have length at most $b$.

Follow a short external path from $v_m$ to a nearer end $w$ in
$k\le3$ steps. From the last internal vertex $v_j$ met on $P$
let $t$ steps remain. Then $|j-m|\le k-t$, or a shortcut in the
first two steps saves at most $m-1<l-b$ edges. If $w\ne v_0$,
$j+t\le m+3<l$, so $j+t\le6$. Similarly $l-j+t\le6$ if $w\ne v_l$.
Both are impossible together, even for $l=10$ by hypothesis.
Thus $w$ is an end of $P$. From the other end, following $P$ to
$v_j$ then continuing to $w$ takes at most $b$ steps. Hence for
the distance $h$ along $P$ from $v_m$ to this other end,
\[
            \lfloor l/2\rfloor\le h\le b+k-2t .
\]
For $k=3$ both directions take three steps to the two ends of $P$.
By parity $l=2m$ and $m$ is odd, and length six excludes $l=10$. Thus $m=7$, with equality both ways giving
$v_5v_{14},v_9v_0$ and a 12-cycle. Consequently $k=2,t=1$ and
$l=11,12$. For eleven equality gives $v_7v_0$ and by reversal
$v_4v_{11}$, hence an external path of length five. For twelve we
may assume $v_5v_{12}$ exists, giving one of length six.

For $l=11$ take both ends as $T$, for $l=12$ their auxiliary
component. By 4-connectivity in $B-T$ take a shortest path
$w_0\ldots w_d$ from $F-T$ to the interior of $P$, ending at $v_i$.
If $d\ge7$, go from $w_7$ along a short external path to a nearer
end in $k\le3$ steps, necessarily reaching $T$. After the last visit
to $w_j$ let $t$ steps remain. Then $|j-7|\le k-t$ by shortestness.
Prepending $w_0\ldots w_j$ gives length six through ten, at most
six since the end in $T$ occurs at length five or six. Thus
$k=3,t=1,j=5$, impossible for the other direction avoiding $w_5$.

Hence $d\le6$. For $l=11$ take $i\le5$. From $v_i$ via $v_7$
we reach the ends in $8-i,11-i$ steps. For $-4\le d-i\le2$
this gives seven through ten. Otherwise $d\ge i+3$, $i\le3$.
Append $i$ steps instead, or four via $v_4$ for $i=1$.
For $l=12$ put $h=\min(i,12-i)$. Then $d+h\notin[6,11]$ since
six contradicts $w_0\notin T$. For $i=d=6$ append $v_6v_5v_{12}$.
If $d+h\le5$, for $d<h$ append the longer segment, otherwise
go via $v_5$ to $v_{12}$ in $6-h$ or $8-h$ steps. Both give six
through eleven. Thus all external paths have length at most six.

A component $Q$ of $B-V(F)$ has minimum degree at least two.
A cycle of length at least six sends four disjoint paths to $F$,
two cycle ends admitting an arc of length at least five, impossible.
Thus 2-connected blocks are $K_{2,t}$ by Lemma~\ref{lem:xii-six}.
In each end-block go from its cut vertex to a degree-two noncut vertex
in three steps, or four if starting in the part of size $t\ge3$.
Each such vertex sees two in $F$, so two end-blocks give external
length at least eight. Thus $Q=K_{2,t}$, with $t=2$ excluded by
$i_B(Q)\le4+8=12$. Any two vertices on the side of size $t$ admit
four steps and see two in $F$. Thus their neighbors in $F$ all lie
in one auxiliary component. Just two would give $K_{3,3}$ using
a further vertex of $Q$.
\end{proof}

\begin{lemma}\label{lem:xii-split}\label{lem:xii-fork}
If rows $a,b$ have at least four common neighbors, at most one other
row sees at least two of them.
\end{lemma}
\begin{proof}
Otherwise take four such columns and rows $c,d$ seeing pairs $P,Q$
respectively, forming $F$. No third neighbor is possible by exclusion
of $K_{3,3}$. Each outside vertex sees at most two vertices of $F$.
Indeed a third gives $K_{3,3}$ except for a column seeing say $a,c,d$.
This too gives $K_{3,3}$ for $P=Q$, otherwise $W$ with $P$ and
one member of $Q-P$.

Within parts we have two, four and six, except possibly six
for $ab$, six for the pair $P$ when $P=Q$ and two for $cd$ when
$P,Q$ are disjoint. For columns use $a,b$ for two and four. For six put
$P$ or $Q$ different from the end pair consecutively in a column
order with the prescribed ends and insert $c$ or $d$ there, $a,b$
elsewhere. For rows use a common neighbor for two, a universal row
for four or $c$ between $a,b$. For six use row orders $cabd,cbda$,
starting the latter with a column of $P-Q$ or changing to $cdba$
when $P=Q$. For $ab$ use $acdb$ if $|P\cap Q|=1$.

Across parts we have three via another universal row. For five go
from $c$ via $a,b$ or from $a$ via $c,b$ or $b,c$ according as
the end lies outside $P$ or in it. For seven from $c$ to $v\notin P$
use $cabd$ if $v\in Q$, putting a column of $P-Q$ first and $Q-v$
just before $d$. Otherwise use $cdab$, first a common column then
another in $Q$. For disjoint $P,Q$ also use seven for adjacent ends.
To end in $P$ from $a$ or $c$ use $adbc$ or $cadb$, placing $d$
between the columns of $Q$.

Hence external lengths seven through nine are excluded. In $Z$ every
added vertex lies on a short external path of length at most six.
We may group contacts since $B$ is $K_{3,3}$-free by
Lemma~\ref{lem:xii-core}.

Suppose a component $L$ remains outside $Z$. Group any contacts in
$\{a,b\}$, or in $P$ if $P=Q$. Indeed the two members of such a
pair admit a common triple to every other vertex, preserved under
extension. For a vertex seeing just the pair use one, three and
five via two and four between them. All other pairs are good when
$P,Q$ meet, and this persists since only the exceptions can give
a new exception, already treated. Grouping a single contact then
suffices.

For disjoint $P,Q$ the remaining exception is $cd$.
If $c,d$ have at most one common neighbor add it first if present.
It makes $cd$ good, with possible exceptions only to $c,d$.
Thus no further addition gives exceptions, since it cannot see
both $c,d$ or a pair across parts. Of at least four contacts one
forms good pairs with all others.

Otherwise add two common neighbors $w,u$ first. From $w$ to $c$
use one, three via $du$, and five via $d$ and four to $c$.
Thus by symmetry only $wu$ remains besides $ab$, admitting two,
six and eight via $c,d$. A vertex seeing just $w,u$ admits one,
three, seven and nine to each. Thus each pair involving a later
vertex is good or admits $j,j+2,j+6,j+8$, by extending one step
from a neighbor different from the target.

An end-block of $L$, or $L$ itself if 2-connected, has at least
three contacts from its interior by 4-connectivity. Choose one
besides $w,u$. To every other contact it admits two lengths differing
by two through $L$. Use Theorem~\ref{m6:th:twopath}(1) with $b=2$ in the block between corresponding
neighbors, or to its cut vertex then continue outside.
The roots are distinct by closure. Only the cut vertex can have degree below three in the block as $\delta(L)\ge3$. This excludes
the four displayed residues. Again group a single contact.

Thus $Z=V(B)$. External length ten requires $cd$ for disjoint $P,Q$
and neither end allows five or six. The auxiliary graph of
Lemma~\ref{lem:xii-bypass} has at most the disjoint edges $ab,P$.
As $B-F$ is nonempty this is impossible.
\end{proof}

\begin{lemma}\label{lem:xii-seven}
The graph $B$ satisfies $(*)$.
\end{lemma}
\begin{proof}
Let $X$ consist of three rows with common neighbors $p,q$.
Let $Y$ be the columns seeing at least two of $X$, and suppose $|Y|\ge4$. All in
$Y-\{p,q\}$ see exactly two. No further row sees $p,q$ by
Lemma~\ref{lem:xii-split} applied to these columns.
If an outside row $z$ sees at least two columns of $Y$, take $r,s$
so it sees two of $p,q,r,s$. For equal pairs seen by $r,s$ in $X$
apply the same lemma to that pair. Otherwise the four rows and
columns give $W$ since $r,s$ miss different rows and $z$ misses
one of $p,q$ with at most one other omission.

Thus $F=B[X\cup Y]$ is closed. From $p$ to any $r\in Y-\{p,q\}$
we have two, four via $q$, and six. For six take a fourth column
$s$ and use $piqjskr$, ordering the rows so $s$ sees $j,k$ and
$r$ sees $k$. To each row we have one, three and five.
For five place the neighbors
of $s$ consecutively in a row order ending there and put $s,q$ in
the gaps. Grouping the contacts in $\{p,q\}$ shows neither has an
outside neighbor, contradicting minimum degree four.
\end{proof}

\subsubsection{Components outside closed sets}
Let $F\subseteq B$, $|F|\ge6$, with closure $Z$.
In each component $Q$ of $B-Z$, $\delta(Q)\ge3$ and
$i_Q(S)>2|S|$ for nonempty $S\subseteq V(Q)$ by~\eqref{t10:i}.
Thus in a 2-connected $Q$ choose any two roots, delete their
joining edge if present and apply Lemma~\ref{ten:short}(2).
We can also use an end-block rooted at its cut vertex and any
interior vertex since incident counts on non-roots are unchanged.

Suppose all pairs in $Z$ admit lengths differing by two or four
in $B[Z]$, except possibly for pairs forming a star forest.
Then $Q$ is 2-connected. Otherwise two end-block interiors
each see at least three vertices of $Z$. Choose distinct contacts,
one from each, forming a nonexceptional pair. This is possible
since otherwise each contact in either set is on at least two
exceptional edges, so all are centers. Fix the contact edges
and a path between cut vertices. By Theorem~\ref{m6:th:twopath}(1) with $b=2$, two lengths differing
by two in the second block combine with those in $B[Z]$ to give
a triple of sums. This leaves only a triple for paths in the first
block, impossible.

In particular if the possible exceptions in $F$ form a matching
with each admitting two steps, the condition persists on enlargement.
Indeed if a new vertex sees just the prescribed end and its mate
use one and three steps. From a 2-connected $Q$ two disjoint
paths to $F$ internally avoiding both cannot end at a pair good in $F$
by Lemma~\ref{ten:short}(2). Nor can the ends admit
$j,j+2,j+6,j+8$ in $F$, since two lengths differing by two
in $Q$ from Theorem~\ref{m6:th:twopath}(1) give all six even sums
on including the connectors.
We shall take four disjoint paths by 4-connectivity.

\subsection{Paths between contacts for moduli eight and ten}\label{r29:eight}
For $t=4,5$ let $B$ be 3-connected and bipartite, with neither
a 4-cycle nor a forbidden cycle. For $t=5$ also suppose vertices
of degree three are independent. Take a closed set $F$, $|F|\ge3$,
writing also $F$ for $B[F]$. In a component $Q$ off $F$, label
each vertex seeing $F$ by its unique neighbor there. Thus
$\delta(Q)\ge2$. Take an end-block $J$ of $Q$ with cut vertex $z$,
calling its vertices except $z$ internal. For 2-connected $Q$ take
$J=Q$ with all vertices internal. Write $A,T$ for the labels inside
and outside the interior. Then $|A|\ge2$, $|A\cup T|\ge3$ by
3-connectivity. Internal vertices of degree two in $J$ are labeled
and have degree three in $B$.

Apply Lemma~\ref{r22:goodall} to $J$ with two roots, marking
only the first and taking the second as terminal root. Recall that
on its $2l$-cycle ($l\ge3$ here) positions $l\pm i$ are degree-two non-roots if
$2i$ is a prescribed difference and $i<l$.
\begin{enumerate}
\item For $t=4$ suppose no two labeled vertices share a neighbor
in $Q$. Any two roots admit lengths differing by two modulo four
if $z$ is among them, $J=Q$ or the girth is at least ten.
Otherwise use differences $\{2,6\}$. The vertices at $l\pm1$
share a neighbor. If one is $z$ use $l-3,l-1$ or $l+1,l+3$
since then $l\ge5$.
\item For $t=5$ any two roots admit at least two residues.
Otherwise use $\{2,4\}$, giving adjacent positions $l-2,l-1$
or $l+1,l+2$ avoiding $z$. Suppose $z$ is a root or $J=Q$.
If at most two residues occur, the differences omit either two or
both four and six modulo ten. In the first case use $\{2\}$ at
$l\pm1$. In the second use $\{4,6\}$, so $l=3$ by adjacency at
$l-3,l-2$, and take $1,5$. Thus two internal degree-two vertices
share a neighbor and admit the same two residues to the terminal
root via both arcs and the fixed continuation.
\end{enumerate}
For distinct $a\in A,b\in A\cup T$ take an internal vertex labeled
$a$ as first root. If $b\in T$ take $z$ as second root with fixed
continuation to $b$ outside the interior, otherwise an internal
vertex labeled $b$. Thus the same differences
occur for paths through $Q$ between the labels.

\begin{theorem}\label{r22:eightcycle}
Every 3-connected bipartite graph has a 4-cycle or a cycle of
length divisible by eight.
\end{theorem}
\begin{proof}
Suppose $B$ is a counterexample and take $t=4$. Number a shortest
cycle $C$ of $B$ cyclically modulo
$2h$, so $h\ge3$ and $4\nmid h$. It is induced and closed by
girth. Use $F=C$. No two labeled vertices share a neighbor in $Q$.
Equal labels give a 4-cycle, distinct ones an 8-cycle via a four-edge
arc if $h=3$, otherwise a cycle of length at most $h+4<2h$.

For $a\in A,b\in A\cup T$ distinct write $d$ for their distance on
$C$. By (1) we have
\[
 d\not\equiv h+2\pmod4
 \qquad\text{unless }h=3,\ J\ne Q,\ b\notin T.
\]
Indeed otherwise arcs differing by four modulo eight combine with
two paths through $Q$ to give all even residues.

For $b\in A$ take $J$ with $b$ and its edges to internal vertices,
rooted at $b$. Alternatively for $b\in T$ take $J$ rooted at $z$.
Mark each internal vertex whose label $a\ne b$ gives
$d\not\equiv h\pmod2$, allowing $b$ to vary over $T$ in the latter
case. Paths from a mark to the root cannot differ by four modulo
eight since the arcs differ by $\pm2$ and we can fix the continuation.
When a mark exists Lemma~\ref{r22:goodall} applies by 2-connectivity
of $J$. Indeed the only possible cut vertex is a unique neighbor of
$b$ in the first construction, necessarily unmarked. Thus positions
$l\pm2$ for difference four give two unmarked degree-two non-roots
joined by a four-edge path.

Every $A$ meets both parities. Otherwise for odd $h$ take $b\in A$.
Every degree-two non-root except possibly $z$ is marked. For
$h\equiv2\pmod4$ the displayed restriction forces two labels in $A$
to differ modulo four and excludes any further label of that parity
in $A\cup T$. A label of the other parity in $T$ then marks every
degree-two non-root.

For $J\ne Q$, $T$ also meets both parities by another end-block.
For even $h$ this again marks every degree-two non-root. For odd
$h$ a mark exists since $|A\cup T|\ge3$. The two resulting degree-two
vertices have labels of the same parity, necessarily the unique
label of that parity in $T$. This gives a 6-cycle, so $h=3$.
But opposite parities across $A,T$ must then be antipodal, so a
common label forces $A=T$ to be a single antipodal pair.

Thus $J=Q$, excluding $h=3$ by the same antipodal condition.
Choose $b$ of a parity occurring at least twice. A mark exists for
either parity of $h$. The four-edge path avoids $b$ since adjacent
labeled vertices give a cycle of length at most $h+3$. Its ends have
labels distinct from $b$ and each other. Hence $2h\le h+6$. For
$h=6$ both labels differ from $b$ by two modulo four by the two
rules. Thus their distance is four, giving a 10-cycle. Hence $h=5$
and both labels have parity opposite to $b$.

Now each parity occurs at least twice and no two labels have distance
three. Even labels at distance two allow only one odd label.
Thus up to rotation the even labels are $0,4$, allowing just $5,9$
and conversely. Each component therefore uses
$\{i,i+1,i+5,i+6\}$ for some $i$ modulo five. Every cycle vertex
sees the outside, so at least three indices occur, including two at
distance two modulo five, say $0,2$. Use the pairs $0,6$ and $2,8$
respectively. Arcs of lengths four and six leave just residues zero
and six for paths through the components. Both occur by (1).
Use six modulo eight in each with the arcs from $0$ to $2$ and $6$
to $8$, a contradiction.
\end{proof}

\subsection{Cycles between consecutive levels}
Let $X,Y$ be consecutive levels of a breadth-first search in a bipartite graph $G$ without forbidden cycles,
with $X$ nearer the root. Group any set of at least two vertices
of $X$ by the branches below their lowest common ancestor. Vertices
in different groups have common tree distance $2H$, the paths in
the tree internally avoiding $X\cup Y$. Thus on the chosen set the
graph joining pairs that admit paths in $G[X\cup Y]$ of length
$-2H$ modulo $2t$ is disconnected.

\begin{lemma}\label{u:layer}\label{all:twoarms}\label{sm:bipcycle}
Let $C$ be a cycle of length $2m$ in $G[X\cup Y]$.
\begin{enumerate}
\item For $t=5,7$ we have $m\le2t-2$ and $m$ cannot be prime greater than $t$.
\item If $C$ has a chord or two nonconsecutive vertices of $C\cap Y$
in the cyclic order on $C\cap Y$ have a common neighbor in $X-V(C)$,
then $m<t$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose $m>t$, as $m=t$ is forbidden. For the first assertion
number the vertices in $C\cap X$ cyclically modulo $m$. Indices
differing by $d\equiv-H\pmod t$, $1\le d<m$, are in one group.
This excludes prime $m$. For $m\ge2t-1$ take $d\le t$. If $d+t<m$,
then $\gcd(m,d,d+t)=1$ since $t$ is prime and $t\nmid m$. Otherwise
$d=t$ or $d=t-1,m=2t-1$, and $\gcd(m,d)=1$. Both alternatives
give just one group.

Given a chord put $C\cap X$ in groups as above. Separate one group
from all other vertices of $C$. By~\cite[Lemma 2]{V} the cycle and
chord give paths between the two sets of lengths $2,4,\ldots,2t$,
necessarily between groups by parity, impossible.

Otherwise write $C=y_0x_1y_1\cdots x_my_0$ and take $z\in X-V(C)$
seeing $y_0,y_j$, where $j,\ell=m-j\ge2$. Group $z$ and the $x_i$.
For $d\equiv-H\pmod t$, $1\le d\le t$, join pairs admitting length
$2d$. Each residue class of indices modulo $g=\gcd(m,d)$ is
connected on $C$, and $z$ reaches classes $0,1,j,j+1$ via its two
neighbors. Write $\sim$ for belonging to a common component.
If $j\ge d$, from $x_r$, $1\le r<d$, go backwards to $y_0$, via
$z$ to $y_j$ and backwards to $x_{j+1-d+r}$. This gives
$r\sim r+j+1$ for all classes, including zero. Similarly $\ell\ge d$
gives step $\ell+1$. If both apply, $\gcd(g,j+1,\ell+1)$ divides
two, so $0\sim1$ suffices.

Take $\ell<d$. If $j\ge d$ use the step above to work modulo
$h=\gcd(g,j+1)$, so $\ell\equiv1\pmod h$ and $\ell\ge h$.
Otherwise put $h=g$. For $d-\ell\le r\le\min(j,d-1)$ join
$x_r$ to $x_{j+d-r}$ via $y_0zy_j$, and $x_{j+1-r}$ to
$x_{1-d+r}$ via $y_jzy_0$, using different arms before and after
$z$. These paths have length $2d$. The range has $\ell$ or
$m-d+1$ terms respectively, at least $h$. Hence every class $i$
satisfies $i\sim j-i$ and $i\sim j+2-i$, giving $i\sim i+2$.
Again $0\sim1$ gives connectivity, a contradiction.
\end{proof}

\subsubsection{A pair of dense levels}
Let $t=5,6$. Suppose a smallest counterexample $B$ in
Theorem~\ref{th:xii-bip} contains no 4-cycle. Put $a=\alpha,b=\beta$.
Each part has at least $1+(t-2)(t-3)$ vertices by counting at distance
two. Thus $n>2b$, giving a vertex of degree at least $t$.
Root a breadth-first search there with levels $V_0,\ldots,V_h$.
For some consecutive $X=V_i,Y=V_{i+1}$,
\begin{equation}\label{joint:layer}
             e(B[X\cup Y])>|X|+(a-1)|Y|.
\end{equation}
Otherwise sum over the pairs, using $|V_1|$ edges for the first,
to get
\[
    e(B)\le an-a-|V_h|-(a-2)|V_1|\le an-\binom{t-1}2\le an-b .
\]

Write $\Theta_{a,b,c}$ for three internally disjoint paths with
common ends, called branch vertices, of lengths $a,b,c$.
Write $S(A)$ for $A$ with each edge $e$ subdivided once at $w_e$.
We shall exclude some such configurations by considering contacts.
For $t=6$ we use the component argument following
Lemma~\ref{lem:xii-seven}.

\subsubsection{Contacts for modulus ten}
Let $t=5$, $G=B$. By~\eqref{t10:i} vertices of degree three are
independent. Use (2) of Section~\ref{r29:eight} with the same notation.
Any internal label and any other label of $Q$ admit at most three
residues in $F$, since there are at least two through $Q$.

If no two labeled internal vertices in any such block
share a neighbor, $Q$ is 2-connected and
\begin{equation}\label{bip30:two}
         |D_F(u,v)|\le2\qquad(u\ne v\text{ contacts of }Q).
\end{equation}
Indeed two end-block interiors each have at least two labels by
3-connectivity. Choose distinct ones and fix a path between the
cut vertices. The two sets of at least three residues sum to all
five of the required parity. In 2-connected $Q$ use the same argument
for paths between labeled vertices and between their labels.

Also suppose $p\in F$ admits at least three residues to every other
vertex of $F$ and sees $Q$. Choose $J$ with a representative of
$p$ outside the interior, unless $J=Q$. Root at $z$ with fixed
continuation to $p$, or the representative in $J=Q$.
Choose the other root with a different internal label. At most two
residues are possible. The two degree-two vertices above give an
external path of length four with distinct labels $u,v$ at its ends
by exclusion of 4-cycles. Both admit the same two residues through
$Q$ to $p$, using a cycle if an end is $p$. Hence
\begin{equation}\label{bip30:union}
          |D_F(p,u)\cup D_F(p,v)|\le3,\qquad D_F(p,p)=\{0\}.
\end{equation}

Suppose $G$ contains $\Theta_{3,3,5}$ with arms $xpqv,xrsv,xabcdv$.
Among rows $x,q,s,b,d$ only $xd,bq,bs$ lack a common neighbor.
The last two admit eight via $bcdvsrxpq$ and symmetry.
The other part is similar. If $x,d$ share a new neighbor $h$,
$v,a$ admit eight via $vqpxhdcba$ and $h$ shares a neighbor with
every old column. Hence up to symmetry this set, including $h$
if present, is closed. Take it for $F$.

From $p$ to $x,q,v,r,s,a,b,c,d$ we have respectively
\[
            157,\ 157,\ 246,\ 248,\ 379,\ 268,\ 357,\ 468,\ 359 ,
\]
writing lengths as digits. Use either arm end or go via the third
arm. To $h$ extend paths to $x$. Also $p$ has degree two in $F$
since $s,b,d$ are reachable in three steps.
But an external path of length four can join only $xd,va,pr,qs$,
each violating~\eqref{bip30:union}. Indeed all other pairs in
one part admit six. For rows use $xabcdvq,xpqvdcb,qvsrxab,qpxabcd,
baxpqvd$ and symmetry and for $h$ use $hxabcdv,hdvsrxp,hdvqpxa,
hxpqvdc$ and symmetry.

\subsubsection{Two configurations for both moduli}\label{r23:subdiv}
Suppose there is a $\Theta_{3,3,3}$ and take a maximum family
of internally disjoint arms $xa_ib_iy$ with these ends, with
union $F$. It is induced and closed. Indeed each nonadjacent
opposite pair admits three and each pair in one part shares
a neighbor. From $a_i$ we have one and five to $x,b_i$, two and
four to $y$, and for $j\ne i$ two, four and six to $a_j$ and
three, five and seven to $b_j$. For the longer lengths go via
$b_i,y,b_l,a_l,x$ for $l\ne i,j$.

For $t=6$ only $x,y$ can lack two lengths differing by two or
four. Thus remaining components are 2-connected and have no good
pair of contacts. For $t=5$ no external path has length four.
Between $a_i,a_j$ this closes six, and between $a_i,y$ preceding
it by $xa_i$ gives $\Theta_{3,3,5}$ with two other arms.
Thus~\eqref{bip30:two} applies since repeated labels at distance
two give a 4-cycle. In either case no remaining component sees
interiors of different arms, contradicting connectivity off $x,y$.

Now take $F=S(K_4)$. To read lengths in a subdivision, replace
each subdivision end by either end of its original edge, removing
that edge. Double the path length between the resulting ends,
allowing zero, and add one per replacement.
Two originals or subdivision vertices of incident edges admit
two, four and six. From $w_{ab}$ to $w_{ac}$ use $a,bc,bdc$, to
$w_{cd}$ use $ac,acbd$ giving four and eight, to $a$ use $a,bca,bcda$
giving one, five and seven, and to $c$ use $ac,adc,adbc$ giving
three, five and seven. Thus $F$ is induced. Only $w_{ab},w_{cd}$
could have a new common neighbor, giving $\Theta_{3,3,3}$ from
$a$ to $w_{cd}$ via $w_{ab},w_{ac},w_{ad}$. Thus $F$ is closed.

For $t=6$ each remaining component is 2-connected. Four contacts
include two originals or three subdivision vertices, giving a good
pair. For $t=5$ an external path of length four must join
$w_{ab},w_{cd}$ up to symmetry. Appending $w_{cd}c$ gives
$\Theta_{3,3,5}$ from $w_{ab}$ to $c$ with two arms via $a,b$.
Thus~\eqref{bip30:two} holds, but $w_{ab}$ needs an outside
neighbor and admits three residues to every vertex except $w_{cd}$.

\subsubsection{A 4-cycle for modulus twelve}\label{ten:girth}
Let $t=6$. Exclude $\Theta_{2,4,4}$ with arms $xoy,xabcy,xa'b'c'y$.
It has no chord by absence of 4-cycles. A new common neighbor
of $b,b'$ gives $S(K_4)$ and one of $a,c'$ or $c,a'$ gives
$\Theta_{3,3,3}$, with ends $x,c'$ in the first case. Thus it is
closed. All pairs admit lengths differing by two or four.
On a 6-cycle only opposite pairs need checking. Use three and
seven for $o,b$ and three and five for $x,c$. On the 8-cycle
only adjacent or opposite pairs need checking. Adjacent pairs
admit five, $a,c'$ four and eight, $b,b'$ four and six.
Take a remaining component seeing $o$, which has degree two
inside. It is 2-connected. From $o$ to $a,c,a',c'$ and from
$x,y$ to $b,b'$ we have two, four and six, leaving at most three
contacts, impossible.

Between the levels in~\eqref{joint:layer} choose a smallest
subgraph with more than $|X|+2|Y|$ edges, writing $X,Y$ for its
parts. Columns in $X$ have degree at least two, rows in $Y$ at
least three. Take a longest path $p_0p_1\ldots$ starting in a
row. For each column seeing $p_0$ other than $p_1$ take its edge
if on the path. Otherwise continue through it to any other neighboring
row, on the path by maximality. Two choices return at distinct
$p_i,p_j$, $i<j$, in $a,a'$ steps by exclusion of 4-cycles.
The three arms from $p_0$ to $p_i$ have lengths $a,i,j-i+a'$.
For $a=1$, Lemma~\ref{u:layer} bounds the sum of the last two
below twelve, so both are five. For $a=2$ the same lemma and
exclusion of $\Theta_{2,4,4}$ force four and six. Hence
$i\in\{4,5,6\}$ and $j+a'=10$. Each pair thus gives one index
in $\{4,5,6\}$ and one in $\{8,9\}$. Three choices are impossible
so there are just two columns besides $p_1$, say $f,g$ respectively.

Put $u=p_0,v=p_{i-a},r=p_8$. Go from $v$ backwards to $u$, via $f$
to $p_i$, then continue on the path. This preserves length and $r$
remains at step eight. The old $a$ steps to $p_i$ give a column
with index $i$, namely $f$ if $a=1$ and $p_{i-1}$ off the new path
otherwise. Thus $v$ has another neighbor $g'$ seeing $r$, as does
$g$ at $u$. Both $g,g'$ avoid the first eight vertices in either
order since at most $f,p_{i-1}$ were exchanged, both corresponding
to the smaller index.

Two internally disjoint $uv$-paths along the original path or via
$p_i$ have lengths $i-a,2a$. For $i=4,5$ these are two and four.
Then $g\ne g'$ by exclusion of 4-cycles, and adding $ugrg'v$
gives $\Theta_{2,4,4}$. For $i=6$ both lengths are four. If
$g=g'$ add $ugv$. Otherwise go from $p_i$ to $r$ along the path
in two steps and via $u,g$ or $v,g'$ in four each, again giving
$\Theta_{2,4,4}$.

\subsubsection{A 4-cycle for modulus ten}\label{t10:g}\label{sec:tenfree}
Return to $t=5$, $G=B$. We exclude $F=S(K_{3,3}-e)$.
Label original rows $a,b,c$, columns $p,q,r$, with $cr$ missing
before subdivision. Include $w_{cr}$ if a common neighbor exists.
Two originals in one class admit eight via the third with distinct
common neighbors. For independent edges $ij,kl$ with $i,k$ rows
and remaining row and column $u,v$, their subdivision vertices
admit eight via $ivul$ or $kvuj$ unless $uv$ is missing.
Here use the rule of Section~\ref{r23:subdiv}. In the exception
take $ij,kl=ap,bq$. A new common neighbor of $w_{ap},w_{bq}$
would give $\Theta_{3,3,5}$ from $a$ to $w_{bq}$ via $w_{ap}$,
via $q$ and via $arb$. Hence $F$ is closed.

Put $w=w_{ap}$. For $i,j=b,c$ in either order take
$pi,aqi,pjqi,aqjpi$ to get four residues to $i$. For the other
subdivision vertices use the following and symmetry.
\[
\begin{array}{c|l}
 aq&a,\ pbq,\ arbq\\
 ar&a,\ pbr,\ aqbr,\ pcqbr\\
 bq&aq,\ arb,\ aqcpb,\ arbpcq\\
 cq&aq,\ pbq,\ arbq,\ aqbpc
\end{array}
\]
Since every nonincident original is reachable in three steps,
$w$ has an outside neighbor. In its component the internal labels
in each end-block therefore lie in $\{w,w_{aq},w_{bp},a,p\}$.
Any two distinct labels in one part admit six, using also $arb$
between $w_{aq},w_{bp}$. Thus~\eqref{bip30:two} holds. But each
triple of these labels containing $w$ has a pair with three residues,
using also $ap,aqbp,arbqcp$ for $a,p$, contradicting 3-connectivity.

Put $J=G[X\cup Y]$ from~\eqref{joint:layer}. Suppose there is a
$\Theta_{4,4,4}$ or $\Theta_{2,4,4}$ with branch vertices $p,q$
in $Y$. Extend the four-edge arms in $G$ to a maximal family
$pa_ib_ic_iq$, $1\le i\le m$, together with $poq$ if present.
Call this union $F$. Thus $m\ge3$ or $o$ occurs.

A new common neighbor of $b_i,b_j$ gives $S(K_4)$ if $o$ occurs
and otherwise closes eight via a third arm. One of $a_i,c_j$,
$i\ne j$, gives from $p$ to $c_j$ three steps via $a_i$ and via
$a_j$, and three via $o$ or five via a third arm. The other pairs
already share a neighbor except possibly $p,q$. Thus $F$ is closed.

An external path of length four between $p,q$ violates maximality.
Between $b_i,b_j$ it gives $S(K_{3,3}-e)$ with a third arm or
closes six via $o$. Between $a_i,c_j$, $i\ne j$, with $o$ present
it gives $\Theta_{3,3,5}$ from $q$ to $a_i$ via $c_i,o,c_j$.
All remaining pairs in one part admit six. Use another arm for
$p,b_i$ or $o,a_i$ or $a_i,c_i$, go via $q$ for $a_i,a_j$, and
use a third arm between $p,q$ for $a_i,c_j$ when $o$ is absent.

Thus~\eqref{bip30:two} holds outside $F$. Take the tree path
from $a_1$ to $o$ if originally present, to $a_2$ otherwise,
using original arms. The path first leaves $F$ since $a_1$
sees only $p,b_1$ there by exclusion of 4-cycles. It returns
at the target or an added vertex as its interior lies above $X$.
But to $o$ we have two, four and six. For $j\ne1$ with $m\ge3$
we have two, six and eight to $a_j$, three, five and seven to
$b_j$ and four, six and ten to $c_j$ via either end or a third arm.
This contradicts~\eqref{bip30:two}.

Suppose a theta in $J$ has a branch vertex $p\in Y$ and arm lengths
$a\le b\le c$. By Lemma~\ref{sm:bipcycle} all pair sums are
in $\{6,8,12,16\}$. For $a=1$ we get $b+c\ge12$, impossible
by the same lemma. For $a=2$, $b+c<10$ leaves only $2,4,4$.
For $a\ge3$ choose the three pair sums in order, discarding
$3,3,3$, $3,3,5$ and $4,4,4$. This gives the eight rows below.

Write $s_i,t_i,z_i$ for the vertices at position $i$ from $p$ on
the three arms, and $q$ for their common end. For vertices $u,v$
in $X$ let $h(u,v)$ be half their tree distance. Let $D_{ij}$ list,
as digits, the residues modulo five of half the path lengths in
the theta graph between vertices $i,j$ of the indicated list.
On one arm take the distance along it and subtract that distance
from either cycle length through the arm. On different arms, say
$s_i,z_j$ internal, use the lengths
\[
          i+j,\quad a+c-i-j,\quad i+b+c-j,\quad a-i+b+j
\]
via either end or the third arm. This gives
\[
\begin{array}{c|c|cccccc}
(a,b,c)&\text{vertices in order}&D_{12}&D_{13}&D_{14}&D_{23}&D_{24}&D_{34}\\\hline
3,3,9  &s_1,z_7,z_5,q       &1234&034&012&01&01&24\\
3,3,13 &s_1,z_1,z_7,z_9     &123&014&0234&03&4&12\\
4,4,8  &s_1,s_3,t_1,z_3     &013&13&024&02&134&024\\
4,4,12 &s_1,z_1,z_{11},z_7  &1234&1234&024&03&03&12\\
4,8,8  &t_1,t_5,z_5,z_1     &124&034&12&013&034&124\\
6,6,6  &s_1,t_5,s_3,t_3     &34&01&024&024&01&13\\
6,6,10 &s_1,s_5,z_1,z_7     &124&123&04&034&12&03\\
8,8,8  &s_1,t_3,z_5,s_7     &124&013&03&24&013&124
\end{array}
\]
In row $6,6,6$ also take $z_3$ as vertex five, giving
$D_{15}=D_{25}=024$ and $D_{35}=D_{45}=13$.

Group the listed vertices by the branches below their lowest common
ancestor. Between groups $h$ has a fixed value $H$. For $d\equiv-H$
modulo five, join $i,j$ if $D_{ij}$ contains $d$. Such pairs lie
in one group since the tree path closes each path in the theta graph
to a cycle. Reading the six columns for each digit gives a connected
graph except for $d=3$ in rows $3,3,9$ and $6,6,6$, with components
$\{1,2,3\},\{4\}$ and $\{1,2\},\{3,4,5\}$ respectively. Indeed in
the latter row the extra vertex joins $1,2$ for $d=2$, connecting
the pairs $14,23$.

For disjoint tree paths of heights $h,h'$ joining two pairs of
listed vertices, two disjoint paths in the theta graph linking
one pair to the other with total length $2l$ give
$h+h'+l\not\equiv0\pmod5$ by forming a cycle.

In row $3,3,9$ we have $h(s_1,z_7)\equiv0$ since $D_{12}=1234$.
Both heights to $z_5$ are nonzero modulo five, so they are equal
and strictly larger, as the two largest of three tree heights agree.
Thus the tree paths for $s_1,z_7$ and $z_5,q$ are disjoint, the
latter of height $H\equiv2$. Join $s_1$ to $q$ via $p$ and the second
arm and $z_7$ to $z_5$ along the third. This gives $l=3$, impossible.

In row $6,6,6$ denote the vertices in $X$ on each arm in order by
$a_i,b_i,c_i$ for $1\le i\le3$. Permuting the arms, for distinct
$i,j,k$ the tree path for $a_i,c_j$ is disjoint from those for
$b_i,b_j$ and $b_i,b_k$. For $b_i,b_j$ the two segments on arms
$i,j$ have total four, or twelve on replacing one by a detour through
arm $k$. For $b_i,b_k$ join $a_i,b_i$ along their arm and go from
$c_j$ to $b_k$ via $q$ or $p$, giving six or ten. Both pairs allow
eight edges by going from $c_j$ to $b_i$ via $q$ and from $a_i$ to
the other middle vertex via $p$. Thus the two sums of heights lie
modulo five in $\{0,2\}$ and $\{3,4\}$, respectively. This gives
$h(b_i,b_j)\ne h(b_i,b_k)$ for all distinct $i,j,k$, impossible.

\subsubsection{Summing over blocks}
Give $X,Y$ weights $1,3/2$, respectively. For each nontrivial block
$L$ of $J$ with total vertex weight $w(L)$ we show
$e(L)\le w(L)-3/2$. This holds for bridges. Otherwise every
vertex of $Y$ in $L$ has degree two there, since deleting one of
higher degree and taking a minimal tree joining three neighbors
gives a theta branching there. Thus $L=S(A)$ for a simple
2-connected graph $A$ on vertices of $X$, having only cycle lengths
$3,4,6,8$ and containing neither $K_4$ nor $K_{3,3}-e$.
It suffices to prove $e(A)\le2|A|-3$.

First suppose $A$ is triangle-free, hence bipartite. If the bound fails,
Lemma~\ref{sm:bipmin} with $(2,4,3)$
gives a 3-connected $H\subseteq A$ with $e(H)>2|H|-4$.
By Lemma~\ref{r30:starforest} one part lies on a longest cycle.
By minimum degree and exclusion of
$K_{3,3}$ we have four rows and at least four columns. Two columns
sharing three rows give $K_{3,3}-e$ with a third seeing at least
two of them. Hence each column misses a distinct row, giving
$e(H)=12=2|H|-4$, a contradiction.

If $A$ contains a triangle start there. The first ear has length
two since closing by one and two must give lengths in $\{3,4,6,8\}$.
For $K_{2,r}$ plus the edge $pq$ in the two-vertex part, $r\ge2$,
an ear between $p,q$ again has length two. Across parts the old
lengths one, two and three exclude any ear. Within the other part
two and three allow only an edge. For $r\ge3$ length four excludes
it, and for $r=2$ it gives $K_4$. Thus $e(A)=2|A|-3$.

Summing over blocks sharing at most one vertex of weight at most
$3/2$ with earlier blocks in a suitable order gives $e(J)\le w(J)$,
contrary to~\eqref{joint:layer}.

\subsection{The closure of a 4-cycle for moduli eight and ten}\label{cuts:810}
Let $W$ be closed with $|W|\ge4$. Divide the contacts of a component
$Q$ of $G-W$ into nonempty sets $X,Y$, each in one part. Identify
them to $x,y$ as in Lemma~\ref{r20:collapse}, giving a bipartite
graph $H$ with $K=H+xy$ 2-connected.

\begin{lemma}\label{r22:eightear}
For $k=8$ suppose the $xy$-path lengths in $H$ lie in $\{r,r+2\}$
modulo eight. If $|X|\ge2$ a four-edge path through $Q$ joins two
members of $X$. If $r=1$ then $Q$ contains a $K_{2,3}$.
\end{lemma}
\begin{proof}
Each 2-cut of $K$ contains exactly one root since $Q$ is connected
and $G$ is 3-connected. For a cut $\{x,v\}$ take a component
$D$ of $K-\{x,v\}$ missing $y$, minimizing $|D|$ over these choices.
Retain $D$ and its edges to $x,v$ as $H'$, putting $K'=H'+xv$.
Any cut of size at most two in $K'$ also separates $K$ since
$xv$ is present. Thus it contains $x$ and a vertex of $D$ and gives
a smaller component, impossible. Appending a fixed $vy$-path off
$x,D$ restricts $xv$-path lengths in $H'$ to a translate of
$\{0,2\}$. If there is no such cut use $H'=H,K'=K,v=y$.

For $|X|\ge2$ label edges at $x$ in $H'$ by original ends in $X$.
At least two labels occur since otherwise in a proper restriction
one label and $v$ separate $G$. As $K'-\{x,v\}$ is connected with
no cut of size at most two in $K'$ avoiding $v$,
Lemma~\ref{ten:labelcycle} gives an induced cycle through $x$
avoiding $v$ with distinct labels at $x$ and connected complement.
For length $2l\ge6$ a vertex $l-2$ steps from $x$ can reach $v$
off the cycle by its degree at least three. The arcs give lengths
differing by four, so the cycle has length four as required.

Let $r=1$ and suppose $Q$ contains no $K_{2,3}$. If $K$ has a
2-cut order the roots to take a proper restriction. Thus $K'$
is 3-connected. Apply Lemma~\ref{ten23:two} to $K'-v$ rooted
at $x$, using $N_{H'}(v)$ for the marked set by extending paths
to $v$. Deleting $x$ leaves a subgraph of $Q$, excluding the third
form and limiting the second to $K_{3,2}$.
In $K_{2,d}$ all vertices opposite $x$ must see $v$ by degree,
giving $H'=K_{3,d}$ with $d\ge3$. In $K_{3,2}$ the others in the
part of $x$ must see $v$, giving $H'=K_{3,3}-xv$. Both contain
$K_{2,3}$ off $x$, impossible in a proper restriction, but they
admit lengths two and five respectively, impossible if $H'=H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ten:bip} for $t=4,5$]
Suppose all $X,Y$ pairs admit $d,d+2$ in $G[W]$ for a fixed $d$.
Then lengths through $Q$ miss $-d,-d-2$. For $k=8$ they lie in
$\{-d+2,-d+4\}$, so in either set of size at least two some pair
admits no four steps in $G[W]$ by Lemma~\ref{r22:eightear}.
For $k=10$ they lie in a triple. As $2e(H)>5|Q|$,
Lemmas~\ref{ten:short}(2) and~\ref{r20:rootclaim} give a $K_{3,3}$
in $H$ using three contacts in one set, possibly repeated but
not all equal. No two distinct ones admit four or six in $G[W]$.
Restoring a repeated contact yields $K_{3,3}-e$ in $G$.

By Theorem~\ref{r22:eightcycle} for $k=8$ and the preceding block
count for $k=10$, there is a 4-cycle. We next find $K_{3,3}-e$.
Otherwise take
$K_{2,a}$ with $a\ge2$ maximum, parts $\{u,v\},F$. This set is
closed by maximality and exclusion of $K_{3,3}-e$. Split contacts
by parts with $d=1$, or arbitrarily with $d=2$ if all lie in $F$.
For $k=10$ the three contacts above must be distinct, hence in $F$
where four is available. For $k=8$, $a=2$ forces $d=1$ and gives
$K_{2,3}$ outside by Lemma~\ref{r22:eightear}.
Thus $a\ge3$. Since every pair in $F$ admits four, each component
sees only one vertex of $F$, so sees both $u,v$ and supplies a
four-edge $uv$-path. As each member of $F$ has an outside neighbor
two components give an 8-cycle.

Starting with $F=K_{3,3}-e$ form its two-neighbor closure $W$.
At each step we claim three and five across parts, four within
parts, also two within parts for original pairs and six otherwise.
Initially use two universal vertices for two and four. Across parts
for either length there are four paths in $K_{3,3}$, permuting
the remaining two vertices in each part. No edge occurs in all four.
The claims imply $W=V(G)$, since we could split contacts by parts
with $d=3$ or, within a part, isolate one added vertex with $d=4$
or split arbitrarily with $d=2$ for all original contacts.
Each pair in either set admits four, impossible.

For a new vertex $v$ extend old paths from a neighbor other than
the target to obtain four, six within parts and five across.
Only three remains. For $k=8$ all old neighbors are original, since
meeting an earlier addition and another vertex closes six steps.
Thus any two vertices of one part share an original neighbor,
as both see at least two of the same three. This gives three by
starting through a neighbor distinct from the target.
Hence $W=V(G)$ and minimum degree gives all three original neighbors
at each addition. With original parts $\{a_i\},\{b_i\}$, $1\le i\le3$,
and $a_3b_3$ missing, additions $u,v$ in opposite parts give
$ub_1a_3b_2a_1va_2b_3u$. Thus one part has size three, giving
$K_{3,3}$ by minimum degree.

Let $k=10$. External paths of $F$ of lengths five through eight are
excluded, so those in $W$ have length at most four by
Lemma~\ref{r30:starforest}. Each new vertex lies on one when added
by Section~\ref{common:shortear}. Suppose $v$ is the first addition
lacking three steps to an opposite old vertex $x$.

Suppose $vx$ is present. Another old neighbor $y$ of $v$ shares
no old neighbor with $x$. They cannot both be new.
Indeed the two disjoint paths to distinct originals given by
Section~\ref{common:shortear} in the old graph have total length
at most two by joining through $v$. Thus both see $F$ and one,
say $x$, has just one neighbor there. Take a preceding neighbor
$u$ of $x$ outside $F$. Take an external path through $u$ before
adding $x$. Its interior misses $y$, since the distance from $u$
along it would be odd and at most two, yet $uy$ is absent.
Go to an end different from a chosen original neighbor of $y$.
Appending $uxvy$ and the edge to $F$ gives at least five steps.

Thus on renaming neighbors $x$ is an original row and $y$ is new.
An earlier neighbor $i$ of $y$ off $F$ has no still earlier neighbor
$a$ off $F$, or we could extend $xvyia$ along an external path through
$a$ preceding $i$ to an end other than $x$.
Thus two earlier neighbors of $y$ are original or see at least two
originals. They miss $x$, hence see both other original rows $p,q$.
On $x,y,p,q$ we have two original columns of type $A$ seeing
$x,p,q$, two of type $B$ seeing $y,p,q$, and $v$ seeing only $x,y$.
Indeed meeting $p$ or $q$ gives three steps to both.

On these nine vertices row pairs admit four and six. In any row
order fill gaps with distinct columns using $v$ for $xy$, $A$ at $x$,
$B$ at $y$, either for $pq$. From columns to rows we have five and
seven. Starting in $A$ put $x$ first unless prescribed last, leaving
enough columns. From $v$ start at $x$ or $y$ keeping them nonconsecutive.
For columns of types $AA,AB,Av$ we have six and eight via the
respective row orders
\[
              (xyp,xypq),\quad (xpy,pxyq),\quad (xpy,xpqy).
\]
Use symmetry for the rest. Include all columns seeing two of these
rows. The lengths persist by extending one step at each new end,
choosing distinct neighbors. No outside row meets two columns by
length eight. Thus the set is closed. Split by parts with $d=5$,
within rows with $d=4$ or within columns with $d=6$. All pairs
within sets admit six, so the whole graph is present. This leaves
$v$ of degree two, impossible.

If $vx$ is absent their distance is at least five. Thus $x$ is new. Indeed from $v$ one step into $F$ suffices to
reach an opposite original in at most three steps, or a short external path
through $v$ reaches two originals in two steps each, one seeing $x$
if $x$ is original.
Neither has two original neighbors, since from the other end one
step into $F$ reaches a vertex seeing one of them or two steps
each way reach at least one of them.
Take external paths through $v,x$ of lengths three or four.
Their interiors are disjoint since each internal vertex is within
two steps of the prescribed one. At any shared end distances sum
to at least five, so at most one is shared.

For two lengths three all ends are distinct. The original neighbors
of $v,x$ form the missing pair since adjacency gives three steps.
Join the row ends through the unused full column and the column ends
through the unused full row. For lengths three and four with a common
end the distances there must be two and three. The other ends again
form the missing pair and admit three steps avoiding the common end.
With no common end suppose the longer path has row ends. The column
end of the shorter meets one and the other two rows can be joined
via another column. For two lengths four with ends in opposite
parts use independent edges. If all ends lie in one part exactly
one is shared, so join the others in two steps.
Each case gives a 10-cycle, proving the claims and $W=V(G)$.

By Lemma~\ref{r30:starforest} the vertices outside $F$ induce stars,
none isolated since three original neighbors give $K_{3,3}$.
At least one exists by the missing edge. Label original rows $P,Q,R$
and columns $A,B,C$ with $RC$ missing. A star centered in the row
part, say, has $t'\le2$ original neighbors of its center and $l$
leaves each seeing two original rows. Any three leaves together
see all original rows or give $K_{3,3}$ with the center and two
rows. With $A,B$ and these four rows they give the excluded subgraph
of minimum degree three. Thus $l\le2$. By~\eqref{t10:i} on the star
$l+2t'>5$, so $l=t'=2$. If the center sees $A,B$, they and a leaf
give $K_{3,3}$. Thus it sees $C$, so neither leaf sees both $P,Q$.
The leaves and all original columns with the four rows again give
the excluded subgraph.
\end{proof}

\subsection{The closure of a 4-cycle for modulus twelve}
Return to $B$ for $t=6$, which we have shown contains a 4-cycle.
\begin{lemma}\label{lem:xii-delete}\label{lem:xii-three}
$B$ contains no $K_{3,3}-e$ and no 4-cycle with an external
path of length three.
\end{lemma}
\begin{proof}
A copy of $K_{3,3}-e$ is closed by $(*)$ on either part.
Pairs in one part admit two and four, opposite pairs three and
five, adjacent pairs also one. Each remaining component therefore
has at least four contacts with no adjacent pair, impossible.

In the second configuration take rows $a,b,c$ seeing $pqr,pq,pr$
respectively, with no further edges by the first assertion.
Pairs in one part admit two and four, opposite pairs three and five
except $ap$, which admits one and three. For five use
$arcpbq,bqarcp,bqapcr$ and symmetry. Thus every four vertices
contain a good pair, so by the four disjoint paths argument
after Lemma~\ref{lem:xii-seven} the closure is $B$.

If a row $d$ sees $q,r$, let $F$ consist of these seven vertices.
Omitting any of $b,c,d$ gives the preceding configuration.
Thus all opposite pairs admit three and five and all pairs within
parts two and four. Rows also admit six by $aqdrcpb,bqdrapc$
and symmetry. This excludes external lengths seven through ten,
and length six requires column ends. Outside rows see at most two
columns by exclusion of $K_{3,3}-e$, outside columns at most one
of $b,c,d$ by exclusion of $W$. Hence every component off $F$
is $K_{2,t}$, $t\ge3$, by Section~\ref{common:shortear} and
Lemma~\ref{lem:xii-bypass}, with $t$ rows each seeing two of
$p,q,r$. By 4-connectivity an outside column $w$ sees a row of
$F$. Take an adjacent outside row $v$, say seeing $p,q$.
If $w$ sees $a$ or $b$, then $a,b,v$ with $p,q,w$ give $K_{3,3}-e$.
If $w$ sees $c$, then $a,v,c,d$ with $p,q,r,w$ give $W$, and
similarly for $d$.

Thus no such $d$ occurs. In the closure deleting $a,p$ always
leaves two stars, initially $bq,cr$, with $a,p$ universal to the
opposite part. Indeed a new row cannot see columns in different
stars since with one row in each we obtain the excluded $d$.
Seeing two in one star gives $K_{3,3}-e$ using $p,a$ and the
center. Thus it sees $p$ and just one star column, in a star
with only one column since otherwise the same vertices give
$K_{3,3}-e$. Similarly add columns. This leaves vertices of
degree two in $B$, impossible.
\end{proof}

Consider maximal complete bipartite subgraphs $M$ containing
a 4-cycle. By Lemma~\ref{lem:xii-delete} each has form $K_{2,t}$
and is closed since otherwise
we obtain $K_{3,3}-e$ or enlarge $M$. Two sharing two vertices in
one part share all their common neighbors. Hence a 4-cycle lies
in a unique $M$, since it cannot grow in both parts. Distinct
such graphs cannot share an edge. Indeed 4-cycles sharing only
an edge give an external path of length three, while sharing
three vertices forces a common 4-cycle by closedness. Thus they
meet in at most one vertex.

For a 4-cycle with an external path $p_0\ldots p_5$ we use
\begin{equation}\label{xii:five:two}
 p_1,p_4\text{ have degree at least four in the closure of the union}.
\end{equation}
Indeed $p_i,p_j$ admit $d,6-d,8-d$ for $d=|i-j|$, so consecutive
terms of $4,2,0,5,3,1$ give good pairs. Any four vertices on the
path contain one. Each remaining cycle vertex forms a good pair
with both $p_1,p_4$ via the path ends. To any internal vertex
it admits two lengths differing by two via the end opposite it.
Thus only the two opposite pairs of the 4-cycle may be exceptional.
If a component off the closure sees $p_1$ or $p_4$, take four
disjoint paths to the union including this end. If absent, use
its incident edge instead of the path at the component end
of this edge, or any path if unused. The four ends contain a
good pair, impossible.

\begin{lemma}\label{lem:xii-yfour}
Let $M$ have row set $X$ and column set $Y$, $|Y|\ge3$.
No external path of $M$ joins two members of $Y$ in four steps.
\end{lemma}
\begin{proof}
First, two edges $pu,qv$ from $Y$ to a disjoint maximal complete
bipartite graph $M'$ with parts $U,V$, $u,v\in U$, are impossible.
The edges between the graphs form a matching by closedness.
Take $x\in X,s\in V$. Now $xpusvq$ is external to the 4-cycle
on $X,q$ and another member of $Y-p$.

Include with $M,M'$ all vertices seeing both.
Each sees one vertex in each graph, neither on a matching edge
by the three-edge exclusion. They are independent. Otherwise
an edge gives a three-edge path from $Y$ to $U$ with $|U|\ge3$,
and $pu$ with four steps in each graph gives a 12-cycle.
A further column added meets one of these rows, hence neither
graph by the same exclusion. Thus it meets two such rows, giving
four steps from $Y$ to $V$. Use $pu$ and four steps in $M$,
three in $M'$ to close twelve. For a further row exchange the
graphs since the added columns require $|U|\ge3$. Thus the set
is closed, leaving $p$ of degree three contrary to~\eqref{xii:five:two}.

Suppose now $pusvq$ is any external path of $M$ with $p,q\in Y$.
As above $u,v$ both satisfy~\eqref{xii:five:two}, using reversal.
Take $M,s$ and all rows seeing $s$ and a vertex of $Y$.
Here $s$ misses $X$ by the three-edge exclusion. Since $v$ has
degree two here, a column $w$ can be added. Similarly $w$ misses
$X$, so sees two outside rows $h,h'$. The maximal graph $M'$
at $whsh'w$ must meet $M$ by the previous paragraph. Hence $h,h'$
share a neighbor $p'\in Y$, the only intersection. Let $Y'$
be the column set of $M'$, containing $p',s,w$.

Include with $M,M'$ all outside rows seeing both $Y-p',Y'-p'$,
including at least one of $u,v$. No further row can be added.
An additional column cannot meet rows of both graphs since with
$p'$ this gives a 4-cycle sharing edges with both. Nor can it see
an inside and an outside row by the three-edge exclusion. Thus
it sees two outside rows, giving four steps from $Y-p'$ to $Y'-p'$.
Four steps to $p'$ on each side complete a 12-cycle. Thus one of
$u,v$ has degree two in a closed set, again impossible.
\end{proof}

Consider any family of induced cycles of length at least six in
which each outside vertex seeing two cycle vertices sees just
two, at distance two, and can replace their common cycle neighbor
to give another member. For a cycle $C$ with vertices $p_i$ in
order put $T_i=N(p_{i-1})\cap N(p_{i+1})$.
If $|T_i|>1$ write the parts of the maximal graph there as
$T_i,\{p_{i-1},p_{i+1}\}\cup R_i$, calling the graph $M_i$.
Otherwise put $R_i=\varnothing$.

The $T_i$ are disjoint by the neighbor condition. Two consecutive
sets cannot both have size at least two, as their maximal graphs
would share an edge and coincide, giving a chord. Thus any choice
of representatives gives a cycle in the family, and $T=\bigcup_iT_i$
has edges only between consecutive sets. Any outside vertex seeing
two in $T$ belongs to some $R_i$. This holds for neighbors in one
set. For neighbors in different sets use both as representatives.
They are two steps apart. If one replaced an original vertex,
the resulting 4-cycle shares an edge with the maximal graph there,
forcing both into the same set. Otherwise the new vertex belongs
to the intervening set.

\begin{lemma}\label{lem:xii-four}
No 4-cycle has an external path of length four or five.
\end{lemma}
\begin{proof}
The observation applies to all 6-cycles. A chord or a common
neighbor of three cycle vertices gives two 4-cycles sharing just
an edge. Each $M_i$ meets the cycle in just three vertices by
chordlessness. Thus the complementary arc and
Lemma~\ref{lem:xii-yfour} give $R_i=\varnothing$, so $T$ is closed.

A shortest offending path is external also to the maximal graph $M$
containing the 4-cycle, since a shorter external segment between
vertices of $M$ is impossible. For length four, say $xuvwx'$,
$M$ has parts $\{x,x'\},Y$ by Lemma~\ref{lem:xii-yfour}. Use
$C=xuvwx'yx$ with $y\in Y$. The set replacing $y$ is $Y$,
so $y$ has degree two in $T$.

In $M$ with the path, lengths differing by two or four occur
except possibly for opposite vertices on $C$, allowing $y$ to vary,
since two vertices of $Y$ also admit two and six. These exceptions
form disjoint stars. None arises on adding the other representatives
since they miss $Y$ and the exceptions are across parts.
Thus remaining components are 2-connected. Each $y$ admits one,
three and five to $x,x'$ and two, four and six to $u,w$ by
detours via another member of $Y$. For $|Y|\ge3$ the latter
lengths also hold to the other members of $Y$. Every additional
representative sees one of $x,x',u,w$, so also forms a good pair
with $y$. Hence a component seeing $y$ has at most three contacts,
impossible.

For length five close the path by the edge joining its ends.
This 6-cycle is closed since a replacement gives a 4-cycle with a
four-edge external path. Its union with $M$ is closed too.
An outside vertex seeing an internal path vertex and a vertex of
$M$ off this cycle gives an external path of $M$ of length at most
four via the nearer end. Each internal vertex has degree two in
the union by chordlessness and the three-edge exclusion, contrary
to~\eqref{xii:five:two}.
\end{proof}

Thus every external path of any such $M$ has length at least
six, by taking a 4-cycle through its ends.
Write $X,Y$ for the parts of $M$, with $|X|=2$. Choose $M$
and an external path $P=p_0\ldots p_l$ minimizing $m$ as follows,
preferring B in a tie.
\begin{enumerate}
\item[A.] $p_0\in X,p_l\in Y$, $m=l$.
\item[B.] $p_0,p_l\in Y$, $|Y|\ge3$, $m=l+1$.
\end{enumerate}
A choice exists since any component of $B-M$ sees at least four
vertices of $M$. Close $P$ by an edge in A and through either
member of $X$ in B, giving a cycle $C$ of length $g=m+1\ge8$.

\begin{lemma}\label{sm:rigid}
$M\cup P$ is induced and closed.
\end{lemma}
\begin{proof}
No path of one or two steps using no edge of $M$ and with interior
outside $M\cup P$ can shorten $P$ or join $w\in M-V(P)$ to an
internal $p_i$.
Indeed for the latter in B continue to the nearer end, giving at
most $l/2+2<l$ steps. In A let $w$ be in the part of $p_0$ up
to reversal. For fewer than $i$ steps append the suffix, otherwise
go to $p_0$ in at most four steps in total.

Thus the observation before Lemma~\ref{lem:xii-four} applies
to all such $C$. An outside vertex can see only two vertices at
distance two if it sees more than one. Replacing $p_0$ or $p_l$
would give a 4-cycle sharing an edge with $M$, while all other
replacements preserve the choice. Use cyclic indices, with
$M_{l+1}=M$ in B.

In A all $R_i$ are empty. Otherwise $M_i$ meets $C$ in just
three vertices and the complementary arc gives B with the same $m$.
Thus $L=M\cup T$ is induced and closed by the observation and
the first paragraph applied to all choices of representatives.

In B include the $R_i$ in $L$. They avoid $T$ since $T_{i-1},T_{i+1}$
are singletons when $R_i\ne\varnothing$. For $r\in R_i$,
an external path of $M_i$ from $r$ has at least $g-2$ edges by
minimality since its part has size at least three. Thus $r$ cannot
reach $T_j$ outside $M_i$ in at most two steps with interior off
$L$. Continue along representatives to the nearer of $p_{i\pm1}$,
giving at most $g/2+1$ steps. In particular $R_i,R_j$ are disjoint
for $j\ne i$, as $R_j$ sees $p_j$. To reach $R_j$ instead append
first the edge to $p_j$, giving at most $g/2+2$ steps.
Hence only $g=8$ with opposite indices and two steps is possible.
Lengthen the edge entering $p_j$ by two via another vertex of
$T_j$ and the unused cycle neighbor of $p_j$. Four steps in $M_i$
give a 12-cycle. Thus $L$ is induced and closed in B too.

In $M\cup P$ pairs on $P$ admit lengths differing by two around
the other side via $M$. From each internal vertex to the remaining
vertices of $M$ go first to a suitable end, then take one or three
steps, or in B two or four between members of $Y$. Only $X$ and,
for $|Y|=2$, $Y$ are possible exceptions. Thus components of $B-L$
are 2-connected with no good pair of contacts.

Suppose $1\le i<l$ and $|T_i|>1$. From any $v\in T_i$ to any
member of $T_j$, $0\le j\le l$, $j\ge i+2$, go towards $p_0$,
through $M$ and back from $p_l$, giving two lengths differing by
two. Replacing the first edge to $p_{i-1}$ by three via $p_{i+1}$
and another member of $T_i$ gives a good pair. Use symmetry for
$j\le i-2$ and extend by one at ends in $R_i,R_j$.
To $w\in M-\{p_0,p_l\}$ the same detour works with the two
lengths above via a suitable end. For $i=1,l-1$ use the nearer
end to avoid entering $M$ prematurely. Only in A, if that end
belongs to a part of size two, can the other vertex be exceptional.
Deleting $p_{i-1},p_{i+1}$ and at most one exceptional vertex
separates $T_i\cup R_i$ from the rest of $L$, even through
components of $B-L$, contrary to 4-connectivity. Thus no such
$i$ exists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:xii-bip} for $t=6$]
By Lemma~\ref{sm:rigid}, $L=M\cup P$ is induced and closed.
Every internal vertex
of $P$ sees a component of $B-L$. Each component is 2-connected
with at least four contacts and no good pair among them.
In $M$ the ends of $P$ admit $h,h+2$, $h=m+1-l$, giving
$m\equiv1,3,5,7\pmod{12}$.
For two contacts $p_i,p_j$ of one component with $i<j$, write
$d=j-i$. Then $d,m+1-d,m+3-d$ do not form a triple, so
$m+1-2d\not\equiv2,-4$. Thus
\[
\begin{array}{c|ccc}
m\pmod{12}&1,7&3&5\\
\text{excluded } d\pmod3&0&1&2
\end{array}
\]

Put $U=V(M)-\{p_0,p_l\}$. For $0<i<l,w\in U$, using either end
gives lengths from $p_i$ to $w$ which after subtraction of $i$ include
\[
             D(p_0,w)\cup (l-2i+D(p_l,w)).
\]
Here use $D=\{1,3\}$ across parts, $\{2\}$ within and $\{2,4\}$
within $Y$ if $|Y|\ge3$. Thus $p_i$ forms good pairs with all
of $U$ if $l-2i\equiv\pm3$ in A or $\pm2,\pm4$ in B.
For $l-2i\equiv7$ in A with $|Y|\ge3$ it does so with all of
$U\cap Y$ by $\{1,3,9,11\}$.

For $m\equiv1,7$ a component seeing $p_2$ has all contacts on
$P$ at distinct indices modulo three, impossible.
For $m\equiv3,5$ the lengths minus $d$ from $p_i$ to $p_j$
internally through their component must lie respectively in
\[
                    \{10,0,2,4\},\qquad\{8,10,0,2\},
\]
by closing via $M$. By Lemma~\ref{ten:short}(2) in that component,
rooted at the internal ends of the contact edges with their
joining edge deleted if present, they lie in no triple. Thus we attain four and two respectively.
Consequently two edge-disjoint segments of $P$ cannot have ends
seeing two different components respectively. Replacing both and
closing by $h$ or $h+2$ gives $m+1+8$ or $m+3+4$ modulo twelve,
both zero. Thus at most one component sees three vertices or more
on $P$, by comparing middle indices of two triples.

For $m\equiv3$ take $j=4$ in A, $2$ in B. A component seeing
$p_3$ misses $U$ and one seeing $p_j$ sees at most one vertex in
$U$. In A with $|Y|=2$ the two vertices of $U$ admit one and three
and also $m+2$ via $P$. These components differ since $|j-3|=1$,
but each sees at least three vertices of $P$, impossible.

For $m\equiv5$ all components seeing one of $p_1,p_4,p_7,p_{10}$
miss $U$ and thus coincide. Take $j=5$ in A or $6$ in B. A component
seeing $p_j$ differs from this one since $7-5=6-4=2$. It sees at
most two vertices of $U$, hence another vertex of $P$. Use this
vertex and $p_j$ for one segment and $p_1Pp_4$ or $p_7Pp_{10}$
for the other, a contradiction.
\end{proof}

\subsection{Bipartite graphs without 10-cycles or 12-cycles}\label{sec:modfourteen}\label{fr:find}
For $t=7$ we use the following two observations.
\begin{lemma}\label{r22:alternating}
Suppose a graph contains neither $C_{2r+4}$ nor $K_{r+1,r+1}$.
Let $U,V$ be disjoint vertex sets such that the vertices of $U$ have degree in $V$ at least $r\ge1$ and have
a common neighbor outside $U\cup V$, denoted by $z$.
Then there is a matching between $U,V$ saturating $U$.
\end{lemma}
\begin{proof}
Otherwise by Hall's theorem choose a minimal $U'\subseteq U$ such that $V'=N_V(U')$ satisfies $|V'|<|U'|$.
For any $x_0\in U'$ the remaining vertices can be matched bijectively to $V'$.
Starting at $x_0$, repeatedly visit an unused neighbor in $V'$ and return along its matching edge to obtain a path
$x_0y_1x_1\cdots y_rx_r$.
If an end of any path on this same vertex set, using only edges between the parts, has an unused neighbor in
$V'$, extend it by this neighbor and its mate, then close through $z$ to obtain a $C_{2r+4}$.
Hence $x_0,x_r$ are adjacent to all $y_i$.
For $1\le i<r$ use $y_ix_r$ and reverse the final segment to make $x_i$ an end.
Thus $x_i$ too is adjacent to all $y_j$.
Together with $z$ this gives a $K_{r+1,r+1}$, a contradiction.
\end{proof}

\begin{lemma}\label{sm:largegirth}
A connected bipartite graph $B$ of girth at least sixteen with no cycle of length
divisible by fourteen is a tree or satisfies $e(B)\le3|B|-15$.
\end{lemma}
\begin{proof}
Otherwise root a breadth-first search tree at a vertex of a shortest cycle, with levels
$V_0,\ldots,V_b$. Opposite vertices of the cycle admit no shortcut, so $b\ge8$.
Between consecutive levels $X,Y$ each block of order $n$ has at most $3(n-1)/2$ edges.
This holds for bridges and cycles. When adding an ear of length $l$ to a 2-connected
block under construction, its ends lie on a common cycle. Each arc has length
at least $16-l$, so $2(16-l)\le24$ by Lemma~\ref{sm:bipcycle}.
Thus $l\ge4$ and $l\le3(l-1)/2$, preserving the bound.
Summing over blocks gives $e(X,Y)\le3(|X|+|Y|-1)/2$.
Hence $e(B)\le3|B|-3(1+|V_b|+b)/2\le3|B|-15$.
\end{proof}

\subsubsection{The 2-connected subgraphs containing short cycles}
Let $G$ be a smallest counterexample in Theorem~\ref{rt:c8} for $t=7$.
Take path lengths modulo fourteen. Call a maximal 2-connected subgraph of circumference at most eight
a \emph{segment}. Adding an ear of length at most eight preserves
this circumference bound. Indeed its ends lie on a common cycle so
their distance is at most four. The shortest new cycle has length
at most twelve, hence at most eight. Successive new lengths differ
by at most six by Lemma~\ref{sm:equal}, so cannot reach sixteen.
Thus segments are induced and have no external paths of length
at most eight. Two segments meet in at most one vertex. Otherwise
in one take a cycle through an edge leaving the other at a common
vertex and through another common vertex, giving a forbidden ear.
Hence every cycle of length at most eight lies in a unique segment.

\begin{lemma}\label{rt:extract}
If $U\subseteq V(G)$, $|U|\ge5$, $e(U)>3|U|-8$, then $G[U]$
contains a subgraph $Y$ where any two vertices admit at least
four path lengths modulo fourteen avoiding their joining edge.
Any two such sets $U$ meet in at least three vertices.
\end{lemma}
\begin{proof}
Lemma~\ref{sm:bipmin} with $(3,8,5)$ gives a 3-connected $Y$
of minimum degree at least four. Without $K_{4,4}$ both parts
have size at least five. Thus the circumference is at least ten by
Lemma~\ref{r30:starforest}, hence at least sixteen.
If $x,y$ admit at most three residues
in $Y-xy$, they form a triple by Theorem~\ref{m6:th:twopath}(1)
with $b=3$ and bipartiteness. By Section~\ref{sm:layer}
with $k=14$, in constructing $Y-y$ the initial cycle and each ear
have length at most six. Restoring $y$ by a two-edge ear then
adding the remaining edges still gives circumference at most eight,
a contradiction.

If two sets meet in at most two vertices, join their subgraphs
by two disjoint paths, allowing trivial paths at common vertices.
All resulting cycles are even, so the two sets of four residues
contradict $4+4>7$.
\end{proof}

As above $G$ contains a cycle of length at least sixteen. Thus each
segment has at least four \emph{exits}, vertices seeing the outside,
by 4-connectivity.

\begin{lemma}\label{rt:delete}
Let $W$ be connected of circumference at most eight, containing a
segment and every segment with which it shares an edge.
Suppose $W$ has diameter at most ten. We also allow
$W=A\cup P\cup B$ where $A$ is a segment, $B$ a nearest other
segment and $P$ a shortest path between them, possibly trivial.
Then $W$ is induced, $X=G-V(W)$ is 3-connected and
$e(X)>3|X|-9/4$. Between any two vertices of $W$ seeing $X$
there are at most three path residues in $W$.
\end{lemma}
\begin{proof}
An external path of length $l\le4$, allowing a missing edge,
completes with a shortest path in $W$ to a cycle of length at
least sixteen. Indeed a shorter cycle belongs to a segment sharing
an edge with $W$, and in the second case no edge of $P$ lies in a
segment by the choice of $B$. Thus we are in the second case.
After contracting $A,B$ the ends have distance at most $l$ along
$P$ by shortestness. The cycle has length at most $2l+8$, so
$l=4$, the path joins $A,B$ and $P$ has length four.

Hence $W$ is induced, $X$ nonempty and $T=N_X(W)$ independent.
Each vertex of $T$ has a unique neighbor in $W$, its attachment,
and at least three neighbors in $X-T$. Group $T$ by attachment.
Different groups have disjoint neighborhoods there except as above,
between groups attached to $A$ and to $B$.

In this exception match each $u\in T$ attached to $A$ to a neighbor
seeing no other member of $T$. Indeed any other member sharing a
neighbor must attach to $B$, since at the same attachment we get
a 4-cycle contradicting the choice of $B$. If two neighbors of $u$
see $v,w\in T-u$, respectively, then $v=w$ gives a 4-cycle within
one step of $A$. Otherwise extend the four-edge $vw$-path through
$u$ by both attachment edges. This gives either a six-edge external
path of $B$ or a 6-cycle within one step of $A$, both impossible.
Now Lemma~\ref{r22:alternating} with $r=3$ matches the remaining
groups separately into $X-T$, without conflicts.

If $X-S$ is disconnected with $s=|S|\le2$, each component $Q$ of
$X-S$ contains an edge by $\delta(X)\ge3$. Its ends have disjoint
neighborhoods, so $q+s\ge6$ for $q=|Q|$. Hence at least $|W|+6$
vertices remain off $Q$. The matching gives $|Q\cap T|\le(q+s)/2$,
so by~\eqref{t10:i}
\[
 e(V(Q)\cup S)>7q/2-(q+s)/2>3(q+s)-8.
\]
Applying Lemma~\ref{rt:extract} to two components gives a contradiction.
Thus $X$ is 3-connected. For $|W|\ge7$ the same count with
$Q=X,S=\varnothing$ gives $e(X)>3|X|$. Otherwise subtract at most
$\lfloor|W|^2/4\rfloor+|X|/2$ from $e(G)$ to obtain the claimed
bound. Now $X$ contains $Y$ as in Lemma~\ref{rt:extract}. From the
two vertices of $W$ join distinct neighbors in $X$ disjointly to
$Y$, giving four residues internally through $X$, leaving at most
three in $W$.
\end{proof}

\begin{lemma}\label{bik:twores}
Every segment $A$ is a $K_{2,m}$, $m\ge2$. At most two of its
vertices admit paths of length at most two to other segments,
meeting $A$ only at the start. Trivial paths are allowed.
\end{lemma}
\begin{proof}
If only one segment exists, deleting it leaves girth at least
sixteen contrary to Lemmas~\ref{rt:delete} and~\ref{sm:largegirth}.
For any $A$ take $B,P$ as in Lemma~\ref{rt:delete} with ends
$p\in A,q\in B$ of $P$. By Lemma~\ref{sm:equal} choose an exit
$b\ne q$ of $B$ with two $qb$-path residues differing by
$d\ne0$ modulo fourteen. For each exit $a\ne p$ of $A$ let
$S$ be the $pa$-path residues in $A$. Both $a,b$ see the outside
of $W=A\cup P\cup B$ since $W$ is induced. Extending via $P$
to $b$ gives $|S\cup(S+d)|\le3$ by Lemma~\ref{rt:delete}.
As $d$ has order seven, $|S|\le2$, with difference $\pm d$ for two.

Adjoining a vertex to $A$ adjacent to all exits and to $p$ gives
a 3-connected graph by 2-connectivity of $A$ and 4-connectivity
of $G$, since deleting two vertices of $A$ leaves an exit in
each component. Apply Lemma~\ref{ten23:two} with $s=|d|_{14}$.
Every vertex of degree at most three in $A$ is an exit, excluding
the third form. Thus $A=K_{2,m}$.

Suppose $p,q\in A$ distinct admit the indicated paths. Take shortest
ones ending in segments $B,C$. Their interiors miss all segments.
A nontrivial path ends in a segment disjoint from $A$, or we could
use a trivial path or obtain an external path of $A$ of length at
most four. The two paths with their end segments are disjoint, since
otherwise we get an external $pq$-path of length at most eight.
Their union with $A$ has diameter at most ten since segments have
diameter two. The joining edges lie in no segment, so
Lemma~\ref{rt:delete} applies.

In each end segment again choose an exit giving two residues to
the joining end. It sees the outside since the union is induced.
If $p,q$ admit two residues in $A$, the paths
between the chosen exits through $A$ give at least four residues,
impossible. Indeed adding a pair of residues of the same parity
increases the size by at least one until the parity class is full.
By Lemma~\ref{sm:equal} for fixed $p$ there is at most one such $q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rt:c8} for $t=7$]
In each segment $K_{2,m}$ at least $m$ vertices admit no path as in
Lemma~\ref{bik:twores}, including at least $m-2$ vertices of degree two
in the segment. Each of the latter has at least two neighbors outside
all segments. These neighbors are distinct throughout the count,
since a coincidence would give a two-edge external path or a path to
another segment. Thus $|G|\ge\sum(3m-4)\ge2\sum(m-1)$.
Retain a spanning tree in each segment. This deletes at most $|G|/2$
edges, leaving a connected graph of girth at least sixteen.
Since $|G|\ge16$, Lemma~\ref{sm:largegirth} gives $e(G)\le 7|G|/2-15$,
a contradiction.
\end{proof}

\subsection{Three vertices with three common neighbors}\label{sec:tenextra}
In this subsection and the next let $D$ be the 3-connected graph of Lemma~\ref{core} for $t=5$, with no
forbidden cycle, $|D|\ge15$, $\delta(D)\ge5$ and
\begin{equation}\label{eq:dstrict10}
 2i_D(S)>9|S|\qquad
       (\varnothing\ne S\subseteq V(D),\ |D-S|\ge6).
\end{equation}
In particular no two vertices of degree five are adjacent.

\begin{lemma}\label{ten:trip}
If three vertices of $D$ have at least three common neighbors then they span at most one edge.
\end{lemma}
\begin{proof}
Suppose $X=\{0,1,2\}$ contains the edges $01,02$. Let three common neighbors form $Y$ and put $W=X\cup Y$.
Every pair in $W$ admits lengths two, three and four. If one end lies in $Y$ we also have length five. Hence
for external paths relative to $W$ with nonempty interior,
\begin{equation}\label{sm:tripEar}
  \text{lengths 6, 7 and 8 are excluded, as is length 5 for an end in $Y$.}
\end{equation}
Call an external path short if its length is at most five. In forming
the two-neighbor closure $Z$ of $W$, every new vertex lies on a short
path at its addition by Section~\ref{common:shortear}. If $z\in Z$
admits four consecutive lengths to every other vertex there, then it
has no neighbor outside $Z$, by Lemma~\ref{lem:close} with $a=0$ and
$p_v=2r_v$. Indeed $r_v\le1$ and~\eqref{eq:dstrict10} applies.
Every vertex of $Y$ has this property since we can reach a new vertex
via an old neighbor other than the prescribed end.

Only the pair $1,2$ may lack four consecutive lengths in $W$. For an
edge $ab$ of $Y$ take $1ab0c2$ with $c$ the remaining vertex. Otherwise
by minimum degree take the first new vertex seeing some $a\in Y$.
Through it we have a path from $a$ to $b\in W$ of length $d=2,3,4$
with $b\in X$ for $d>2$ and $b\ne0$ for $d=4$. Indeed if the second
old neighbor is outside $W$, continue to a nearer end of its earlier
short path. Both ends are in $X$, and if four steps are needed to
one, the other also takes four by~\eqref{sm:tripEar}.

For $b=1,2$ continue from $a$ to the remaining end in one to three
steps avoiding $b$, using $0$ or $0$ and another vertex of $Y$ if
needed. For $b=0$ add $1a$ and one or two steps to $2$, and for
$b\in Y$ add $10a,b2$. Thus we have length five. For an internal
vertex go via $a$ and continue in $W$, using $b$ if the target is
$a$. Between internal vertices detour through $W$ from $a$ to $b$.
This gives four consecutive lengths for all pairs, preserved on
adding the rest of $Z$ in order. Hence $Z=V(D)$.

In $U=D-W$ label each vertex by all its neighbors in $W$. Let $S,T$
consist of labeled and unlabeled vertices, respectively. Short paths
give each vertex of $T$ a neighbor in $S$. For ends of a two- or
three-edge path in $T$, distinct neighbors in $S$ must have the same
unique label, by~\eqref{sm:tripEar}.

Suppose $P=p_0\ldots p_m$ is a shortest external path that is not
short. Then $m\ge9$, and we can take $x=p_j\in T$ for $j=\lfloor m/2\rfloor$.
Indeed for $m\ge10$ any label of $x$ gives with a segment of $P$
a length in $[6,m-1]$. For $m=9$, if $p_4,p_5$ are both labeled
their labels must be $p_9,p_0$, respectively. Replacing $p_4p_5$
by these two edges gives a 10-cycle. Thus we may reverse $P$.

No chord meets $x$ by minimality, so $L=N(x)-V(P)$ has at least
three vertices. We cannot reach $W$ from $x$ in two or three steps
internally avoiding $P,W$, again by appending a segment of $P$.
Thus $L\subseteq T$ and its neighbors in $S$ lie on $P$, necessarily
at $j\pm1,j\pm2$, since otherwise two steps shorten $P$. The two
positions preceding $x$ can only have label $p_m$, those following
it only $p_0$. Paths through $x$ therefore force all neighbors of
$L$ in $S$ to have the same label $w$, leaving at most two such
neighbors.

Each $u\in L$ thus has a neighbor $r\in T-x$. By $rux$ and
$ruxu'$ for $u'\in L-\{r,u\}$, all neighbors in $S$ of $x$ or
any such $r$ have label $w$ alone. A short path through $u$ must
therefore have form $wfucdz$ with $f,c,d\in S$ and $z\ne w$.
This uses both possible neighbors $f,c$, so $u'$ sees both as
well. Now $wfu'xucdz$ contradicts~\eqref{sm:tripEar}.

Call a vertex of $U$ with at least four labels heavy. Every cycle in $U$
has length at most four. Otherwise use 3-connectivity to link it to $W$
by three disjoint paths. Two of these and an arc of length at least four
give an external path that is not short.

Take a longest path in a component of $U$. Each end has all its neighbors
in $U$ among the next three vertices on the path, by the cycle bound.
Thus both ends have at least two labels, so the path has at most three
edges. If it has three, neither end is heavy by~\eqref{sm:tripEar},
since a heavy vertex has a label in $Y$. Each end then has at least two
neighbors on the path. This gives a 4-cycle, using the edge joining the
ends or both diagonals. By maximality this cycle spans the component,
so each vertex starts a three-edge path and none is heavy. Its four
vertices are incident with at most $6+4\cdot3=18$ edges,
contrary to~\eqref{eq:dstrict10}.

Thus components are stars, triangles or isolated vertices.
Leaves, isolated vertices and two vertices per triangle are heavy,
since degree-five vertices are independent. Take six heavy vertices
as rows ($2|U|/3\ge6$), retaining four labels per row. Order the six
columns by decreasing degree.

If the fifth degree is at least three, omit the last column.
At least 20 incidences remain, hence at most three columns of
degree three. Together these meet the rows at most nine times.
Omit a row seeing at most one of them. Each remaining row has
degree at least three. Complete
the columns of degree at least three, then the possible column
of degree two. Each added edge has degree sum at least six and
preserves Hamiltonicity. Indeed on a spanning path $x_1y_1\cdots x_5y_5$
between its ends some $i$ satisfies $x_1y_i,x_iy_5\in E$ by counting, giving a 10-cycle.

Otherwise the first four columns miss at most four incidences.
Unless two rows miss two each or a column misses four, omit a row
missing two if there is one, covering a missing incidence of any
column missing three. This is possible since at most four are
missing. The resulting five rows and four columns have minimum
degree three, contrary to Lemma~\ref{lem:xii-five}.
In the first exceptional case
join the two rows via the last column, extend to distinct retained
columns and complete a 10-cycle through three full rows. In the
second, three columns are full and three partition the rows into
pairs. Join two pairs via their columns, closing through a fifth
row and the three full columns.
\end{proof}

\subsection{The intersection of two complete bipartite subgraphs}\label{sec:tenend}
Continue with $D$ as in~\eqref{eq:dstrict10}. We prove the remaining restriction
on intersections used in Lemma~\ref{r20:forest}.

\begin{lemma}\label{r22:nofan}
No two copies of $K_{3,3}$ in $D$ meet in exactly two vertices that lie in the same part in both copies.
\end{lemma}
\begin{proof}
Let the copies $A,B$ have rows $p,q,r$ and $p,q,s$ and column sets $R,S$ respectively, where $R\cap
S=\varnothing$. Call $p,q$ the centers and $R\cup S$ the original columns.

Put $X=\{p,q,r,s\}$ and let $Y$ be the set of all vertices outside $X$ with at least two neighbors in $X$.
We call these vertices columns. No vertex of $R$ sees $s$, since otherwise $R$ and two columns of $S$
violate Lemma~\ref{lem:xii-five}. The same applies to $S$. Call a column with neighborhood exactly $p,q$ in the
rows ordinary.

Unless both are ordinary, two columns of $Y$ admit a path of length eight.
The path can avoid a prescribed $z\in R$ distinct from its ends unless both
ends are in $R$. Indeed if the ends see $r,q$, respectively, use row order
$r,p,s,q$ and fill the gaps from $R,S,S$, avoiding the ends and $z$.
At most one end lies in $S$. Interchange $p,q$ freely. If neither end sees
$r$ but one sees $s$, interchange $r,s$ as well, since neither end is in $R$.
If both see only $r,s$ use $r,p,q,s$. Thus each vertex outside $X\cup Y$
seeing at least two columns sees only ordinary ones. Let $T$ consist of
these vertices and add them to the rows.

Take as new columns $Y'$ the remaining vertices seeing at least two rows. If $T\ne\varnothing$ then in
$\{r,s\}\cup T$ every pair of rows $i,j$ admits an eight-edge path. Choose a third row $h$, preferably in
$\{r,s\}$, and insert columns between successive terms of $i,p,h,q,j$. When distinct neighboring columns are
needed for two rows in $T$, each uses only one. Thus every new column sees exactly one row of $T$, say $u$,
and one center. It too admits a path of length eight to every other column $d$,
avoiding $z$ if $d\ne z$. For $d$ seeing $q$ use $u,p,r,q$ (use $s$ instead
of $r$ for $d\in R$), taking an ordinary column other than $d$ in the first
gap. Interchange $p,q$ if necessary. For $d$ seeing only $r,s$ use $u,p,q,r$.
Let $W$ consist of all edges between $X\cup T$ and $Y\cup Y'$ and put $V=V(W)$.
Every vertex outside $V$ now sees at most one vertex of each part.

Fix $z\in R$. The following lengths are available from $z$.
\begin{equation}\label{r22:fanlength}
\begin{array}{c|cccc}
 \text{end}& p,q,r & s & u\in T & (Y\cup Y')-z\\\hline
 \text{lengths}&1357&357&3579&2468
\end{array}
\end{equation}
If $T\ne\varnothing$, there is also a path of length nine to $s$. For $r,p,s,u$ use the respective row
orders $p,s,q,r$, $r,q,s,p$, $r,p,q,s$ and $r,p,s,q,u$. To $s$ also use $r,p,u,q,s$. Omitting suitable
intermediate rows gives the shorter paths. To another column $d$ we already have length eight. If $d$ sees
$q$ also use $q$, $p,q$ and $r,p,q$ (in the last case for $d\in R$ fill the second gap from $S$). If it sees
only $r,s$ use $r$, $p,r$ and $p,q,r$.

Use Section~\ref{r20:earsec} with the original columns as the designated
set $R\cup S$. If there is no such path,
$z$ has a neighbor in a component $Q$ of $D-V$ by minimum degree.
Each vertex of $Q$ sees at most one vertex of $V$. Indeed a row and a column
would give paths from $z$ of the same length to opposite parts, one of the wrong
parity (if the column is $z$, take just two edges to the row).

In $Q+z$ take an end-block $J$ with cut vertex $y$ and $z\notin J-y$,
or the whole graph with $y=z$ if it is 2-connected.
By 2-connectivity of $D$ some $x\in J-y$ sees $w\in V-z$.
Every vertex of $J-y$ has degree at least four in $J$. Apply
Section~\ref{sec:prescribed} to $x,y$ and extend to $z$ and $w$.
The three lengths must have difference two, since all these paths
respect the bipartition at their ends. With three lengths
from~\eqref{r22:fanlength} their sums cover every even residue, a contradiction.

Otherwise choose $P$ as there with $a\in R$ by symmetry.
Take any $z\in R-\{a,b\}$, except that if $b=s$ we take $z\in S$.
Thus~\eqref{r22:fanlength} gives four residues in steps of two from $z$
to each end of $P$.

For the prescribed edge condition of Lemma~\ref{r20:ear}, add $ab$,
marking it separately if present. To each $w\in V-z$ we need two
$zw$-paths through this edge of distinct lengths modulo 10.

For $b\ne s$ fix $f\in S-\{b,w\}$. First take $b,w\in A$, allowing
$f$ internally. If $w=a$ or $b$, delete $w$ and use two lengths
from $z$ to the other end. These exist in $A-w$ unless all three
are columns, when we use lengths two and four via $p$ and $pfq$,
respectively.

For four distinct vertices, if $b,w$ are rows, use $zbaw$ and
insert the unused row and column on $zb$. Otherwise one of $b,w$
is a row. Choose another row $u$ so the two are $r$ and a center.
Use $zuabw$ if $w$ is a row and $zbauw$ otherwise. Replace an
unmarked edge at the center by three edges through $f$ and the
unused center.

Add $S-f$, then $s$, the remaining columns of $Y$, the rows of $T$
and finally $Y'$. Apply the observation in Section~\ref{r22:design}
for $b,w\ne f$, $b\ne s$. Each added vertex has two earlier
neighbors outside $\{a,z,f\}$, at most one of them $s$.
For $b=w$ new use two ordinary $za$-paths in $A$.

For $b=s$ we have $z\in S$. Use $zsa$ followed by two $aw$-paths in
$A$ if $w\in A-a$, and two $zs$-paths in $B$ followed by $sa$ if
$w=a$. For $w=s$ use $zp$, one or three steps to $a$ in $A-q$ and
$as$. For $w\in S-z$ use $zsa$, one or three steps to $p$ in $A-q$
and $pw$. Extend to the remaining vertices as above.

Thus Lemma~\ref{r20:ear} applies by~\eqref{r22:fanlength} and
$d_{X\cup T}(z)=3$. Hence $m=1$, so $b$ is a column. Each $z\in R-\{a,b\}$ has
at least two column neighbors.
Any two such neighbors cannot both lie in $R$ by Lemma~\ref{ten:trip}.
Nor can they admit a path of length eight avoiding $z$. By our initial
construction both must therefore be ordinary.

Given two such vertices
$z,z'$ choose distinct column neighbors $c,d$ and take from $S$ two columns $u,v$. Then $rzcpusvqdz'r$ is a
10-cycle. Hence $a,b$ both lie in $R$. Take for the remaining column $z$ a column neighbor $c$. Again
$rabpusvqczr$ is a 10-cycle, a contradiction.
\end{proof}

\subsection{Maximal families of complete bipartite subgraphs}\label{r20:square}

\begin{theorem}\label{cuts:unified}
For $4\le t\le7$ a graph $D$ satisfying the conclusions of
Lemma~\ref{core} must have $t=7$ and a cycle of length ten or twelve.
\end{theorem}

Suppose otherwise, and put $N=|D|$ and $a=\lfloor t/2\rfloor+1$.
We claim that each spanning bipartite subgraph $L$ of $D$ with
$4e(L)>2e(D)+N$ contains $K_{a,a}$. Indeed
$2e(L)>tN-t^2/2$ by Lemma~\ref{core}. This gives
$2e(L)>tN-\lfloor t^2/2\rfloor$, since otherwise $t$ is odd and
$2e(L)=tN-\lfloor t^2/2\rfloor$, forcing $N$ even and hence
$2e(D)\ge(2t-1)N-t^2+1$. Apply Theorem~\ref{r22:eightstruct},
using Lemma~\ref{lem:xii-five} to exclude its alternatives for $t=5,6$.

\subsubsection{Retaining edges of a cut}\label{sm:cut}
A maximum cut thus contains $K_{a,a}$. Take a maximal family
$\mathcal F$ of copies of $K_{a,a}$ with bipartite union, and fix
a black and white coloring of each component $U_1,\ldots,U_c$
of the union. Call a component $Q$ of $D-\bigcup_i V(U_i)$
exceptional if every nontrivial block is an odd clique and each
$v\in Q$ has equally many black and white neighbors in each $U_i$.
Let $s(U_i)$ count the exceptional components adjacent only to $U_i$.

\begin{lemma}\label{r20:cutall}
Suppose that in each $U_i$ the path lengths between any two vertices
of opposite colors contain $a$ consecutive odd residues in steps of
two modulo $2t$. Mark $r_i$ edges in $U_i$ so that each member of
$\mathcal F$ has an unmarked edge. Then for some $i$,
\[
            4r_i-2e(D[V(U_i)])-|U_i|\le s(U_i).
\]
\end{lemma}
\begin{proof}
At most $c-1$ exceptional components see several $U_i$. For each
such $Q$ join two of the indices it sees by an edge. Their subgraphs
admit an even path through $Q$ with prescribed end colors. Indeed the
two contacts in $Q$ have neighbors of either color. If distinct we
can adjust parity between them using one or two edges of an odd clique
block. A cycle of indices, possibly two parallel edges, would join
these subgraphs cyclically by paths with disjoint interiors. Prescribe opposite
colors within two subgraphs and equal colors in the others. Join
each pair of ends internally, allowing trivial paths. Varying the two
odd lengths gives all even residues since $2a-1\ge t$, a contradiction.

Independently switch each $U_i$ with probability $1/2$. Take a
maximum cut $\sigma$ in each remaining component $Q$, reversing it if advantageous.
For $d$ edges from $Q$ to the union, at least
$(e(Q)+d)/2+(|Q|-1)/4$ incident edges cross by Edwards' bound.
We gain at least $1/4$ in expectation unless $Q$ is exceptional.
Indeed, by integrality and Section~\ref{cuts:edwards} it remains
to consider odd clique blocks and some $i$ for which the differences
$d_i(v)$ of black and white degrees into $U_i$ are not all zero.
With colors $\pm1$, choose $\sigma$ with $\sum_{v\in Q}d_i(v)\sigma(v)\ne0$ by
Section~\ref{cuts:improved}. Writing $\epsilon_j$ for the independent
signs of the switches, the gain on leaving edges is
$\frac12|\sum_j\epsilon_j\sum_{v\in Q}d_j(v)\sigma(v)|$, averaging
at least $1/2$ over $\epsilon_i$ alone.

Keep the marked edges in each $U_i$ and all crossing edges elsewhere,
obtaining $L$. Each edge between two $U_i$ crosses with probability
$1/2$. Thus if the conclusion fails,
\[
 4\mathbb E e(L)\ge2e(D)+N+\sum_i(1+s(U_i))-
              \big(c-1+\sum_i s(U_i)\big)=2e(D)+N+1 .
\]
For some choice $L$ contains $K_{a,a}$. This copy belongs to
$\mathcal F$ by maximality since the cut respects all $U_i$, yet
it lost no edge.
\end{proof}

Fix a component $U$ of the union. An edge of $D[V(U)]$ whose ends
lie in no common block of $U$ is called an edge between blocks.
We take lengths modulo $2t$.

\subsubsection{The blocks and the paths between them}

\begin{lemma}\label{r21:eight3}
For $t=5$, if two copies of $K_{3,3}$ meet only in a row,
at least one edge between their two remaining pairs of rows is absent from $D$.
\end{lemma}
\begin{proof}
Suppose the row sets $\{0,1,2\}$ and $\{0,3,4\}$ have disjoint triples
of common columns $P$ and $Q$, respectively, and all four edges between
$\{1,2\}$ and $\{3,4\}$ are present. Put $X=\{0,1,2,3,4\}$, let $S$
consist of all vertices outside $X$ with at least two neighbors in $X$,
and put $R=X\cup S$. We claim that any pair in $R$ with $i$ ends in $S$
admits all lengths from $4+i$ to $7+i$ in $D[R]$.

Replace each end in $S$ by an adjacent row so that the resulting rows are
distinct. If both ends belong to $P$, choose $0,1$, and similarly for $Q$.
Up to symmetry use the following orders of rows, inserting a fresh column
of $P$ or $Q$ between successive rows of the first or second set, respectively,
and using a single edge otherwise.
\[
\begin{array}{c|cccc}
\text{Rows}&4&5&6&7\\\hline
0,1&0231&0321&02341&03421\\
1,2&102&1302&13042&10342\\
1,3&103&1243&1203&10243
\end{array}
\]
Each order needs at most two columns from either triple, and the first
line needs at most one from $P$. Thus all columns can avoid the original
ends. Restoring their incident edges proves the claim.

Any vertex outside $R$ with two neighbors there has one in $S$, so the
two neighbors admit length eight, a contradiction. By Lemma~\ref{lem:close}
with $Y=R$, $a=0$ and $p_v=2r_v$, no vertex of $R$ has an outside
neighbor. Indeed the four consecutive lengths suffice at every end,
and Lemma~\ref{core} gives~\eqref{local:target}. Thus $R=V(D)$. As pairs in $S$ admit length nine,
$S$ is independent. Then $\delta(D)\ge5$ gives all edges from $S$ to
$X$, yielding a 10-cycle since $|S|\ge6$.
\end{proof}

\begin{lemma}\label{r20:forest}
Every block of $U$ has one of the following forms.
\begin{enumerate}[label=\textup{(\Roman*)}]
\item $K_{a,p}$ with $p\ge a$.
\item For $t=5$ only, $K_{4,4}$ with $j$ independent edges deleted, $0\le j\le2$.
\end{enumerate}
The lengths of paths in $U$ between vertices of opposite colors contain $a$ consecutive
terms of an arithmetic progression with difference two. Edges between blocks join
vertices of the same color.

Every exceptional component adjacent only to $U$ is a single vertex with $a-1$ neighbors
of each color. All its neighbors of a given color lie in one block. If $t=5$ or $7$ then
$s(U)=0$.

Let $M$ be an end-block of a connected union of at least two blocks of $U$, let $z$ be
its cut vertex in this union and let $H$ be the union of the remaining blocks there.
The number of edges from $M-z$ to $H-z$ is at most $a$ for $t\ne5$ and at most four
for $t=5$. For $t\ne5$ these edges, if present, share an end. For $t=5$,
four such edges form a star whose leaves are the four columns of a $K_{3,4}$
of form \textup{(I)}. Whenever the edges share an end, their other ends
lie in one block.
\end{lemma}

\begin{proof}
Group the members of $\mathcal F$ in $U$ by taking the transitive closure of the relation
of sharing at least two vertices. When considering the union of some members of a group,
include all edges of $D$ between the two colors on their vertex set. In either of the
two forms in the lemma, each such edge lies in a copy of $K_{a,a}$. In (II), for example,
if the two missing edges are $r_1c_1,r_2c_2$, delete $r_1,c_2$ or $r_2,c_1$.
The cases with fewer missing edges are immediate. All these copies belong to
$\mathcal F$ by maximality.

Suppose first that $t\ne5$. Two members sharing at least two vertices have an entire
part in common. Suppose otherwise. For $t=4,7$, if there are common vertices of different
colors, join them by a Hamilton path in the first member and by three edges through
two new vertices in the second. If only vertices of one color are shared, use $2a-2$
edges in the first and four in the second, with the latter path internally outside
the first. Both give an excluded cycle of length $2a+2$. For $t=6$, three common vertices
in one part give part sizes five and at least five, contrary to Lemma~\ref{lem:xii-five}.
If each part shares one or two vertices, use paths of lengths seven and five between
common vertices of different colors, with the latter path internally outside the first
member. If just two vertices of one color are shared, use six edges in each member.
Both give a 12-cycle.

A member cannot share different parts with two others. One new vertex in each part
would give $K_{a+1,a+1}$ with at most one edge missing, containing a $(2a+2)$-cycle
or, for $t=6$, contradicting Lemma~\ref{lem:xii-five}. Thus each group has form (I).
Distinct groups meet in at most one vertex, since any two vertices in a group belong
to a common member.

We record the lengths available within a graph of either form. For different and
equal colors, respectively, in (I) we have
\begin{equation}\label{sm:sets}
        \{1,3,\ldots,2a-1\},\qquad \{2,4,\ldots,2a-2\}.
\end{equation}
In a part of size greater than $a$ we also have length $2a$. In (II) we have lengths
two, four and six for equal colors. For different colors we have three and five,
and also one for adjacent vertices and seven for nonadjacent vertices.
Indeed order the rows and insert distinct common columns in successive gaps.
Each gap has at least two choices, two consecutive gaps together have at least
three, and two disjoint gaps together have four. For a prescribed terminal
column take as last row a neighbor of that column other than the first row.
Reserving the column reduces these bounds by at most one, so Hall's theorem
still applies. In both forms lengths two for equal colors and three for
opposite colors persist on deleting any other vertex. Indeed, if a row is
deleted, for a path from a row to a column choose another surviving row
adjacent to that column, then a common column different from the terminal one.

Consider now $t=5$. Add members to a group one at a time, each sharing at least two
vertices with an earlier member. Two copies sharing all three rows or columns give (I).
Two common rows and two common columns give (II). Two common rows and no common column
are excluded by Lemma~\ref{r22:nofan}. One common row and one common column give a
10-cycle by using two paths of length five. Two common rows and one common column
contradict Lemma~\ref{lem:xii-five}. We may interchange rows and columns throughout.

Suppose the current graph is $K_{3,p}$ with $p\ge4$ and the next member omits at least
one old row. Apply the preceding restrictions to any three old columns. With two
common rows, every triple must share at least two columns, forcing $p=4$ and three
common columns, which gives (II). With one common row we can select a triple sharing
one or two columns, and with no common row we can select a triple sharing two. Both
are impossible.

In (II) start with the two copies on the two common rows $u,v$ and
columns $w,z$, with extra row and column $r_i,c_i$ in copy $i$, for
$i=1,2$. Each copy has all nine edges, even when fewer than two
edges are missing in (II). A new member meeting one copy in at least
two vertices cannot enlarge just one part. Indeed the old graph with any one new vertex has minimum degree
at least three, contrary to Lemma~\ref{lem:xii-five}.

If both parts grow, the new copy meets some old copy in two rows
and two columns by the restrictions above. Any two rows among four
meet each of the two displayed triples of rows, and likewise for
columns. Hence the new copy meets each displayed copy in at least
one row and one column, and therefore in two of each. Its old rows must therefore be $u,v$ and its old columns
$w,z$. With $r_3,c_3$ the new vertices we have the 10-cycle
$r_1c_1uc_2r_2wr_3c_3vzr_1$. This proves the classification.

A member meeting a different group at least twice can meet it
only twice. Indeed the group is covered by two members in (II),
each meeting the given member at most once, and in (I) any two
vertices lie in one member. But paths between the two common
vertices of lengths four and six for equal colors, or five and
five for different colors, give a 10-cycle. Thus each member
meets every other group at most once. By the same covering
argument two groups could share at most two vertices, and the
same paths exclude two.

For all four moduli consider the incidence graph of the groups and their vertices.
A shortest cycle would use at least three groups, disjoint apart from the consecutive
intersections on the cycle. We may therefore choose a path in each independently.
Each segment offers at least $a-1$ lengths in steps of two, so the sums include at
least $\min\{t,3(a-2)+1\}$ consecutive even residues in steps of two. This suffices
unless $t=5$. In that case four segments suffice, as do two odd segments, each offering
three lengths. With three even segments use $2+4+4$. Consequently the incidence graph
is a tree. The groups are 2-connected, so they are precisely the blocks of $U$.

Along a path in the incidence tree, successive blocks share only the
prescribed joining vertex, and nonconsecutive blocks are disjoint.
Thus paths between the indicated ends may be chosen independently in the
successive blocks, even when edges of $D$ within a color are used.
For $t\ne5$ three or more blocks give every residue of the required parity.
With two we get the even lengths from four to $4a-4$ for equal colors and
the odd lengths from three to $4a-3$ for different colors.
For $t=5$ two or more blocks give at least three residues, including six
and eight for equal colors or five, seven and nine for opposite colors.
Indeed two odd segments, four segments, or one odd and two even segments
give every residue of the required parity. Otherwise use $\{2,4\}$ on each
even segment and $\{3,5\}$ on the odd one, if present.
These facts prove the progression assertion. In particular, through at least two
blocks we obtain $2t-1$ for different colors and $2t-2$ for equal colors. Thus an
edge between blocks has ends of the same color, and vertices of the same color
sharing a neighbor outside $U$ lie in a single block. Here and below, vertices
pairwise in common blocks all lie in one block by the tree property.

Let $Q$ be exceptional and adjacent only to $U$. If it is a singleton, it has
equally many neighbors of each color, at least $\lceil t/2\rceil$ of each, and
those of one color lie in one block. Any $a$ vertices of one part have at least
$a-1$ common neighbors in that block, also in (II). Thus $a$ neighbors of one color
would extend $\mathcal F$ using the singleton. This proves the assertion for singletons.

If $Q$ is nontrivial, its blocks are odd cliques. Each end-block, allowing $Q$ itself,
has two noncut vertices $v,w$ meeting $U$ by 3-connectivity. Take any neighbors
of opposite colors in $U$, one at each of $v,w$. For $t=4$ use length five modulo
eight in $U$ and the three-edge path through $vw$. For $t=7$ use seven steps in a
common block for a 10-cycle, or eleven modulo 14 across blocks. For $t=5,6$ the
two chosen neighbors must be adjacent in one block, since otherwise they admit
length $2t-3$ modulo $2t$. The end-block must be a triangle, since three steps
from $v$ to $w$ in a larger clique combine with length $2t-5$ in $U$.

For $t=6$ there cannot be two end-blocks. Choose a contact vertex in each with
neighbors of opposite colors in $U$. Along the $h\ge2$ blocks joining them in $Q$,
we can take any length in $[h,2h]$. One such length is congruent to three, five,
seven or nine modulo 12, directly for $2\le h\le9$ and by counting for $h\ge10$.
Use length seven, five, three or one modulo 12, respectively, in $U$.
Thus for $t=6$ we have a single triangle. Two of its vertices have degree at least
seven since vertices of degree six are independent by the strict inequality for
$i_D$. Choose these as $v,w$. For either $t=5$ or $6$, each of $v,w$ now has at
least $a-1$ neighbors of each color in $U$. Take $a-1$ black neighbors of $v$ and
$a-1$ white neighbors of $w$. All edges between the two sets exist by the preceding
argument. Together with $v,w$ they extend $\mathcal F$, a contradiction.

It remains to count edges from $M-z$ to $H-z$. If two are independent, say $x_i y_i$
with $x_i\in M-z$, $y_i\in H-z$, join $x_1,x_2$ in $M-z$ and $y_1,y_2$ in $H$.
For $t\ne5$ the following pairs of lengths are available by~\eqref{sm:sets} and
the sums above. The colors refer to $x_1,x_2$. Only the third row needs actual lengths.
\[
\begin{array}{c|cc}
 &\text{Same color}&\text{Different colors}\\\hline
 t=4 &(2,4)&(3,3)\\
 t=6 &(4,6)&(3,7)\\
 t=7,\ y_1,y_2\text{ in a common block}&(4,4)&(3,5)\\
 t=7,\ y_1,y_2\text{ in no common block}&(4,8)&(3,9)
\end{array}
\]
Adding the two edges gives a 10-cycle in the third row and a forbidden cycle
otherwise.

For $t=5$, different colors give lengths three and five, again impossible.
For equal colors take length two in $M-z$. Hence $y_1,y_2$ cannot admit length six
modulo 10 in $H$, so lie in a part of size three in a block $J$ of form (I).
We can now use length two in $H-z$ and argue symmetrically for $x_1,x_2$.
Both pairs must lose their four-edge paths on deleting $z$, since otherwise a
four-edge path for each pair gives a 10-cycle. Consequently
\begin{equation}\label{cuts:two}
 \{z,x_1,x_2\},\qquad\{z,y_1,y_2\}
\end{equation}
are parts of size three in $M,J$, respectively. Each further edge is independent
of one of the first two or uses only their ends. Since $z$ and any end determine
the corresponding block, all these edges run between the two pairs
in~\eqref{cuts:two}. By Lemma~\ref{r21:eight3} at most three are present.

Finally, if all edges share an end, the other ends lie in one block. Indeed a
path of length $2t-2$ modulo $2t$ on their side would close through the common
end. For $t\ne5$, more than $a$ such ends together with the opposite part and
the common end give a $K_{a+1,a+1}$, already excluded. For $t=5$ all four vertices
of a part in (II) are impossible by Lemma~\ref{lem:xii-five}, as are three columns
in (I) when $p\ge5$ (take five columns including the three). Thus equality at
four edges in this case requires the four columns of a $K_{3,4}$.
\end{proof}

\subsubsection{Marking edges in the blocks}

In a block $M$ of form (I) call the vertices in the part of size $p$ columns and
the others rows. Mark all edges at $a-1$ columns and all but one edge at each
remaining column. In (II) leave three independent pairs missing, including the
$j$ already missing, and mark all other edges between the parts. The number
$r(M)$ marked is $(a-1)(p+1)$ in (I) and 13 in (II). Every member of $\mathcal F$
lies in a block and loses an edge, since deleting one row and one column cannot
cover three independent pairs.

Write $\ell(M)$ for the total number of edges of $D$ within the two parts of $M$.
Put $d(M)=4r(M)-2e(D[V(M)])-|M|$. Thus
\[
 d(M)=\begin{cases}
 (2a-5)p+3a-4-2\ell(M)&\text{in (I)},\\
 12+2j-2\ell(M)&\text{in (II)}.
 \end{cases}
\]
Let $r(U)=\sum_M r(M)$ and let $b(U)$ count the edges between blocks of $U$.
Since $\sum_M(|M|-1)=|U|-1$,
\begin{equation}\label{r20:blocksum}
 4r(U)-2e(D[V(U)])-|U|=\sum_M(d(M)+1)-1-2b(U).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{cuts:unified}]
We prove for each component $U$ that
\begin{equation}\label{cuts:target}
             \sum_M(d(M)+1)\ \ge\ 2+2b(U)+s(U).
\end{equation}
This will contradict Lemma~\ref{r20:cutall} by~\eqref{r20:blocksum} and
Lemma~\ref{r20:forest}.

For each exceptional singleton $w$ adjacent only to $U$ denote by $A_w,B_w$ the
blocks containing its black and white neighbors, respectively. They are unique as
$a-1\ge2$. Let $S_M=\{w:A_w=B_w=M\}$, $s_M=|S_M|$ and put
\[
                 c(M)=d(M)+1-s_M.
\]
For each edge between blocks take the path joining its ends in the incidence tree.
For each remaining singleton, namely one with $A_w\ne B_w$, take the tree path
from $A_w$ to $B_w$ and extend each end to a neighbor of $w$ of the corresponding
color other than the first cut vertex. Each path uses at least two blocks.
Its ends are joined outside the indicated segments by one edge in the first case
and by two edges through $w$ in the second. In the first case the ends have the
same color and in the second they have opposite colors. Call a block used if it
lies on at least one of these paths.

We first prove $c(M)\ge2$ in all cases. For $t=4,7$ all blocks have form
\textup{(I)}. If $p\ge a+2$ there is at most one edge among the columns.
Indeed, two edges on $a+2$ columns form $a$ paths, including isolated
vertices, which the $a$ rows join into an excluded $(2a+2)$-cycle.
For $t=7$ we have $s_M=0$. If $p=4,5$ then $e(D[V(M)])\le22,26$,
respectively, by~\eqref{se:small}. For $p\ge6$ we have $\ell(M)\le7$.
In either case $c(M)\ge9$.

For $t=4$ the two neighbors of each color of a singleton lie in
a part of size three, since otherwise length six gives an 8-cycle.
Hence $s_M=0$ unless $M=K_{3,3}$. Even then $s_M\le1$, since
two such singletons have a common black neighbor $u$ and distinct
white neighbors joined by four edges in $M-u$. For $p=3,4$
Lemma~\ref{core} gives $e(D[V(M)])\le12,16$, respectively.
Thus $\ell(M)\le3$ for $p=3$ and $\ell(M)\le4$ otherwise,
giving $c(M)=p+6-2\ell(M)-s_M\ge2$.
For $t=5$ there are no such singletons. In (I), or in (II) with $j\le1$, the
edges within each part form a matching by Lemma~\ref{ten:trip}. For $j=2$ denote
the ends of the missing edges on one side by $a_1,a_2$ and the other two vertices
by $a_3,a_4$. Each of the triples $a_i,a_3,a_4$ for $i=1,2$ spans at most one edge,
and there may also be the edge $a_1a_2$. Thus $d(M)\ge3$ and $c(M)\ge4$.

For $t=6$ we have
\begin{equation}\label{sm:single}
       s_M\le3,\qquad d(M)=11|M|-36-2e(D[V(M)])\ge s_M+1 .
\end{equation}
Indeed, given four vertices $w_1,\ldots,w_4$ in $S_M$, choose three rows to form
a path $x_1w_1x_2w_2x_3$, taking the common neighbor $x_2$ first. Denote the
remaining row by $x_4$. If the triples of columns adjacent to $w_3,w_4$ differ,
choose two columns from each, all four distinct, and use
$x_3y_1w_3y_2x_4y_3w_4y_4x_1$. For a common triple $\{y_1,y_2,y_3\}$ take
another column $y_4$ and use $x_3y_4x_4y_1w_3y_2w_4y_3x_1$. Both give a 12-cycle.

Apply Lemma~\ref{core} to $V(M)\cup S_M$. Each singleton adds six edges, so if
this set is proper the second inequality in~\eqref{sm:single} follows. Otherwise
$p=N-4-s_M\ge11$ and $d(M)\le s_M$. Thus the columns $Y$ satisfy
\[
             e(D[Y])\ge\ell(M)-6\ge(3p-7)/2\ge p+2 .
\]
Hence they contain one or more disjoint paths totaling four edges. Indeed, if there is
no path of length three, each component is a star or a triangle and there are at
most $p$ edges. Take a path $abcd$ of length three. If the required paths do not
exist, there is no edge outside this path, no outside vertex sees $a$ or $d$, and
none sees both $b,c$ by insertion. This gives at most $6+p-4$ edges. Equality
gives a clique of order four with an outside neighbor, still yielding a path of
length four. Add trivial paths on unused columns to make four paths. Use the rows to
join them into a 12-cycle. This proves~\eqref{sm:single}, so again $c(M)\ge2$.

For $t=4,5,6$ suppose a tree path uses $M$. For $t=4$ consider
only paths corresponding to edges. Write $x,z$ for the ends of
the segment in $M$ and $q\ge1$ for the number of other segments.
In (I) we may contract an edge within a part, take an alternating
path between the images of $x,z$ through the contracted vertex and
expand. It suffices that the images be distinct and that we can
include the prescribed vertices in the two parts of the path.

For $t=4$ we now have $s_M=0$. Indeed, if $w\in S_M$, then
$M=K_{3,3}$. For $x,z$ of the same color, one sees $w$ and the
other sees a neighbor of $w$ of the other color, giving length
three. For different colors use $xuwvz$ with $u,v$ distinct
neighbors of $w$ avoiding $x,z$, of the colors of $z,x$, respectively.
The other segments give four and three modulo eight, respectively,
a contradiction.

If $x,z$ have different colors, any edge within a part gives length
four. In (I) take two vertices in each part after contraction.
In (II), say the edge is in the part of $x$. If it meets $x$, use
three edges from its other end to $z$ avoiding $x$. Otherwise orient
it toward a neighbor of $z$ and reach its first end from $x$ via a
common neighbor other than $z$. For an edge between blocks the other
segments give $2t-5$ modulo $2t$, and for a singleton ($t=6$) they
give six, by~\eqref{sm:sets} and the sums in Lemma~\ref{r20:forest}.
Thus $\ell(M)=0$.

Let $x,z$ have the same color. For $t=6$ any edge within a part
other than $xz$ gives five by contraction, since both parts retain
at least three vertices. The other segments give six for an edge
and five for a singleton, so $\ell(M)\le1$.

For $t=4,5$ an edge within the opposite part gives both three and
five. This follows by contraction in (I). In (II) orient it as $uv$
to obtain $xuvz$, possible since the missing edges are independent.
Replace $vz$ by $vrhz$, choosing $r$ of full degree outside $\{x,z\}$
in their part if possible. Otherwise $z$ has full degree and we take
any such $r$ seeing $v$. In either case $r,z$ share a neighbor $h$
outside $\{u,v\}$. Also an edge from $x$ or $z$ to a third vertex
in their part gives three, using a common neighbor in the other
part, which exists in (II) since the missing edges are independent.

For $t=4$ the other segments always give four modulo eight, so length
three is impossible in $M$. Hence all edges within parts are $xz$
or disjoint from it in its part. Two disjoint from it would require
a part of size at least five, where only one edge is possible. If
$xz$ and a disjoint edge occur, use length five by contraction for
$q=1$ and length one for $q\ge2$, completing to seven by two and
six, respectively. Thus again $\ell(M)\le1$.

For $t=5$ the other segments give four for $q=1$ and six and eight
modulo ten for $q\ge2$. Thus length five in the first case, and
one and three in the second, are impossible. Again all edges within
parts lie in the part of $x,z$. In (II) there are at most two for
$j\le1$ and at most three for $j=2$, so $d(M)\ge8$. In (I) these
edges form a matching. For $q\ge2$ they avoid $x,z$, giving
$2\ell(M)\le p-2$. For $q=1$ two edges would require at least four
vertices in this part, so contracting one other than $xz$ would
give length five. Thus $d(M)\ge6$, with equality only for $K_{3,3}$
and $q=1$, with the two ends and the joining vertex of the same color.

Root the incidence tree at any block $M_0$. Assign each path to a block
on it farthest from $M_0$, breaking ties arbitrarily. Each path uses at
least two blocks, so none is assigned to $M_0$. For $M\ne M_0$ let $l_M$
and $f_M$ count the paths assigned to $M$ for edges and singletons,
respectively. We show that $2l_M+f_M\le c(M)$.

Write $l=l_M$, $f=f_M$ and suppose $l+f>0$. Restrict the tree to the
blocks at distance at most that of $M$ from $M_0$, together with their
vertices. This gives a connected union with end-block $M$. Write $z$
for its cut vertex in $M$ and $H$ for the union of its other blocks.
Every assigned path lies in this tree with ends in $M-z$ and $H-z$.
In particular, for a singleton one of its two blocks is $M$ and the
other is in $H$. Lemma~\ref{r20:forest} gives $l\le4$, and $l\le3$ for
$t=4$. For $t=7$ this suffices since $f=0$ and $c(M)\ge9$.

For $t=4,6$ we show that $f\le1$. Suppose two singletons $w,w'$
are assigned to $M$. Choose their respective neighbors $x,x'$ in
$M-z$ and $y,y'$ in $H-z$. First suppose $t=6$ or $x,x'$ have
opposite colors. We may take the four neighbors distinct. Indeed,
for $t=6$ each triple loses at most one vertex, and for opposite
colors both pairs are already distinct. Join the pairs in $M-z$
and $H$, respectively. For $t=6$ use lengths four and four modulo
12 for equal colors, three and five for opposite colors. For $t=4$
use the edge $xx'$ and length three modulo eight in $H$. For the
latter, one block gives three, two give $1+2$, and at least three
give every odd residue. With $xwy,x'w'y'$ this gives a forbidden cycle.

It remains that $t=4$ and both singletons have their black
neighbors in $M$. The two pairs share a vertex $u$ since the
part has size three. Take distinct white neighbors $v,v'$ of
$w,w'$ in $H$. If the block path from $v$ to $v'$ does not use
$u$ as a joining vertex, at most one block on it loses $u$ on
deletion. If all segments are even their ends are white, so each
still admits two and four. Their sum can be four modulo eight
for any number of segments. Otherwise at least two segments are
odd, both admit one and three and one also admits five, giving
all even residues. Either way we close $vwuw'v'$ to a forbidden
cycle.

If $u$ is a joining vertex then $u=z$. We may assume $x,x'$ are
distinct, since otherwise we could take $u=x$ above. On either
side of $z$ the block path has an odd segment. Without deletion
these two segments give all even residues for the sum, in
particular two modulo eight. Join $x,x'$ by two edges in $M-z$
to obtain a forbidden cycle. This proves $f\le1$.
For $t=6$, $\ell(M)\le1$ and $s_M\le3$ give $c(M)\ge16>2l+f$. For $t=4$ use
$2l+f\le7\le c(M)$ when $l>0$, since then $\ell(M)\le1$. Otherwise $f\le1<c(M)$.

For $t=5$ we have $f=0$ and $c(M)\ge7$. If $l=4$ and $d(M)=6$,
then $M=K_{3,3}$ and every assigned edge joins vertices of the
color of $z$ in two blocks meeting at $z$. By Lemma~\ref{r20:forest}
the four leaves form one part of a $K_{3,4}$ block in $H$.
Each leaf also shares a block with $z$. By the tree property all
five vertices lie in the same part of this block, a contradiction.
Hence $2l\le c(M)$ also for $t=5$.

Each path is counted only at its assigned block. Since no path was
assigned to $M_0$ and $c(M_0)\ge2$, summing gives
\[
 \sum_M c(M)\ge 2+\sum_{M\ne M_0}(2l_M+f_M)
        =2+2b(U)+s(U)-\sum_Ms_M.
\]
This is~\eqref{cuts:target}, proving the theorem.
\end{proof}

\section{Proofs of the main results}\label{sec:conclusion}

Put $b_*=2\lfloor t/2\rfloor$ except that $b_*=t+1$ for $t=7,9,11$.
We consider an even cycle of maximum length in $(b_*,2t)$ or,
if none exists, one of minimum length greater than $2t$.

\subsection{Cycles of length at least twelve for \texorpdfstring{$k\ge16$}{k at least 16}}\label{r19:small}
We first give a consequence of Corollary~\ref{pent:average} applying
both to short and to long cycles.

\begin{lemma}\label{cy:one}
Let $8\le t\le11$, let $D$ be as in Lemma~\ref{core} and let $C$
have length $c=2h\ge12$. Suppose every position has an external
neighbor, $Z=D-C$ is 2-connected with no 2-connected bipartite
subgraph of minimum degree at least $t-2$, and
$e(Z)+p(Z)\ge(t-.5)z$, $z=|Z|$.
Then some $v\in Z$ has $s_v\ge2$. If $t=11$ and $c\le20$, we may
choose $v$ with $s_v\ge3$ or with two indices differing by
$2(h-5)$ modulo $c$.
\end{lemma}
\begin{proof}
Suppose otherwise. Put $M=2$ for $t=11,c\le20$ and $M=1$ otherwise.
Thus $\delta(Z)\ge t-M\ge t-2$, so $Z$ is nonbipartite. Put
$A=\{d:0<d<c,\ d\equiv h\pm\lfloor t/2\rfloor\pmod{2t}\}$.
Then $|I_v-A|=s_v|A|$ for every $v\in Z$. Indeed, for $M=2$
we have $A=\{h-5,h+5\}$ and the two translates of $I_v$ are disjoint.
Hence the sets $T_{i+d}$ for $d\in A$ are pairwise disjoint,
so $|S_i|\ge|A|\ge2$ in Corollary~\ref{pent:average}.
Since $\lceil t/2\rceil+3\ge t-2$ and $p(Z)\le Mz$,
\eqref{pent:av} with $G=Z$, $\epsilon=1$ gives
\[
 a_t(z-2)+6\ge e(Z)+\frac{|A|+1}{c}p(Z)
 \ge\left(t-.5-M+\frac{M(|A|+1)}{c}\right)z .
\]
The last coefficient is at least $a_t$, a contradiction.
For $M=2$ we have $8.5+6/c>8.75$. For $M=1$ only
$t=9$ needs checking, when $(|A|+1)/c\ge3/32$ suffices.
Indeed the positive offsets $4,14,22,32,\ldots$ from $h$ have
gaps at most ten. If $q=|A|/2$ of them are less than $h$, then
$h\le10q+4$ and $(2q+1)/(2h)>1/10$.
\end{proof}

\begin{theorem}\label{smad:long}
For $t\ge8$ the graph $D$ of Lemma~\ref{core} contains no even cycle
of length $c\ge12$ with $b_*<c<2t$.
\end{theorem}
\begin{proof}
Suppose such a cycle exists. Among the longest even cycles of
length less than $2t$ choose $C$ maximizing $e(Z)$. Write $c=2h$.
By Lemma~\ref{smad:all}, $8\le t\le11$, $Z=W$, and every
position has an external neighbor, some at least two. Thus $Z$
is 2-connected by Theorem~\ref{r22:mainblock}, and
Lemma~\ref{smad:nobip} excludes a 2-connected bipartite subgraph
of minimum degree at least $t-2$.

For $t=10$ take $G$ as in~\eqref{r22:sevenfive}, with $g=|G|$ and
$B=n_0(G)$. The graph $Z$ contains the nonbipartite subgraph $X$
from the proof of Lemma~\ref{r31:twoarcs}. Thus~\eqref{cy:common}
with $A=\{h-5,h+5\}$ and $\epsilon=0$ gives
\[
 7.6g+11\le7.5g+.1B+11+2(g-B)/c\le e(G)+2(g-B)/c
 \le(243/32)(g-3)+6,
\]
a contradiction.

For $t=8,9,11$ we have $e(Z)+p(Z)\ge(t-.5)z$ by~\eqref{nn:c}
or, for $t=11$, by~\eqref{outside:base} and $e(C)\le h^2+16$.
Apply Lemmas~\ref{cy:one} and~\ref{r31:forces}. For $t=11$ we
have $14\le c\le20$, and the disjoint translates and the bound
$s_v\le2$ contradict Lemma~\ref{cy:one}.

Thus $t=8,9$ and at least one vertex has two indices. By
Lemma~\ref{r31:forces}, $c=2t-2$ and every such pair is at
distance three. For $0,3\in I_v$ take an external neighbor $w\ne v$ at position one.
Between $v,w$ we get lengths $1,2,c-2,c-1$
after subtracting two. The pair starts have cyclic distance five,
so Lemma~\ref{r30:pairs} gives $e(Z)\le(t-2)(z-2)+1$.
By~\eqref{nn:c} we have $p(Z)\ge1.5z+\Delta+2t-5$, so at least
$z/2+\Delta+2t-5$ vertices have two indices.
There are only $c$ possible pairs and $\Delta>3$, so more than
half the vertices have a repeated pair. Since $\delta(Z)\ge t-2$
and $2e(Z)<2(t-2)z$, some such $x$ has degree less than $3(t-2)$.

Relabel so that $I_x=I_v=\{0,3\}$, $v\ne x$, choosing $w$ as above.
Since each vertex of $Z$ has at most two neighbors on $C$,
Lemma~\ref{et:three} gives 3-connectivity of $Z$. Thus $Z-x$ is 2-connected.
Outside it we obtain the further lengths $3,4$
after subtracting two, via $vp_3xp_0p_1w$ and $vp_0xp_3p_2p_1w$.
Now the pairs starting at $3,c-2$ have cyclic distance seven.
Since $e(Z-x)>(t-2.5)z+\Delta-3(t-2)>(t-3)(z-3)+1$,
Lemma~\ref{r30:pairs} gives a contradiction.
\end{proof}

\subsection{Even cycles of length greater than the modulus}\label{oo:sec}
Let $D$ be as in Lemma~\ref{core}, $t\ge8$, with no even cycle
of length strictly between $b_*$ and $2t$. Since $D$ is 2-connected,
$\delta(D)\ge t$ and $|D|\ge 2t$, it contains an even cycle of
length at least $2t$ by~\cite[Theorem 2]{FGJM} (see also~\cite{VZ}).
Take a shortest even cycle $C$ longer than $2t$. Use the notation
of Section~\ref{outside:both}, writing $m=c=2H$ temporarily.
Put $g=b_*-2$, so $6\le g\le t-1$ and $H\ge g+2$.

\begin{lemma}\label{r19:half}
We have $e(C)\le2m-4$, each position has at least two external
neighbors and each $I_v$ has at most two indices of each parity.
Two indices of the same parity are at distance two.
\end{lemma}
\begin{proof}
A chord between opposite parities closes a cycle of length in
$[H+1,m-2]$ with the longer arc. Thus the chord neighbors of
$p_i$ have its parity. Their span on $C-p_i$ is at most $g$,
since the extreme neighbors with $p_i$ give an even cycle of
length at most $m-2$. This leaves at least $t-2-b_*/2\ge2$
neighbors outside.

Within one parity class two crossing chords and the two pairs
of opposite arcs give even cycles of total length $m+4$, each
of length at most $m-2$, impossible. Within this class at most one chord has span
two, since two such shortcuts give length $m-2$. Drawing the
class as a convex $H$-gon gives at most $H-3$ noncrossing diagonals
and one side. Thus $e(C)\le m+2(H-2)$. Finally two indices in
$I_v$ at even distance $r\ge4$ give an even cycle of length
$m-r+2\in[H+2,m-2]$, and no three have pairwise distance two.
\end{proof}

By~\eqref{outside:base},
\begin{equation}\label{oo:total}
 e(Z)+p(Z)\ge dz+\Delta,\qquad \Delta=(t-2.5)m+4-t^2/2>0.
\end{equation}
Write $n_j(W)$ for the number of vertices of weight $j$ in $W$,
and $n_j=n_j(Z)$. In $W\subseteq Z$ we may clear index sets,
using the resulting weights. If the ends of an $l$-edge path
have indices whose distance $r$ on $C$ has the parity of $l$,
closing along either arc excludes
\begin{equation}\label{oo:dist}
               g+2<l+2+r<m.
\end{equation}
For $r=0$ use the common neighbor, and for $r>0$ we may also
replace $r$ by $m-r$.

\subsubsection{Paths starting in a prescribed set}\label{tf:geo}
\begin{lemma}\label{oo:rot}
In each case below there is a set $M\subseteq U\subseteq W-P$ with
\begin{equation}\label{s9:rot14}
            2i_W(U)\le\ell |U|+2\lceil\ell/2\rceil |P|-|M|.
\end{equation}
\begin{enumerate}
\item $\ell=g$. Fix a parity. Take for $M$ the vertices of weight
at least three having two indices of that parity, and for $P$ the
vertices of weight at most one with no index of that parity.
\item $\ell=g-1$. Take for $M$ the vertices of weight four and
for $P$ those of weight at most two.
\item $\ell=g+1$. Suppose all weights are at most two and every
pair in one $I_v$ has distance congruent to $\pm3$ or $\pm5$
modulo $2t$. Take for $M,P$ the vertices of weights two and zero,
respectively.
\end{enumerate}
\end{lemma}
\begin{proof}
Delete edges within $P$, which do not affect $i_W(U)$.
It suffices that every path of length $\ell$ or $\ell+1$ from $M$
ends in $P$. Indeed let $P'$ be the set of ends for length $\ell$.
For each $y\in P'$ fix such a path $v_0\cdots v_\ell=y$.
Every neighbor of $y$ outside $P$ lies on the path by the
condition for $\ell+1$. For each such $v_i$, rotation at $v_i$ gives $v_{i+1}\in P'$.
Thus these neighbors are nonconsecutive and number at most
$\lceil\ell/2\rceil$.

In $W-P'$ let $J$ be the union of components meeting $M$. In each
such component $K$ a path from $M$ has length less than $\ell$.
Thus each cycle has length at most $\ell$ and every cycle of length $\ell$
contains $M\cap K$, by approaching it from $M$ and following all
but one edge. By Erd\H{o}s--Gallai~\cite{EG} we have
$2e(K)\le\ell(|K|-1)$, with $\ell-1$ replacing $\ell$ if there
is no $\ell$-cycle. Either way $2e(K)\le\ell|K|-|M\cap K|$.
Take $U=J-P$. Adding at most $\lceil\ell/2\rceil|P'|$ edges
from $U$ to $P'$ gives~\eqref{s9:rot14}.

Now let $v_0\cdots v_l$ be a path starting in $M$.
For (1) write $i-1,i+1,j\in I_{v_0}$, where $i\pm1$ have the
specified parity and $j$ the other. If $v_g\notin P$, either it
has an index of the specified parity or it has two of the other.
This gives two distances from a fixed index to indices two apart.
Each is zero or $H$ by~\eqref{oo:dist}, impossible. This also
works for (2). At $v_{g-1}$ each index is at distance one from
every initial index of opposite parity by~\eqref{oo:dist}, since
$H+g+1<m$. Thus in (2) at most one index of each parity is
possible, proving (2).

In (1), suppose $v_{g+1}\notin P$. Since $v_g\in P$ we have
$v_{g-1}\notin P$. At $v_{g+1}$ each index is at distance at least
$2H-g-3\ge H-1$ from every initial index of opposite parity.
Thus at $v_{g-1}$ and $v_{g+1}$ there is at most one index of the
parity of $j$, namely $i$ and $i+H$, respectively, by comparison
with $i\pm1$. Each vertex therefore has an index of the specified
parity. These are at distance at least $H-2$ by comparison with
$j$, contradicting~\eqref{oo:dist} with $l=2$.

For (3) take a shortest path $v_0\cdots v_l$ from $M$ with
$1\le l\le g+2$ and indices $i,a$ at its ends satisfying
$r(i,a)\ge m-l-2$ and $r(i,a)\equiv l\pmod2$, where $r$ denotes
distance on $C$. A counterexample supplies such a path
by~\eqref{oo:dist} since $I_{v_0}$ meets both parities. Thus
$g+2\le H\le l+2\le g+4$. Write $I_{v_0}=\{i,j\}$.
Take $s=l-1$ or $l-2$ with $v_s\notin P$. For $b\in I_{v_s}$
choose $h\in\{i,j\}$ with $b-h\equiv s\pmod2$. Minimality and
\eqref{oo:dist} give $r(h,b)\le g-s\le2$. If $h=i$, then
$r(a,b)\ge m-l-2-g+s\ge g+2-(l-s)$, contradicting
\eqref{oo:dist} with $l-s$.

Hence $h=j$. Since $H\le g+4<2t-5$, we have $r(i,j)\in\{3,5\}$.
The short $p_jp_b$-arc avoids $p_i,p_a$ since $r(i,a)\ge m-g-4\ge8$.
Take the $p_ip_a$-arc disjoint from it, of length
$m-l-2\le q\le l+2$. The arcs, $v_s\ldots v_l$ and
$v_lp_a,v_sp_b,p_jv_0,v_0p_i$ form an even cycle since
$q\equiv l$ and $r(j,b)\equiv s$ modulo two. Its length satisfies
\[
 g+2<m-s+2\le q+r(j,b)+l-s+4\le g+2(l-s)+6\le g+10<m,
\]
a contradiction.
\end{proof}

\begin{corollary}\label{med:dens}
Put $d=t-.5$. For $t=9,11$ take $L=5/2$ and otherwise $L=2$. Set $a=d-L$.
For every $W\subseteq Z$ there is a graph $G\subseteq W$ such that
\begin{equation}\label{nn:F}
e(W)+p(W)\le d|W|+e(G)-a|G|.
\end{equation}
In particular, $Z$ contains a nonempty subgraph $G$ with $e(G)>a|G|$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{oo:rot}(1) for the two parities to obtain $U_0,U_1$.
Among $W,W-U_0,W-U_1$ choose a graph maximizing $F(X)=e(X)-a|X|$ and denote it by $G$.
Write $c=a-(g-1)/2=t-L-g/2$. Averaging $F(G)-F(W)\ge c|M|-g|P|/2$ over the two choices gives
\[
F(G)-F(W)\ge c(n_3/2+n_4)-\tfrac g2(n_0+n_1/2).
\]
Here $n_j=n_j(W)$. Since the left side is nonnegative we may multiply the right side by $2L/g\le1$.
We have $L(t-L)\ge2g$, since for $L=2$ we have $g\le t-2$ and for $L=5/2$ we have $g=t-1,\ t\ge9$.
Thus $2Lc/g\ge4-L$, so
\[
F(G)-F(W)\ge (4-L)(n_3/2+n_4)-L(n_0+n_1/2)\ge p(W)-L|W|,
\]
where the last step follows by comparing the coefficients of $n_0,\ldots,n_4$. For $W=Z$ inequality \eqref{oo:total} gives $F(G)\ge\Delta>0$.
\end{proof}

\subsubsection{Connectivity of the graph outside a long cycle}

\begin{lemma}\label{oo:two}
The graph $Z$ is 3-connected and contains no 2-connected bipartite
subgraph of minimum degree at least $t-2$. It has a nonempty subgraph
$G$ with $e(G)>a|G|$ for $a$ as in Corollary~\ref{med:dens}.
\end{lemma}
\begin{proof}
The last assertion follows from Corollary~\ref{med:dens}. Since
$\delta(Z)\ge t-4\ge4$, if $Z$ is not 3-connected we can delete two
vertices $x,y$ and disconnect it. Let $Q$ be a smallest remaining
component, $q=|Q|$, $V=D-Q$, $v=|V|$. Put $W=Z[Q\cup\{x,y\}]-xy$
and clear the index sets at $x,y$ in $W$. Then $v\ge q+m+2$ and
\[
 dq<i_D(Q)=e(W)+p(W)\le \binom q2+6q,
 \qquad q>2t-12.
\]
Choose $G$ as in the proof of Corollary~\ref{med:dens} for $W$.
Writing $j=|G|$, we have $e(G)>aj-2d$. If $j\ge6$, then $B(G)\ge a+.5$
since $4a-6>2d$. Now $G$ meets $V$ in at most two vertices and
$v-j\ge m\ge2t+2$. Apply~\eqref{r23:bothcuts} with $s=0,\alpha=a,K=2d$,
using $d-a\le\min\{3,(t-4)/2\}$ and~\eqref{nn:F}. We obtain
$(t-7)(t+1)\le t^2/2-2t-9$, contrary to $t\ge8$.
For $j=4,5$ we have $aj-2d>\binom j2$.

Thus $G=W-U$ for one of the sets in Lemma~\ref{oo:rot}(1). Both $x,y$
remain, so $e(G)\le2$. Put $f=4q-p(W)$ and let $n_4$ count vertices of
weight four in $Q$. All of them belong to the initial set in that lemma.
Since $n_4\ge q-f$,
\[
 (d-4)q+f<e(W)\le g(q+2)/2-n_4/2+2,
 \qquad (t-4-g/2)q+f/2<g+2.
\]
For $t\ge10$ the coefficient of $q$ is at least two, an impossibility.
For $t=8,9$ it is one, giving $g-1\le q\le g+1$.
For $t=8$ and $q=5,6$, the bounds $19,23$ on $e(W)$
in~\eqref{se:small} give $f\le1$. The same holds for $q=7$ by
$q+f/2<8$. For $t=9$ the bounds at orders $9,10,11$ are $31,36,41$,
forcing $q=9$ and $f=0$.

Let $M$ consist of the $n_4$ vertices and $P$ of all vertices of $W$
of weight at most two. Lemma~\ref{oo:rot}(2) gives $U\subseteq Q$,
so strict deletion gives
\[
 (d-4)|U|< i_W(U)\le (g-1)|U|/2+g|P|/2-n_4/2 .
\]
This gives $3n_4<g|P|$, whereas $|P|=2$ and $n_4\ge q-f\ge2g/3$.

Finally suppose $J$ is a 2-connected bipartite subgraph of $Z$ of
minimum degree at least $t-2$. Write $H=a_1+a_2+a_3$ with each
$a_i\ge3$ and $a_i\bmod t\in[3,t-3]$. Indeed the sums of three
integers in $[3,t-3]$ fill $[9,3t-9]$, which contains $[t+1,2t-1]$.
Represent $H$ modulo $t$ there, using $t\nmid H$, and add the
remaining multiple of $t$ to one summand.

Choose three positions with successive gaps $H-a_1,H-a_2,H-a_3$.
Each has at least two external neighbors. Two positions of the same
parity have disjoint neighborhoods in $Z$ by Lemma~\ref{r19:half},
since the gaps are at least six. Thus the three positions admit
distinct representatives in $Z$. Link these simultaneously to $J$
by 3-connectivity. Lemma~\ref{r20:color} with $b=t-3$ requires three
different colors, a contradiction.
\end{proof}

\subsection{Long even cycles for moduli 16, 18, 20 and 22}\label{nn:short}
Let $8\le t\le11$ and choose $C$ under the assumptions of Section~\ref{oo:sec}.
Thus $m=2H\ge2t+2$ and every cycle vertex has at least two external neighbors.
By Lemma~\ref{oo:two}, $Z$ is 2-connected, contains no 2-connected bipartite
subgraph of minimum degree at least $t-2$ and has a nonempty subgraph $G$
satisfying $e(G)>a|G|$, where $a=5.5,6,7.5,8$ for $t=8,9,10,11$, respectively.

Apply Lemma~\ref{r20:out14} with $W=Z$, taking paths through $C$.
We may increase $a$ whenever we improve the lower bound on $e(Z)$.
\begin{lemma}\label{nn:triple}
Every vertex of $Z$ has weight at most one.
\end{lemma}
\begin{proof}
We first exclude two indices of the same parity in $I_v$.
By Lemma~\ref{r19:half} they must be at distance two.
First let $t=9$. If a vertex $v$ has at least three neighbors on
$C$, choose three indices $-1,1,d$ with $d$ even and
$0\le d\le H+1$, by reversing the order if necessary.
For $2\le l\le7$ choose a neighbor $w\ne v$ of $p_{H+l}$ outside $C$.
Since $d<H+l<2H-1$, the $vw$-path lengths through $C$ minus $H+2$
include $E=\{\pm(l-1),\pm(l+1),\pm(l-d)\}$.
For $d\equiv0,2,6,8\pmod {18}$ choose $l\in\{3,5\}$ with $l-d\equiv\pm3$.
Then $E$ contains $3,4,14,15$, two pairs starting at distance seven,
impossible for $a=6$. For $d\equiv4$ take $l=7$. Then
$E=\{\pm3,\pm6,\pm8\}$ has $\Delta_1(E),\Delta_2(E)\le6$,
again impossible.
For the negative residues replace $l$ by $9-l$, translating $E$
by nine. Thus every weight is at most two and~\eqref{oo:total}
gives $e(Z)>6.5z$.

Now let $8\le t\le11$ and suppose $-1,1\in I_v$. Put $b=\lfloor t/2\rfloor$
and choose a neighbor $w\ne v$ off the cycle at $p_{H+b}$. Subtracting
$H+2$ gives $E=\{\pm(b-1),\pm(b+1)\}$, two disjoint pairs of difference $2b$ in one parity class,
contrary to Lemma~\ref{r31:twoarcs}(1) with $W=Z$.
Indeed Lemma~\ref{oo:two} gives the hypotheses, using the improved
edge bound just obtained for $t=9$.

Thus every weight is at most two and~\eqref{oo:total} gives $e(Z)>(t-5/2)z$.
Take a vertex $v$ of weight two and write $I_v=\{0,d\}$, where $1\le d\le H$
is odd. For $1\le l<t$ choose a neighbor $w\ne v$ of $p_{H+l}$ outside the
cycle. Since $d<H+l<m$, subtracting $H+2$ from the four path lengths gives
$E=\{\pm l,\pm(l-d)\}$. Write $d\equiv\sigma b\pmod{2t}$ with $\sigma=\pm1$, $1\le b\le t$.
For $1\le r<t$ choose $l\equiv\sigma r\pmod t$.
Up to translation $E=\{\pm r,\pm(r-b)\}$.

For $b=1$ take $r=\lfloor t/2\rfloor$, and for $b\ge5$ take
$r=(b-1)/2$. The two consecutive pairs have starts at cyclic
distance at least $t-2$ and exactly $b$, respectively.
Lemma~\ref{r20:out14} with $a=t-5/2$ excludes distances at least six,
leaving only $b=3,5$.

Now Lemma~\ref{oo:rot}(3) and strict deletion give
\[
 (2t-5)|U|\le2i_Z(U)\le(g+1)|U|+(g+2)n_0-n_2.
\]
Since $|U|\ge n_2$ and $2t-5-g\ge(g+2)/2$, we have $2n_0\ge n_2$.
Thus $n_2-n_0\le z/3$ and $e(Z)>(t-2)z$ by~\eqref{oo:total}.
Now $a=t-2$ excludes $b=5$. For $b=3$ take
$r=\lceil(t+2)/2\rceil$. The gaps of $E$ are
$3,2t-2r,3,2r-6$ in cyclic order, all at most $t-2$.
Also $\Delta_2(E)\le t-2$ since each parity has two terms at
cyclic distance at least four. This contradicts Lemma~\ref{r20:out14}.
\end{proof}

\subsection{The remaining short cycles for moduli 14 and 16}\label{sec:ten16}
Let $(t,c)=(7,12),(7,10)$ or $(8,10)$ and take a longest even
cycle $C$ shorter than $2t$ with $|C|=c$, maximizing $e(Z)$ among ties
if $c=12$. For $c=10$ there is no 12- or 14-cycle.
Use $W$ from Theorem~\ref{r22:mainblock} and let $x$ be the possible
vertex of $Z-W$. Write $S,U$ for the sets of positions with at least
one and at least two neighbors in $W$, respectively, and put
$b=c-|S|$, $u=|U|$. A position outside $S$ is empty.
An edge of $C$ is usable if its ends admit distinct neighbors in $W$.

\subsubsection{A 12-cycle for modulus 14}\label{nj:14}
Here $t=7$ and $c=12$.
\begin{lemma}\label{nine:two}
Let $\varnothing\ne Q\subseteq Z$ have weights at most two,
$R=N_Z(Q)-Q$. Then $e(Q\cup R)>5|Q|-1.5|R|$.
\end{lemma}
\begin{proof}
Let $M,P$ consist of vertices of $Q$ of weights two and one,
respectively, and put $B=(Q\cup R)-(M\cup P)$. Since $e(Q\cup R)>6.5|Q|-2|M|-|P|$
by strict deletion, it suffices that $|M|\le|P|+3|B|$.
Otherwise apply Section~\ref{r22:rotation} on $Q\cup R$, setting
weights in $R$ to zero. Use $a_v=1,L=0$ and costs one on $M\cup P$,
three on $B$. Take $T,F,A$ as there. Write $q=|A|\le6$. Each vertex
of $A$ has degree at least five in $F$, so $q>1$ by~\eqref{sm:rotsum},
which gives $K\le2q-r-1$.

In the cycle case $Y=N_Z(A)-A$ has cost at most $q-1$. Thus
$4.5q<i_Z(A)\le\binom q2+q(q-1)$ gives $q\ge5$.
For $q=6$, $Y\subseteq B$ by~\eqref{fr:closed}, so $|Y|\le1$,
impossible. For $q=5$, $e(A,Y)\ge13$, hence $3\le|Y|\le4$ and
$Y\cap B=\varnothing$. The three highest degrees into $A$ are at
least $3,3,2$, since $5+2+2+2,5+5+1+1<13$. On these three vertices
and $A$, each vertex of $A$ has degree at least four. Adding nonedges
of degree sum at least seven preserves traceability by~\cite{BC}
after adjoining a universal vertex. Complete $A$, then join the three
vertices in order to all of $A$. This gives a Hamilton path, of weight
at least thirteen originally, contrary to~\eqref{fa:path}.

Otherwise form the graph $H$ on the $r$ possible ends, joining
simultaneous ends. Let $p_v$ count the neighbors of $v$ off the path,
$l$ their union size. For $uv\in E(H)$ rotation gives
$p_v\ge6-r$, $p_u+p_v\le l$, $d_H(u)\ge5-p_v$.
For $q\le5$, $l\le K\le9-r$, and for $q=6$ these neighbors have
weight zero by~\eqref{fa:path}, so $3l\le11-r$. Thus
$d_H(u)+d_H(v)>r$, giving a triangle. Its off-path neighborhoods
are pairwise disjoint, so $3(6-r)\le l$. This gives $q=r=5,l\le4$
or $q=r=6,l\le1$. Two triangle vertices satisfy $p_v=6-r$, making
all their neighbors universal. Hence $H$ is complete, so $l\ge r(6-r)$ and $q=r=6$.

Thus $A$ is independent, as any edge would close a path. Between $A$
and the five intervening vertices at most one edge is missing, since
$l\le1$. Any two vertices of $A$ admit lengths $2,4,\ldots,10$
by alternating, filling gaps at the possible missing edge first.
Distinct indices of the same parity at two such vertices therefore give
a 14-cycle, using an arc of length $d$ and a path of length $12-d$.
If one vertex uses just one parity, the other five must use just
the opposite parity, again impossible. Thus all have the
same two indices. Adjoin either cycle neighbor to the intervening
vertices, contradicting Lemma~\ref{lem:xii-five}.
\end{proof}

\begin{lemma}\label{fr:rank}
Any two vertices of $W$ admit lengths differing by two
modulo fourteen in each parity.
\end{lemma}
\begin{proof}
By Theorem~\ref{r22:mainblock} and Lemma~\ref{fr:pure}(1) with
$a=4.5$, we may assume $W$ contains a 2-connected bipartite subgraph
$H$ of minimum degree five or more.
Suppose three vertices of weight at least three are linkable to $H$.
Color each by its link length plus terminal color modulo two.
By~\cite{COY} each pair admits four lengths in steps of two of parity
the sum of their colors. For distances $d$ of this parity between
indices, add $2+d$ and, for $d>0$, $14-d$. A largest gap at most
eight gives a forbidden cycle. Hence equal colors exclude distance two
and cannot have zero together with four or six. Different colors
exclude three and cannot have one and five together.

Choose a parity occurring twice or more at each start. Two starts $v,w$
have the same sum of color and chosen parity modulo two. If the chosen
parities differ, all cross distances between the two pairs are one,
or all five, impossible since two positions have at most one common
position at either fixed distance.
Thus the chosen parities are say even, and the two sets of even indices
are disjoint and nonadjacent in the 6-cycle in steps of two. Each has
size at least two, so they are say $\{0,2\},\{6,8\}$. Choose odd
$a\in I_v,b'\in I_w$, necessarily distinct.

If the third start has the same color, its indices are odd and at distance
four or six from each of $a,b'$. These two sets of three positions
are distinct, so there are at most two choices.
For the other color, avoiding distance three leaves only one and seven
as odd indices. Index one gives distance one in both directions
to $0,2$, so any even index must be at distance one from $a$, violating
\eqref{ec:cross}. Index seven is symmetric. With all indices even, their
distances from $a$ are all one or all five, again impossible.

By Menger's theorem some $S\subseteq Z$ of size at most two leaves
the union $Q$ of components of $Z-S$ meeting $H$ with weights at most
two. Thus $|Q|\ge8$ and $e(Q\cup S)>5|Q|-3$ by Lemma~\ref{nine:two}.
Deleting the possible vertex outside $W$ costs at most one edge, leaving
$Y$ with $e(Y)>5(|Y|-3)$. Apply Lemmas~\ref{smad:nobip}
and~\ref{fr:pure}(1) at five.
\end{proof}
\begin{lemma}\label{na:external}
For this $W$ no set $E$ as in Lemma~\ref{r20:out14} contains
a translate of $\{1,5,7,11\}$, $\{0,2,4,8,10\}$ or $\{2,3,9,10\}$.
If $\{2,10\}\subseteq E\subseteq[2,11]$, some parity class has
at most three terms. If $\{1,11\}\subseteq E\subseteq[1,12]$,
then $|E|\le7$.
\end{lemma}
\begin{proof}
By Lemma~\ref{fr:rank} the complement in each parity class must
contain a pair of difference two. This excludes the first two sets.
Use Lemma~\ref{r20:out14} for the third. If $2,10\in E\subseteq[2,11]$
and both classes have at least four terms, eleven occurs since otherwise
$2,3,9,10$ occur. Thus the gaps are at most five overall and eight within
either parity, impossible. Finally for $1,11\in E\subseteq[1,12]$
at most four odd terms occur, since thirteen is isolated in the odd
complement. Apply the last bound of Lemma~\ref{r20:out14}.
\end{proof}
\begin{lemma}\label{na:edge}
We have $Z=W$, a usable edge and no empty position.
\end{lemma}
\begin{proof}
Suppose $x$ is a leaf with neighbor $w\in W$.
For $p_j\in U$ apply Lemma~\ref{na:external} to
$E_j=(I_x-j)\cup(j-I_x)$ modulo twelve in $[0,11]$,
going from $w$ via $x,C$ to a neighbor of $p_j$ in $W-w$.
Thus one and five cannot both be distances from $j$ to $I_x$.
Nor can two and four if $j\in I_x$. As in the case $t=8$ in
Lemma~\ref{smad:all}, four indices of one parity would give $u\le4$.
Hence $I_x$ has three of each parity since $s_x\ge6$.
For $p_j\in U$ neither $j\pm2$ can occur in $I_x$, since otherwise
the opposite parity must avoid $j\pm3$ by exclusion of $2,3,9,10$,
without using one and five together. Thus in each class $U$ has at
most as many positions as there are pairs at distance four among the
three missing positions. As $u\ge5$, one class has three pairs.
Its present and missing positions alternate, giving distances one and
five at every position of the other class.

Suppose there is no usable edge. Both neighbors of every position in
$U$ are empty, so $u\le h$, $b\ge u$, with equality in the second
only for $u=h$ by invariance under shifting by two. Substitution in
\eqref{na:count} gives $u=b=h=6$. Say the odd positions are empty.
Omit an odd position and number the remaining path
$0,\ldots,10$. Let $N$ be the neighbor indices of the omitted vertex
or the isolated $x$. If $|N|\ge7$, the ends admit two, ten and
$12-d$ for all positive differences $d$ of $N$.
Four indices of one parity give at least three positive even differences,
with equality only for a progression, whose span cannot be ten.
Including length two gives at least four even lengths. Hence by
Lemma~\ref{na:external} there are at most three positive odd differences.
For the even and odd parts $A,B$ of $N$, we obtain
$6\le|N|-1\le|A-B|\le6$, so $|N|=7$.
If $x$ exists it misses some odd position, since otherwise substituting
it for an even one increases $e(Z)$. Omitting this odd position gives
$d_D(x)=7$. Thus every odd position has seven or more neighbors on $C$
by independence of vertices of degree seven.
Taking $N$ for the omitted vertex gives $0,10\in A$.
If $|B|\ge2$, equality forces progressions of common even difference
dividing ten and less than ten, whence $|A|=6$, impossible.
Thus $|A|=6$. Every odd position sees all even positions, contrary
to Lemma~\ref{lem:xii-five}.

At a usable edge an isolated $x$ would give at least seven
further lengths in $[2,12]$ by Lemma~\ref{sm:degree}, contrary
to Lemma~\ref{na:external}. Hence $Z=W$.
If a position is empty, number it zero and let $N\subseteq[1,c-1]$
be its neighbor indices.
Cutting at a usable edge splits $N$ into nonempty left and right parts
$A,B$. The ends admit one and $1+B-A$ via zero. Thus
$7\ge1+|B-A|\ge |N|\ge7$ by Lemma~\ref{na:external}.
All empty positions have degree seven, so are independent.

We record a consequence of $0,1\in I_v$ after relabeling. Then $p_{10},p_3$ have no
external neighbor other than $v$, since another gives $2,3,9,10$
after subtracting two from the external lengths.
If $p_2$ has another, we obtain $1,2,10,11$. As $p_3$ has at
least six cycle neighbors it sees some $p_j$, $6\le j\le11$.
Going backwards from $p_0$ or $p_1$ to $p_j$ then via $p_3$ to $p_2$ adds
$14-j,15-j$. For $j=6,11$ this gives a translate of $2,3,9,10$.
Otherwise the largest gap is at most five overall and eight within
either parity, again impossible. Thus $p_2$ and by reflection $p_{11}$
also attach only to $v$.

Return to zero empty. An unusable edge with nonempty ends
excludes six consecutive positions from $U$. Excluding even one more gives $u\le5$ with
$e(U)\ge3$ at equality, impossible by~\eqref{na:count} since $b>0$.
Every edge on $p_2\cdots p_{10}$ with nonempty
ends is usable. Otherwise its six positions include zero, leaving
$p_2p_3,p_9p_{10}$, but then $p_1$ or $p_{11}$, both nonempty, gives
a second consecutive unusable edge.

Two consecutive terms of $N\cap[2,10]$ would give a usable edge,
so equality forces $A,B$ to be progressions of the same difference.
Five such gaps and one unit gap cannot sum to ten. Thus
$N\cap[2,10]=\{2,4,6,8,10\}$. Positions $3,5,7,9$ are empty,
since otherwise cutting at the preceding edge again forces two such
progressions although one has gaps one and two. Applying the description
at three forces adjacency to nine, impossible.
\end{proof}
\begin{lemma}\label{nc:mixed}
Every vertex of $Z$ has weight at most one or has
exactly two neighbors at distance two on $C$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{r31:forces}, for incompatible $i,j$ each
of $j-i,i+j$ forces the other. A consecutive pair would propagate
along $C$ by the chord argument in Lemma~\ref{na:edge},
contradicting $u>0$. Distances four and six force consecutive indices using
$i=1,j=5$, and five does so using $i=2,j=3$ by
Lemma~\ref{na:external}. Thus all distances are two or three,
precluding three indices. By Lemma~\ref{nine:two}, $e(Z)>5|Z|$.
Now $i=1,j=2$ are incompatible by Lemma~\ref{r30:pairs} at distance
five, excluding three as well.
\end{proof}
\subsubsection{A 10-cycle for modulus 14 or 16}\label{ec:c10}
Here $c=10$. The following arguments apply to every 10-cycle of $D$.
\begin{lemma}\label{r20:tendif}
We have $Z=W$, $b=0$, and each $I_v$ lies in one parity class
or consists of two opposite indices.
\end{lemma}
\begin{proof}
By Theorem~\ref{r22:mainblock}, Lemma~\ref{r20:out14} applies, in particular
to lengths in $D-W$ between ends of a usable edge by appending the two
joining edges. Thus $1,2,8,9$ cannot occur together, nor for $t=7$
can $1,4,9,10$ by the gap bound. By~\eqref{na:count} we have $|S|\ge6,7$
for $t=7,8$, respectively.

If $x$ is isolated, $I=I_x$ has size at least $t$, so $x$ can be
inserted into at least four edges. Thus any two consecutive nonempty
positions form a usable edge, since inserting two vertices would give
a 12-cycle. Break $C$ at any such edge and number the path from zero
to nine. Each positive difference $d$ in $I$ gives length $11-d$ via
$x$. For $d=1,3$ such a difference occurs since $2|I|>10+d$.
Thus the ends admit $1,8,9,10$, so cannot both belong to $I$.
For $t=8$, $|I|\le5+b\le8$, leaving four consecutive positions
in $I$. For $t=7$ difference seven would give length four, so
$\{0,7\},\{1,8\},\{2,9\}$ each miss a position. Hence $|I|=7$
and $3,4,5,6\in I$. In either case one of the middle positions
of four consecutive neighbors is empty. Substitute $x$ there.
The displaced vertex is isolated outside and hence also has degree
$t$ by the same argument, contrary to strict deletion.

If $x$ is a leaf with neighbor $a$, no $j\in U$ is at distances one
and two from $I_x$, as the paths from $a$ via $x$ to a neighbor in
$W-a$ of $p_j$ would give $1,2,8,9$ up to translation.
Thus the unions $(I_x+r)\cup(I_x-r)$, $r=1,2$, cannot both have size
eight or more, since their intersection would meet $U$. Each gains
at least one position per partly occupied parity class, as both shifts
$2r$ generate the even class. Since $s_x\ge t-1$, this forces $t=7$,
with $I_x$ say all odd indices and zero. Then $\pm1,\pm2$ have no
neighbors in $W-a$ and miss $a$ as well by insertion of $a,x$ in
one edge. Thus $b=4,u=6$ by~\eqref{na:count}. All four empty positions
have degree at least seven on $C$, since neighbors of $x$ have degree
at least eight in $D$.

Suppose $b>0$, including the leaf case. Every empty position has
at least $t$ neighbors on $C$ and must miss one end of every usable
edge on a 9-cycle in $D[C]$, to avoid $1,2,8,9$. If two such edges
are disjoint, then $t=7$ and all empty positions are pairwise adjacent
of degree seven on $C$. Thus $b=1$, by strict deletion of any two if $b\ge2$,
taking $2,-2$ in the leaf case.

Suppose an empty position sees one at distance two. Skipping the
intervening vertex gives a 9-cycle containing all but at most one
usable edge. If $b=1$, the empty position misses at most two
others, so there are at most five usable edges. If $b\ge2$, there
are at most three. But there are at least
$10-2b-\max\{0,9-b-u\}$ since unusable edges in $S$ lie in $S-U$.
For $b=1$ this forces $u=5$ and the four positions in $S-U$
consecutive, giving $e(U)\ge3$ contrary to~\eqref{na:count}.
For $b=2,3$ we get at least four usable edges, except possibly when
$b=3,u=5$. Then $e(U)=0$ by~\eqref{na:count}, so $U$ alternates
and all edges in $S$ are usable. If $b=4$ then $S=U$, with four
usable edges from three to seven in the leaf case. Otherwise the
empty positions $A$ satisfy $e(A)+e(A,U)>26$, leaving at most three
missing edges to $U$. Every pair in $U$ shares a neighbor in $A$,
impossible since at least two edges are usable and one lies on the 9-cycle.

Thus $t=7$ and every empty position misses exactly the two at distance two.
In the leaf case $2,-2$ are adjacent of degree seven, impossible.
Otherwise all empty positions have degree seven and are independent.
Take zero empty. For $j=5,6,7$ positions one and $j$ are nonempty.
They admit two and three via zero to $j$ or $j-1$, and eight and nine by going
forward to $j-2$ or $j-1$, via zero to nine, then backwards to $j$.
Lemma~\ref{r30:pairs} with $d=6$ excludes distinct external neighbors.
Thus $1,5,6,7$ and by reflection also nine are outside $U$,
contrary to $u\ge5$.

Hence $Z=W$ and $b=0$. If $i,i+1\in I_v$, at $i-1,i+2$ the only
possible external neighbor is $v$, since otherwise the two arcs from
each index give $1,2,8,9$. Iteration contradicts $u\ge5$.
Indices at distance three likewise force an intermediate index into $I_v$.
Thus opposite parities require distance five, excluding a third index.
\end{proof}
Let $B,P,M$ consist of
vertices of weight zero, one and at least two, respectively. Color a
vertex by the parity of its indices if defined and unique. A path of
length two in $Z$ excludes indices at distance two at its ends.
Thus same-colored members of $M$ with a common neighbor have identical
index sets, a pair at distance four. Indeed, in one parity class the
complement of a pair shifted by $\pm2$ has at most two positions,
with equality only in this case.

\begin{lemma}\label{rt:not}
Every vertex of positive weight is colored and $Z$ contains no
2-connected bipartite subgraph of minimum degree at least six.
\end{lemma}
\begin{proof}
For such a subgraph three consecutive positions have rank at most two
by Lemma~\ref{r20:color} with $b=5$. Consecutive pairs are linkable by
Lemma~\ref{r20:tendif}, so Corollary~\ref{r20:row} gives rank at most
two, contrary to connectivity.

Suppose $T=\{v:I_v=\{0,5\}\}\ne\varnothing$. Put
$A=\{0,5\},D'=\{1,4,6,9\}$ and $E=\{2,3,7,8\}$.
For $x\in Z-T$, the lengths to any vertex of $T$ via $C$, minus two,
include each of $A,D',E$ met by $I_x$. By Lemma~\ref{r20:out14}
the last two cannot both occur. Let $S$ consist of vertices meeting
$E$ or both $A,D'$. It is nonempty by Lemma~\ref{r20:tendif}.
Give them labels $1+E$ or $1+(E-2)$, respectively, since $E-2\subseteq A\cup D'$.

Add a terminal $y$ adjacent to $T$. No label plus a path length to
$y$ gives zero, by replacing the last edge with a path via $C$.
Adding another vertex adjacent to $y$ and $S$ gives a 2-connected
graph since $S,T$ are disjoint. In Corollary~\ref{sm:whole} use the
weight in the proof of Lemma~\ref{r29:transfer} for the two consecutive
pairs at distance five in Lemma~\ref{r30:pairs}. Each label set has
weight two, giving $e(Z)+|T|+|S|\le(t-2)z$.

An index set of size at least three lies in one parity and cannot meet both
$D',E$, so weights are at most three and triples belong to $S$. Outside
$T\cup S$ only $\{4,6\},\{9,1\}$ are possible pairs,
as~\eqref{ec:cross} excludes $\{1,6\},\{4,9\}$.
Write $U$ for the vertices with these two possible pairs or weight three.
By~\eqref{nn:c},
$z/2+9.5\le\sum s_v-z-|T|-|S|\le|U|$.
But each vertex sees at most one member of $U$ of either color,
so $4|U|\le(t-3)|U|\le2z$, impossible.
\end{proof}

Let $R$ consist of vertices with a pair at distance four as index set,
$H$ those of weight at least four, and $F$ the union of same-colored
pairs in $M$ sharing at least two neighbors in $B\cup P$.

\begin{lemma}\label{rt:pay}
These pairs are disjoint, $F\subseteq R$, $|H|\le|B|$ and
$|H|+|F|\le|B|+|P|$. If $X\subseteq M$ has one color and contains
at most one vertex of each pair, then
$i_Z(X)-|N_{Z-X}(X)|\le\tfrac32|X\cap(R-F)|$.
\end{lemma}
\begin{proof}
If $0,2\in I_v$ and $vy\in E(Z)$ then $I_y\subseteq\{5,7\}$.
Indeed substituting $v$ for $p_1$ makes every index of $y$ odd
by Lemma~\ref{rt:not}, while $9,1,3$ are excluded by~\eqref{smad:shift}.
If also $6\in I_v$, then $I_y=\varnothing$. Every four positions of
one parity contain a translate of $\{0,2,6\}$, so $N_Z(H)\subseteq B$.

For $I_v=\{0,4\}$ each neighbor in $M$ lies in $R$ of the same color,
since $1,3,5,9$ are excluded and we have treated distance two.
Suppose $v,w\in M$ of one color share a neighbor $y$, so
$I_v=I_w=\{0,4\}$ up to symmetry. Replacing $p_1,p_2,p_3$ by $v,y,w$
excludes any neighbor of $v,w$ in $M-\{v,w,y\}$, since it retains an
even index and gains an odd one. Thus $Z[R]$ contains no path of length
three and consists of stars and triangles.
Nor can two same-colored members of $M$ be joined by a four-edge path
in $Z$, since indices at distance two or four would give a 14- or
12-cycle, respectively. Hence a member of $M$ can share neighbors in
$B\cup P$ with several others of its color only via a single common
neighbor. This proves disjointness.

Each member of $F$ has at least $t-3\ge4$ neighbors in $B\cup P$,
each of $H$ at least two in $B$. For each color a vertex sees at
most one member of $H$ or two of $F$, never both. Thus $|H|\le|B|$
and $2|H|+2|F|\le e(H,B)+e(F,B\cup P)/2\le2(|B|+|P|)$.

The loss $i_Z(X)-|N_{Z-X}(X)|$ counts edges inside $X$ and all but one
edge at each outside neighbor. Only $X\cap(R-F)$ contributes.
In a component of $Z[R]$ of order at least three, no vertex can share
a neighbor in $B\cup P$ with another of its color in $M$, since then
each could see only the other in $M$. In a star the loss is at most
the number of selected leaves. In a triangle selecting one, two or
three costs zero, two or three edges. Smaller components cost at
most half an edge per selected vertex on average and at most one more
at shared neighbors in $B\cup P$.
\end{proof}

\subsubsection{Identifying vertices}
In all three cases we now identify some vertices of $Z$ into one end
of a path, counting parallel edges only once.

\begin{lemma}\label{fr:quotient}
Suppose $Z$ is 2-connected with no 2-connected bipartite subgraph
of minimum degree at least six. Let $\varnothing\ne X\subsetneq Z$,
$Y=Z-X$, $y\in Y$, $i\in I_y$. Then $e(Y)+|N_Y(X)|\le a|Y|$,
improving to $a(|Y|-3)+6$ if $d_Y(y)\ge4$, in either case below.
\begin{enumerate}
\item $t=7$, $a=5.25$ and every $I_x$, $x\in X$, meets both
$\{i\pm1\}$ and $\{i\pm3\}$.
\item $a=103/16$ and every such $I_x$ meets $\{i\pm r\}$,
where $r=h-\lfloor t/2\rfloor$.
\end{enumerate}
\end{lemma}
\begin{proof}
It suffices to bound $e(A)+|N_A(X)|$ for each component $A$ of $Y$
of order $m$ by $am$, improving to $a(m-3)+6$ if $y\in A$, $m\ge5$.
For $m\le4$ use $\binom m2+m\le am$.

For $y\in A$ take $v=y$, $P=y$, $X'=X$. Otherwise let $P$ be a shortest
path from $y$ to $N_X(A)$, ending at $v$. Then $X'=X-\{v\}$ still
sees $A$ by 2-connectivity. Add to $Z[A\cup\{v\}]$ a vertex
$u$ with neighborhood $N_A(X')$, giving $J$. Then $J+uv$ is
2-connected since every component of $A-w$ for $w\in A$ still sees
$X$. Every $uv$-path lifts to a path from $X'$ and extends along $P$
to $y$, since for $v\ne y$ the path $P$ avoids $A$ and $N_{X'}(A)$.

If the bound fails, $e(J)\ge e(A)+|N_A(X)|>a(|J|-4)+\min\{a,6\}$.
Take a minimal subgraph in~\eqref{ec:dense}. Unless the bipartite
alternative holds, in case~1 use Lemma~\ref{fr:pure}(2).
The lengths via $C$ minus two include $1,3,c-3,c-1$, missing just
$5,11,13$ or $5,7,13$ in their class. In case~2 they include $r,c-r$.
Link $u,v$ to the subgraph and use Corollary~\ref{r19:arcs}(2)
with $l=t,s=1,j=3$. Both give a forbidden cycle.

Otherwise $J$ contains a 5-connected bipartite $K$ with $\delta(K)>a$.
We need $u\in K$, $a=5.25$, since otherwise $K$ or $K-u$ is
excluded in $Z$. Two neighbors of $u$ in $K$ have distinct neighbors
$x,x'\in X'$, since otherwise one vertex of $X'$ can replace $u$.
In $K-u$ they admit four even lengths in steps of two by~\cite{COY}.
Via $x,x'$ and $C$ they admit $6,c+2$ if two indices, one from
each, have distance two. Otherwise they share $i+1$ or $i-1$ and
some indices have distance four, giving $4,8,c$. Both sets have
largest gap at most eight modulo fourteen, a contradiction.
\end{proof}

\begin{theorem}\label{et:end}
For $t=7,8$ let $D$ be as in Lemma~\ref{core}. The length of a
longest even cycle shorter than $2t$ in $D$
cannot be ten, nor can it be twelve for $t=7$.
\end{theorem}
\begin{proof}
Suppose otherwise and choose $C$ as above. Every position has an
external neighbor and $Z$ satisfies the hypotheses of
Lemma~\ref{fr:quotient}, by Lemmas~\ref{smad:nobip} and~\ref{na:edge}
for $c=12$ and Lemmas~\ref{r20:tendif} and~\ref{rt:not} for $c=10$.

Write $B,P,M$ for the vertices of weights zero, one and at least two.
Take $R,F,H$ as in Lemma~\ref{rt:pay} for $c=10$, empty for $c=12$.
Put $a=5.25$ for $t=7$, $a=103/16$ for $t=8$, $\lambda=t-.5-a$.
By~\eqref{nn:c} and Lemma~\ref{rt:pay},
\begin{equation}\label{fr:average}
 az-e(Z)<\sum_{v\in M}(s_v-\lambda)-\lambda|B|-(\lambda-1)|P|
 \le\sum_{v\in M}(s_v-\lambda)-\lambda|H|-(\lambda-1)|F|.
\end{equation}
Suppose $M\ne\varnothing$. For each $i$ choose $y$ with $i\in I_y$
and let $X_i$ contain the vertices of $M$ meeting the index condition
of Lemma~\ref{fr:quotient}(1) for $t=7$ or (2) for $t=8$,
retaining just one of each pair defining $F$, whose indices coincide.
All indices of $X_i$ have parity opposite to $i$, so $y\notin X_i$.
For $X_i\ne\varnothing$, Lemmas~\ref{fr:quotient} and~\ref{rt:pay} give
$az-e(Z)\ge a|X_i|-\tfrac32|X_i\cap(R-F)|$ for $c=10$.
For $c=12$ instead subtract $|X_i|/2$. Indeed, Lemma~\ref{nc:mixed}
leaves just $\{i+1,i+3\}$ and $\{i-1,i-3\}$, so~\eqref{smad:shift}
excludes a common neighbor, giving $e(X_i)\le |X_i|/2$.
At least one set is nonempty by the counts below, so the bounds hold
also for empty sets.

Average over $i$. For $c=12$ every pair qualifies twice, giving
$(a-.5)/6>2-\lambda$ per member of $M$. For $c=10$, up to symmetry,
$\{0,2\},\{0,4\},\{0,2,4\},\{0,2,6\}$ qualify for $t=7$
at $3,9$ and $1,3$ and $1,3,5,9$ and $3,5,7,9$, respectively.
For $t=8$ only distance one is needed, so $\{0,4\}$ qualifies four
times. Four or five indices qualify five times in either case.
Thus contributions per vertex, shared equally within pairs defining
$F$, are bounded below as follows.
\[
\begin{array}{c|ccccc}
 &s_v=2,\ v\notin R&R-F&F&s_v=3&H\\ \hline
 &a/5&(a-1.5)/5&(t-6)a/10&2a/5&a/2\\
 &\ge2-\lambda&\ge2-\lambda&\ge3-2\lambda&\ge3-\lambda&\ge5-2\lambda
\end{array}
\]
Substitution of $\lambda=5/4,17/16$ gives the last row, contradicting
\eqref{fr:average}. Finally for $M=\varnothing,t=8$ take external
neighbors at zero and one as the singleton $X$ and $y$ in
Lemma~\ref{fr:quotient}(2), giving $e(Z)\le az$, also impossible.

\emph{The remaining case $t=7$.}
Now $P_i=N_Z(p_i)$ are disjoint with union $P$. Put $p=|P|$ and $b=|B|$.
Put $r=h-3$. Then $\delta(Z)\ge6$, $Z$ is 3-connected by
Lemma~\ref{et:three} and $e(Z)\ge5.5z+b+9.5$ by~\eqref{nn:c}.

If $P$ is not independent, take the last edge $xv$ of a longest path
in $Z[P]$, $x\in P_0$, $v\in P_d$, $0\le d\le h$.
By~\eqref{smad:shift}, $d\ne1$. By~\eqref{fa:path} the path has
at most $c$ vertices, so $d_Z(v)\le b+c-1$ and $e(Z-v)\ge5.5z-1.5$.
Go from $x$ directly or via $v$ to the cycle and take either arc to
$i\ne0,d$, ending in $P_i$. Subtracting two gives
$\{i,c-i,1+|i-d|,1+c-|i-d|\}$.
For even $d$ take $i=d/2$ if positive, $i=r$ otherwise.
The consecutive pairs start at $i,c-i$, at distance at least four
modulo fourteen. Apply Lemma~\ref{r30:pairs} to $Z-v$ with $a\le5.5$.
For $d=3,5$ take $i=4,1$, respectively. The sets
$\{2,4,c-4,c\}$ and $\{1,5,c-3,c-1\}$ each miss three terms
of their class that do not form a single run. Apply Lemma~\ref{fr:pure}(2) to $Z-v$ at $5.25$.
Both give a contradiction.

Write degrees in $Z$. For $x\in P_j$, $Z-x$ is 3-connected by
Lemma~\ref{et:three} since $N_Z(x)\subseteq B$.
If neighbors $v,w$ of $x$ are adjacent,
$e(Z-x-w)\ge4.5z+11.5$ since $d(x)\le b$ and $d(w)<z$.
Go from $v$ via $x$ or $wx$ to $p_j$, then along either arc to
$p_{j+r}$ and on to $P_{j+r}$. This gives a translate of $0,1,6,7$,
contrary to Lemma~\ref{r30:pairs} at $4.5$.
Thus $d(v)\le b-1$ for $v\in B$. Indeed each member of $N_P(v)$
has at least five other neighbors in $B$, all missing $v$.
As Lemma~\ref{lem:xii-five} excludes $K_{6,6}$, Lemma~\ref{r22:alternating}
with parameter five matches $N_P(v)$ into these nonneighbors.

If distinct $x,x'\in P_{i-r}\cup P_{i+r}$ share a neighbor $v$,
then $d(x)>z/4$. Otherwise $Z-x-v$ is 2-connected with at least
$5.25z+11.5$ edges. From $x'$ go directly or via $vx$ to the cycle,
then by either arc to $p_i$ and on to $P_i$. Up to translation we obtain
$0,2,6,8$, missing just $4,10,12$, contrary to
Lemma~\ref{fr:pure}(2).

By Lemma~\ref{sm:bipmin} with $(5,15,6)$, $e(P,B)\le5(z-3)$, so
at most nineteen vertices of $P$ have degree above $z/4$. For some $i$
the others in $P_{i-r}\cup P_{i+r}$ form a set $X$ of size at least
$2(p-19)/c$ by averaging. If empty use a singleton in $P_{i+r}$.
Thus $X$ is independent with disjoint neighborhoods, $a|X|\ge p-19$
for $a=103/16$, and any $y\in P_i$ has at least six neighbors in $Z-X$.
By Lemma~\ref{fr:quotient}(2),
$6.5z+9.5\le e(Z)+p\le a(z-|X|-3)+6+p\le a(z-3)+25$, impossible.
\end{proof}

\subsection{Choosing an even cycle and completing the proof}\label{cy:main}
\begin{proof}[Proof of Theorem~\ref{r21:dense}]
For $t=3$ Theorem~\ref{m6:th:block} gives $2e(B)\le5|B|-10<5|B|-9$.
Otherwise take $D$ as in Lemma~\ref{core}. By Theorem~\ref{cuts:unified}
we have $t\ge7$, with a 10- or 12-cycle if $t=7$.
Theorems~\ref{smad:long} and~\ref{et:end} exclude every even cycle
of length in $(b_*,2t)$, since for $t\ge9$ we have $b_*\ge10$.
Thus $t\ge8$.

Take a shortest even cycle $C$ longer than $2t$ as in Section~\ref{oo:sec}.
By Lemma~\ref{r19:half} each position has at least two external neighbors.
By Lemma~\ref{oo:two} and~\eqref{oo:total}, $Z=D-C$ is 3-connected, contains no 2-connected
bipartite subgraph of minimum degree at least $t-2$ and satisfies
$e(Z)+p(Z)\ge(t-.5)z$. For $8\le t\le11$ Lemmas~\ref{cy:one}
and~\ref{nn:triple} contradict each other.

Finally let $t\ge12$ and $a=t-5/2\ge a_t$. By Lemma~\ref{oo:two}
take $G\subseteq Z$ with $e(G)>a|G|$. Since $|G|>2a+1$ and $4a>6$, we can choose
$X\subseteq G$ by~\eqref{pr:min}. A bipartite subgraph of minimum degree
greater than $a$ has minimum degree at least $t-2$. Thus
Lemma~\ref{dense:common} implies that $X$ is 4-connected, remains
nonbipartite after any edge deletion and satisfies $i_X(S)>a_t|S|$
for $1\le |S|\le |X|-4$.
Choose distinct external neighbors of $p_0$ and $p_{|C|/2-\lfloor t/2\rfloor}$.
By Menger's theorem in $Z$, we can join them by disjoint paths to
distinct vertices of $X$. Stopping each path at its first vertex in $X$
and adding the two edges to $C$ contradicts Lemma~\ref{r19:two}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Proposition~\ref{r21:periodprop} with $t=k/2$, using
Theorem~\ref{r21:dense}. This also gives~\eqref{r21:gap}.
\end{proof}

\section*{Declaration of AI use}
Under the author's guidance, ChatGPT 6.3 Astra provided proofs, including the
simplifications in this version. 

\begingroup\small
\phantomsection

\endgroup
\end{document}